%% file: main.tex
\documentclass[aps,prx,twocolumn,superscriptaddress,amsmath,amssymb,longbibliography]{revtex4-2}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsthm}
\usepackage{mathtools}
\usepackage{mathrsfs}
\usepackage{bm}
\usepackage{braket}
\usepackage{booktabs}
\usepackage{graphicx}
\usepackage{microtype}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue,hypertexnames=false]{hyperref}

\newtheorem{theorem}{Theorem}

\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\Tr}{\operatorname{Tr}}

\begin{document}

\title{Testing Quantum Entanglement Across States, Unitaries, and Channels}

\author{Shuaifan Cao}
\affiliation{State Key Laboratory of Surface Physics, Institute of Nanoelectronics and Quantum Computing, and Department of Physics, Fudan University, Shanghai 200433, China}
\affiliation{Shanghai Buchou Quantum Technology Co., Ltd.}
\author{Xinyang Yu}
\affiliation{State Key Laboratory of Surface Physics, Institute of Nanoelectronics and Quantum Computing, and Department of Physics, Fudan University, Shanghai 200433, China}
\affiliation{Shanghai Buchou Quantum Technology Co., Ltd.}
\author{Xiaopeng Li}
\email[Corresponding author: ]{xiaopeng\_li@fudan.edu.cn}
\affiliation{State Key Laboratory of Surface Physics, Institute of Nanoelectronics and Quantum Computing, and Department of Physics, Fudan University, Shanghai 200433, China}
\affiliation{Shanghai Buchou Quantum Technology Co., Ltd.}
\date{\today}

\begin{abstract}
Deciding whether a classically specified density matrix is positive under partial transpose (PPT) is an elementary eigenvalue check, whereas deciding separability (SEP) is a hard convex membership problem. When information must instead be extracted from copies of an unknown state or queries to an unknown operation, we show that this complexity ordering can invert---and that its sign depends on the measurement architecture. On balanced $d\times d$ states at trace-distance gap $\varepsilon=c d^{-\alpha}$ (fixed sufficiently small $c>0$, fixed $0<\alpha<1/2$), SEP costs fewer copies than PPT under collective or preassigned single-copy measurements (by $d^{1-2\alpha+o(1)}$), whereas classical adaptive single-copy feedback reverses the ordering so that PPT beats SEP by $d^{2\alpha+o(1)}$. In multipartite systems, we establish a fixed-party hierarchy $\mathrm{SEP}_k\ll\mathrm{BISEP}_k\ll\mathrm{PPT}_k$, a three-regime Pauli-weight phase transition for $n$-qubit separability ($2+H_2(1/\log_2 3)\approx 2.950$ at $\varepsilon=2^{-n/2}$), and a $2^{n-O(\sqrt{n\log n})}$ separation between all-cut $\mathrm{PPT}_n$ ($4^{n+o(n)}$ collective, $8^{n+o(n)}$ single-copy) and $\mathrm{SEP}_n$ at fixed sufficiently small gap. For $k$-partite product and product-preserving unitaries of dimension $N$ through their exact half-diamond radii $R_K$ ($R_{E_2}=\sin(3\pi/8)$ for two qubits), testing costs $\Theta(N/\varepsilon)$ queries unless sequential coherent access to both $U$ and $U^\dagger$ lowers it to $\Theta(\sqrt N/\varepsilon)$. By contrast, on $x\to y$ memoryless channels in the small-gap regime whenever $\min(x,y)\varepsilon^2$ grows as a positive power of $xy$, causality prevents coherent quantum memory from overturning the polynomial entanglement-breaking (EB) advantage over PPT and antidegradable (AD) channels, while at fixed output dimension $y$ and fixed sufficiently small gap Choi and diamond PPT exponents separate polynomially.
\end{abstract}

\maketitle

\section{Introduction}
\label{sec:intro}

\subsection{Measurement-dependent ordering of entanglement tests}

Quantum entanglement is organized by nested geometric classes whose classical decision complexities differ sharply. For a bipartite mixed state $\rho$ on $\mathbb{C}^a\otimes\mathbb{C}^b$, positivity under partial transpose ($\rho^{\Gamma}\succeq 0$, defining the class $\mathrm{PPT}$) is verified in polynomial time by computing the smallest eigenvalue of $\rho^{\Gamma}$, whereas membership in the convex hull of product states ($\mathrm{SEP}$) is an intractable convex optimization problem in high dimension. In a laboratory or statistical learning setting, however, the experimenter is not handed the classical matrix entries of $\rho$; information must be extracted from $T$ independent copies of $\rho$ or $Q$ black-box queries to an unknown unitary gate or noisy channel~\cite{MontanaroDeWolf2016}.

This operational shift raises a basic question: when sample or query complexity is the bottleneck, does testing the computationally simpler relaxation ($\mathrm{PPT}$) remain easier than testing the tighter convex hull ($\mathrm{SEP}$), and how do classical feedback, coherent quantum memory, and inverse oracle access alter the answer across states, unitaries, and channels? Because set inclusion $\mathrm{SEP}\subseteq\mathrm{PPT}$ shifts both sides of a property-testing promise simultaneously---enlarging the YES region while shrinking the $\varepsilon$-far NO region---inclusion alone imposes no complexity ordering (Appendix~\ref{app:geometry}).

Our central finding is that the statistical complexity ordering between $\mathrm{SEP}$ and $\mathrm{PPT}$ is controlled by the measurement architecture and reverses sign when classical feedback is enabled. Consider a balanced $d\times d$ bipartite system (or a $d\to d$ memoryless channel) at precision $\varepsilon=c_0 d^{-\alpha}$ with fixed sufficiently small $c_0>0$ and fixed $\alpha\ge 0$. Table~\ref{tab:central-reversal} summarizes the limiting logarithmic cost ratio $\lim_{d\to\infty}\log_d(\text{cost}_1/\text{cost}_2)$ across the five core experimental models. Throughout the open precision window $0<\alpha<1/2$, testing $\mathrm{SEP}$ is polynomially cheaper than testing $\mathrm{PPT}$ under collective multi-copy measurements and under preassigned single-copy measurements, yet classical adaptivity between single-copy measurements flips the exponent from $+(1-2\alpha)$ to $-2\alpha$. At $\alpha=1/4$, for instance, $\mathrm{SEP}$ beats $\mathrm{PPT}$ by $d^{1/2+o(1)}$ in collective and preassigned single-copy testing, while $\mathrm{PPT}$ beats $\mathrm{SEP}$ by $d^{1/2+o(1)}$ under adaptive single-copy measurements. For memoryless channels, by contrast, even unrestricted coherent adaptive quantum memory cannot overturn the polynomial advantage of entanglement-breaking ($\mathrm{EB}$) testing over $\mathrm{PPT}$ and antidegradable ($\mathrm{AD}$) testing throughout $0\le\alpha<1/2$.

\begin{table}[t]
\centering
\caption{Limiting dimension-exponent ratios $\lim_{d\to\infty}\log_d(\text{numerator}/\text{denominator})$ on balanced $d\times d$ states and $d\to d$ channels at $\varepsilon=c_0 d^{-\alpha}$ (fixed sufficiently small $c_0>0$, fixed $\alpha\ge 0$, $v_+=\max(v,0)$). Classical feedback reverses the sign of the bipartite state separation on $0<\alpha<1/2$, whereas coherent quantum feedback preserves the channel separation.}
\label{tab:central-reversal}
\begin{tabular}{@{}llr@{}}
\toprule
Experiment & Cost ratio & Exponent \\
\midrule
Collective state measurements (C) & $\mathrm{PPT}/\mathrm{SEP}$ & $(1-2\alpha)_+$ \\
Preassigned single-copy (N) & $\mathrm{PPT}/\mathrm{SEP}$ & $(1-2\alpha)_+$ \\
Adaptive single-copy (A) & $\mathrm{PPT}/\mathrm{SEP}$ & $-\min(2\alpha,1)$ \\
Parallel channel queries ($\parallel$) & $\mathrm{PPT\text{ or }AD}/\mathrm{EB}$ & $(1-2\alpha)_+$ \\
Adaptive channel queries ($\mathrm{ad}$) & $\mathrm{PPT\text{ or }AD}/\mathrm{EB}$ & $(1-2\alpha)_+$ \\
\bottomrule
\end{tabular}
\end{table}

Three general mechanisms explain the full landscape across states, unitaries, and channels. First, \emph{decomposition geometry compresses verification}: applying a known local depolarization channel preserves trace distance up to a universal factor while embedding each target inside the convex hull of a compact finite dictionary whose log-size scales far below the $\Theta(D^2)$ tomography scale---namely $O(b)$ for bipartite $\mathrm{SEP}$, $O(rb)$ for Schmidt number $\mathcal{S}_r$, $O_k(z)$ for fixed-$k$ partition hulls with largest block $z$, and $O(n\log(2n))$ for $n$-qubit product states (Appendix~\ref{app:entropy}). A Kubo--Mori relative-entropy learning step paired with a noncommuting swap U-statistic verified directly against the actual noisy target achieves log-free sample bounds well below full tomography.

Second, \emph{feedback plays distinct statistical roles across states and channels}. On states, classical adaptive single-copy measurements can form unbiased estimates of matrix-vector products $\rho^{\Gamma}v$ and run stochastic preconditioned power iteration directly on the partial transpose, cutting the single-copy $\mathrm{PPT}$ cost by a full local dimension factor while $\mathrm{SEP}$ remains hard even under a $\mathrm{PPT}$ input promise (Appendix~\ref{app:bipartite}). On memoryless channels, a causal adaptive circuit may retain arbitrary quantum memory and interleave arbitrary CPTP operations between queries, yet a weighted Schatten-$p$ recursion over correlated Choi slots (Appendix~\ref{app:indist}) proves that causality and trace preservation lock down multi-slot perturbation growth in the small-gap regime, keeping $\mathrm{PPT}$ and $\mathrm{AD}$ at the full channel-tomography scale while $\mathrm{EB}$ remains polynomially cheaper whenever $\min(x,y)\varepsilon^2$ grows as a positive power of the Choi dimension $D=xy$ (e.g., $0\le\alpha<1/2$ for balanced $d\to d$ channels at $\varepsilon=c_0 d^{-\alpha}$, merging with tomography up to logarithms for $\alpha\ge 1/2$).

Third, \emph{reversibility, multipartite intersections, and metric geometry induce sharp transitions}. For composite product or product-preserving unitaries, parallel inverse queries yield no asymptotic gain over forward-only access; achieving a quadratic $\Theta(\sqrt N)$ speedup requires sequential coherent access to both $U$ and $U^\dagger$ to implement amplitude amplification around the unknown gate. In many-qubit systems, the dominant Pauli weight of product states shifts with $\varepsilon$, creating a three-regime phase transition strictly below fixed-party extrapolation, while simultaneously enforcing $\mathrm{PPT}$ across all $2^{n-1}-1$ cuts drives an exponential $2^{n-o(n)}$ gap against $\mathrm{SEP}$. Finally, on rectangular channels with fixed output dimension $y$, switching from worst-input diamond distance to normalized Choi distance alters the input-dimension exponent for $\mathrm{PPT}$ testing.

\subsection{Unified framework, distances, and access models}

Let $\mathcal{X}$ be a compact space of finite-dimensional quantum states, unitary channels, or CPTP maps, let $K\subseteq\mathcal{X}$ be a nonempty compact target class, and let $P\subseteq\mathcal{X}$ be a compact input promise (normally $P=\mathcal{X}$). For a metric $\Delta$ taking values in $[0,1]$, define
\begin{align}
\Delta(z,K)&=\min_{w\in K}\Delta(z,w),\qquad Y=P\cap K, \nonumber\\
N_\varepsilon&=\{z\in P:\Delta(z,K)\ge\varepsilon\}.
\label{eq:promise}
\end{align}
A tester must accept every $z\in Y$ and reject every $z\in N_\varepsilon$ with worst-case probability at least $2/3$. The complexity is the minimum worst-case number of independent copies $T$ (for states) or black-box calls $Q$ (for operations); perfect completeness requires acceptance probability $1$ on $Y$. Classical computation, known quantum operations, and ancillary registers are unrestricted. When $Y\neq\varnothing$, both promises are nonempty precisely for $0<\varepsilon\le R_K(P)=\max_{z\in P}\Delta(z,K)$ (written $R_K$ for $P=\mathcal{X}$), with closed NO threshold retaining all farthest objects at $\varepsilon=R_K$.

For states we use half trace distance $\Delta_{\rm tr}(\rho,\sigma)=\frac{1}{2}\|\rho-\sigma\|_1$. For channels $\mathcal{N},\mathcal{M}$ from input dimension $x$ to output dimension $y$ (including unitary channels modulo global phase), we use half diamond distance $\Delta_\diamond(\mathcal{N},\mathcal{M})=\frac{1}{2}\|\mathcal{N}-\mathcal{M}\|_\diamond$~\cite{Watrous2009} and normalized Choi trace distance $\Delta_J(\mathcal{N},\mathcal{M})=\frac{1}{2}\|J_{\mathcal N}-J_{\mathcal M}\|_1$, where $J_{\mathcal N}=(\mathrm{id}\otimes\mathcal{N})(\Phi_x)$, $\Phi_x=|\phi_x\rangle\langle\phi_x|$, and $|\phi_x\rangle=x^{-1/2}\sum_{i=0}^{x-1}|ii\rangle$. Every comparator is CPTP ($J\succeq 0$, $\Tr_{\rm out}J=I_x/x$). Since $2\Delta_\diamond=x\max_{\rho\succeq 0,\Tr\rho=1}\|(\sqrt\rho\otimes I_y)(J_{\mathcal N}-J_{\mathcal M})(\sqrt\rho\otimes I_y)\|_1$, one has $\Delta_J\le\Delta_\diamond\le x\Delta_J$, and therefore $Q_J(\varepsilon)\le Q_\diamond(\varepsilon)\le Q_J(\varepsilon/x)$ within every channel access model.

For states, we compare collective multi-copy POVMs ($\mathrm{C}$), adaptive single-copy POVMs with unrestricted classical memory ($\mathrm{A}$), and preassigned single-copy POVMs with shared randomness ($\mathrm{N}$), where every single-copy POVM may act jointly across all subsystems of that copy; thus $T_{\rm C}\le T_{\rm A}\le T_{\rm N}$. For memoryless channels, parallel testers ($\parallel$) apply $\mathcal{N}^{\otimes Q}$ in one layer to a possibly entangled probe followed by a joint measurement, while causal adaptive testers ($\mathrm{ad}$) interleave $Q$ forward calls to $\mathcal{N}$ with arbitrary intermediate CPTP maps and coherent quantum memory (with no access to an inverse, controlled oracle, or Stinespring environment), giving $Q_{\rm ad}\le Q_\parallel$. For unitaries, $+$ provides forward calls to $U$, and $\pm$ provides calls to both $U$ and $U^\dagger$ at unit cost per call, yielding four models ordered by $Q^\pm\le Q^+$ at fixed depth and $Q_{\rm ad}\le Q_\parallel$ for fixed direction access.

Throughout, $D$ denotes total state or channel Choi dimension, $u=\varepsilon^{-2}$, $L=\log(2D)$ (natural logarithms unless a base is indicated), and we define the three master scaling functions
\begin{align}
B_D(z)&=Du\min(zu,D), \nonumber\\
F_D(z)&=D B_D(z),\qquad G_D(z)=D^2 z u.
\label{eq:master-scales}
\end{align}
We write $f\asymp g$ for equality up to absolute constants, and $\widetilde\Theta,\widetilde O,\widetilde\Omega$ suppress only powers of $L=\log(2D)$ unless stated otherwise. In summary tables, a bare entry $V$ stands for $\widetilde\Theta(V)$, and $[V,W]$ denotes lower bound $\widetilde\Omega(V)$ and upper bound $\widetilde O(W)$.

\subsection{Relation to prior work}

Our results build on and extend several active lines of quantum property testing and learning theory. For bipartite collective separability testing on $d\times d$ states, B\u{a}descu and O'Donnell~\cite{BadescuODonnell2020} proved a lower bound $\Omega(d^2/\varepsilon^2)$ for small gaps $\varepsilon=\Omega(1/\sqrt d)$, while O'Donnell and Wright's state tomography~\cite{ODonnellWright2016} supplies the baseline $O(D^2/\varepsilon^2)$ for arbitrary state properties. In closely related contemporary work, Shiwei Chen~\cite{Chen2026FixedGap} established the fixed-gap collective sample complexity $\Theta(d^3)$ for balanced $\mathrm{SEP}$, $O(uv^2)$ and $\Omega(uv^2/\log^4 v)$ for rectangular $u\times v$ $\mathrm{SEP}$, and fixed-gap bounds for fixed Schmidt number $\chi$. In particular, the cubic dimension exponent for balanced collective $\mathrm{SEP}$ at fixed small gap belongs to Ref.~\cite{Chen2026FixedGap}. Here we resolve the uniform precision dependence $\Theta(\min\{d^3/\varepsilon^4,d^4/\varepsilon^2\})$ and its transition at $\varepsilon=d^{-1/2}$, establish the full six-cell collective and single-copy $\mathrm{SEP}$--$\mathrm{PPT}$ phase diagrams with the classical-feedback ordering reversal (Theorem~\ref{thm:bipartite}), treat growing mixed-state Schmidt number up to maximal entanglement depth $r=a-1$ (Appendix~\ref{app:schmidt}), and solve the multipartite and growing-$n$-qubit regimes (Theorem~\ref{thm:multipartite}).

The role of quantum versus classical memory in learning experiments was highlighted by Chen, Cotler, Huang, and Li~\cite{ChenCotlerHuangLi2021} and Huang \emph{et al.}~\cite{HuangEtAl2022Science}. For pure states, Harrow and Montanaro~\cite{HarrowMontanaro2013} and Soleimanifar and Wright~\cite{SoleimanifarWright2022} analyzed the two-copy product test; recent works by Beckey \emph{et al.}~\cite{BeckeyEtAl2025} and Akresh and Beckey~\cite{AkreshBeckey2026} studied single-copy pure product testing and PPT relaxations on measurement operators, while Wang~\cite{Wang2026Unified} developed a unified functional-estimation lower-bound framework for spectrum, operator-rank, and Schmidt-rank properties up to polylogarithmic factors. By contrast, Theorems~\ref{thm:bipartite} and~\ref{thm:multipartite} treat worst-case mixed-state convex hulls and all-cut PPT state properties, showing that even within single-copy measurements classical feedback reverses the $\mathrm{SEP}$--$\mathrm{PPT}$ exponent.

For unitary operations, Haah, Kothari, O'Donnell, and Tang~\cite{HaahKothariODonnellTang2023} established $\Theta(N^2/\varepsilon)$ for full diamond-distance estimation, Chen, Wang, and Zhang~\cite{ChenWangZhang2026} established a strict hierarchy for certifying a channel against a single known unitary, and Bao, Gao, and Yao~\cite{BaoGaoYao2026} settled optimal quantum $k$-junta testing with and without inverse queries. Theorem~\ref{thm:unitaries} instead characterizes testing composite product and product-preserving unitary classes across all four depth-and-direction models up to exact maximal radii with universal constants.

For general CPTP channels, full diamond-norm tomography scales as $\Theta(D^2/\varepsilon^2)$ at unrestricted Kraus rank, established recently by Mele and Bittel~\cite{MeleBittel2025} and Chen, Girardi, Oufkir, Yu, and Zhang~\cite{ChenGirardiOufkirYuZhang2026} alongside average-case and diamond channel testing~\cite{RosenthalEtAl2026}, incoherent certification~\cite{FawziEtAl2023}, and channel singular-value transformation~\cite{NiwaEtAl2025}. Taking full channel tomography as the baseline (with a self-contained proof in Appendix~\ref{app:entropy}), Theorem~\ref{thm:channels} determines which composite channel entanglement classes ($\mathrm{PPT}$ and $\mathrm{AD}$) inherit that full tomography cost even under coherent feedback, which class ($\mathrm{EB}$) escapes it polynomially in the small-gap regime whenever $\min(x,y)\varepsilon^2=D^{\Omega(1)}$ (merging with tomography up to logarithms for $\varepsilon\lesssim\min(x,y)^{-1/2}$), and how diamond and Choi distances separate polynomially at fixed output dimension.

\section{Bipartite States: Classical-Feedback Reversal and Full-Gap Structure}
\label{sec:bipartite}

On $\mathbb{C}^a\otimes\mathbb{C}^b$ with $2\le a\le b$ and $D=ab$, $\mathrm{SEP}=\mathcal{S}_1$ is the convex hull of pure product states and $\mathrm{PPT}=\{\rho:\rho^{\Gamma_A}\succeq 0\}$. Both sets are compact and convex with $\mathrm{SEP}\subseteq\mathrm{PPT}$, equality holding if and only if $(a,b)\in\{(2,2),(2,3)\}$~\cite{Horodecki1996}. Beyond those two low-dimensional cases, bound-entangled states populate the gap $\mathrm{PPT}\setminus\mathrm{SEP}$. Our first main theorem resolves the bipartite testing phase diagram across all three measurement models, including PPT-promised bound entanglement, maximal-distance endpoints, and interior large-gap regimes.

\begin{figure*}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig1.pdf}
\caption{Classical-feedback reversal on bipartite states versus causal persistence on memoryless channels. (a)~Asymptotic copy-complexity exponents $\lim_{d\to\infty}\log_d T$ versus precision exponent $\alpha$ ($\varepsilon=c_0 d^{-\alpha}$, fixed sufficiently small $c_0>0$, fixed $\alpha\ge 0$) on balanced $d\times d$ states across collective (C), preassigned single-copy (N), and adaptive single-copy (A) measurements (Theorem~\ref{thm:bipartite}). Over the shaded window $0<\alpha<1/2$, SEP (solid) lies strictly below PPT (dashed) in C and N, whereas classical feedback reverses the ordering in A so that PPT lies strictly below SEP (e.g., at $\alpha=1/4$, SEP beats PPT by $d^{1/2+o(1)}$ in C/N while PPT beats SEP by $d^{1/2+o(1)}$ in A). (b)~Query-complexity exponents $\lim_{d\to\infty}\log_d Q$ on balanced $d\to d$ channels (Theorem~\ref{thm:channels}): across both parallel and coherent adaptive strategies, EB lies strictly below PPT and AD by $1-2\alpha$ in exponent (a query factor $d^{1-2\alpha+o(1)}$) for $0\le\alpha<1/2$ and merges with them at $4+2\alpha$ for $\alpha\ge 1/2$, showing no reversal. (c)~Rectangular bipartite state phase diagram in $(v,w)$ with $a=D^{v+o(1)}$ and $\varepsilon=D^{-w+o(1)}$ ($0<\varepsilon\le c$), demarcating the guaranteed simultaneous reversal wedge $1-2v<2w<v$ (opening at $v>1/3$), the open adaptive rectangular region, and the tomography-dominated region $2w\ge v$.}
\label{fig:reversal}
\end{figure*}

\begin{theorem}[Bipartite states and feedback reversal]
\label{thm:bipartite}
Let $2\le a\le b$, $D=ab$, $u=\varepsilon^{-2}$, $h=\min(a,u)$, and $\gamma=\max(a/b,1/a)$.
\begin{enumerate}
\item \emph{Small-gap six-cell diagram.} There exists an absolute constant $c>0$ such that for every $0<\varepsilon\le c$, the sample complexities satisfy Table~\ref{tab:bipartite} (up to powers of $L=\log(2D)$). The $\mathrm{SEP}$ row also holds under a $\mathrm{PPT}$ input promise whenever the system contains a $2\times 4$ or $3\times 3$ local subspace; in $2\times 2$ and $2\times 3$, $\mathrm{SEP}=\mathrm{PPT}$~\cite{Horodecki1996} and the restricted NO promise is empty. For unrestricted $\mathrm{SEP}$, the collective upper bound is $O(B_D(b))$ for every $\varepsilon>0$, and the matching lower bound is log-free for $0<\varepsilon\le c$ whenever $a\ge D^\xi$ (fixed $\xi>0$, constants depending on $\xi$). In particular, for balanced $d\times d$ states at $0<\varepsilon\le c$,
\begin{equation}
T_{\rm C}(\mathrm{SEP})=\Theta\!\left(\min\!\left\{\frac{d^3}{\varepsilon^4},\frac{d^4}{\varepsilon^2}\right\}\right).
\label{eq:balanced-sep}
\end{equation}
The adaptive $\mathrm{PPT}$ upper bound is $O(G_D(b)L^2)$.
\item \emph{Reversal conditions.} In the small-gap domain $0<\varepsilon\le c$ of item~1, up to logarithms $\mathrm{PPT}/\mathrm{SEP}$ has order $a/h$ in $\mathrm{C}$ and $\mathrm{N}$, whereas $\mathrm{SEP}/\mathrm{PPT}$ lies between $\gamma h$ and $h$ in $\mathrm{A}$. Writing $a=D^{v+o(1)}$ and $\varepsilon=D^{-w+o(1)}$ with $0<\varepsilon\le c$, a sufficient condition for simultaneous ordering reversal by positive powers of $D$ is $1-2v<2w<v$, and a necessary condition is $0<2w<v$.
\item \emph{Exact endpoints and interior bounds.} Both unrestricted targets have radius $R=1-1/a$, attained precisely by states locally isometric to $\Phi_a\otimes\tau$ with $\tau$ on the $b$-dimensional side of rank at most $\ell=\lfloor b/a\rfloor$. Setting $\delta=R-\varepsilon$, throughout $0\le\delta\le c\min\{\max(a^{-2},b^{-1}),\ell^{-1/2}\}$ both targets obey $T_{\rm C}\asymp\ell$ and $T_{\rm A}\asymp T_{\rm N}\asymp\ell\sqrt D$. Moreover, for every $0<\varepsilon<R$, with $p=1+\log b/\log a$ and $L_\delta=C_* L/\delta$ (absolute $C_*,K>0$), both targets satisfy
\begin{equation}
T_{\rm C}\gtrsim\frac{Db\,\delta^{19}}{p^9},\quad T_{\rm A}\gtrsim\frac{D^2\max(a,b/a)}{L_\delta^K},\quad T_{\rm N}\gtrsim\frac{D^2 b}{L_\delta^K},
\label{eq:interior-bipartite}
\end{equation}
via separable YES states and alternatives far from $\mathrm{PPT}$. In particular, when $\varepsilon,\delta$ are bounded below by positive constants and $b\le a^B$ (fixed $B$), $T_{\rm C}(\mathrm{SEP})=\Theta_B(ab^2)$.
\end{enumerate}
\end{theorem}

\begin{table}[t]
\centering
\caption{Small-gap rectangular sample complexities for bipartite $\mathrm{SEP}$ and $\mathrm{PPT}$ on $\mathbb{C}^a\otimes\mathbb{C}^b$ ($2\le a\le b$, $D=ab$, $u=\varepsilon^{-2}$, $h=\min(a,u)$, $\gamma=\max(a/b,1/a)$), up to powers of $L=\log(2D)$. Recall $B_D(b)=Du\min(bu,D)$, $F_D(b)=D B_D(b)$, and $G_D(b)=D^2 bu$.}
\label{tab:bipartite}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}lrrr@{}}
\toprule
Target & Collective ($\mathrm{C}$) & Adaptive ($\mathrm{A}$) & Preassigned ($\mathrm{N}$) \\
\midrule
$\mathrm{SEP}$ & $B_D(b)$ & $[\gamma F_D(b),F_D(b)]$ & $F_D(b)$ \\
$\mathrm{PPT}$ & $D^2 u$ & $G_D(b)$ & $D^3 u$ \\
\bottomrule
\end{tabular}
\end{table}

\noindent\textit{Physical mechanisms and proof overview.}---Figure~\ref{fig:reversal}(a) displays the six-cell exponents on balanced $d\times d$ states. The collective $\mathrm{SEP}$ upper bound $O(B_D(b))$ arises from a log-free relative-entropy dictionary engine (Appendix~\ref{app:entropy}): applying local depolarization $\Lambda=\mathcal{D}_{a,1/2}\otimes\mathcal{D}_{b,1/2}$ (with $\mathcal{D}_{m,1/2}(X)=\frac{1}{2}X+\frac{1}{2}(\Tr X)I_m/m$) preserves trace distances up to the sharp inverse-norm factor $8$ while placing every $\Lambda(\rho)$ for $\rho\in\mathrm{SEP}$ inside the convex hull of an $e^{O(b)}$-element dictionary of rounded product projectors. To prevent false acceptance from the larger enclosing dictionary hull, the verification step uses a noncommuting sum of swap operators centered against a candidate drawn from the \emph{actual} noisy target $\Lambda(\mathrm{SEP})$. Taking the minimum with log-free Schur--Weyl state tomography $O(D^2u)$ yields $O(B_D(b))$. Preassigned single-copy testing incurs an unavoidable extra factor $D$ from measuring one copy at a time ($O(F_D(b))$).

Why does classical feedback accelerate $\mathrm{PPT}$ testing by a full local-dimension factor while leaving $\mathrm{SEP}$ hard? For $\mathrm{PPT}$, we construct a single-copy quantum instrument whose outcomes yield unbiased rank-one matrix-vector multiplications by $\rho^{\Gamma}$ with variance controlled by the marginals $\rho_A\otimes I+I\otimes\rho_B^{\mathsf T}$ (Appendix~\ref{app:bipartite}). After estimating the local marginals to build a preconditioner $J$, adaptive single-copy measurements run stochastic power iteration on the preconditioned partial transpose, detecting negative eigenvalues in $O(D^2buL^2)$ copies---saving a full factor $a$ over preassigned $\mathrm{PPT}$ ($D^3u$). By contrast, hard $\mathrm{SEP}$ instances hide entangled perturbations inside a shared-basis subspace---even within the $\mathrm{PPT}$ cone, using Horodecki's $2\times 4$ range-criterion state~\cite{Horodecki1997} and the $3\times 3$ Tiles unextendible product basis~\cite{BennettEtAl1999} on short sides. Matrix Freedman concentration~\cite{Tropp2011} and Brascamp--Lieb strongly log-concave posterior variance bounds~\cite{BrascampLieb1976} then show that history-dependent single-copy measurements cannot concentrate signal faster than $\widetilde\Omega(\gamma F_D(b))$. Figure~\ref{fig:reversal}(c) maps the resulting rectangular reversal wedge in $(v,w)$. Full proofs appear in Appendices~\ref{app:geometry}--\ref{app:bipartite}.

\noindent\textit{Extension to mixed-state Schmidt number.}---The bipartite framework extends directly from separability ($\mathrm{SEP}=\mathcal{S}_1$) to arbitrary mixed-state entanglement dimensionality $\mathcal{S}_r$ ($1\le r<a$, the convex hull of pure states of Schmidt rank at most $r$), established in full in Appendix~\ref{app:schmidt}. Setting $s=a-r$ and $f=s/a$, $\mathcal{S}_r$ has exact radius $f$ with the same farthest states $\Phi_a\otimes\tau$ as Theorem~\ref{thm:bipartite}. At the maximal gap $\varepsilon=f$, testing $\mathcal{S}_r$ retains a hidden local-embedding cost $T_{\rm C}(f)\asymp br/s$. In the interior, it achieves a log-free collective upper bound $O(\min\{B_D(rb),fD^2u\})$ matching $\widetilde\Theta(B_D(rb))$ throughout $1\le r\le a/2$ for $0<\varepsilon\le cf$, and develops distinct high-Schmidt-number phases for $a/2<r<a$. On balanced $d\times d$ states with $r=d-1$, sufficiently large $d$, and fixed $0<\eta<1$, the collective cost separates into three regimes: $\Theta(1/(d\varepsilon^2))$ for $0<\varepsilon\le d^{-14}$, $\widetilde\Theta_\eta(d^4/\varepsilon)$ for $d^{-3}\le\varepsilon\le(1-\eta)/d$, and $\Theta(d^2)$ for $0\le 1/d-\varepsilon\le c'/d^2$.

\section{Multipartite Hierarchies and Many-Qubit Phase Transitions}
\label{sec:multipartite}

Moving beyond two parties introduces a fundamental structural contrast: separability classes such as biseparability ($\mathrm{BISEP}_k$) allow a mixed state to change its product bipartition from term to term in the convex combination, whereas all-cut $\mathrm{PPT}_k$ requires a single density matrix to pass all nontrivial partial transposes simultaneously. For example, a Bell pair tensored with a third qubit is biseparable yet violates $\mathrm{PPT}$ across any cut splitting the Bell pair; conversely, Appendix~\ref{app:geometry} constructs an explicit six-qubit symmetric-support state (certified via a 28-pivot exact moment matrix and a Motzkin polynomial witness) that is $\mathrm{PPT}$ across all 31 nontrivial cuts yet strictly outside $\mathrm{BISEP}_6$. Our second main theorem settles both the fixed-party multipartite hierarchy and the qualitatively distinct behavior that emerges as the number of qubits $n$ grows.

\begin{figure*}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig2.pdf}
\caption{Fixed-party multipartite hierarchy and growing-$n$-qubit phase transitions (Theorem~\ref{thm:multipartite}). (a)~Excess dimension exponents (after subtracting $k+2\alpha$ in C and $2k+2\alpha$ in A/N) for equal-dimension tripartite states ($k=3$, $d_i=d$, $\varepsilon=c_0 d^{-\alpha}$ with fixed $0<c_0\le c_3$ and fixed $\alpha\ge 0$). Over $0\le\alpha<1/2$, $\mathrm{SEP}_3$, $\mathrm{BISEP}_3$, and $\mathrm{PPT}_3$ separate into three distinct polynomial scales in C and N; over $1/2<\alpha<1$, classical feedback reverses $\mathrm{PPT}_3$ below $\mathrm{SEP}_3$. (b)~Growing $n$-qubit collective separability exponent $E(\beta)=\lim_{n\to\infty}n^{-1}\log_2 T_{\rm C}(\mathrm{SEP}_n)$ versus precision exponent $\beta$ ($u=\varepsilon^{-2}=2^{\beta n+o(n)}$ within $0<\varepsilon\le c_{\rm SEP}$). The exact three-branch Pauli-weight transition (solid blue) bends strictly below naive fixed-$k$ extrapolation $\min(1+2\beta,2+\beta)$ (dashed gray), passing through $E(1)=2+H_2(1/\log_2 3)\approx 2.950$ at $\varepsilon=2^{-n/2}$ (versus $3$). Inset: fixed-gap ($\beta=0$, $0<\varepsilon\le\min(c_{\rm SEP},2^{-31})$) base-2 exponents per qubit comparing $\mathrm{SEP}_n$ against all-cut $\mathrm{PPT}_n$, illustrating the exponential $2^{n-O(\sqrt{n\log n})}$ gap across both collective ($4^{n+o(n)}$ vs.\ $2^{n+o(n)}$) and single-copy ($8^{n+o(n)}$ vs.\ $\le 4^{n+o(n)}$) measurements.}
\label{fig:multipartite}
\end{figure*}

\begin{theorem}[Multipartite hierarchies and many-qubit phase transitions]
\label{thm:multipartite}
\emph{Part I (Fixed number of parties $k\ge 2$).} Let $2\le d_1\le\cdots\le d_k$, $D=\prod_{i=1}^k d_i$, and $d_S=\prod_{i\in S}d_i$. For any nonempty family $\mathcal{F}$ of partitions of $[k]$ into at least two blocks, let $K_{\mathcal F}$ be the convex hull of pure states that factor across some $\pi\in\mathcal{F}$, and set
\begin{equation}
z=\max_{\pi\in\mathcal{F},\,S\in\pi}d_S,\qquad P_*=d_k,\qquad B_*=D/d_1.
\label{eq:mp-params}
\end{equation}
Denote $\mathrm{SEP}_k$ (singleton blocks), $\mathrm{BISEP}_k$ (all bipartitions), and $\mathrm{PPT}_k$ (intersection of PPT across all nontrivial cuts). Define
\begin{align}
X&=\max_{\varnothing\neq S\subsetneq[k]}\min(d_S,D/d_S),\quad h_*=\max_j\frac{d_j}{\prod_{i<j}d_i}, \nonumber\\
H_*&=\max\{X\min(u,X),(D/d_1^2)\min(u,d_1)\}.
\label{eq:mp-aux}
\end{align}
Then for $D\ge D_0(k)$ and $0<\varepsilon\le c_k$ (with constants depending on $k$), the sample complexities satisfy (up to powers of $L$):
\begin{itemize}
\item $T_{\rm C}(K_{\mathcal F})=\widetilde\Theta_k(B_D(z))$ (with log-free upper bound $O_k(B_D(z))$ for every $\varepsilon>0$, and matching log-free lower bound in equal dimensions), $T_{\rm N}(K_{\mathcal F})=O_k(F_D(z))$, and $T_{\rm A}(K_{\mathcal F})=O_k(F_D(z))$;
\item $T_{\rm C}(\mathrm{SEP}_k)=\widetilde\Theta_k(B_D(P_*))$, $T_{\rm N}(\mathrm{SEP}_k)=\widetilde\Theta_k(F_D(P_*))$, and $\widetilde\Omega_k((h_*/P_*)F_D(P_*))\le T_{\rm A}(\mathrm{SEP}_k)\le \widetilde O_k(F_D(P_*))$;
\item $T_{\rm C}(\mathrm{BISEP}_k)=\widetilde\Theta_k(B_D(B_*))$, $T_{\rm N}(\mathrm{BISEP}_k)=\widetilde\Theta_k(F_D(B_*))$, and $\widetilde\Omega_k(G_D(H_*))\le T_{\rm A}(\mathrm{BISEP}_k)\le \widetilde O_k(F_D(B_*))$;
\item $T_{\rm C}(\mathrm{PPT}_k)=\widetilde\Theta_k(D^2u)$, $T_{\rm A}(\mathrm{PPT}_k)=\widetilde\Theta_k(G_D(B_*))$, and $T_{\rm N}(\mathrm{PPT}_k)=\widetilde\Theta_k(D^3u)$.
\end{itemize}
Furthermore, $R_{\mathrm{BISEP}_k}=1-1/d_1$ and $1-1/X\le R_{\mathrm{PPT}_k}\le R_{\mathrm{SEP}_k}\le 1-d_k/D$. For equal local dimensions $d_i=d$ at $\varepsilon=c_0 d^{-\alpha}$ (fixed $0<c_0\le c_k$, fixed $\alpha\ge 0$), the feedback reversal window shifts to $(k-2)/2<\alpha<(k-1)/2$, while for $k\ge 3$ and $0\le\alpha<1/2$, $\mathrm{SEP}_k\ll\mathrm{BISEP}_k\ll\mathrm{PPT}_k$ form three distinct polynomial scales in $\mathrm{C}$ and $\mathrm{N}$.

\emph{Part II (Growing number of $n$ qubits, $D=2^n$).} Put $\mathcal{F}_n(u)=u\max_{0\le w\le n}\binom{n}{w}\min(u,3^w)$ and $A_3=\log_2 3$. There exist absolute constants $c_{\rm SEP},c',C>0$ such that for all sufficiently large $n$ and $0<\varepsilon\le c_{\rm SEP}$,
\begin{equation}
c' n^{-60} 2^{-C\sqrt{n\log(2n)}}\mathcal{F}_n(u)\le T_{\rm C}(\mathrm{SEP}_n)\le C n^{24}\mathcal{F}_n(u).
\label{eq:nqubit-sep}
\end{equation}
Consequently, for $u=2^{\beta n+o(n)}$ with fixed $\beta\ge 0$ (within $0<\varepsilon\le c_{\rm SEP}$) and binary entropy $H_2$ in bits,
\begin{equation}
\lim_{n\to\infty}\frac{\log_2 T_{\rm C}(\mathrm{SEP}_n)}{n}=
\begin{cases}
1+2\beta, & 0\le\beta\le A_3/2,\\
H_2(\beta/A_3)+2\beta, & A_3/2\le\beta\le 3A_3/4,\\
2+\beta, & \beta\ge 3A_3/4.
\end{cases}
\label{eq:pauli-exponent}
\end{equation}
In addition, for every $n\ge 2$ and $\varepsilon>0$, with $p_n=n\log(2n)$, $T_{\rm C}(\mathrm{SEP}_n)\lesssim\min(Dp_n u^2,D^2u)$ and $T_{\rm A}(\mathrm{SEP}_n)\le T_{\rm N}(\mathrm{SEP}_n)\lesssim\min(D^2 p_n u^2,D^3u)$. Finally, for all sufficiently large $n$ and every $0<\varepsilon\le c_{\rm PPT}=2^{-31}$, all-cut $\mathrm{PPT}_n$ satisfies
\begin{align}
2^{2n-C\sqrt{n\log(2n)}}&\le T_{\rm C}(\mathrm{PPT}_n)\le C D^2 u, \label{eq:nqubit-ppt-c}\\
2^{3n-C\sqrt{n\log(2n)}}&\le T_{\rm A}(\mathrm{PPT}_n)\le T_{\rm N}(\mathrm{PPT}_n)\le C D^3 u. \label{eq:nqubit-ppt-a}
\end{align}
At fixed $0<\varepsilon\le\min(c_{\rm SEP},c_{\rm PPT})$, all-cut $\mathrm{PPT}_n$ costs $4^{n+o(n)}$ copies collectively and $8^{n+o(n)}$ one copy at a time, exceeding $\mathrm{SEP}_n$ by at least $2^{n-O(\sqrt{n\log n})}$ in all three models.
\end{theorem}

\noindent\textit{Physical mechanisms and proof overview.}---For fixed $k$, the largest allowed block $z$ controls the convex-hull dictionary cost, whereas the most asymmetric cut ($d_1$ vs.\ $D/d_1$) governs adaptive $\mathrm{PPT}$ power iteration and biseparable radii. To protect a maximizing block $U$ against splits across arbitrary partition families (Appendix~\ref{app:multipartite}), we distinguish two regimes: when no allowed block contains every active site, we attach a star of ancillary pairs centered at an active site $u_0\in U$ so that every split breaks at least one edge---using a single qutrit Pyramid-UPB register~\cite{BennettEtAl1999} per leaf to preserve all-cut $\mathrm{PPT}$ whenever every leaf of $U$ has dimension at least $3$ (covering all $q$-block partitions and site-balanced bipartitions via the largest, necessarily active sites, as well as every family in equal dimensions), omitting star edges altogether for a single prescribed cut (likewise preserving all-cut $\mathrm{PPT}$), and falling back to a qubit Bell star (without a $\mathrm{PPT}$ promise) when an arbitrary family's maximizing block contains an inactive qubit leaf; when an allowed block contains all active sites, the Pyramid-UPB $\mathrm{PPT}$ star protects only the active sites (each of dimension $\ge L^{110}\ge 3$) while each remaining inactive site carries a single label qubit paired with a symmetric-support all-cut $\mathrm{PPT}$ exterior state. For $k=2$, Theorem~\ref{thm:multipartite} specializes identically to Theorem~\ref{thm:bipartite} ($G_D(H_*)=\gamma F_D(b)$).

When $n$ grows on qubits, fixed-$k$ scaling breaks down qualitatively [Fig.~\ref{fig:multipartite}(b)]. Every $n$-qubit pure product projector has squared Hilbert--Schmidt mass $\binom{n}{w}/2^n$ inside the weight-$w$ Pauli subspace of dimension $\binom{n}{w}3^w$. Depending on $u=\varepsilon^{-2}=2^{\beta n+o(n)}$ (within $0<\varepsilon\le c_{\rm SEP}$), an optimal collective tester balances learning the full low-weight Pauli sectors ($3^w\le u$) against sampling product atoms in high-weight sectors ($3^w>u$). At $\varepsilon=2^{-n/2}$ ($\beta=1$), the optimum sits at Pauli weight fraction $w/n=1/\log_2 3\approx 0.631$, yielding exponent $2+H_2(1/\log_2 3)\approx 2.949956$ instead of the fixed-party extrapolation $3$. For all-cut $\mathrm{PPT}_n$, proving an exponential lower bound at a dimension-independent gap ($c_{\rm PPT}=2^{-31}$) requires states that are simultaneously $\mathrm{PPT}$ across all $2^{n-1}-1$ cuts on the YES side and at constant trace distance from the \emph{intersection} on the NO side. We achieve this via Hermite moment-matched finite laws under Pauli partial-transpose basis transformations, certifying NO distance with a summed multi-cut witness $W=\sum_i W_i$ where each summand is positive on its own cut's PPT cone without $W$ itself being PPT (Appendix~\ref{app:multipartite}).

\section{Composite Product and Non-Entangling Unitaries}
\label{sec:unitaries}

We now turn from static states to reversible dynamics on $\mathcal{H}=\bigotimes_{i=1}^k\mathbb{C}^{d_i}$ with $k\ge 2$, $d_i\ge 2$, and total dimension $N=\prod_{i=1}^k d_i$. Two canonical zero-entangling gate classes arise: tensor products of local unitaries $K_k=\{\bigotimes_{i=1}^k A_i: A_i\in U(d_i)\}$, and the class $E_k$ of all unitaries mapping every pure product state to a pure product state, which strictly contains $K_k$ whenever at least two local dimensions coincide (and equals $K_k$ when all $d_i$ are distinct). Even without experimental noise, distinguishing $K_k$ from $E_k$ is operationally sharp: swapping two equal-dimensional subsystems lies in $E_k$ at maximal half-diamond distance $1$ from $K_k$. Theorem~\ref{thm:unitaries} settles both classes across all four depth-and-direction oracle models through their exact promise radii, with uniform absolute constants.

\begin{figure*}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig3.pdf}
\caption{Composite unitary oracle hierarchy and rectangular channel metric inequivalence. (a)~Query complexity scaling versus total gate dimension $N$ (Theorem~\ref{thm:unitaries}) for testing $K_k$ or $E_k$: forward parallel, forward adaptive, and reversible parallel access all scale as $\Theta(N/\varepsilon)$ (blue), whereas sequential coherent access to both $U$ and $U^\dagger$ achieves $\Theta(\sqrt N/\varepsilon)$ (vermilion), compared with $\Theta(N^2/\varepsilon)$ for proper unitary tomography across all four models (dashed slate). Inset: verified empirical-entropy phase-gate contrast $D/M$ for $k=2,\dots,5$, illustrating the logarithmic gap between global product distance $D$ and the strongest single-cut distance $M$, together with the exceptional two-qubit radius $R_{E_2}=\sin(3\pi/8)$. (b)~Half-diamond radius $R_{\diamond,K}$ versus normalized Choi radius $R_{J,K}$ for $x\to 4$ channels across $x=2,\dots,10$ (Theorem~\ref{thm:channels}): equality holds precisely when $x\le 4$ or $4\mid x$, whereas nondivisible pairs exhibit a strict deficit, highlighted by the certified $5\to 4$ bounds ($R_{J,\mathrm{PPT}}\in[12001/20000,0.72]$ vs.\ $R_{\diamond,\mathrm{PPT}}=3/4$; $R_{J,\mathrm{AD}}\in[3679/12250,0.36]$ vs.\ $R_{\diamond,\mathrm{AD}}=3/8$). Inset: polynomial separation between parallel Choi PPT testing $O_{y,\varepsilon}(x^{2-2/h})$ and adaptive diamond PPT testing $\Omega_{y,\varepsilon}(x^2/\log^2(2x))$ at fixed output $y$.}
\label{fig:unitaries-channels}
\end{figure*}

\begin{theorem}[Product and non-entangling unitaries]
\label{thm:unitaries}
Let $k\ge 2$, $d_i\ge 2$, and $N=\prod_{i=1}^k d_i$. The product-preserving class equals
\begin{equation}
E_k=\bigcup_{\pi:\,d_{\pi(i)}=d_i\,\forall i} P_\pi K_k,
\label{eq:Ek-class}
\end{equation}
where $P_\pi$ permutes tensor factors, and the exact half-diamond radii are $R_{K_k}=1$ and
\begin{equation}
R_{E_k}=
\begin{cases}
\sin(3\pi/8), & k=2,\ d_1=d_2=2,\\
1, & \text{otherwise}.
\end{cases}
\label{eq:unitary-radii}
\end{equation}
For either target $K\in\{K_k,E_k\}$ and every $0<\varepsilon\le R_K$, with comparison constants uniform in $k$, $(d_i)$, and $\varepsilon$, the worst-case query complexity is
\begin{itemize}
\item $\Theta(N/\varepsilon)$ for forward parallel ($+,\parallel$), forward adaptive ($+,\mathrm{ad}$), and reversible parallel ($\pm,\parallel$) access;
\item $\Theta(\sqrt N/\varepsilon)$ for reversible adaptive ($\pm,\mathrm{ad}$) access, counting each use of $U$ and $U^\dagger$ as one query.
\end{itemize}
All upper bounds achieve perfect completeness, and all lower bounds hold under two-sided error. By comparison, full proper unitary tomography---returning a classical unitary estimate $\widehat U$ with $\Pr[\Delta_\diamond(U,\widehat U)\le\varepsilon]\ge 2/3$---costs $\Theta(N^2/\varepsilon)$ in all four models throughout $0<\varepsilon<1$.
\end{theorem}

\noindent\textit{Physical mechanisms and proof overview.}---As shown in Fig.~\ref{fig:unitaries-channels}(a), vectorizing $U$ maps product unitaries to product pure states on local dimensions $d_i^2$. Applying the two-copy product swap test~\cite{HarrowMontanaro2013,SoleimanifarWright2022} across a uniformly random bipartition $S\subseteq[k]$ detects a purity deficit $\delta_S\ge t/4$ with probability at least $1/2$, where $1-t$ is the maximum squared product overlap of $\operatorname{vec}(U)/\sqrt N$. Because half-diamond distance can exceed average-input Choi distance by a factor of $\sqrt N$ (for example, for a computational basis vector $z$ and $0\le\theta\le\pi$, the single-cell phase gate $U=I+(e^{i\theta}-1)|z\rangle\langle z|$ has normalized Choi distance $2\sqrt{N-1}\sin(\theta/2)/N$ to the identity channel yet half-diamond distance $\Delta_\diamond(U,K_k)=\Delta_\diamond(U,E_k)=\sin((k-1)\theta/(2k))$), a worst-input distance $\varepsilon$ guarantees a rejection signal $t\gtrsim\varepsilon^2/N$ across a constant fraction of cuts.

How the tester converts this $\Omega(\varepsilon^2/N)$ signal into $O(N/\varepsilon)$ or $O(\sqrt N/\varepsilon)$ queries depends jointly on circuit depth and invertibility (Appendix~\ref{app:unitaries}). With a single parallel layer of forward calls, a shared-control interference circuit raises a random two-copy overlap to $O(N/\varepsilon)$ powers on distinct parallel registers, amplifying the phase kickback linearly in $Q$ while preserving exact acceptance (unit overlap $z=1$) on every $U\in K_k$. For $E_k$, an independent parallel batch of $2\lceil\log_2 k\rceil$ forward queries probes deterministic $\pm 1$ swap eigenspaces to decode the unknown factor permutation $\sigma$ in the final measurement without increasing circuit depth. Only when \emph{both} sequential depth and inverse access $U^\dagger$ are available can the tester reflect about the state prepared by $U$ and run randomized amplitude amplification~\cite{BBHT1998}, reaching $\Theta(\sqrt N/\varepsilon)$ with perfect completeness because zero rejection probability ($p=0$) fixes the initial state identically under every Grover iterate.

Matching lower bounds through the closed radius $R_K$ pair single-marked-cell perturbations with an eight-dimensional distance-one winding family. The exceptional two-qubit radius $R_{E_2}=\sin(3\pi/8)\approx 0.9239$ (attained by the two-qubit $B$ gate) follows from the magic-basis Takagi reduction $E_2\cong U(1)O(4)$~\cite{HillWootters1997,KrausCirac2001}. Moreover, an empirical-entropy diagonal phase gate exhibits a sharp $\Omega(\log k)$ ratio $D/M$ between global product distance and the largest single-cut distance [Fig.~\ref{fig:unitaries-channels}(a) inset], showing why global entanglement testing cannot be reduced to a single worst bipartition without logarithmic overhead.

\section{Rectangular Memoryless Channels: Causal Persistence and Metric Inequivalence}
\label{sec:channels}

For general noisy quantum channels $\mathcal{N}:\mathcal{L}(\mathbb{C}^x)\to\mathcal{L}(\mathbb{C}^y)$ ($x,y\ge 2$, Choi dimension $D=xy$), three canonical zero-quantum-capacity classes govern entanglement transmission: entanglement-breaking channels ($\mathrm{EB}$, separable normalized Choi state $J_{\mathcal N}$~\cite{HorodeckiShorRuskai2003}), PPT channels ($J_{\mathcal N}^{\Gamma_{\rm out}}\succeq 0$), and antidegradable channels ($\mathrm{AD}$), where the environment can simulate the output---equivalently, $J_{\mathcal N}$ admits a two-output symmetric extension~\cite{MyhrLutkenhaus2009}. Duplicating the conditional output of each separable Choi term gives $\mathrm{EB}\subseteq\mathrm{PPT}\cap\mathrm{AD}$, while $\mathrm{PPT}$ and $\mathrm{AD}$ are mutually incomparable; Appendix~\ref{app:geometry} exhibits explicit witnesses in $\mathrm{AD}\setminus\mathrm{PPT}$, Fourier private-state channels in $\mathrm{PPT}\setminus\mathrm{AD}$~\cite{HorodeckiEtAl2005}, and flagged channels in $(\mathrm{PPT}\cap\mathrm{AD})\setminus\mathrm{EB}$. Every comparator must preserve the maximally mixed reference marginal $\Tr_{\rm out}J=I_x/x$, and an adaptive channel strategy may maintain arbitrary coherent quantum memory across queries rather than merely sampling copies of $J_{\mathcal N}$.

\begin{theorem}[Rectangular memoryless channels]
\label{thm:channels}
Let $x,y\ge 2$ be the input and output dimensions, $D=xy$, $m=\min(x,y)$, $M=\max(x,y)$, $L=\log(2D)$, $L_x=\log(2x)$, $u=\varepsilon^{-2}$, and
\begin{equation}
H=D^2 u,\qquad F=B_D(M)=H\min(1,u/m).
\label{eq:channel-scales}
\end{equation}
\begin{enumerate}
\item \emph{Small-gap phase diagram.} There exists an absolute constant $c>0$ such that for every aspect ratio $(x,y)$, the bounds in Table~\ref{tab:channels} hold in half-diamond distance for $0<\varepsilon\le c$ and in normalized Choi distance for $0<\varepsilon\le c\min(1,y/L^2)$; all upper bounds hold for every $\varepsilon>0$. Whenever $m\ge C L^6$, the adaptive $\mathrm{PPT}$ lower bound tightens to $\Omega(H/L^6)$ in both small-gap domains. Consequently, within these domains and under either parallel or coherent adaptive access, each of $\mathrm{PPT}$ and $\mathrm{AD}$ costs $\widetilde\Theta(\max(1,m\varepsilon^2))$ times as much as $\mathrm{EB}$---yielding a strict polynomial separation whenever $m\varepsilon^2$ grows as a positive power of $D$ and coinciding up to logarithms for $\varepsilon\lesssim m^{-1/2}$.
\item \emph{Choi-versus-diamond exponent separation.} For every fixed output dimension $y\ge 2$ and every fixed sufficiently small $\varepsilon>0$, there exists an integer $h=h(y,\varepsilon)\ge 2$ such that
\begin{align}
Q_{\parallel,J}(\mathrm{PPT})&=O_{y,\varepsilon}(x^{2-2/h}), \nonumber\\
Q_{\mathrm{ad},\diamond}(\mathrm{PPT})&=\Omega_{y,\varepsilon}\!\left(\frac{x^2}{\log^2(2x)}\right).
\label{eq:choi-diamond-sep}
\end{align}
\item \emph{Exact radii and endpoints.} Setting $c_K=1$ for $K\in\{\mathrm{EB},\mathrm{PPT}\}$ and $c_{\mathrm{AD}}=1/2$, the maximal half-diamond and normalized Choi radii satisfy
\begin{align}
R_{\diamond,K}&=c_K\!\left(1-\frac{1}{m}\right), \nonumber\\
R_{J,K}&=R_{\diamond,K}\iff (x\le y\ \text{or}\ y\mid x).
\label{eq:channel-radii}
\end{align}
For square channels ($x=y$), each class costs $\Theta(1)$ queries at its own radius under either distance and access model. For $x\ge y$, the half-diamond endpoint obeys $Q_{\mathrm{ad},\diamond}=\Omega(\lfloor x/y\rfloor)$ and $Q_{\parallel,\diamond}=\Omega((x/y)^2)$.
\end{enumerate}
\end{theorem}

\begin{table}[t]
\centering
\caption{Small-gap query complexities for testing $\mathrm{EB}$, $\mathrm{PPT}$, and $\mathrm{AD}$ on $x\to y$ channels ($D=xy$, $M=\max(x,y)$, $L=\log(2D)$, $L_x=\log(2x)$, $u=\varepsilon^{-2}$, $H=D^2u$, $F=B_D(M)$; lower bounds hold for $0<\varepsilon\le c$ in $\Delta_\diamond$ and $0<\varepsilon\le c\min(1,y/L^2)$ in $\Delta_J$, while upper bounds hold for all $\varepsilon>0$). Lower bounds allow arbitrary coherent adaptive quantum memory; upper bounds use a single parallel layer of maximally entangled probes.}
\label{tab:channels}
\footnotesize
\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{@{}lrrr@{}}
\toprule
Target & Adaptive & Parallel ($\Delta_\diamond$) & Parallel ($\Delta_J$) \\
\midrule
$\mathrm{EB}$ & $\Omega(F/L^7)$ & $O(\min\{DM L_x^4 L^2 u^2, H\})$ & $O(F)$ \\
$\mathrm{PPT}$ & $\Omega(H/L^7)$ & $O(H)$ & $O(H)$ \\
$\mathrm{AD}$ & $\Omega(H/L^6)$ & $O(H)$ & $O(H)$ \\
\bottomrule
\end{tabular}
\end{table}

\noindent\textit{Physical mechanisms and proof overview.}---Two structural obstructions make Theorem~\ref{thm:channels} qualitatively harder than lifting state bounds via the Choi isomorphism. On the upper-bound side, testing $\mathrm{EB}$ in worst-input \emph{diamond} distance cannot be done by naive block-wise tangent tests or by testing each input subspace independently: Appendix~\ref{app:channels} exhibits a classical $\mathrm{EB}$ tangent counterexample where the symmetrized linear term is strictly negative ($-3/200$ raw, $-3/2560$ noisy), as well as a multiscale-rank channel at half-diamond distance $1/2$ from $\mathrm{EB}$ whose normalized block norms against its $\mathrm{EB}$ midpoint vanish as $O(1/\log x)$ (and vanish identically on individual whole-group pairs against distinct $\mathrm{EB}$ comparators for $k\ge 3$). To defeat both obstructions using only parallel maximally entangled probes, our tester combines a weighted-path tree measurement, a Fock-space rectangular quadratic estimator, and local exclusion against a \emph{single shared} trace-preserving separable Choi matrix $Y\in\mathcal{Y}$ (Appendix~\ref{app:channels}).

On the lower-bound side, coherent adaptive circuits can entangle the input of slot $t$ with outputs of slots $1,\dots,t-1$ through arbitrary quantum memory, breaking naive parallel orthogonality: a three-use swap feedback circuit already produces an exact cross term $4/81$ versus $0$ in parallel. Appendix~\ref{app:indist} develops a causal-circuit weighted Schatten-$p$ derivative recursion across correlated Choi slots that retains low-rank output variance when $x>y$, coupled with finite-order Gaussian, spherical, and Haar-unitary Wirtinger integration by parts. For $\mathrm{AD}$ channels, we convert Hastings's constant-degree random-unitary quantum expander~\cite{Hastings2007} into three Hermitian reflections that certify a dimension-independent spectral gap against all symmetric two-output extensions, and implement the statistical replacement via a physical two-flag CPTP processor (Appendix~\ref{app:channels}).

Finally, Theorem~\ref{thm:channels} shows that a $y$-dependent small-gap restriction in the Choi lower bound (here $\varepsilon\le c\min(1,y/L^2)$, without claiming that this specific cutoff is optimal) reflects a genuine metric-dependent separation rather than a mere technical artifact. For fixed output dimension $y$, a marginal-restoring filter bounds $\Delta_J(J,\mathrm{PPT})$ in terms of the negative trace mass $\nu=\Tr(J^\Gamma)_-$, which is detected by a fixed-degree $h(y,\varepsilon)$ Bernstein polynomial U-statistic in $O_{y,\varepsilon}(x^{2-2/h})$ parallel queries, whereas in half-diamond distance an adaptive tester still needs $\Omega_{y,\varepsilon}(x^2/\log^2(2x))$ queries to locate a hidden input direction. At the maximal-distance endpoint, divisibility similarly separates the two metrics: whenever $x>y$ and $y\nmid x$, the Choi radius drops strictly below $R_{\diamond,K}$ [Fig.~\ref{fig:unitaries-channels}(b)], certified explicitly at $5\to 4$ by exact rational bounds $R_{J,\mathrm{EB}},R_{J,\mathrm{PPT}}\ge 12001/20000>3/5$ (below $3/4$) and $R_{J,\mathrm{AD}}\ge 3679/12250>3/10$ (below $3/8$).

\section{Discussion and Open Regimes}
\label{sec:discussion}

We have established a unified complexity phase diagram for testing quantum entanglement across bipartite states, multipartite and many-qubit systems, composite unitary gates, and rectangular memoryless channels. Together, Theorems~\ref{thm:bipartite}--\ref{thm:channels} (and Appendix~\ref{app:schmidt}) demonstrate that operational access and metric choice are not mere constant-factor implementation details: classical feedback reverses the polynomial ordering of $\mathrm{SEP}$ and $\mathrm{PPT}$ on states, multipartite Pauli geometry alters the per-qubit scaling exponent of separability and opens an exponential gap against all-cut $\mathrm{PPT}$, reversible amplitude amplification on composite unitaries requires both sequential depth and inverse access, and causality prevents coherent quantum memory from overturning the channel entanglement hierarchy in the small-gap regime while diamond and Choi distances separate polynomially at fixed output dimension and fixed sufficiently small gap.

Two methodological engines introduced here transfer directly beyond entanglement testing. First, the log-free relative-entropy finite-dictionary tester (Appendix~\ref{app:entropy}) applies to any compact quantum state family admitting a known distance-preserving noise contraction into a low-entropy convex hull, bypassing polylogarithmic covering overheads. Second, the causal-circuit weighted Schatten-$p$ recursion over correlated Choi slots (Appendix~\ref{app:indist}) provides a general template for proving adaptive quantum-memory query lower bounds on composite channel properties, even when output dimensions are smaller than input dimensions.

All bounds in this work are information-theoretic: classical postprocessing, state preparations, and measurements (including collective multi-copy POVMs and adaptive joint single-copy POVMs) carry unit statistical cost per copy or call. Determining which regimes survive under gate-efficient circuits, restricted quantum memory, or local operations and classical communication (LOCC) remains a rich open direction.

Even within the unconstrained information-theoretic model, several sharp quantitative regimes remain open and merit direct follow-up:

\begin{enumerate}
\item \emph{Adaptive rectangular $\mathrm{SEP}$ and skewed reversal.} In Theorem~\ref{thm:bipartite}, a factor $\min(b/a,a)$ separates the lower and upper bounds for adaptive single-copy $\mathrm{SEP}$ on rectangular systems. On $a=d$, $b=d^2$ at $\varepsilon=c_0 d^{-1/4}$, adaptive $\mathrm{SEP}$ lies between $d^8$ and $d^9$ (up to logarithms), straddling adaptive $\mathrm{PPT}$ at $d^{17/2}$ and leaving the ordering open [Fig.~\ref{fig:reversal}(c)]. The analogous adaptive gap persists for fixed-party $\mathrm{SEP}_k$ and $\mathrm{BISEP}_k$.
\item \emph{High Schmidt number and large-gap interior $\mathrm{PPT}$.} In Appendix~\ref{app:schmidt}, for $a/2<r<a$ and $s=a-r\ge 5$, the upper-to-lower coefficient ratio before logarithms is $1+r(b-a)/(bs)$, leaving long rectangles open; on balanced $d\times d$ with $r=d-1$, the intermediate precision window $d^{-14}<\varepsilon<d^{-3}$ remains open. For balanced $\mathrm{PPT}$ at fixed interior gaps bounded away from both $0$ and $1-1/d$, collective bounds span $\Omega(d^3)$ to $O(d^4)$ and preassigned bounds span $\widetilde\Omega(d^5)$ to $O(d^6)$.
\item \emph{Precision scaling of $n$-qubit all-cut $\mathrm{PPT}_n$ and subexponential factors.} Sharpening the $2^{-O(\sqrt{n\log n})}$ lower-bound losses in Eqs.~\eqref{eq:nqubit-sep}--\eqref{eq:nqubit-ppt-a} and characterizing how $T(\mathrm{PPT}_n)$ depends on vanishing $\varepsilon$ as $n\to\infty$ remain open.
\item \emph{Optimal fixed-output Choi exponents and channel polylogs.} Determining the optimal $x$-exponent for parallel and adaptive Choi $\mathrm{PPT}$ testing at fixed output $y$, testing whether $\mathrm{EB}$ or $\mathrm{AD}$ exhibit an analogous Choi-vs-diamond separation, tightening the $L^6$--$L^7$ polylogarithmic gaps in Table~\ref{tab:channels}, and resolving exact nondivisible Choi radii (such as the remaining interval $[0.60005,0.72]$ for $5\to 4$ $\mathrm{PPT}$) are natural targets.
\end{enumerate}

\noindent\textit{Reproducible finite verification.}---The key finite algebraic identities, extremal witnesses, moment-matrix pivots, Choi semidefinite-programming certificates, Wirtinger integration-by-parts tables, and channel counterexamples supporting Appendices~\ref{app:geometry}--\ref{app:channels} are independently verified by the deterministic standard-library Python suite accompanying this manuscript (37 certificates across 5 groups: 18 exact rational, 12 complex numerical, and 7 mixed).

\begin{acknowledgments}
The research problems, objectives, and overall strategy were formulated and directed by the human authors. During the preparation of this manuscript, AI reasoning and coding models (Google Gemini and OpenAI Codex) were used to assist with proof exploration, LaTeX drafting, multi-instance mathematical verification, and deterministic verification scripts. The problem formulation, main theorem statements and hypotheses, proof architecture, literature comparison, and computational verification outputs were reviewed by the authors.
\end{acknowledgments}

\clearpage
\onecolumngrid
\appendix

\noindent\textit{Appendix organization and internal numbering.}---Appendices~\ref{app:geometry}--\ref{app:channels} provide complete, self-contained mathematical proofs of Theorems~\ref{thm:bipartite}--\ref{thm:channels} together with the mixed-state Schmidt-number extension (Appendix~\ref{app:schmidt}). To preserve internal cross-reference clarity across the long proof chain, modular theorem, lemma, and equation labels such as (3.1)--(9B.1) and Theorem~3.1--Theorem~9.1 are retained locally within their respective appendices: Appendix~\ref{app:geometry} develops extremal geometry and inclusion counterexamples; Appendix~\ref{app:entropy} proves the log-free relative-entropy dictionary engine and tomography baselines; Appendix~\ref{app:indist} proves the universal indistinguishability and causal-circuit Schatten engines; Appendices~\ref{app:bipartite}, \ref{app:multipartite}, \ref{app:unitaries}, and~\ref{app:channels} prove Theorems~\ref{thm:bipartite}, \ref{thm:multipartite}, \ref{thm:unitaries}, and~\ref{thm:channels}, respectively; and Appendix~\ref{app:schmidt} establishes the mixed-state Schmidt-number theorem.

\input{appendices/app_A}

\input{appendices/app_B}

\input{appendices/app_C}

\input{appendices/app_D}

\input{appendices/app_E}

\input{appendices/app_F}

\input{appendices/app_G}

\input{appendices/app_H}

\bibliography{refs}

\end{document}

%% file: appendices/app_A.tex
\section{Extremal Entanglement Geometry, Maximal Distances, and Inclusion Counterexamples}
\label{app:geometry}

\noindent\textit{Proof strategy.}---We begin by characterizing the support functions and exact maximal distances of compact convex entanglement classes, demonstrating why set inclusion alone imposes no ordering on testing sample complexity. For bipartite states, Schmidt-subset covariance and polarization classify all mixed extremizers; in the multipartite and operational settings, explicit moment matrices, Magic-basis Takagi decompositions, Fourier private states, and Weyl--Heisenberg symmetries yield exact radii and strict separations between SEP, PPT, BISEP, EB, and AD.

Bipartite separability and positivity under partial transpose have the same
radius and the same farthest states, which can be mixed. For channels,
divisibility can separate the Choi and diamond radii.

\subsection{Distances, support functions and two partial orders}
\label{app:geom-distances}

All Hilbert spaces are finite dimensional over $\mathbb C$. Write
$P_v=vv^*$, $\phi_j=j^{-1/2}\sum_{i=0}^{j-1}|ii\rangle$
and $\Phi_j=P_{\phi_j}$.
A state is positive semidefinite with trace one. A channel is a completely
positive trace-preserving linear map. We use
\[
\Delta_{\rm tr}(\rho,\sigma)=\tfrac12\|\rho-\sigma\|_1,\qquad
 \Delta_\diamond(\mathcal N,\mathcal M)
   =\tfrac12\|\mathcal N-\mathcal M\|_\diamond .
\]
Here $\|X\|_1=\operatorname{Tr}\sqrt{X^*X}$. The diamond norm is the
supremum of induced trace norms after adjoining arbitrary reference systems.
For input dimension $a$ define
\[
\begin{aligned}
 J_{\mathcal N}&=(\mathrm{id}\otimes\mathcal N)(\Phi_a),&
 \operatorname{Tr}_{\rm out}J_{\mathcal N}&=I_a/a,\\
 \Delta_J(\mathcal N,\mathcal M)&=\tfrac12\|J_{\mathcal N}-J_{\mathcal M}\|_1 .
 \end{aligned}
\]
All three distances lie in $[0,1]$. Unitaries denote conjugation channels.

For a nonempty compact target $K$ in a compact domain $\mathcal X$, set
\[
\Delta(x,K)=\min_{y\in K}\Delta(x,y),\qquad
 R_K=\max_{x\in\mathcal X}\Delta(x,K).
\]
The YES and NO sets are $K$ and $N_K=\{x:\Delta(x,K)\ge\varepsilon\}$.
For $\varepsilon>0$, continuity gives $N_K\ne\varnothing$ exactly
when $\varepsilon\le R_K$.

\textbf{The support formula.} For a compact convex set $K$ of states, define
$h_K(E)=\max_{\sigma\in K}\operatorname{Tr}(E\sigma)$. Over the full state
space,
\[
R_K=\max_{0\le E\le I}\{\lambda_{\max}(E)-h_K(E)\}
     =1-\min_{\|v\|=1}h_K(P_v).
\]

For traceless Hermitian $X$ the positive and negative parts have trace
$\|X\|_1/2$. Thus the positive spectral projection maximizes
$\operatorname{Tr}(EX)$ over effects $0\le E\le I$, giving
\[
s=\Delta_{\rm tr}(\rho,K)
 \ge\max_{0\le E\le I}\{\operatorname{Tr}(E\rho)-h_K(E)\}.
\]
Equality holds for $s=0$ by $E=0$. Otherwise separate $\rho-K$
from the open ball $\|X\|_1/2<s$ in the traceless Hermitian space.
Indeed, for smaller closed balls take unit normals joining Euclidean
closest points towards $\rho-K$. Differentiating along segments gives
separation by convexity. A subsequential limit as radii tend to $s$
gives a unit normal $H$. The supremum of $\operatorname{Tr}(HX)$
on the ball equals $s$ times the spectral width of $H$, by the sign
parts and the two extreme eigenvectors. Thus subtracting the smallest
eigenvalue from $H$ and dividing by its width gives an effect attaining
$s$.

Maximizing over $\rho$ now gives the first formula. For a top eigenpair
$(\lambda,v)$ of $E$, positivity gives $E\ge\lambda P_v$, so
\[
\lambda-h_K(E)\le\lambda(1-h_K(P_v))\le1-h_K(P_v).
\]
Optimizing rank-one effects gives equality. For fixed $v$,
$1-h_K(P_v)$ is only a lower bound. For $K=\{P_w\}$, $\|w\|=1$,
diagonalizing $P_v-P_w$ gives distance $\sqrt{1-|\langle v,w\rangle|^2}$.

\textbf{Resources and inclusions.} For fixed promises and success probability,
simulation orders the minimum copy and query counts as
\[
T_{\rm collective}\le T_{\rm adaptive\ single}\le T_{\rm preset\ single},
 \qquad Q_{\rm adaptive}\le Q_{\rm parallel}.
\]
Classical feedback includes preset measurements. Summing tensor products
of conditional effects over leaves per decision gives a joint measurement.
Quantum memory allows sequential execution of parallel slots. Allowing
paid inverse calls includes all forward unitary procedures.

By minimization, $K\subseteq H$ gives
\[
\Delta(x,K)\ge\Delta(x,H),\qquad R_K\ge R_H,\qquad N_H\subseteq N_K .
\]
The opposite changes in YES and NO preclude a general cost ordering.
Promise one of the pure states on
$|0\rangle,(\sqrt{15}|0\rangle+|1\rangle)/4,|2\rangle$
at $\varepsilon=1/4$. Separating the first two with success $2/3$
requires an effect probability gap $1/3$, exceeding their one-copy
distance $1/4$. Isolating the third takes one copy. Thus adding the
second state to the first singleton lowers cost, while adding the first
to the third singleton raises it.

\subsection{Schmidt number and bipartite extremizers}
\label{app:geom-bipartite}

\textbf{Bipartite theorem.} Let $2\le a=d_A\le b=d_B$. The Schmidt rank
is the rank of a vector's coefficient matrix, whose singular values give
the Schmidt coefficients. Let $\mathcal S_r$ be the convex hull of
pure states of Schmidt rank at most $r$. The least admissible $r$
is the Schmidt number. Separability means membership in
$\mathrm{SEP}=\mathcal S_1$. Partial transpose $\Gamma_A$ transposes
only $A$ in a fixed basis. Thus $\mathrm{PPT}=\{\rho:\rho^{\Gamma_A}\ge0\}$
contains SEP by conjugating the first vector in each product projector.

The generators are compact by vanishing minors. In real dimension $n$,
varying weights along affine dependencies until one vanishes reduces
mixtures to at most $n+1$ terms. The hull is thus a continuous image
of a compact product.

For $1\le r<a$,
\[
R_{\rm SEP}=R_{\rm PPT}=1-1/a,\qquad R_{\mathcal S_r}=1-r/a .
\]
Their common farthest states are exactly
\[
\rho=(I\otimes V)(\Phi_a\otimes\tau)(I\otimes V)^*,\qquad
 r_\tau=\operatorname{rank}\tau\le\lfloor b/a\rfloor ,
\]
where $\tau$ is a state on $\mathbb C^{r_\tau}$ and $V$ embeds
$\mathbb C^a\otimes\mathbb C^{r_\tau}$ isometrically into $B$. Mixed
maximizers exist exactly when $b\ge2a$.

\emph{Proof.} Write a unit vector as $\psi=\sum_{i=1}^a\sqrt{p_i}|ii'\rangle$,
padding by zeros. Retain a uniform $r$-subset of its terms to obtain
$u$, and put $t=r/a$. Then $\mathbb E u=t\psi$,
$\mathbb E\|u\|^2=t$, and
\[
\sigma=t^{-1}\mathbb E P_u\in\mathcal S_r,\qquad
 C=\sigma-tP_\psi=t^{-1}\mathbb E P_{u-t\psi}\ge0 .
\]
Thus $P_\psi-\sigma=(1-t)P_\psi-C$ gives distance at most $1-t$.
Equality requires an effect accepting $\psi$ surely and annihilating
$C$. Hence $\langle\psi,C\psi\rangle=0$, so every retained weight
sum is $t$. Exchanging any two indices across a subset shows $p_i=1/a$
for all $i$. The case $r=1$ also bounds the PPT distance and forces
the same condition at equality.

Mixing nearest states proves convexity of distance, extending the bounds
to mixtures. Equality forces maximal entanglement of every support vector
of unit norm. Each can occur in an ensemble, since subtracting its projector
times half the smallest positive eigenvalue leaves a positive remainder.

Write orthonormal support eigenvectors as $(I\otimes V_j)\phi_a$.
The first marginal of every linear combination is proportional to $I_a$,
so for all complex $z_j$
\[
\Big(\sum_j z_jV_j\Big)^*\Big(\sum_j z_jV_j\Big)=\|z\|^2 I_a .
\]
Testing single coordinates and pairs with relative phases $1,i$ gives
$V_i^*V_j=\delta_{ij}I_a$. Thus $V(x\otimes|j\rangle)=V_jx$ is
isometric, $a r_\tau\le b$, and the eigenvalues form the diagonal of $\tau$.

Conversely replace $\tau$ by $I_{r_\tau}$ to form the support projection
$P$. Since $\Phi_a^{\Gamma_A}=F/a$ for the swap $F$, we have
$P^{\Gamma_A}\le I/a$. Partial transposition is self-adjoint for the
trace pairing, so PPT states give $P$ probability at most $1/a$.
For a unit $w$ of Schmidt rank at most $r$, let $Q$ project onto
its first marginal support. Every unit $v$ in the range of $P$ has
first marginal $I_a/a$, hence
\[
|\langle v,w\rangle|^2\le\|(Q\otimes I)v\|^2
   =\operatorname{Tr}(Q)/a\le r/a .
\]
Maximizing over $v$ bounds $\|Pw\|^2$, hence by mixing
$h_{\mathcal S_r}(P)\le r/a$. Since $\operatorname{Tr}(P\rho)=1$
this proves sharpness. At Schmidt number $a$
the target is the full space and every state is farthest at distance zero.

\subsection{Multipartite inclusions and exact radii}

Let $2\le d_1\le\cdots\le d_k$, $k\ge2$. Each partition family
defines the convex hull of pure states factoring over an allowed partition,
chosen separately per summand. If each partition refines one in a second
family, grouping factors gives inclusion in the second hull. Thus the
$j$-block hulls increase from full separability to biseparability as
$j$ decreases from $k$ to two.

For a nontrivial cut $S|S^c$, let $\mathrm{SEP}_S$ denote separability
across it and $\mathcal P_S$ positivity under $\Gamma_S$.
Complementary tests differ by full transposition. Set
$\mathrm{PPT}_k=\bigcap_S\mathcal P_S$ and
$\mathcal P_{\rm mix}=\operatorname{conv}\bigcup_S\mathcal P_S$.
Since $\mathrm{SEP}_S\subseteq\mathcal P_S$,
\[
\begin{aligned}
 \mathrm{SEP}_k&\subseteq\bigcap_S\mathrm{SEP}_S
 \subseteq\mathrm{PPT}_k\subseteq\mathcal P_S\subseteq\mathcal P_{\rm mix},\\
 \mathrm{BISEP}_k&=\operatorname{conv}\bigcup_S\mathrm{SEP}_S
 \subseteq\mathcal P_{\rm mix}.
 \end{aligned}
\]
Also $\bigcap_S\mathrm{SEP}_S\subseteq\mathrm{BISEP}_k$.
For $k=2$ there is just one cut. Already on six qubits BISEP and
all-cut PPT are incomparable.

\textbf{BISEP outside PPT.} For $k\ge3$,
$\Phi_2\otimes P_{|0\rangle}^{\otimes(k-2)}$ factors across
$12|3\cdots k$. Transposing site one gives eigenvalue $-1/2$
from the antisymmetric pair.

\textbf{A symmetric six-qubit PPT state outside BISEP.} Define a real moment
functional $L$ through degree twelve, extended complex linearly. Write
$m_{ij}=L(x^iy^j)=m_{ji}$, with odd exponents giving zero. Set
\[
(m_{00},m_{20},m_{40},m_{22},m_{60},m_{42})
       =(1,3,20,1,500,1/2).
\]
For $p=u+v$ equal to $4,5,6$, respectively, use
\[
m_{2u,2v}=s_p\frac{(2u)!(2v)!}{4^p u!v!p!},\qquad
 (s_4,s_5,s_6)=(2^{19},2^{39},2^{61}).
\]
Put $s_0=\cdots=s_3=1$. With $w=x+iy$ and $z=(1,w)^T$, the state is
\[
X=L[(zz^*)^{\otimes6}],\qquad \rho=X/\operatorname{Tr}X ,
\]
where $L$ acts entrywise.

To verify positivity on sums of squares, form
$G_{(i,j),(u,v)}=m_{i+u,j+v}$ for $i+j,u+v\le6$.
Split by parity pair and order by increasing $(i+j,j)$ in each block.
At each pivot $q=G_{11}$ of monomial degree $p$, retain
$(G_{ij}-G_{i1}G_{1j}/q)_{i,j>1}$. The exact integer quotients
$\lfloor1000q/s_p\rfloor$ are
\[
\begin{array}{c|l}
 (0,0)&1000,\ 11000,\ 5181,\ 214,\ 16,\ 105,\ 137,\ 3,\ 2,\ 81\\
 (1,0)&3000,\ 366666,\ 62,\ 231,\ 5,\ 11\\
 (0,1)&3000,\ 166,\ 138500,\ 14,\ 5,\ 166\\
 (1,1)&1000,\ 39,\ 24,\ 15,\ 2,\ 7
 \end{array}
\]
The first three even-even pivots are $1,11,57/11$.
Completing squares thus proves $G>0$.
Every quadratic form of $X^{\Gamma_S}$, including $S=\varnothing$,
is $L(|g|^2)$ for a contraction of the tensor with factors $\bar z$
on $S$ and $z$ elsewhere. Its degree before squaring is at most six.
Thus all these matrices are positive and $X_{0^6,0^6}=1$.

The range of $X$ is symmetric. In any pure decomposition every vector
lies in that range, by testing the kernel. For a symmetric vector factoring
across a cut, two qubits on opposite sides have joint marginal
$\xi\otimes\xi$ with identical one-site marginals. Their swap fixes the
vector, so $\operatorname{Tr}\xi^2=1$. Purity then splits off every site,
leaving a power of a single vector.

To exclude such a mixture, use the Motzkin polynomial
\[
f=1+x^4y^2+x^2y^4-3x^2y^2\ge0
\]
by the arithmetic-geometric mean inequality. It cannot be a sum of real
squares. The summands before squaring would have degree at most three
by their leading forms and would be constant on each axis by boundedness.
Only $xy,x^2y,xy^2$ could supplement the constants, forcing the
$x^2y^2$ coefficient to be nonnegative.
Write $f=\sum c_{ij}\bar w^i w^j$ by substituting
$x=(w+\bar w)/2,\ y=(w-\bar w)/(2i)$. In the normalized symmetric
basis of equal superpositions at each weight, take
\[
H_{ij}=c_{ij}/\sqrt{\binom6i\binom6j}.
\]
Reality gives $H=H^*$, and the coordinates of $z^{\otimes6}$ are
$\sqrt{\binom6j}w^j$. Thus $H$ is nonnegative on every tensor power
by scaling and continuity, yet $\operatorname{Tr}(HX)=L(f)=1+1-3=-1$.
This excludes biseparability.

\textbf{The biseparable radius.} On $P_v$, the support function of BISEP
is the largest squared Schmidt coefficient over all cuts. Indeed each cut
gives the squared operator norm of the coefficient matrix by optimizing
the two local vectors, and convexification preserves the maximum. The first
site cut gives at least $1/d_1$. The vector
$d_1^{-1/2}\sum_{j=1}^{d_1}|j\rangle^{\otimes k}$, using $d_1$ levels
per site, has exactly this value on every cut. Hence
$R_{\mathrm{BISEP}_k}=1-1/d_1$.

\textbf{The multipartite radius chain.} For the radius chain
$1-1/X\le R_{\mathrm{PPT}_k}\le R_{\mathrm{SEP}_k}\le 1-d_k/D$ with
$X=\max_{\varnothing\ne S\subsetneq[k]}\min(d_S,D/d_S)$, embed $\Phi_X$
across a cut attaining $X$. Its expectation on every state PPT across that
cut is at most $1/X$ by Subsection~\ref{app:geom-bipartite}, giving the
lower bound for the all-cut intersection. The middle inequality follows
from $\mathrm{SEP}_k\subseteq\mathrm{PPT}_k$. For any unit vector,
successively retain the largest Schmidt term across site $i$ versus the
remaining sites for $i=1,\ldots,k-1$, normalizing after each step. Each
conditional squared overlap is at least $1/d_i$, so the resulting product
vector has squared overlap at least $\prod_{i<k}d_i^{-1}=d_k/D$ with the
original vector. The support formula in Subsection~\ref{app:geom-distances}
gives the upper bound.

\textbf{Three and four qubits.} The exact radii satisfy
\[
R_{\mathrm{SEP}_3}=R_{\mathrm{PPT}_3}=5/9,\qquad
 R_{\mathrm{SEP}_4}=R_{\mathrm{PPT}_4}=7/9 .
\]
For a unit three-qubit vector rotate a maximizing product vector to
$000$ and divide by the amplitude there. Single-excitation coefficients
vanish since varying one site would otherwise increase the overlap.
Choosing local phases with prescribed pair sums makes the double-excitation
coefficients nonnegative, giving
\[
|000\rangle+x|011\rangle+y|101\rangle+z|110\rangle+h|111\rangle,
 \qquad x,y,z\ge0 .
\]
Contracting the last site with $(1,q)$ gives
$M=\left(\begin{smallmatrix}1&xq\\yq&z+hq\end{smallmatrix}\right)$
with $\|M\|_\infty^2\le1+|q|^2$, where the norm is the largest singular
value. Put $A=x^2+y^2+z^2,\ B=(1-x^2)(1-y^2),\ p=xyz$.
Expand $\det((1+|q|^2)I-MM^*)$ for $q=u e^{i\theta}$ and divide by
$u^2$. Continuity gives for every real $u$
\[
1-A-2p\cos(2\theta)
 -2u\operatorname{Re}[(zh+xy\bar h)e^{i\theta}]
 +(B-|h|^2)u^2\ge0 .
\]
At $u=\theta=0$ this gives $3p^{2/3}+2p\le A+2p\le1$, so $p\le1/8$.
Choose $\theta$ making the linear coefficient maximal in modulus.
The discriminant condition gives
\[
(z-xy)^2|h|^2\le |zh+xy\bar h|^2
 \le (1-A+2p)(B-|h|^2).
\]
Since $1-A+2p+(z-xy)^2=B$, we get $|h|^2\le1-A+2p$ for $B>0$.
If $B=0$, the quadratic coefficient forces $h=0$.
The squared norm is therefore at most $2+2p\le9/4$, giving squared
product overlap at least $4/9$ before rescaling. On four qubits, first
project one site onto a top marginal eigenvector with probability at least
$1/2$. Applying the three-qubit bound conditionally gives at least $2/9$.

For $W=(|001\rangle+|010\rangle+|100\rangle)/\sqrt3$, average a PPT
state over permutations, common phases $\operatorname{diag}(1,e^{i\theta})$
and conjugation, preserving all-cut PPT and overlap with $W$.
Only equal weights couple. Write $a,d$ for weights zero and three
and $(b,x),(c,y)$ for diagonal and off-diagonal entries at weights
one and two. Positivity gives $b\ge x,\ c\ge y$. After transposing
site one, compress to $000$ and the normalized sum of $101,110$,
then to $111$ and the normalized sum of $001,010$, obtaining
\[
\begin{pmatrix}a&\sqrt2 x\\\sqrt2 x&c+y\end{pmatrix}\ge0,\qquad
 \begin{pmatrix}d&\sqrt2 y\\\sqrt2 y&b+x\end{pmatrix}\ge0 .
\]
Testing $(1,-\sqrt2)$ and $(1,-1/\sqrt8)$ yields
$a+2(c+y)\ge4x,\ d+(b+x)/8\ge y$. Substitution gives
\[
1=a+3b+3c+d\ge\tfrac94(b+2x)+\tfrac58(b-x)+(c-y).
\]
Thus the overlap $b+2x$ is at most $4/9$.

For four qubits label strings by their binary integers. Set
$\omega=e^{2\pi i/3}$ and
\[
v=\frac{|3\rangle+|12\rangle+\omega(|5\rangle+|10\rangle)
                   +\omega^2(|6\rangle+|9\rangle)}{\sqrt6},
 \qquad P=P_v .
\]
Every single-site marginal is $I/2$ by counting and fixed weight. Thus
$P^{\Gamma_i}$ has nonzero eigenvalues $\pm1/2$ by its Schmidt form,
and $E_i=2(P^{\Gamma_i})^2-P^{\Gamma_i}$ is the negative spectral
projection. For each pair $S$, order the sites on each side increasingly.
Let $\Pi=(I+F)/2$ on two qubits and let $u_S$ have coefficient matrix
$\Pi/\sqrt3$ across the cut. Define
\[
A=\tfrac14\sum_i I_i\otimes\operatorname{Tr}_i P,\qquad
 B=\tfrac16\sum_{|S|=2}P_{u_S}^{\Gamma_S}.
\]
The Schmidt form gives $2(P^{\Gamma_i})^2=I_i\otimes\operatorname{Tr}_iP$,
so $A-P=\tfrac14\sum_i E_i^{\Gamma_i}$. We claim
\[
I-\tfrac92P=\tfrac12\bar P+8(A-P)+3B .
\]

All terms preserve weight. Within each weight the entries are as follows,
where complementary strings differ everywhere.
\[
\begin{array}{c|c|cc}
 \text{weight}&\text{relation}&A_{st}&B_{st}\\ \hline
 0,4&s=t&0&1/3\\
 1,3&s=t&1/8&0\\
 1,3&s\ne t&-1/24&1/9\\
 2&s=t&1/6&1/18\\
 2&\text{complementary}&0&1/6\\
 2&\text{other}&P_{st}/2&1/36
 \end{array}
\]
Indeed, at weight two each equal digit contributes $P_{st}/4$ to $A$.
At weight one there are three possible additions of a common excitation
on the diagonal and two off it, the latter contributing phases
$\omega,\omega^2$ in units of $1/24$. Complementing all digits gives
weight three. Each term of $B$ before averaging is the swap of the two
sides times $\Pi\otimes\Pi$, divided by three, by transposing the matrix
units of $P_{u_S}$. For one excitation, two of three cuts can move it
to any specified other site, each with amplitude $1/6$. For two
excitations one cut moves both to the complement with amplitude $1/3$.
Each remaining cut gives four strings with amplitude $1/12$ each,
including the original and its complement in both cases. Averaging yields
the table. Substitution proves the identity using
$P_{st}+\overline{P_{st}}=-1/6$ in the last row.

Pairing the identity with any all-cut PPT state $\sigma$ gives
$1-\tfrac92\operatorname{Tr}(P\sigma)\ge0$. Thus the PPT overlaps
meet the universal product bounds in both dimensions. The support
formula and $\mathrm{SEP}_k\subseteq\mathrm{PPT}_k$ give the radii.

\subsection{Unitaries preserving product vectors}

\textbf{The metric.} For channel differences the diamond norm is attained on
a pure state. Placing $X,X^*$ off the diagonal in a Hermitian block
matrix with zero diagonal doubles both trace norms, since the map preserves
adjoints. Spectral decomposition and the triangle inequality then bound
the ratio by the largest pure-state ratio. Schmidt decomposition reduces
the reference to the input dimension. This proves $\Delta_\diamond\le1$.

For unitaries $U,V$ the two pure outputs have inner product
$\operatorname{Tr}(\rho U^*V)$ for input marginal $\rho$. Every
marginal occurs by purification, and its diagonal in an eigenbasis of
$U^*V$ gives arbitrary probability weights. Hence
\[
\Delta_\diamond(U,V)=\sqrt{1-\nu^2},\qquad
 \nu=\operatorname{dist}(0,\operatorname{conv}\operatorname{spec}(U^*V)).
\]
If $\nu>0$, rotate a closest point to the positive axis. Differentiating
squared distance towards every other point shows that after this phase
change $\operatorname{Re}(U^*V)\ge\nu I$, where
$\operatorname{Re}T=(T+T^*)/2$. Equivalently the spectrum lies in an arc
of half-width $h=\arccos\nu$. Conversely an arc of half-width
$h<\pi/2$ gives distance at most $\sin h$.

\textbf{Classification.} Let $K_k=\{\bigotimes_i U_i:U_i\in U(d_i)\}$.
Let $E_k$ consist of unitaries sending every product vector to a product
vector. With $P_\pi$ permuting tensor factors,
\[
E_k=\bigcup_{\pi:\ d_{\pi(i)}=d_i\ \forall i}P_\pi K_k .
\]

Independent product vectors have a product sum exactly when their factor
lines differ at one site. Two differences give rank two across the cut
isolating one of them. Thus in a linear space of product vectors and zero,
only one site can vary. Given an independent pair, a third vector varying
elsewhere from the first would differ from the second at two sites.

Vary only input $i$. For two orthogonal choices the output marginal
distances are one at the varying site and zero elsewhere. They depend
continuously on the remaining inputs, whose unit spheres are connected.
Thus the varying site $\pi(i)$ depends only on $i$. Any omitted site
would retain a fixed line as all inputs change successively, contradicting
surjectivity on the span of a product basis. Hence $\pi$ is a permutation,
and $d_i\le d_{\pi(i)}$ gives equality throughout by multiplication.

Undo the permutation. Each output line depends only on its own input.
Local basis vectors give orthogonal lines by varying just that site.
Undoing those basis changes leaves a diagonal unitary. The uniform product
superposition has product image, so the array of diagonal entries factors.
Taking phases in each factor gives local diagonal unitaries. Conversely
each displayed product and permutation preserves product vectors.

\textbf{Maximal distances over unitaries.} For $k\ge2$ and all $d_i\ge2$,
\[
R_{K_k}=1,\qquad
 R_{E_k}=
 \begin{cases}
 \sin(3\pi/8)& k=2,\ d_1=d_2=2,\\
 1&\text{otherwise}.
 \end{cases}
\]
Identify two-dimensional subspaces at sites one and two. Swap on their
tensor product and act as identity on its orthogonal complement. Against
a product comparator fix the first input in its subspace. Choose the
second in its subspace so the swapped first output is orthogonal to the
comparator's. This proves $R_{K_k}=1$ and covers unequal bipartite
dimensions. For equal dimensions at least three, against a swapped
comparator fix the first input orthogonal to its subspace. The gate acts
as identity while the comparator's second output is fixed, so choose the
second input orthogonal to it.

For $k\ge3$ control this swap on site three being $|0\rangle$.
If the permutation fixes both sites, use that control and the preceding
product argument. Otherwise fix the control at $|1\rangle$ and vary
only a moved input $j$ among the first two. The comparator's output at
$j$ is fixed while the gate can give any orthogonal output there.

\textbf{Two qubits.} Use the basis
$(\phi^+,i\phi^-,i\psi^+,\psi^-)$, where
$\phi^\pm=(|00\rangle\pm|11\rangle)/\sqrt2$ and
$\psi^\pm=(|01\rangle\pm|10\rangle)/\sqrt2$.
For coordinates $x$ the coefficient matrix is
\[
\tfrac1{\sqrt2}\begin{pmatrix}
 x_1+ix_2&ix_3+x_4\\ix_3-x_4&x_1-ix_2
 \end{pmatrix},
\]
with determinant $x^Tx/2$. Thus a unitary $T$ preserving products
satisfies $x^T(T^T T)x=0$ for $x=e_j\pm i e_l$, $j\ne l$.
The two signs force zero off-diagonal entries and equal diagonal entries
in $T^T T$. This scalar matrix is unitary. Removing a phase makes $T$
both orthogonal and unitary, hence real. Conversely a phased real
orthogonal matrix preserves determinant zero. Thus $E_2=U(1)O(4)$.

For any unitary $T$ in this basis the real and imaginary parts of
$T^T T$ are commuting real symmetric matrices by unitarity. Diagonalize
them together with real orthogonal $O$, writing $O^T T^T T O=D^2$
for diagonal unitary $D$. Then $TOD^{-1}$ is unitary and complex
orthogonal, hence real. Left and right orthogonal factors preserve the
target and the distance, leaving $D=\operatorname{diag}(e^{i\theta_j})$.

Let $h_*$ be the smallest covering arc half-width of the four phases
modulo $\pi$. The largest gap on that circle is at least $\pi/4$,
so $h_*\le3\pi/8$. Choosing diagonal signs and a common phase lifts
the arc to give distance at most $\sin h_*$. Conversely a comparator
of distance $\sin h<1$, $0\le h<\pi/2$, after phase adjustment has
the form $e^{i\gamma}O'$ with
\[
\cos h\le O'_{jj}\cos(\gamma-\theta_j)
          \le|\cos(\gamma-\theta_j)|
\]
by the real-part bound. Hence $h_*\le h$. The four phases $j\pi/4$,
$0\le j<4$, have equal gaps and attain the stated maximum.

\subsection{Rectangular channels}

Write $a,b$ for the input and output dimensions in that order. The
Choi states on $AB$ are exactly the states $J$ with $J_A=I_a/a$.
Indeed complete positivity gives $J\ge0$, and expanding $\Phi_a$ gives
\[
\mathcal N(X)=a\operatorname{Tr}_A[(X^T\otimes I)J].
\]
Conversely decompose $aJ=\sum_i P_{w_i}$ with
$w_i=\sum_j|j\rangle\otimes K_i|j\rangle$. This formula becomes
$\sum_i K_iXK_i^*$ and the marginal condition gives $\sum_i K_i^*K_i=I$.
Every comparison below retains that condition. A pure input is
$(T\otimes I)\phi_a$ with $\operatorname{Tr}T^*T=a$. Since
$\|T\|_\infty^2\le a$, the pure input formula gives
$\Delta_J\le\Delta_\diamond\le a\Delta_J$ by taking $T=I$ and bounding
the two multiplications. The inequalities persist under minimization.

\textbf{The three classes.} Entanglement breaking (EB) means separability of
the output from every reference. This is equivalent to separability of
$J$ by testing $\Phi_a$ and conversely applying the local filter $T$
and mixing. PPT means $J^{\Gamma_B}\ge0$.

Antidegradability (AD) means the environment can reproduce the output.
Equivalently $J$ extends to $ABB'$ with equal $AB,AB'$ marginals.
Indeed a minimal purification on $ABE$ gives an isometry into $BE$
by the column construction. Reproducing the output from $E$ gives the
extension. Conversely purify the extension on $ABB'C$. Matching Schmidt
vectors across $AB$ yields an isometry $E\to B'C$ since both purify
$J$. Discarding $C$ recovers the output from $E$.

Copying each output factor in a separable ensemble gives
$\mathrm{EB}\subseteq\mathrm{PPT}\cap\mathrm{AD}$.
Compactness follows from compact hulls, closed positivity constraints
and compact extension spaces. All three classes are stable
under composition on either side. Expanding $\Phi_a$ shows that input
processing acts on $A$ by transposed Kraus operators up to normalization.
Output processing acts on $B$. Both preserve separability and PPT
(transposition conjugates Kraus operators), and the output map can act
on both copies in an extension.

\textbf{AD outside PPT.} The qubit Choi state $(\Phi_2+I_4/4)/2$ has an
extension obtained by averaging $\Phi_{AB}\otimes I_{B'}/2$ with its
output swap. Its partial transpose has antisymmetric eigenvalue
$-1/4+1/8<0$.

\textbf{PPT outside AD.} We use the key and shield registers of the private-state
framework of K. Horodecki, M. Horodecki, P. Horodecki and J. Oppenheim
[\emph{Secure Key from Bound Entanglement}, Phys. Rev. Lett. 94, 160502 (2005)].
Fourier phases on the shield give a PPT Choi state. We rule out AD by
bounding its off-diagonal key block in any putative two-output extension.

Give each side a qubit and a $t$-dimensional
register, with integer $t>16$. In qubit order $00,01,10,11$ use
\[
\begin{aligned}
 D&=I/t^2,\qquad Y=t^{-3/2}\sum_i P_{|ii\rangle},\\
 X&=t^{-2}\sum_{i,j=0}^{t-1}e^{2\pi\mathrm i\,ij/t}|ij\rangle\langle ji|,\\
 J&=\frac1{2(1+t^{-1/2})}
 \begin{pmatrix}D&0&0&X\\0&Y&0&0\\0&0&Y&0\\X^*&0&0&D\end{pmatrix}.
 \end{aligned}
\]
The output trace of $D+Y$ on the registers is
$(1+t^{-1/2})I/t$, giving the required marginal. Since $t^2X$ is
unitary, the corner block is positive. Output transposition moves $X$
to the middle block and turns it on the diagonal subspace into
$t^{-3/2}$ times the unitary Fourier matrix, zero elsewhere.
Its columns are orthogonal by summing roots of unity. Thus both coupled
blocks are positive by congruence with the block matrix of four identities.

The qubits disagree with probability $e=1/(1+\sqrt t)$, and
$\|J_{00,11}\|_1=(1-e)/2$. Measure the second output qubit $z$ of a
putative extension. Write $p_{ijz}$ for the three-bit probabilities.
For block rows $U,V$ of a positive matrix's square root,
$\|UV^*\|_1\le\sqrt{\operatorname{Tr}(UU^*)\operatorname{Tr}(VV^*)}$
by singular value decomposition and Cauchy-Schwarz. Applying this to the
unnormalized conditional states gives
\[
(1-e)/2\le\sum_z\sqrt{p_{00z}p_{11z}}
 \le\sqrt{(p_{000}+p_{111})(p_{110}+p_{001})}
 \le\sqrt{(1-e)e}.
\]
The two groups require reference agreement and disagreement with $z$,
respectively, contradicting $e<1/5$.

\textbf{PPT and AD outside EB.} The same flagging construction applies to any PPT-entangled channel Choi state $J$: append an orthogonal
output flag $f$ and take $(J+J_A\otimes P_f)/2$. This is PPT and
extends by averaging $J\otimes P_f$ with its output swap. Local projection
away from the flag recovers $J$ after normalization, excluding EB. Applied to the Fourier channel above this yields a $2t\to 2t+1$ example, while applied to the $4\to 2$ PPT-entangled channel constructed next it gives the smaller $4\to 3$ instance used in the finite verification script.

\textbf{A PPT-entangled $4\to2$ channel.} We use the $2\times4$ PPT entangled
state and range criterion of P. Horodecki [\emph{Separability criterion and
inseparable mixed states with positive partial transposition}, Phys. Lett. A
232, 333--339 (1997)]. An invertible local filter imposes the trace-preserving
Choi marginal. In output-first order take
$0<s<1$, $S=\sum_{j=0}^2|j\rangle\langle j+1|$, and
\[
v=\sqrt{(1+s)/2}|0\rangle+\sqrt{(1-s)/2}|3\rangle,\qquad
 X=\begin{pmatrix}sI&sS\\sS^*&sS^*S+P_v\end{pmatrix}.
\]
Eliminating the top block gives $P_v$. After output transpose it gives
$P_v+s(S^*S-SS^*)=P_{v'}$, where $v'$ exchanges the end coordinates.
Both matrices are positive. Separability would place some product vector
in the first range and its output conjugate in the second, by decomposing
into pure products. For output $(1,z)$ and reference $u$, elimination
requires
\[
zu-S^*u\in\mathbb Cv,\qquad \bar z u-Su\in\mathbb Cv'.
\]
The middle coordinates give
$zu_1=u_0,\ zu_2=u_1,\ \bar z u_1=u_2,\ \bar z u_2=u_3$.
Thus $u_1=0$ forces zero. Otherwise $|z|=1$, so
$zu-S^*u$ has nonzero first and zero last coordinate, impossible.
Output $(0,1)$ would require $u$ parallel to both distinct lines.
Finally $R=\operatorname{Tr}_{\rm out}X\ge sI$. The state
$(I\otimes R^{-1/2})X(I\otimes R^{-1/2})/4$ has reference marginal
$I_4/4$. The invertible local filter preserves PPT and entanglement.

\textbf{Channel radii.} Put $m=\min(a,b)$ and
$c_{\rm EB}=c_{\rm PPT}=1,\ c_{\rm AD}=1/2$. Then
\[
R_{\diamond,K}=c_K(1-1/m),\qquad
 R_{J,K}=R_{\diamond,K}\ \Longleftrightarrow\ a\le b\ \text{or}\ b\mid a .
\]
For $a=hb+r,\ h\ge1,\ 0<r<b,\ t=h+1$,
\[
c_K(1-t/a)\le R_{J,K}
 \le R_{\diamond,K}-c_K\frac{b-r}{ab(b+1)} .
\]

For the identity in dimension $j$, PPT comparators have $\Phi_j$
probability at most $1/j$ by partial transpose. On AD this probability
is the extension's expectation of $(UU^*+VV^*)/2$, where
$Ux=\phi_j\otimes x,\ V=F_{BB'}U$. Contraction gives $U^*V=I/j$.
By singular value decomposition the nonzero spectrum equals that of
the Gram matrix
\[
\tfrac12\begin{pmatrix}I&I/j\\ I/j&I\end{pmatrix},
\]
whose top value is $(1+1/j)/2$. Testing $\Phi_j$ gives lower bound
$c_K(1-1/j)$ in both metrics.

Let $\mathcal D_j(X)=\operatorname{Tr}(X)I/j$ and set
\[
\mathcal C_j=(1-\lambda_j)\mathrm{id}+\lambda_j\mathcal D_j,\qquad
 \lambda_j=c_K j/(j+1).
\]
For EB and PPT use $u_l=e^{i\theta_l}/\sqrt j$ with independent
uniform phases. With $D=\sum_l P_{|ll\rangle}$, phase cancellation gives
$j^2\mathbb E(P_{\bar u}\otimes P_u)=I+j\Phi_j-D$
(the repeated diagonal is counted once). Adding $D$ and dividing by
$j(j+1)$ gives exactly the separable Choi state of $\mathcal C_j$.
For AD an extension is
$(U+V)(U+V)^*/[2(j+1)]$. Tracing out $B'$ gives numerator
$j\Phi_j+I/j+2\Phi_j$, as required. The case $j=1$ is immediate.

Averaging conjugations by all $j^2$ products of cyclic shifts and
powers of $\operatorname{diag}(e^{2\pi i l/j})_{l=0}^{j-1}$ gives
$\mathcal D_j$ by dephasing then averaging diagonals. Removing the
identity term bounds the diamond distance to $\mathcal C_j$ by
$\lambda_j(1-1/j^2)=c_K(1-1/j)$. This proves equality for both metrics.

Compose with $\mathcal C_m$ at the smaller end. Diamond distance
contracts since preprocessing restricts inputs and postprocessing pulls
effects back to effects. For equality transmit an $m$-dimensional block
isometrically and prepare a fixed state on the measured complement.
Restricting any comparator to that block and undoing the isometry
(preparing a fixed state outside its range) reduces to the identity.
For $a\le b$ only output recovery is needed, proving Choi equality too.

For $a>b$ measure input blocks of sizes $j_i=b$ with a possible
smaller remainder and transmit each isometrically. Pinching a comparator
between reference blocks preserves its class and contracts trace distance.
Each block has weight $j_i/a$ and normalizes to a comparator on that
input block. Trace norms add, and conversely the optimal block comparators
combine by direct sum with these weights. The resulting class distance
$\sum_i(j_i/a)c_K(1-1/j_i)$ gives equality for $b\mid a$ and the
lower bound otherwise.

For $0<r<b$, let $\mu$ be an eigenvalue of $J$. The reference
marginal $R$ of its unit eigenvector has rank at most $b$.
Thus $\|R\|_\infty\ge1/b$ and $\mu R\le I/a$ imply $\mu\le b/a$.
Postcomposing with $\mathcal C_b$ therefore gives
\[
\Delta_J(\mathcal N,K)
 \le\lambda_b\Big(1-\sum_i\min(\mu_i,1/(ab))\Big)
 \le\lambda_b(1-t/(ab)).
\]
Here the new Choi state mixes $J$ with $I/(ab)$. Concavity lets us
move mass between two interior eigenvalues until one reaches zero or
$b/a$, choosing the endpoint with smaller sum. This leaves $h$ full
entries and one of size $r/a$, all at least $1/(ab)$. Substitution
gives the strict gap.

\textbf{Strictness at $5\to4$.} Label the reference by $0,(i,j)$ and
the output by $L_i,H_j$, with $i,j=1,2$. Put
\[
w_i=|0,L_i\rangle/\sqrt2+\sum_j |(i,j),H_j\rangle,\quad
 W=\sum_i P_{w_i},\quad J=W/5,\quad P=2W/5 .
\]
The output trace of $W$ is $I_5$, and the orthogonal columns have
squared norm $5/2$, making $P$ the support projection.

For a PPT comparator $\sigma$ denote the masses on
$0L,0H,(\ne0)L,(\ne0)H$ by $x,y,z,v$, so $x+y=1/5$.
Output transposition turns the last diagonal block of $W$ into a swap
on $j,H$ for each $i$, bounded above by identity. The cross term
becomes the isometry
$|0,H_j\rangle\mapsto\sum_i|(i,j),L_i\rangle/\sqrt2$
and its adjoint. Applying the positive block bound to $\sigma^\Gamma$
gives
\[
\operatorname{Tr}(W\sigma)\le x/2+v+2\sqrt{yz}
 =1-x/2-(\sqrt y-\sqrt z)^2 .
\]
Equality at one forces $x=0,\ y=z=1/5$. Positivity of $\sigma$
then annihilates the original cross term, leaving at most $v<1$.
By compactness the maximum is below one. Quantitatively, if
$\operatorname{Tr}(W\sigma)>1-\eta$ then $x<2\eta$. Taking
$\eta=1/8000$, the off-diagonal block of $W$ has operator norm one,
so positivity of $\sigma$ bounds the cross term by
$2\sqrt{xv}\le 1/20$, while $\sigma^\Gamma\succeq 0$ keeps the
$(\ne 0)H$ diagonal contribution at most $v\le 4/5$. Hence
$\operatorname{Tr}(W\sigma)\le \eta+4/5+1/20<1-\eta$, a
contradiction. Testing the support projection $P=2W/5$ therefore
gives distance at least $1-(2/5)(1-1/8000)=12001/20000>3/5$ for
PPT and hence for EB.

For AD let $U|i,h\rangle=\sqrt{2/5}\,w_i\otimes|h\rangle$ and
$V=F_{BB'}U$. Contracting equal reference labels gives
\[
U^*V=\tfrac25\big[(F_2/2)\oplus I_4\big]
\]
on parameters in $L$ and $H$, respectively. Reference zero supplies
the half swap, while $(i,j)$ fixes $i$ and matches the $H_j$ labels.
The Gram matrix has diagonal blocks $I/2$ and cross block $U^*V/2$.
Its top value $7/10$ requires equal components in the $H$ block.
Thus the top space for the average of the two support projections
consists of $(U+V)\xi$ with $\xi$ in that block.
For unit $\xi$ the squared norm is $2(1+2/5)$. Its reference-zero part
has squared norm $2/5$ since the two output patterns $LH,HL$ are
orthogonal. The resulting probability $1/7$ contradicts the required
$1/5$ for any extension supported there. Thus the maximum AD probability
of $P$ is strictly below $7/10$ by compactness. Quantitatively, let
$p$ be the weight of an extension witnessing AD in this top eigenspace.
For $p>0$, projecting a purification onto the top eigenspace and
normalizing changes the reduced state by at most $\sqrt{1-p}$ in half
trace distance; since the reference-zero probability shifts from
$1/5$ to $1/7$, we obtain $1-p\ge (1/5-1/7)^2$ (trivially true for
$p=0$). Because the top eigenvalue is $7/10$ and the spectral gap to
the next eigenvalue is $1/10$, the support probability is at most
$7/10-(1-p)/10$, giving distance at least
$3/10+(1/5-1/7)^2/10=3679/12250>3/10$. We obtain
\[
\frac{12001}{20000}\le R_{J,\rm EB},R_{J,\rm PPT}\le\frac{18}{25},\qquad
 \frac{3679}{12250}\le R_{J,\rm AD}\le\frac{9}{25} .
\]

%% file: appendices/app_B.tex
\section{Unified Log-Free Relative-Entropy Testing Engine and Tomography Baselines}
\label{app:entropy}

\noindent\textit{Proof strategy.}---To eliminate logarithmic overheads across all convex-hull upper bounds, we construct a finite-dictionary relative-entropy tester (Theorem~3.1) combining Kubo--Mori information measurements, geometric reference updates, and an unbiased noncommuting swap U-statistic verified directly against the actual noisy target. Explicit local-depolarization channels with sharp dimension-independent inverse bounds and prescribed-covariance rounding supply compact dictionaries for bipartite SEP, Schmidt number, arbitrary partition families, and growing $n$-qubit systems, complemented by log-free Schur--Weyl purification tomography for states and channels in half-diamond distance.

A finite dictionary of $K$ states gives a collective test using
\[
O\!\left(\frac{D\max\{1,\log K\}\,c^4}{\varepsilon^4}\right)
\]
copies if a channel into dimension $D$ maps the target into their convex hull and preserves at least $1/c$ of every distance to a target member. One hidden label costs at most $\log K$ in entropy. Geometric batching avoids a factor of $\log D$. For bipartite separability with $2\le d_A\le d_B$, combining this test with tomography gives
\begin{equation}
N\le \min\left\{
 \frac{2^{46}d_A d_B^2}{\varepsilon^4},
 \frac{2^{35}d_A^2d_B^2}{\varepsilon^2}\right\}.
 \tag{3.1}
\end{equation}
For each $0<\varepsilon\le 1-1/d_A$, \textbf{there exists a binary collective POVM} on $N$ copies with both worst-case errors at most $1/16$.

All spaces are finite-dimensional and complex. States are positive semidefinite of trace one. Write $\omega_d=I_d/d,\ P_z=zz^*$ for arbitrary $z$. Matrix norms $\|\cdot\|_1,\|\cdot\|_2,\|\cdot\|_\infty$ are trace, Hilbert--Schmidt and operator norms. Vector norms are Euclidean. Unmarked logarithms are natural. We use
\[
\Delta_{\mathrm{tr}}(\rho,\sigma)=\tfrac12\|\rho-\sigma\|_1,\qquad
 \Delta_\diamond(\mathcal N,\mathcal M)=\tfrac12\|\mathcal N-\mathcal M\|_\diamond .
\]
Distance to a set is the infimum over its members. For a nonempty compact target $\mathcal T$ and $0<\varepsilon\le1$ the membership and separation promises are
\[
\rho\in\mathcal T\quad\text{and}\quad
 \Delta_{\mathrm{tr}}(\rho,\mathcal T)\ge\varepsilon .
\]
A binary positive operator-valued measure (POVM) has effects $E,I-E$, $0\preceq E\preceq I$, and accepts with probability $\operatorname{Tr}(E\rho^{\otimes N})$. Membership requires acceptance and separation requires rejection. Empty separation permits unconditional acceptance. Only independent copies or parallel channel uses are counted. Classical computation and collective measurements are unrestricted.

For traceless Hermitian $X$, both parts $X_\pm$ have trace $\|X\|_1/2$. Thus $\max_{0\preceq E\preceq I}|\operatorname{Tr}(EX)|=\|X\|_1/2$, attained by the positive spectral projection. Applying a positive trace-preserving map to both parts and using the triangle inequality proves contraction on all Hermitian inputs. Channels are completely positive and trace-preserving, so this holds under identity extensions.

\subsection{Relative entropy and an observable on a new register}

For positive definite $U,V$ of arbitrary, possibly unequal, traces define
\[
\mathcal D(U\Vert V)=\operatorname{Tr}U(\log U-\log V),\qquad
 \mathcal L_V(H)=\int_0^\infty (V+sI)^{-1}H(V+sI)^{-1}\,ds .
\]
Direct integration gives
$\log t=\int_0^\infty[(1+s)^{-1}-(t+s)^{-1}]\,ds$.
Apply spectral calculus and differentiate using $d(Z^{-1})=-Z^{-1}(dZ)Z^{-1}$ to obtain $\mathcal L_V(H)=\left.\frac{d}{dt}\log(V+tH)\right|_{t=0}$. A local spectral lower bound $\delta>0$ gives the integrable majorant $\|H\|_\infty/(\delta+s)^2$. Each congruence preserves positivity and is self-adjoint for $\langle X,Y\rangle=\operatorname{Tr}(X^*Y)$. Eigenvalue integration gives $\mathcal L_V(V)=I$. For $0\prec X\preceq Y$, diagonalize $X^{-1/2}YX^{-1/2}\succeq I$ and invert to get $Y^{-1}\preceq X^{-1}$. The integral then gives $\log X\preceq\log Y$.

\textbf{Integral representation and joint convexity.} Let $L_V$ and $R_U$ act on matrix space by left and right multiplication. Then
\begin{equation}
\mathcal D(U\Vert V)=\int_0^\infty
 \left(\langle U,(L_V+sR_U)^{-1}U\rangle
            -\frac{\operatorname{Tr}U}{1+s}\right)ds .
 \tag{3.2}
\end{equation}
In eigenbases $Vv_i=y_i v_i,\ Uu_j=x_j u_j$, the matrix units $v_i u_j^*$ diagonalize the sum with eigenvalues $y_i+s x_j$. The coordinates of $U$ are $x_j v_i^*u_j$. Distribute the subtraction using $\sum_i|v_i^*u_j|^2=1$. Each pair contributes $|v_i^*u_j|^2$ times
\[
x_j\int_0^\infty\left(\frac1{s+y_i/x_j}-\frac1{s+1}\right)ds
 =x_j\log(x_j/y_i).
\]
The difference decays as $O(s^{-2})$. Summing the weighted integrals gives (3.2).

For a positive definite operator $M$ on matrix space, completing the square at $Z=M^{-1}U$ gives
\[
\langle U,M^{-1}U\rangle
 =\sup_Z\{2\operatorname{Re}\langle Z,U\rangle-\langle Z,MZ\rangle\}.
\]
For $M=L_V+sR_U$ each expression in braces is affine in $(U,V)$. Taking the supremum, subtracting the linear term, integrating on bounded intervals and passing to the pointwise limit preserve joint convexity.

\textbf{Tangent plane.} The directional derivative at $(A,B)$ along $(H,J)$ is
\[
\begin{aligned}
 &\operatorname{Tr}H(\log A-\log B)+\operatorname{Tr}A\mathcal L_A(H)
 -\operatorname{Tr}A\mathcal L_B(J)\\
 &\quad=\operatorname{Tr}H(\log A-\log B+I)-\operatorname{Tr}J\mathcal L_B(A).
 \end{aligned}
\]
Convexity on the segment to $(U,V)$ bounds the increment below by this derivative with $H=U-A,\ J=V-B$. Since $\operatorname{Tr}B\mathcal L_B(A)=\operatorname{Tr}A$, the constant cancels and
\begin{equation}
\mathcal D(U\Vert V)\ge
 \operatorname{Tr}U(\log A-\log B+I)-\operatorname{Tr}V\mathcal L_B(A).
 \tag{3.3}
\end{equation}

\textbf{Observable increment.} Now let $U,V$ act on $B\otimes C$, with marginals $U_B,V_B$ obtained by tracing out $C$. For every Hermitian $T$ on $C$ and real $\lambda$,
\begin{equation}
\begin{aligned}
 \mathcal D(U\Vert V)-\mathcal D(U_B\Vert V_B)
 &\ge\lambda\operatorname{Tr}U(I\otimes T)\\
 &\quad-\operatorname{Tr}V\big[\mathcal L_{V_B}(U_B)
                                  \otimes(e^{\lambda T}-I)\big].
 \end{aligned}
 \tag{3.4}
\end{equation}
In a $T$-eigenbasis $(|z\rangle,t_z)$, average simultaneous conjugations by independent diagonal signs on $C$. Off-diagonal blocks vanish. Joint convexity and unitary invariance give $\mathcal D(U\Vert V)\ge\sum_z\mathcal D(U_z\Vert V_z)$ for the positive definite diagonal blocks. Apply (3.3) at $(e^{\lambda t_z}U_B,V_B)$ with $L=\mathcal L_{V_B}(U_B)$ to obtain
\[
\mathcal D(U_z\Vert V_z)\ge
 \operatorname{Tr}U_z(\log U_B-\log V_B+I)
 +\lambda t_z\operatorname{Tr}U_z-e^{\lambda t_z}\operatorname{Tr}V_z L .
\]
Sum over $z$, use $\sum_z U_z=U_B$, and replace $\operatorname{Tr}U_B$ by $\sum_z\operatorname{Tr}V_z L$. The identity
$\sum_z f(t_z)\operatorname{Tr}W_z H=\operatorname{Tr}W[H\otimes f(T)]$
restores the original matrices, proving (3.4). Each observable may use its own eigenbasis even for noncommuting families.

\subsection{The master finite-dictionary theorem}

\textbf{Theorem 3.1 (Master Finite-Dictionary Theorem).} Let $\mathcal T$ be nonempty and compact, possibly nonconvex. Suppose a known channel $\Lambda$ of output dimension $D$, output states $P_1,\ldots,P_K$ and $c\ge1$ satisfy, for every state $\rho$ and $\sigma\in\mathcal T$,
\begin{equation}
\mathcal Y=\Lambda(\mathcal T)\subseteq\operatorname{conv}\{P_1,\ldots,P_K\},
 \qquad
 \Delta_{\mathrm{tr}}(\Lambda\rho,\Lambda\sigma)
 \ge c^{-1}\Delta_{\mathrm{tr}}(\rho,\sigma) .
 \tag{3.5}
\end{equation}
For every $0<\varepsilon\le1$ there exists a binary collective POVM with both worst-case errors at most $1/16$ using
\[
N=O\!\left(D\max\{1,\log K\}\,c^4/\varepsilon^4\right)
\]
copies. For any integer $h_0\ge\max\{1,\log K\}$ a sufficient budget is
\begin{equation}
4Dh_0+\left\lceil 2^{28}Dh_0/\eta^4\right\rceil
    +\left\lceil 2^{12}D/\eta^2\right\rceil ,
 \tag{3.6}
\end{equation}
where $\eta=\varepsilon/c$ if all members of $\mathcal Y$ are positive definite, and $\eta=\varepsilon/(2c)$ otherwise.

\textbf{Reduction.} Apply $\Lambda$ to each copy. Taking infima in (3.5) gives the gap to $\mathcal Y$. It suffices that $\|X\|_1\le c\|\Lambda X\|_1$ for traceless Hermitian $X$. If needed, apply $X\mapsto(X+\operatorname{Tr}(X)\omega_D)/2$ to outputs and atoms alike, halving distances and ensuring full rank. Retain the notation $\mathcal Y,P_x$. Atoms may be mixed or outside $\mathcal Y$. Verification candidates must belong to $\mathcal Y$, since enlarging the target to the hull can destroy the separation gap.

\subsubsection{Learning with one hidden label}

Fix a finite membership prior $\pi_i>0$ with outputs $\tau_i=\sum_x p_{ix}P_x$, $p_{ix}\ge0,\ \sum_x p_{ix}=1$. Given $i$, draw one hidden label $x$ with law $p_{i\cdot}$ independently of the copies. Only copies of $\tau_i$ are supplied. For a reference state $R$ set
\[
A=A_R=(R+\omega_D)^{-1/2},\qquad
 q_A(X)=\operatorname{Tr}AXAX=\|A^{1/2}XA^{1/2}\|_2^2
 \quad(X=X^*),\qquad M=\sum_i\pi_i q_A(\tau_i).
\]

\textbf{Learning lemma.} For each integer $n\ge1$ and $0<\theta\le1$, a measurement on at most $n$ copies returns a prior member $\sigma=\tau_j$ with marginal index law $\pi_j$ and
\begin{equation}
\mathbb E q_A(\tau_i-\sigma)\le\frac{2Dh_0}{\theta n}+2\theta M .
 \tag{3.7}
\end{equation}

\textbf{Proof.} Put $Q_m=\sum_i\pi_i\tau_i^{\otimes m}$,
$Q_{x,m}=\sum_i\pi_i p_{ix}\tau_i^{\otimes m}$, and $p_x=\sum_i\pi_i p_{ix}$. Omit zero-mass labels. All remaining matrices are positive definite, including $Q_0=1,\ Q_{x,0}=p_x$. The information quantity
\[
I_m=\sum_x\big[\mathcal D(Q_{x,m}\Vert Q_m)-p_x\log p_x\big]
\]
starts at zero. Since $Q_{x,m}\preceq Q_m$, log monotonicity makes each relative entropy here nonpositive. Hence $I_m\le\sum_x p_x\log(1/p_x)\le\log K\le h_0$ by concavity of the logarithm.

Use the Kubo--Mori POVM defined by the Fr\'echet derivative of the matrix logarithm
\begin{equation}
E_j^{(m)}=\pi_j\mathcal L_{Q_m}(\tau_j^{\otimes m}).
 \tag{3.8}
\end{equation}
The effects are positive and sum to $\mathcal L_{Q_m}(Q_m)=I$. In the eigenbasis of $Q_m$, partial fractions give entry multipliers $(\log u-\log v)/(u-v)$ for eigenvalues $u,v$, with limit $1/u$. Self-adjointness makes the joint law
$q_{ij}^{(m)}=\pi_i\operatorname{Tr}(\tau_i^{\otimes m} E_j^{(m)})$
symmetric with both marginals $\pi$, including at $m=0$. Denote expectation by $\mathbb E_m$. Then
\[
C_m=\mathbb E_m\operatorname{Tr}\tau_i A\tau_j A,\qquad
 M-C_m=\tfrac12\mathbb E_m q_A(\tau_i-\tau_j).
\]
The identity follows by expanding the square. The cross term is the squared Hilbert--Schmidt norm of $\tau_i^{1/2}A\tau_j^{1/2}$, so $0\le C_m\le M$.

Apply (3.4) separately with $U=Q_{x,m+1}, V=Q_{m+1}$, the last copy as $C$, $T_x=AP_x A$, and $\lambda=\theta/D$. Since $0\preceq P_x\preceq I$, we have $0\preceq T_x\preceq DI$. On the spectrum of each $T_x$,
\[
e^{\lambda T_x}-I\preceq\lambda T_x+\lambda^2 T_x^2
 \preceq(\lambda+\lambda^2 D)T_x ,
\]
since $e^y-1-y\le(e-2)y^2$ by the power series on $[0,1]$. Tensoring with $\mathcal L_{Q_m}(Q_{x,m})\succeq0$ and tracing against $Q_{m+1}$ preserves order. Now
\[
\begin{aligned}
 \sum_x\operatorname{Tr}Q_{x,m+1}(I\otimes T_x)
 &=\sum_i\pi_i\operatorname{Tr}\tau_i A\tau_i A=M,\\
 \sum_x\mathcal L_{Q_m}(Q_{x,m})\otimes T_x
 &=\sum_{j,x}p_{jx}E_j^{(m)}\otimes T_x
 =\sum_j E_j^{(m)}\otimes A\tau_j A .
 \end{aligned}
\]
Pairing the last line with $Q_{m+1}$ gives precisely $C_m$ under (3.8). Thus all labels use the same physical measurement. Summing (3.4) yields
\[
I_{m+1}-I_m\ge\lambda(M-C_m)-\lambda^2 D C_m
 \ge\tfrac\lambda2\mathbb E_m q_A(\tau_i-\tau_j)-\lambda^2 D M .
\]
Choose $m$ uniformly from $0,\ldots,n-1$ and perform only (3.8) for that $m$. Sum the inequality, use $I_n-I_0\le h_0$, and divide by $n\lambda/2$ to obtain (3.7). $\square$

\subsubsection{Geometric update of the reference state}

For $t>0,\ 0\preceq B\preceq tA$ and Hermitian $X$
\[
q_B(X)\le t\operatorname{Tr}A X B X
 =t\operatorname{Tr}B X A X\le t^2 q_A(X)
\]
by positivity of $XBX$ and $XAX$, respectively. Also
$Z^{-1/2}=\int_0^\infty(Z+sI)^{-1}ds/(\pi\sqrt s)$
by substituting $s=zu^2$ on each eigenvalue $z>0$. Hence the inverse square root reverses order. For $R'=(R+\sigma)/2$, the matrix $R'+\omega_D$ dominates both $(R+\omega_D)/2$ and $(\sigma+\omega_D)/2$. Thus $A_{R'}\preceq\sqrt2 A_R,\ A_{R'}\preceq\sqrt2 A_\sigma$. If $s_j$ are the eigenvalues of $\sigma$, then $q_{A_\sigma}(\sigma)=\sum_j s_j^2/(s_j+1/D)\le1$. Applying the squared triangle bound in the weighted norm gives, on every outcome,
\begin{equation}
q_{A_{R'}}(\tau_i)\le2q_{A_{R'}}(\sigma)+2q_{A_{R'}}(\tau_i-\sigma)
 \le4+4q_{A_R}(\tau_i-\sigma).
 \tag{3.9}
\end{equation}

Use disjoint batches and discard unused copies. Let $g$ record all lengths $m$ and outcomes, with posterior $\pi_i(g)$. After a record $z$ of conditional likelihood $f_i(z\mid g)$ under $i$, the unnormalized joint state of the index and $s$ future copies is
\[
\sum_i \pi_i(g) f_i(z\mid g)\,|i\rangle\langle i|\otimes\tau_i^{\otimes s}.
\]
Only the current batch was measured. Normalize by $\sum_i\pi_i(g)f_i(z\mid g)$, omit zero weights and reject histories of zero prior probability. Given the history alone the future is a mixture of tensor powers. Given also $i$ it remains the product state required by the lemma.

Start at $R_0=\omega_D$, let $L=\lceil\log_2D\rceil$, and in round $k=1,\ldots,L$ apply (3.7) with the conditional prior and
\[
n_k=2^k h_0,\qquad \theta=1/32,\qquad
 R=R_{k-1},\qquad R_k=(R_{k-1}+\sigma_k)/2 .
\]
Write $M_k=\mathbb E q_{A_{R_k}}(\tau_i)$ over the prior and all records. Initially $M_0=(D/2)\mathbb E\operatorname{Tr}\tau_i^2\le D/2$. Given a history with conditional moment $M(g)$, (3.7) bounds the risk by $64D\,2^{-k}+M(g)/16$. Substitute into (3.9) and use $\mathbb E_g M(g)=M_{k-1}$ to get
\[
M_k\le4+256D\,2^{-k}+M_{k-1}/4.
\]
Iterating and setting $j=L-k$ gives
\[
M_L\le D4^{-L}+\tfrac{16}3+256D\,2^{-L}\sum_{j=0}^{L-1}2^{-j}
 <1024,\qquad \sum_{k=1}^L n_k=(2^{L+1}-2)h_0<4Dh_0 .
\]
Only expectations were propagated. The number of rounds incurs no multiplicative cost.

Freeze $A=A_{R_L}$ on each history \textbf{before} drawing the final candidate $\sigma$. Apply (3.7) once more with $\theta=\eta^2/2^{19}$ and $n_f=\lceil2^{28}Dh_0/\eta^4\rceil$. For $w=q_A(\tau_i-\sigma)$, averaging over histories yields
\begin{equation}
\mathbb E w\le2^{-8}\eta^2+2^{-8}\eta^2=\eta^2/128,\qquad
 \Pr(w>\eta^2/2)\le1/64 .
 \tag{3.10}
\end{equation}
This Markov bound averages over the membership prior.

\subsubsection{Verification by a noncommuting sum of swaps}

Fix the actual output state $\tau$ and a history reaching verification. The new copies are in $\tau^{\otimes\ell}$. Write $X=\tau-\sigma,\ w=q_A(X)$, and let $J=\operatorname{sign}X$, extended by $+1$ on the kernel. Since $J$ is unitary, two Hilbert--Schmidt Cauchy--Schwarz inequalities give
\[
\begin{aligned}
 \|X\|_1^2
 &=\big|\operatorname{Tr}[(A^{-1/2}JA^{-1/2})(A^{1/2}XA^{1/2})]\big|^2\\
 &\le w\operatorname{Tr}A^{-1}(JA^{-1}J)
 \le w\operatorname{Tr}A^{-2}=2w .
 \end{aligned}
\]
Under separation $\sigma\in\mathcal Y$ gives $\|X\|_1\ge2\eta$, hence $w\ge2\eta^2$ on every such history.

Let $F(u\otimes v)=v\otimes u$, $W=(A\otimes A)F$, $C=A\sigma A$. On $\ell=\lceil2^{12}D/\eta^2\rceil$ fresh copies measure the single observable
\[
U=\frac1{p_\ell}\sum_{r<s}K_{rs},\quad
 K=W-C\otimes I-I\otimes C+\operatorname{Tr}(\sigma C)I\otimes I,
 \quad p_\ell=\binom\ell2.
\]
Here $K_{rs}$ acts on positions $r,s$. Accept a reading at most $\eta^2$. The swap commutes with $A\otimes A$, so $W$ is Hermitian. Expanding $F=\sum_{ij}|i\rangle\langle j|\otimes|j\rangle\langle i|$ gives
$\operatorname{Tr}[(T\otimes\tau)W]=\operatorname{Tr}(TA\tau A)$
on either side. Both partial means are $B=A\tau A$, so the mean of $U$ is
$\operatorname{Tr}\tau B-2\operatorname{Tr}\tau C+\operatorname{Tr}\sigma C=w$.

For analysis only, put
\[
H=B-C=AXA,\quad Z=H-\operatorname{Tr}(\tau H)I,\quad
 K^0=W-B\otimes I-I\otimes B+\operatorname{Tr}(\tau B)I\otimes I .
\]
Each partial expectation of $K^0$ vanishes, and $\operatorname{Tr}\tau Z=0$. Subtraction gives $K-wI=K^0+Z\otimes I+I\otimes Z$. Each position occurs in $\ell-1$ pairs, so
\[
U-wI=\frac2\ell\sum_r Z_r+\frac1{p_\ell}\sum_{r<s}K^0_{rs}.
\]

For distinct supports some position $r$ occurs in just one factor. With $\mathcal P_r(T)=\operatorname{Tr}_r[(\tau_r\otimes I)T]$, any $Y$ avoiding $r$ satisfies
$\mathcal P_r(TY)=\mathcal P_r(T)Y$ and
$\mathcal P_r(YT)=Y\mathcal P_r(T)$ by the block formula for partial trace. Thus both orders of every cross term vanish in expectation, including intersecting pairs. Equivalently, before removing the linear terms, each pair has $2(\ell-2)$ partners sharing one position, each contributing covariance $\operatorname{Tr}\tau Z^2$ since the partial mean of $K$ is $wI+Z$.

The four terms of $K^0$ each have norm at most $D$. In an eigenbasis of $A$ with eigenvalues $\alpha_i\le\sqrt D$,
\[
\begin{aligned}
 \operatorname{Tr}\tau Z^2
 &=\operatorname{Tr}\tau H^2-(\operatorname{Tr}\tau H)^2
 \le\|H\|_\infty^2\le\|H\|_2^2\\
 &=\sum_{ij}\alpha_i^2\alpha_j^2|X_{ij}|^2
 \le D\sum_{ij}\alpha_i\alpha_j|X_{ij}|^2=Dw .
 \end{aligned}
\]
Thus
\begin{equation}
\operatorname{Var}U
 =\frac4\ell\operatorname{Tr}\tau Z^2+
 \frac{\operatorname{Tr}[\tau^{\otimes2}(K^0)^2]}{p_\ell}
 \le \frac{4Dw}{\ell}+\frac{64D^2}{\ell^2},
 \tag{3.11}
\end{equation}
using $p_\ell\ge\ell^2/4$. For $w\le\eta^2/2$ rejection requires deviation at least $\eta^2/2$. For $w\ge2\eta^2$ acceptance requires deviation at least $w/2$. Dividing (3.11) by the respective squared deviations bounds both probabilities by $8/2^{12}+256/2^{24}<1/256$. Together with (3.10) this gives average false rejection at most $5/256$ and pointwise false acceptance at most $1/256$. Separation inputs required no dictionary representation.

\subsubsection{Finite-prior minimax and compactness}

Pad to (3.6) with identities. Each leaf effect is a tensor product of batch effects weighted by classical randomization. Sum accepting leaves and pull back through the channel adjoint, which preserves positivity and identity.

Effects accepting every separated state with probability at most $1/256$ form a compact convex set $\mathcal E$, an intersection of the compact effect interval with closed half-spaces containing zero. On a finite membership list its rejection vectors form a compact convex affine image $V$. Every prior $\pi$, allowing zero weights, satisfies
$\min_{v\in V}\pi\cdot v\le\alpha=5/256$.

Minimize $\sum_i(v_i-\alpha)_+^2$ on $V$ at $v^*$, where $x_+=\max(x,0)$. If $p_i=(v_i^*-\alpha)_+$ are not all zero, differentiation along each segment from $v^*$ to $v\in V$ gives
\[
p\cdot v\ge p\cdot v^*=\alpha\sum_i p_i+\sum_i p_i^2 .
\]
Normalizing $p$ contradicts the prior bound. Thus every finite family of closed membership constraints in $\mathcal E$ has a common solution. Their complements admit no finite subcover, hence no cover by compactness. One effect suffices. Taking $h_0=\max\{1,\lceil\log K\rceil\}$ in (3.6) proves the theorem. $\square$

\subsection{Exact dictionaries from local depolarization}

Exactness concerns the noisy convex decomposition. Testing still allows statistical error. Every positive summand of a pure state lies on its line, so finite dictionaries cannot cover a continuum of unmodified pure states. The targets below have compact generator sets. In affine dimension $D^2-1$, move mixture weights along an affine dependence until a weight vanishes, repeating until at most $D^2$ remain. The hull is then a compact image of the corresponding product of generator sets and a probability simplex.

\subsubsection{Local channels and their inverse bounds}

In this dictionary construction $\Phi_p$ with probability subscript $p$ denotes a local noise channel. Let $E_i$ replace site $i$ by $\omega_{d_i}$ after partial trace. These commuting idempotent channels contract the trace norm on Hermitian inputs. Write
$\mathcal D_{m,p}(X)=(1-p)X+p\operatorname{Tr}(X)\omega_m$, with replacement probability $0<p<1$. On $k$ sites of total dimension $D=\prod_i d_i$ put
\[
\Phi_p=\prod_i((1-p)\mathrm{id}+pE_i),\qquad
 \Phi_p^{-1}=(1-p)^{-k}\prod_i(\mathrm{id}-pE_i).
\]
Idempotence verifies the inverse. Full replacement gives $\Phi_p(\rho)\succeq p^k\omega_D$. For traceless Hermitian $X$, $(\prod_i E_i)(X)=0$. Summing the other absolute coefficients yields
\begin{equation}
\|\Phi_p^{-1}(X)\|_1\le L_{k,p}\|X\|_1,\qquad
 L_{k,p}=\frac{(1+p)^k-p^k}{(1-p)^k}.
 \tag{3.12}
\end{equation}
Apply this to output differences for (3.5).

For any finite-valued random vector $Z$ with $T_0=\mathbb E\|Z\|^2>0$, normalization always means
\begin{equation}
\frac{\mathbb E P_Z}{T_0}
 =\sum_{z\ne0}\frac{\Pr(Z=z)\|z\|^2}{T_0}P_{z/\|z\|}.
 \tag{3.13}
\end{equation}
Trace gives total weight one.

\subsubsection{Rectangular bipartite separability}

Order the factors as $2\le a=d_A\le b=d_B$, $D=ab$. Let $\mathrm{SEP}$ be the convex hull of $P_u\otimes P_v$ for unit local vectors. Take $p=1/2$. Each one-site inverse $2\,\mathrm{id}-E_i$ has norm at most three on Hermitian inputs, giving the distance factor $1/9$ and $\eta=\varepsilon/9$.

For step $h>0$ write $x/h=l+t,\ l=\lfloor x/h\rfloor,\ 0\le t<1$. Round $x$ to $h(l+1)$ with probability $t$, to $hl$ otherwise. Its mean is $x$ and its variance is $h^2t(1-t)\le h^2/4$. For unit $u\in\mathbb C^m$ round its $2m$ real coordinates independently at $h=m^{-1/2}$. The result $V$ has diagonal error covariance, so
\[
\mathbb E P_V=P_u+\operatorname{diag}(c_i),\quad 0\le c_i\le1/(2m),\qquad
 \mathcal D_{m,1/2}(P_u)=\tfrac12\mathbb E P_V+
 \tfrac12\sum_i(1/m-c_i)P_{e_i}.
\]
Use (3.13) to normalize the nonzero terms. Since $\|V\|\le1+\sqrt2$, the integer encoding $z=V/h$ satisfies
$\sum|z_i|\le\sum z_i^2\le(1+\sqrt2)^2m<6m$
in real coordinates. Unit axis encodings also satisfy this bound. Adding slack to reach $6m$ and counting signs gives at most $2^{2m}\binom{8m}{2m}\le2^{10m}$ possibilities. Taking products gives
$\log K\le10(a+b)\log2\le20d_B$.
In (3.6) take the integer $h_0=20b$ for the entropy bound. Including both ceilings, the coefficient of $Db/\varepsilon^4$ is at most
\[
80+20\cdot2^{28}\cdot9^4+2^{12}\cdot9^2+2
 =35\,224\,100\,868\,178<2^{46}.
\]
This proves the first branch of (3.1).

\subsubsection{Rounding with prescribed covariance}

For the remaining dictionaries, given the input, supplement each rounding of variance $\sigma_h^2=h^2t(1-t)$ with independent three-point noise $N$ of law
\begin{equation}
\Pr(N=+h)=\Pr(N=-h)=
 \frac{1/2-\sigma_h^2/h^2}{2}=\frac{1/2-t(1-t)}2,\qquad
 \Pr(N=0)=1-2\Pr(N=+h).
 \tag{3.14}
\end{equation}
Each sign has probability in $[1/8,1/4]$. The sum is unbiased with variance $\sigma_h^2+2h^2\Pr(N=+h)=h^2/2$ and absolute error at most $2h$. Combining real and imaginary coordinates independently gives for $z\in\mathbb C^m$
\begin{equation}
\mathbb E\widetilde z=z,\qquad
 \mathbb E P_{\widetilde z}=P_z+h^2I_m,\qquad
 \|\widetilde z/h\|\le\|z\|/h+2\sqrt{2m}.
 \tag{3.15}
\end{equation}
If $\|z\|\le Lh\sqrt m$, all encodings have norm at most $B\sqrt m$, $B=L+3$. Give each integer vector $v$ weight $\exp(m-\|v\|^2/B^2)$, at least one in this ball. Summing over $\mathbb Z^{2m}$ bounds the count by
$e^m(\sum_{j\in\mathbb Z}e^{-j^2/B^2})^{2m}\le e^m(1+B\sqrt\pi)^{2m}$
by comparison with the Gaussian integral. For unit $z$ take $h^2=q/[(1-q)m]$, $0<q<1$. Then
\begin{equation}
(1-q)\mathbb E P_{\widetilde z}=\mathcal D_{m,q}(P_z).
 \tag{3.16}
\end{equation}
Using $L=\sqrt{(1-q)/q}$, (3.13) and spectral decomposition, one dictionary of at most $\exp[Cm\log(2/q)]$ pure states works for every input state, with $C$ absolute.

\subsubsection{Rectangular Schmidt number}

The Schmidt number class $\mathcal S_r$ is the convex hull of $P_\psi$ for unit vectors of Schmidt rank at most $r$, i.e., coefficient matrices of rank at most $r$ in product bases. This constraint is closed by minors. Assume $1\le r<a\le b$.

For $\Phi_{1/2}$ the traceless inverse is $4\,\mathrm{id}-2E_A-2E_B$, giving the sharp dimension-independent distance factor \textbf{$1/8$}. Indeed, for equal dimensions $d$, let $X=P_{00}-P_{11}$ in the product basis. Then $Y=\Phi_{1/2}^{-1}(X)$ is diagonal with magnitudes $4-4/d$ at $00,11$, zero at $01,10$, and $2/d$ at the other $4(d-2)$ positions in rows or columns $0,1$. All others vanish. Thus $\|Y\|_1/\|X\|_1=8-12/d$. Normalizing $Y_\pm$ by their common trace gives two separable states with distance ratio $(8-12/d)^{-1}\to1/8$. Sharpness here concerns all state pairs for this channel only.

By singular value decomposition write a unit generator as
$\psi=\sum_{j=1}^{\ell}x_j\otimes v_j$, $x_j=\sqrt{\lambda_j}u_j$, with orthonormal families $u_j,v_j$, $\ell\le r$, $\lambda_j>0$, and $\sum_j\lambda_j=1$. Its marginals are $\rho_A=\sum_j P_{x_j}$ and $\rho_B=\sum_j\lambda_j P_{v_j}$. Choose discrete scales
\[
m_j=\lceil b\lambda_j\rceil,\qquad w_j=m_j/(4b),\qquad
 h_{A,j}^2=w_j/a,\qquad h_B^2=1/b.
\]
Round $x_j,v_j$ to $X_j,Y_j$ by (3.15), independently across sides and columns. Put $Z=\sum_j X_j\otimes Y_j$. Since $\lambda_j\le4w_j$, the count uses $L=2,1$ respectively. Each $m_j$ has $b$ choices. Enumerating scales and lattice points and normalizing nonzero sums yields at most
\[
\sum_{\ell=1}^r (b\,e^{C(a+b)})^\ell\le \exp(C' r(a+b))
\]
directions of Schmidt rank at most $r$, since $\log r+r\log b=O(r(a+b))$. No continuous amplitudes remain.

For distinct columns, independence restores the original cross term \textbf{in expectation}, and that expectation has both partial traces zero by orthogonality. For column $j$ the diagonal contribution is $(P_{x_j}+w_j\omega_a)\otimes(P_{v_j}+\omega_b)$. Writing $V_B=\sum_j w_j P_{v_j}$, $W=\sum_j w_j$, we obtain
\begin{equation}
\begin{aligned}
 \mathbb E P_Z&=P_\psi+\rho_A\otimes\omega_b+
                   \omega_a\otimes V_B+W\omega_a\otimes\omega_b,\\
 4\Phi_{1/2}(P_\psi)&=\mathbb E P_Z+\omega_a\otimes B_0,\qquad
 B_0=\rho_B-V_B+(1-W)\omega_b .
 \end{aligned}
 \tag{3.17}
\end{equation}
To represent the remainder, use $w_j\le(\lambda_j+1/b)/4$ and $\sum_jP_{v_j}\preceq I$. Then
\[
V_B\preceq(\rho_B+\omega_b)/4,\quad W\le(1+\ell/b)/4\le1/2,\quad
 t_0=\operatorname{Tr}B_0=2(1-W).
\]
Thus $B_0\succeq3\rho_B/4+(3/4-W)\omega_b\succeq(t_0/4)\omega_b$ since $1/4-W/2\ge0$. Hence $\xi=(5B_0/t_0-\omega_b)/4$ is a state and $B_0/t_0=\mathcal D_{b,1/5}(\xi)$. Equation (3.16) and the computational basis on $A$ add at most $a e^{Cb}$ product atoms. The branch masses in (3.17) after normalization are $(2+2W)/4,t_0/4$, summing to one. With (3.13) the combined dictionary $\mathcal A_r$ satisfies
\[
\Phi_{1/2}(\mathcal S_r)\subseteq\operatorname{conv}\mathcal A_r
 \subseteq\mathcal S_r,\qquad \log|\mathcal A_r|=O(r(d_A+d_B)).
\]
The first set remains the verification target. Theorem 3.1 with $c=8$ gives $O(rD\max(d_A,d_B)/\varepsilon^4)$ copies in either ordering of the factors.

\textbf{Promise endpoint.} Pad to $a$ Schmidt terms and retain a uniform $r$-subset to get $\psi_S$. Then $\mathbb E\psi_S=(r/a)\psi,\ \mathbb E\|\psi_S\|^2=r/a$. By covariance positivity and (3.13), $(a/r)\mathbb E P_{\psi_S}$ belongs to $\mathcal S_r$ and dominates $(r/a)P_\psi$. Mixing gives a member $(r/a)\rho+(1-r/a)\xi$, for some state $\xi$, within $1-r/a$ of any state $\rho$. Conversely $\phi=a^{-1/2}\sum_{j=1}^a|jj\rangle$ has marginal $\omega_a$. Its squared projection onto any rank-$r$ first-side support is $r/a$, bounding its squared overlap with every generator. The effect $P_\phi$ therefore proves $\Delta_{\mathrm{tr}}(P_\phi,\mathcal S_r)=1-r/a$, including separability at $r=1$. For $r\ge a$ all states belong.

\subsubsection{Arbitrary families of partitions}

For $k\ge2$ let $\mathcal F$ be any nonempty family of partitions of the sites. Put $d_S=\prod_{i\in S}d_i$, $b=\max_{\pi\in\mathcal F,S\in\pi}d_S$, and
\[
C_{\mathcal F}=\operatorname{conv}\bigcup_{\pi\in\mathcal F}
 \left\{\bigotimes_{S\in\pi}P_{z_S}\ \middle|\ \|z_S\|=1\right\}.
\]
Components may use different partitions. Apply one partition-independent sitewise channel $\Phi_p$. For every block state $\theta$, allowing internal entanglement,
\[
\Phi_{p,S}(\theta)=
 \sum_{T\subseteq S}p^{|T|}(1-p)^{|S|-|T|} E_T(\theta)
 =(1-q_S)\zeta_S+q_S\omega_{d_S},\qquad q_S=p^{|S|},
\]
where $E_T=\prod_{i\in T}E_i$. Dividing the sum over proper subsets by $1-q_S$ gives a state $\zeta_S$, generally different from $\theta$. Use (3.16) on $\zeta_S$, tensor dictionaries across blocks and take their union over partitions. Linearity gives
\begin{equation}
\log K\le\log|\mathcal F|+
 C\max_{\pi\in\mathcal F}\sum_{S\in\pi}d_S(1+|S|\log(1/p)).
 \tag{3.18}
\end{equation}
For fixed $k$ take $p=1/2$. Explicitly, with $m=d_S$ and $\gamma=1/(2^{|S|}-1)$, the block grid has $h=\sqrt{\gamma/m}$. In (3.14) each sign has probability
\[
\frac{1/2-m\sigma_h^2/\gamma}{2}.
\]
Here the sign probability uses the variance at the new step $h$. This gives real variance $h^2/2$ and complex covariance $\gamma I_m/m$. Encoding sites by their blocks' smallest indices gives $|\mathcal F|\le k^k$. Thus $\log K=O_k(b)$ and $L_{k,1/2}=3^k-1$, proving the $O_k(Db/\varepsilon^4)$ bound.

\subsubsection{Full separability of a growing number of qubits}

For $\mathrm{SEP}_n$ take the singleton partition, $d_i=2$, $n\ge2$, and $p=1/n$. Then
\[
L_{n,1/n}=\frac{(n+1)^n-1}{(n-1)^n}\le8 .
\]
At $n=2$ equality holds. For $n\ge3$, dropping the subtraction gives a ratio whose logarithm is $2\sum_{j\ge0}n^{-2j}/(2j+1)$ by the logarithm series. This decreases from $\log8$ at $n=3$. Equation (3.18) gives $\log K=O(n\log(2n))$, hence
\[
N=O\!\left(2^n n\log(2n)/\varepsilon^4\right).
\]
The spectral floor $n^{-n}/2^n$ serves only to ensure positivity.

\subsection{Log-free state and channel tomography}

Both procedures recover a mixture of tensor powers of a purification with a \textbf{common} random environment basis. Channels additionally require operator-norm control of the reshaped error.

\subsubsection{Schur--Weyl purification recovery}

Let $J$ be a state on $X=\mathbb C^d$, $E=\bar X$, and $\operatorname{Tr}_E P_\psi=J$. Such a purification pairs eigenvectors with orthonormal labels using square roots of eigenvalues as amplitudes. For $T\ge1$ a channel depending only on $d,T$ maps
\begin{equation}
J^{\otimes T}\ \longmapsto\
 \int \big[(I\otimes U)P_\psi(I\otimes U^*)\big]^{\otimes T}\,dU .
 \tag{3.19}
\end{equation}
Here $dU$ is invariant unitary probability. Take $U=G(G^*G)^{-1/2}$ for independent Gaussian entries of density $\pi^{-1}e^{-|z|^2}$. Each column almost surely avoids the span of its predecessors. The joint density depends only on $\operatorname{Tr}G^*G$ and the polar factor respects left and right unitary multiplication, proving both invariances.

For the required Schur--Weyl decomposition, split the permutation action into minimal nonzero invariant spaces, taking invariant orthogonal complements by unitarity. Group equivalent copies as
\[
X^{\otimes T}=\bigoplus_\lambda H_\lambda\otimes M_\lambda ,
\]
where permutations act on inequivalent irreducibles $M_\lambda$ and trivially on $H_\lambda$. A map intertwining two irreducibles is zero or invertible by invariance of its kernel and image. A commuting endomorphism is scalar by taking an eigenspace. Hence an invertible intertwiner $A$ is a multiple of a unitary since $A^*A$ is scalar. Blockwise, the permutation commutant is
$\bigoplus_\lambda\operatorname{End}(H_\lambda)\otimes I_{M_\lambda}$.

This algebra is spanned by unitary powers $U^{\otimes T}$. Conjugation permutes the factors of $\operatorname{End}(X)^{\otimes T}$, so averaging simple tensors spans the commutant. The sum over permutations of $A_1\otimes\cdots\otimes A_T$ is
\[
\sum_{S\subseteq\{1,\ldots,T\}}(-1)^{T-|S|}
       \left(\sum_{i\in S}A_i\right)^{\otimes T},
\]
since only words containing every index survive. A linear functional annihilating all unitary powers vanishes on
$(V\operatorname{diag}(z_1,\ldots,z_d)W)^{\otimes T}$
for fixed unitaries $V,W$ and $|z_i|=1$. Varying one variable at a time shows this polynomial vanishes identically. Singular value decomposition covers every matrix, proving equality of spans. Thus the unitary actions on the $H_\lambda$ are irreducible and mutually inequivalent, as their span acts by independent full matrix algebras.

Use the conjugate decomposition on $E^{\otimes T}$. Simultaneous permutations fix $\psi^{\otimes T}$. In $M_\lambda\otimes\overline{M_\mu}$, identify $u\otimes\bar v$ with $uv^*$. Invariance is precisely the intertwiner condition, so only equal labels contribute and their invariant line is spanned by the normalized identity vector $\phi_\lambda=\sum_j e_j\otimes\bar e_j/\sqrt{\dim M_\lambda}$. After regrouping factors,
\[
\psi^{\otimes T}=\bigoplus_\lambda \psi_\lambda\otimes\phi_\lambda,\quad
 A_\lambda=\operatorname{Tr}_{\overline{H_\lambda}}P_{\psi_\lambda},\qquad
 J^{\otimes T}=\bigoplus_\lambda A_\lambda\otimes\omega_{\dim M_\lambda}.
\]
Here $\psi_\lambda\in H_\lambda\otimes\overline{H_\lambda}$ may be subnormalized. Tracing out $E^{\otimes T}$ removes cross terms and leaves half of each maximally entangled pair.

On $E^{\otimes T}$ the same irreducibility and inequivalence hold since $\bar U$ ranges over all unitaries. By invariance, averaging a map $\overline{H_\mu}\to\overline{H_\lambda}$ over unitary conjugations gives an intertwiner. It vanishes for $\mu\ne\lambda$ and otherwise equals a scalar identity with unchanged trace. Thus (3.19) has right side
\[
\bigoplus_\lambda A_\lambda\otimes\omega_{\dim H_\lambda}\otimes P_{\phi_\lambda}.
\]
Measure the label on $X^{\otimes T}$, retain $H_\lambda$, discard $M_\lambda$, prepare the two displayed known factors and undo the basis changes. These operations implement (3.19) without knowing $J,\psi$ or the random unitary.

\subsubsection{Covariant estimation and the state bound}

Condition on a common purification in (3.19), now denoted $\psi$, in dimension $m=d^2$. Dimension one is trivial. For $m\ge2$ use on the symmetric subspace the POVM
\begin{equation}
\binom{m+T-1}{T} P_y^{\otimes T}\,dy ,
 \tag{3.20}
\end{equation}
where $dy$ is uniform sphere probability. The integral commutes with all unitary powers and is supported on the symmetric subspace. This subspace corresponds to the trivial permutation representation, hence is irreducible under unitary powers. Its dimension counts word orbits, one per weak composition of $T$ into $m$ parts, giving the displayed binomial coefficient. By trace the integral is the symmetric projection. Assign its complement any outcome.

Normalize a complex Gaussian vector $g$ as above to sample $dy$ by rotation invariance. The $|g_i|^2$ are independent unit exponentials by polar integration. In a basis starting at $\psi$, conditioning on the remaining coordinates gives for $s=|\langle y,\psi\rangle|^2$
\[
\Pr_{dy}(s>u)=\mathbb E e^{-u\sum_{i=2}^m |g_i|^2/(1-u)}
 =(1-u)^{m-1}\qquad(0\le u<1).
\]
On $P_\psi^{\otimes T}$, (3.20) weights this law by a constant times $s^T$. After phase alignment,
\begin{equation}
y=\sqrt s\,\psi+\sqrt{1-s}\,\xi,\qquad
 \mathbb E(1-s)=\frac{m-1}{T+m},
 \tag{3.21}
\end{equation}
where $\xi$ is uniform on the unit sphere in $\psi^\perp$ and independent of $s$ by rotational symmetry. For the density proportional to $s^T(1-s)^{m-2}$, integrating the derivative of $s^{T+1}(1-s)^{m-1}$ gives $(T+1)\mathbb E(1-s)=(m-1)\mathbb E s$.

For $d=D,\ J=\rho$, output $\widehat\rho=\operatorname{Tr}_E P_y$. The traceless difference $P_y-P_\psi$ has rank at most two and squared Hilbert--Schmidt norm $2(1-s)$, hence eigenvalues $\pm\sqrt{1-s}$ up to zeros. Contraction and (3.21) give
\[
\mathbb E\Delta_{\mathrm{tr}}(\widehat\rho,\rho)^2\le (D^2-1)/(T+D^2).
\]
By Markov's inequality $T=\lceil256D^2/\varepsilon^2\rceil\le2^{35}D^2/\varepsilon^2$ ensures accuracy $\varepsilon/4$ with failure probability at most $1/16$. Distance to a target is 1-Lipschitz by the triangle inequality, so accept at estimated distance at most $\varepsilon/2$. Choosing the cheaper test in advance proves (3.1) and gives the minimum with $O(D^2/\varepsilon^2)$ in each state application.

\subsubsection{Parallel channel tomography in half diamond distance}

For a linear map $\mathcal L$ set
\[
\|\mathcal L\|_\diamond=\sup_{r\ge1,\ \|X\|_1=1}
      \|(\mathcal L\otimes\mathrm{id}_r)(X)\|_1 .
\]
For arbitrary input and output dimensions $a,b$, apply $\mathcal N$ in parallel to one half of each of $T$ copies of $a^{-1/2}\sum_i|ii\rangle$. This gives $T$ copies of the normalized Choi state
\[
J=\frac1a\sum_{i,j}|i\rangle\langle j|\otimes\mathcal N(|i\rangle\langle j|).
\]
Use (3.19) with $d=ab$, then (3.20) with $m=a^2b^2$. Reshape the common purification $\psi$ into $k=ab^2\ge a$ output-environment rows and $a$ reference columns. Set $V=\sqrt a\,\operatorname{mat}(\psi)$, $m=ak$. Comparing reference blocks gives
$\mathcal N(|i\rangle\langle j|)=\operatorname{Tr}_E V|i\rangle\langle j|V^*$.
By trace preservation $\langle j|V^*V|i\rangle=\delta_{ij}$, so $V$ is a Stinespring isometry for $\mathcal N$.

\textbf{Rectangular noise estimate.} For $ab=1$ the channel is unique. Otherwise $m\ge4$. Put $Z=\operatorname{mat}(\xi)$ in (3.21). For fixed unit vectors $u\in\mathbb C^k,v\in\mathbb C^a$, the functional $u^*Zv$ corresponds to the projection of the unit vector $\operatorname{mat}^{-1}(uv^*)$ onto $\psi^\perp$, of norm at most one. The sphere tail above in dimension $m-1$ gives
\[
\Pr(|u^*Zv|^2>t)\le e^{-(m-2)t}\quad(t\ge0).
\]
Use $1/4$-nets on the two unit spheres of sizes at most $9^{2k},9^{2a}$. Indeed a maximal separated set covers, and disjoint balls of radius $1/8$ fit inside the ball of radius $9/8$ in the real ambient space. Approximating both maximizing vectors loses at most $\|Z\|_\infty/2$ by the triangle inequality. Thus $\Pr(\|Z\|_\infty^2>4t)\le\min(1,9^{2(k+a)}e^{-(m-2)t})$. Integrating the tail, splitting at $t=2(k+a)\log9/(m-2)$, gives
\begin{equation}
a\,\mathbb E\|Z\|_\infty^2
 \le\frac{4a(1+2(k+a)\log9)}{ak-2}
 \le8(1/k+4\log9)<80 .
 \tag{3.22}
\end{equation}
Here $ak-2\ge ak/2$ and $k\ge a$.

Let $Y=\sqrt a\,\operatorname{mat}(y)$ and take its polar isometry $\widehat V$, completing zero singular directions orthonormally. Output $\widehat{\mathcal N}(X)=\operatorname{Tr}_E(\widehat V X\widehat V^*)$. Phase alignment may rotate the entire completion since a global phase cancels. Testing right singular vectors against $V$ gives
\[
\|\widehat V-Y\|_\infty=\max_i|1-\sigma_i(Y)|\le\|Y-V\|_\infty,
 \qquad \|\widehat V-V\|_\infty\le2\|Y-V\|_\infty .
\]

Singular value decomposition gives $\|X\|_1=\sup_{\|B\|_\infty\le1}|\operatorname{Tr}B^*X|$, attained at the polar factor. Thus partial trace contracts even general inputs since its adjoint tensors with identity, and $\|AXB\|_1\le\|A\|_\infty\|B\|_\infty\|X\|_1$. Expand the difference before partial trace as
$(\widehat V-V)X\widehat V^*+VX(\widehat V-V)^*$,
with arbitrary identity extensions understood. Each term has trace norm at most $\|\widehat V-V\|_\infty\|X\|_1$, so
$\Delta_\diamond(\widehat{\mathcal N},\mathcal N)\le\|\widehat V-V\|_\infty$.
By (3.21), (3.22), independence and $(1-\sqrt s)^2\le1-s$,
\[
\begin{aligned}
 \mathbb E\Delta_\diamond(\widehat{\mathcal N},\mathcal N)^2
 &\le4\mathbb E\|Y-V\|_\infty^2\\
 &\le8\mathbb E[(1-\sqrt s)^2+(1-s)a\|Z\|_\infty^2]\\
 &\le648\,\frac{m-1}{T+m}.
 \end{aligned}
\]
This bound holds for every purification and hence for the recovered mixture. Taking $T=\lceil2^{18}a^2b^2/\varepsilon^2\rceil$ makes the probability of error exceeding $\varepsilon/4$ at most $16\cdot648/2^{18}<1/16$. Thus $O(a^2b^2/\varepsilon^2)$ parallel uses suffice without access to a channel environment.

For finite reports quadruple both budgets before rounding to reach accuracy $\varepsilon/8$. Round estimates to the first qualifying point of a finite $\varepsilon/8$-net in state trace distance or isometry operator norm, available by compactness. Integrate effects within each bin. Orthogonalizing projected coordinate vectors in order gives measurable polar completions. Rounding adds at most $\varepsilon/8$ in the corresponding distance. This preserves accuracy $\varepsilon/4$ within the stated asymptotic budgets and (3.1).

%% file: appendices/app_C.tex
\section{Universal Indistinguishability Engines: Moment Matching, Single-Copy Martingales, and Causal-Circuit Weighted Schatten Recursion}
\label{app:indist}

\noindent\textit{Proof strategy.}---Lower bounds across collective, single-copy, and coherent adaptive channel models flow from three modular engines developed here: Lagrange moment-matched scalar markers with hybrid post-hoc conditioning, Wick-deficit operator-norm bounds for random projector sums (including partial transposes), and a causal-circuit weighted Schatten-$p$ derivative recursion that retains low-rank output variance across correlated Choi slots under arbitrary coherent quantum memory, paired with finite-order Gaussian, spherical, and unitary Wirtinger integration by parts.

Under the hypotheses of Theorem 4.12, replacing a moment-matched marker on one hidden direction of dimension $R$ and amplitude $\alpha$ has negligible effect through $cR^2/(\alpha^2 L^6)$ channel uses, even with unrestricted coherent memory. Under the low-rank hypothesis of Subsection~\ref{app:indist-lowrank} the budget gains an output factor $q$. The proof uses correlated Choi slots and logarithmic-order derivatives.

Let $L=\log(2D_0)$ for ambient dimension parameter $D_0$. Interface and direction dimensions are $O(D_0)$, and $c,C,c_0>0$ denote fixed constants whose values may vary. Negligible means at most $D_0^{-A}$ for any prescribed $A>0$ after choosing constants. Throughout this section, $D_0$ is taken sufficiently large depending on $c_0$ and the prescribed negligible-error exponent $A$. Write $\|X\|_p=(\mathrm{Tr}|X|^p)^{1/p}$, $\|\cdot\|_\infty$ for operator norm and $\Gamma$ for output partial transpose in fixed bases. Each prior samples the unknown object once for all uses.

\subsection{Moment-matched priors and replacement}

\textbf{Lemma 4.1 (Scalar markers).} For each integer $k\ge1$, set $K=4k^2$. There are laws $\nu_Y,\nu_N$ on
\[
{\cal X}=\{-1,0,1,2,3\}\cup\{4j^2:1\le j\le k\}
\]
matching moments of orders $0,\ldots,k+3$. The first law is supported on nonnegative numbers. The second has mass at least an absolute $p_*>0$ at $-1$. Both second moments are bounded by an absolute constant.

\textbf{Proof.} Put $b_t=\prod_{s\in{\cal X},\,s\ne t}(t-s)^{-1}$ and $w_t=b_t/b_{-1}$. For $\deg P\le k+4$,
$\sum_t P(t)b_t\prod_{s\ne t}(X-s)$ agrees with $P$ at all $k+5$ nodes and hence equals it. Comparing leading coefficients gives $\sum_t b_t t^h=\mathbf{1}_{h=k+4}$ for $0\le h\le k+4$. Thus $w^+$ and $w^-$ have equal mass $S\ge1$, since $w_{-1}=1$. Take $\nu_N=w^+/S$ and $\nu_Y=w^-/S$.

At each fixed node $u=0,1,2,3$, the varying part of the absolute ratio is $\prod_i(4i^2+1)/(4i^2-u)$, bounded since the logarithms are $O(i^{-2})$. At a square node, cancel the factor $4j^2+1$ to obtain
\[
|w_{4j^2}|=
 \frac{24}{\prod_{u=0}^3(4j^2-u)}
 \frac{2(k!)^2}{(k-j)!(k+j)!}
 \prod_{i\ne j}\left(1+\frac1{4i^2}\right).
\]
Indeed $\prod_{i\ne j}|j^2-i^2|=(k-j)!(k+j)!/(2j^2)$, by separating differences and sums. The middle factor is at most two by factorial log-convexity. The product is bounded by $\exp(\sum_i1/(4i^2))$, giving uniform decay $Cj^{-8}$. Consequently $S\le C$ and $\sum |w_t|t^2\le C(1+\sum j^{-4})$. Take $p_*=1/C$ using the mass bound. $\square$

For $M$ independent markers of either law, even with one term omitted,
$\Pr\{\sum_i t_i^2>CM\}\le e^{-cM/K^4}$.
Under $\nu_N^{\otimes M}$, $I_-=\{i:t_i=-1\}$ satisfies $\Pr\{|I_-|<p_*M/2\}\le e^{-cM}$. Indeed on an interval of length $b$ the second derivative of the log moment generating function is a tilted variance at most $b^2/4$ by comparison with the midpoint. Integrate twice, multiply centered bounds $e^{s^2b^2/8}$ and optimize exponential Markov with $b=K^2,1$ respectively.

\textbf{Lemma 4.2 (Hybrid replacement, uniform fallback and post-hoc conditioning).} Replace $M$ independent coordinates successively. Map all physically invalid draws to one fixed valid object. At each replacement the other coordinates form a good background except with probability $b_n$ or less. Suppose on every good background the conditional acceptance gap is at most $\eta_T$. Conditioning the endpoints on validity and their respective promises, with failure probabilities $\delta_Y,\delta_N<1$, gives
\begin{equation}
\Delta_{\rm acc}\le\delta_Y+\delta_N+M(\eta_T+b_n). \tag{4.1}
\end{equation}

\textbf{Proof.} Acceptance lies in $[0,1]$, so each unconditional gap is at most $\eta_T+b_n$. Telescope. Each endpoint mean is a convex combination of the success and failure means, hence conditioning costs at most its failure probability. $\square$

Keep valid draws missing the promise until the end to preserve independence. Cover all retained directions and interpolation segments on each good background. A common polynomial of degree $<k$ approximating direction-averaged acceptance within $e$ on $[-1,K]$ gives $\eta_T\le2e$ by moment matching. Changing the direction law by total variation $\xi$ adds at most $2\xi$. Pointwise $2/3$-correctness requires a conditioned gap at least $1/3$.

\subsection{Operator norms of random projector sums}

Let $D=xy\ge D_0^{c_0}$, $\ell=2\lceil L\rceil$. Independent columns are uniform complex unit vectors (Haar) or circular Gaussian vectors with independent entries of variance $1/d$ in dimension $d$. Fix weights and subsets independently of them.

\textbf{Lemma 4.3 (Square Wishart moments).} For the long cycle $\gamma=(1\,\cdots\,\ell)$, let $\#\pi$ count cycles and put $e_\pm(\pi)=\ell+1-\#\pi-\#(\gamma^{\pm1}\pi)$. For a $d\times d$ matrix $G$ of independent standard complex Gaussians,
\begin{equation}
\sum_{\pi\in S_\ell} d^{-e_\pm(\pi)}
   =d^{-1}\mathbb{E}\mathrm{Tr}(GG^*/d)^\ell
   \le C^\ell\qquad(\ell\le C_0d). \tag{4.2}
\end{equation}

\textbf{Proof.} A standard complex Gaussian has uniform phase and unit exponential squared modulus. Mixed moments vanish for unequal powers and equal $j!$ for powers $j,j$. Independence thus counts bijections pairing entries to conjugates with identical indices (Wick's rule). Gaussian variance $1/d$ gives divisor $d^j$. For Haar vectors replace it by $d^{\overline j}=d(d+1)\cdots(d+j-1)$, since the standard Gaussian direction is independent of its squared radius, whose generating function is $(1-s)^{-d}$.

Pair position $i$ with the conjugate at $\pi i$. Column labels follow cycles of $\pi$, row labels those of $\gamma\pi$. Reversing trace order gives the other sign. This proves the equality. Minimum transposition length is $|\pi|=\ell-\#\pi$ since each transposition joins or splits cycles and each $j$-cycle uses $j-1$ swaps. Hence $e_\pm\ge0$ by the triangle inequality.

A maximal $1/4$-separated sphere net has size at most $9^{2d}$ by packing disjoint radius-$1/8$ balls. Approximating both maximizing vectors loses at most half the norm. For standard rectangular $G$, each fixed unit-vector matrix element has tail $e^{-u^2}$, hence
$\Pr\{\|G\|_\infty>2u\}\le9^{2(x+y)}e^{-u^2}$.
For square $G$ the tail of $\|G\|_\infty/\sqrt d$ above a constant is at most $e^{-cdu^2}$. Integrating against $2\ell u^{2\ell-1}$ adds at most $\ell!/(cd)^\ell\le C^\ell$. This proves (4.2). Throughout, for $\ell\ge c\log(2D_0)$ and $D\le D_0^{O(1)}$, an even trace moment bound $D(Ca)^\ell$ gives norm $O(a)$ with negligible failure by Markov at a sufficiently large multiple of $a$. $\square$

\textbf{Lemma 4.4 (Product projectors).} Assume either $x,y\gtrsim L$, or that one factor is the deterministic scalar $1$ and the other dimension is large. Let $P_i=A_i\otimes B_i$ with independent local Haar rank-one projectors; the first factor may instead be a Gaussian outer product (when it is not the deterministic scalar $1$). For $N\le mD,\ m\ge1$,
\begin{equation}
\left\|\sum_{i=1}^N(P_i-I/D)\right\|_\infty\le C\sqrt m \tag{4.3}
\end{equation}
except with negligible probability. The bound holds after output transposition, and for $N\le D$ the uncentered sum has constant norm. (Separately, as shown after the proof below, the unweighted $N\le D$ bound with a Gaussian or Haar first factor holds for arbitrary $y$ whenever $x\ge D_0^{c_0}$.)

\textbf{Proof.} Start with $D$ unweighted terms. For a fixed equality pattern of column labels in the trace word, each local expectation is a sum of nonnegative contractions. Replacing rising factorials by powers increases the bound. Pair the two families by $\pi,\sigma$. Their shared labels have $o$ free classes, the orbits generated by both permutations. Since $o\le\min(\#\pi,\#\sigma)$, the trace moment is bounded by
\[
\sum_{\pi,\sigma}x^{\#(\gamma\pi)-\ell}
       y^{\#(\gamma\sigma)-\ell}D^o
 \le D\left(\sum_\pi x^{-e_+(\pi)}\right)
       \left(\sum_\sigma y^{-e_+(\sigma)}\right)\le D C^\ell .
\]
For a scalar factor use (4.2) once. Conjugation preserves the local law.

For centering, Jensen with independent copies bounds the moment by $\mathbb{E}\|\sum(P_i-P'_i)\|_\ell^\ell$. Swapping copies inserts independent uniform signs. The triangle inequality and convexity give at most $2^\ell\mathbb{E}\mathrm{Tr}(\sum\epsilon_iP_i)^\ell$. Only even label multiplicities survive. With $h\le\ell/2$ labels the count ratio in falling factorials is
\[
\frac{N^{\underline h}}{D^{\underline h}}\le m^h(1-h/D)^{-h}\le 2m^{\ell/2}
\]
since $\ell^2=o(D)$. Nonnegative expected patterns allow restoring all words on $D$ labels. Apply Markov. For $N\le D$ pad positive sums to $D$ columns. $\square$

For $x\ge D_0^{c_0}$ the unweighted bound permits arbitrary $y$. Pad to $D$ terms. Since $y\langle v,B_iv\rangle$ has moments bounded by $j!$, its exponential moment at $1/2$ is at most 2. Exponential Markov and the net give $\|\sum B_i\|_\infty\le Cx$ with negligible failure. Fix these projectors. Wick pairing Gaussian first factors gives for each $\pi$
\[
x^{\#(\gamma\pi)-\ell}\mathrm{Tr}
 \sum_{i_1,\ldots,i_{\#\pi}}B_{i_{c(1)}}\cdots B_{i_{c(\ell)}},
\]
where $c(j)$ numbers cycles. Read right to left using a separate register per repeated cycle. Apply $v\mapsto\sum_i B_iv\otimes|i\rangle$ first, controlled $B_i$ at intermediate occurrences and the adjoint last. Each pair costs $\|\sum B_i^2\|_\infty\le Cx$, each singleton $\|\sum B_i\|_\infty$. The trace costs at most $y(Cx)^{\#\pi}$ even for interlaced cycles. Sum by (4.2). Column normalization at most doubles the positive sum unless some squared length falls below $1/2$, an event of probability at most $De^{-cx}$ by exponential Markov.

\textbf{Lemma 4.5 (Full-space and maximally entangled directions).} For $N\le D$, let $P_i$ be full-space Haar projectors or Gaussian outer products. For real weights with $\sum_i w_i^2\le CD,\ |w_i|\le H$, where $1\le H\le\min(x,y)$, $\max(x,y)\ge H^2$, one has with negligible failure
\begin{equation}
\left\|\sum_i P_i\right\|_\infty+
 \left\|\sum_i w_i P_i^\Gamma\right\|_\infty\le C . \tag{4.4}
\end{equation}
For $x=y=n$ the same holds for $P_i$ projecting onto $\operatorname{vec}(U_i)/\sqrt n$ with independent Haar unitaries $U_i$.

\textbf{Proof.} Padding and (4.2) at $d=D$ give the first bound by denominator comparison. The transposed trace contains
$g_{i_j}(a_j,b_{\gamma j})\bar g_{i_j}(a_{\gamma j},b_j)$.
Pairing $j\mapsto\pi j$ leaves $\#(\gamma\pi),\#(\pi\gamma^{-1})$ free indices respectively. After denominator comparison, each cycle has one label with absolute weight sum
$\sum_i|w_i|^s\le CD H^{(s-2)_+}$ by Cauchy--Schwarz for $s=1$ and the square sum otherwise. Distinct cycles may choose identical labels. With $f$ fixed points the moment is therefore at most
\[
D C^\ell\sum_\pi x^{-e_+}y^{-e_-}H^{\ell-2\#\pi+f}.
\]
We claim $e_++e_-\ge\ell-2\#\pi+f$. Deleting a fixed point shortens the long cycle and deletes one cycle of $\pi$, while merely bypassing the point in each $\gamma^{\pm1}\pi$. Both deficits are unchanged. Check the identity directly. On the remaining $r=\ell-f>0$ points, the relative permutation of $\gamma_r\pi'$ and $\gamma_r^{-1}\pi'$ is conjugate to $\gamma_r^{-2}$. Thus their lengths sum to at least $r-\gcd(r,2)\ge r-2$. Substitution gives $e_++e_-\ge r-2\#\pi'=\ell-2\#\pi+f$. Absorb $H$ into both dimensions. For the larger dimension $d$, $d/H\ge\sqrt d$, so the summand is at most $\lfloor\sqrt d\rfloor^{-e_{\rm large}}$. Sum by (4.2). Indicator weights allow a unit short side.

For the unitary case write a standard Gaussian square matrix as $G=U|G|$ and $v=\operatorname{vec}(G)/\|G\|_2$. Left and right invariance make $U$ Haar independent of the conjugation-invariant positive part. Consequently
\[
\mathbb{E}[vv^*\mid U]=\lambda P_U+(1-\lambda)I/D .
\]
To see the two components, remove $U$. An operator commuting with conjugations preserves every off-diagonal matrix-unit line by diagonal phases, and permutations give the same eigenvalue on all such lines. A two-coordinate rotation takes a symmetric off-diagonal sum to a diagonal difference. These span the traceless diagonal space, leaving the scalar line. The expected overlap with $P_U$ is
$\mathbb{E}[\|G\|_1^2/(n\|G\|_2^2)]\ge c$, since $\|G\|_1\|G\|_\infty\ge\|G\|_2^2$ and with high probability $\|G\|_2^2\ge n^2/2,\ \|G\|_\infty\le C\sqrt n$. Thus $\lambda+(1-\lambda)/D\ge c$ and $\lambda$ is bounded below for large $n$. Condition independently on all unitaries. Jensen for $\|\cdot\|_\ell^\ell$, linearity of transposition and $\sum|w_i|/D\le C$ bound the required moments by $C^\ell$ times the full-space moments plus $DC^\ell$. The same reasoning without transposition proves the first bound. $\square$

In our applications below, $M/K\gg L$. Under this condition, for products with $k\asymp L,\ |t_i|\le K$, $M\asymp mD,\ \sum t_i^2\le CM$,
\[
\left\|\sum |t_i|A_i/y\right\|_\infty\le C\max(m,K/y).
\]
Indeed $X_i=x\langle v,A_iv\rangle$ has moments at most $j!$. At $s=1/(2K)$ the log moment generating function of $\sum|t_i|X_i$ is at most $s\sum|t_i|+2s^2\sum t_i^2\le C sM$ by the power series. A threshold $C'(M+Kx)$ suffices for the input net with negligible failure since $M/K\gg L$. For full-space columns with $M\asymp D$ and $K\le y$, the same argument gives $\|\sum |t_i|\mathrm{Tr}_yP_i\|_\infty\le Cy$. Here $D\langle v,\mathrm{Tr}_y P_i v\rangle$ is a sum of $y$ unit exponentials in the Gaussian case, so the exponent is of order $My/K$. Normalize columns as above for Haar vectors.

For $M=\lfloor c_*D\rfloor$ at the all-$N$ endpoint put $W=\sum_{I_-}P_i,\ X=\sum t_iP_i$. Then $\mathrm{Tr}WX\le-cM$ with arbitrarily high constant probability for small $c_*$. Diagonal terms give $-\sum_{I_-}\mathrm{Tr}P_i^2\le-c'M$ by marker and length concentration for polynomially large Gaussian dimensions. Absolute cross terms have expectation $O(M^2/D)$ by independence and isotropy. Apply Markov. A cutoff of mass $1-\xi$ increases event probabilities by at most a factor $(1-\xi)^{-M}$.

\subsection{Single-copy measurements}

A fresh copy is measured at each time $i$ using the classical past ${\cal F}_{i-1}$, including private coins. Against the null transcript law $P_0$ at marker zero, assume conditional densities
\[
1+\alpha t S_i(g),\qquad \mathbb{E}_{0,i-1}S_i=0,\qquad
 v_i(g)=\mathbb{E}_{0,i-1} S_i^2 .
\]
Here $g$ is a hidden direction independent of the marker and the null history. Compare laws matching through degree $k-1$ on $[-1,K]$. For states $\rho_*+\alpha t H_g$ with full-rank baseline, each positive measurement effect $E$ gives $S_i=\mathrm{Tr}(EH_g)/\mathrm{Tr}(E\rho_*)$. Effects sum to identity, with densities relative to their trace measure for continuous outcomes.

\textbf{Lemma 4.6 (Fixed design).} For predetermined measurements and fixed $g$, the marker mixtures have total variation distance at most
\begin{equation}
\min\left\{1,\left(\sum_{j=k}^T
       \frac{(\alpha^2K^2\sum_i v_i)^j}{j!}\right)^{1/2}\right\}. \tag{4.5}
\end{equation}

\textbf{Proof.} Expand $\prod_i(1+\alpha t S_i)$. Distinct subsets give orthogonal score products under $P_0$ by independence and centering. Squared norms multiply. Marker averaging cancels degrees below $k$, leaving coefficients bounded by $2(\alpha K)^j$. The degree-$j$ elementary symmetric sum of variances is at most $(\sum v_i)^j/j!$ by expansion. Bound half the $L^1$ difference by half its $L^2$ norm. Averaging over directions and design coins preserves the bound in expectation. $\square$

\textbf{Lemma 4.7 (Predictable stopping).} Set $\delta=\Pr_{g,0}\{\sum_i v_i(g)>V\}$. For an adaptive design the mixture distance is at most
\begin{equation}
2^{1-k}\exp(2\alpha^2K^2 V)
       +2\exp(\alpha^2K^2 V/2)\sqrt\delta . \tag{4.6}
\end{equation}

\textbf{Proof.} Include $g$ in the initial information for analysis. Switch permanently to the null kernel before the first observation taking cumulative variance above $V$. The retention indicator $a_i$ is predictable and marker-independent on each path. For complex $z$, $Z_j=\prod_{i\le j}(1+\alpha z a_iS_i)$ satisfies
$\mathbb{E}_{0,j-1}|Z_j|^2=|Z_{j-1}|^2(1+\alpha^2|z|^2a_jv_j)$.
Hence $|Z_j|^2 e^{-\alpha^2|z|^2\sum_{i\le j}a_i v_i}$ is a supermartingale starting at one. This gives $\|Z_T\|_{L^2(g,0)}\le e^{\alpha^2|z|^2V/2}$. Fourier extraction on $|z|=2K$ bounds coefficient $j$ by $e^{2\alpha^2K^2V}(2K)^{-j}$ in that norm. Summing $K^j$ times these bounds for $j\ge k$ gives the first term. Couple up to the switch. Its probability under either stopped law is at most $e^{\alpha^2 K^2V/2}\sqrt\delta$ by Cauchy--Schwarz against the null switch event. $\square$

If $\|S_i\|_{L^{2r}(g)}\le Cr^\nu/R$ at every fixed history and outcome, Minkowski for the null outcome integral and time sum gives
$\|\sum v_i\|_{L^r(g,0)}\le C^2Tr^{2\nu}/R^2$.
Set $r=k=\lceil C_A L\rceil,\ V=e^2C^2Tk^{2\nu}/R^2$. Markov gives $\delta\le e^{-2k}$. For $T\le cR^2/(\alpha^2L^{3+2\nu})$, $\alpha^2K^2V\le k/16$ for small $c$, so (4.6) is negligible without a union over time.

For $S=v^*Bv$ with $B=B^*,\ |\mathrm{Tr}B|+\|B\|_2\le C$, take $\nu=1$. For a Gaussian column $v$ in dimension $R$, the log moment generating function of $RS-\mathrm{Tr}B$ is
$\sum_j[-s\lambda_j-\log(1-s\lambda_j)]\le C's^2$
for eigenvalues $\lambda_j$ and small $|s|$. Integrating both exponential tails gives $2r$-norm $O(r)$. Haar normalization divides the even moment of $S$ by a radial moment at least one by Jensen. Transposition on any factor preserves both hypotheses. For independent local vectors $v=v_1\otimes v_2,\ \|B\|_1\le C$, take $\nu=2,\ R=xy$. Reduce spectrally to a unit rank-one effect. Conditional on $v_1$ the $2r$-norm costs $Cr/y$ times the squared length of the contracted vector. This squared length tests a trace-one positive matrix against $v_1$, costing $Cr/x$.

\textbf{Lemma 4.8 (Single-copy derivative martingale).} For affine outcome kernels in $X$ and acceptance $f$, assume the differential in direction $H$ has density $\mathrm{Tr}(B_i H)$ relative to the current kernel, with
\[
\mathbb{E}_{i-1}B_i=0,\qquad
 \mathbb{E}_{i-1}(\|B_i\|_2^2+|\mathrm{Tr}B_i|^2)\le b^2 .
\]
For an $\ell$-slot tensor $Q$ formed by matching row indices to column indices with Kronecker deltas and placing vectors on all free indices,
\begin{equation}
|D^\ell f(X)[Q]|\le\sqrt{\ell!}(b\sqrt T)^\ell
                     \prod_{\rm free}\|v_i\|_2 . \tag{4.7}
\end{equation}
Use mixed derivatives on simple tensors, extended linearly without factorial divisors.

\textbf{Proof.} Fix a time ordering of the labeled slots. Differentiating the path density inserts $B_i$ at selected times with indices reversed by trace pairing. Retain the indices on edges to future slots. At each insertion contract old incident indices against the matrix, leave future ones open and contract free ones with normalized vectors, extracting their lengths. The induced linear map $C_i$ has Euclidean norm at most $\|B_i\|_2$ by reshaping and Cauchy--Schwarz, with identity on untouched indices. A loop uses $\mathrm{Tr}B_i$.

Sum over increasing choices of $j$ positions through time $i$, starting at $Y_0=1,\ Y_{j>0}(0)=0$. Then $Y_j(i)=Y_j(i-1)+C_iY_{j-1}(i-1)$ using vertex $j$. Conditional centering at the actual evaluation point kills the cross term. Pascal induction gives $\mathbb{E}\|Y_j(i)\|_2^2\le\binom ij b^{2j}$. Pair the final scalar with acceptance by Cauchy--Schwarz, then sum over orders using $\ell!\sqrt{\binom T\ell}\le\sqrt{\ell!}T^{\ell/2}$. Conditioning on the eventual design would invalidate centering. $\square$

\subsection{The causal-circuit derivative and replacement theorems}

\subsubsection{Weighted Schatten norms}

For completeness, Schatten H\"older follows from exterior powers. For decreasing singular values let $u_i=\log s_i(\prod_j X_j)$, $v_i=\sum_j\log s_i(X_j)$, padding by zeros before taking logs. The first $h$ terms of $u$ sum to at most the sum of those of $v$ by submultiplicativity on the $h$-th exterior power, whose norm is the product of the first $h$ singular values by singular value decomposition. Maximizing over $h$ gives $\sum(u_i-t)_+\le\sum(v_i-t)_+$. Integrate against $e^t\,dt$ and apply scalar H\"older to get $\|\prod X_j\|_1\le\prod\|X_j\|_{p_j}$ for $\sum 1/p_j=1$. Aligned singular vectors attain trace duality by scalar duality.

For a density matrix $\rho$, $1\le p\le\infty$, and $\theta=1-1/p$, define
\[
|Z|_{p,\rho}=\|\rho^{-\theta/2}Z\rho^{-\theta/2}\|_p .
\]
Both sides of $Z$ are supported on $\operatorname{supp}\rho$ and inverses act there. Rectangular auxiliary blocks use the respective row and column identities with these weights. With no unnormalized auxiliary identity, Schatten H\"older gives
$\|Z\|_1\le\|\rho^{\theta/2}\|_{2/\theta}^2 |Z|_{p,\rho}=|Z|_{p,\rho}$.
For finite $p$ and probabilities $w_i$, homogeneity gives
\begin{equation}
|\oplus_i w_i Z_i|_{p,\oplus_i w_i\rho_i}^p
      =\sum_i w_i |Z_i|_{p,\rho_i}^p . \tag{4.8}
\end{equation}

\textbf{Lemma 4.9 (Contraction and uniform smoothness).} If ${\cal B}$ is completely positive, ${\cal B}(\rho)\preceq\sigma$ and ${\cal B}^*(I)\preceq hI$, then
\begin{equation}
|{\cal B}(Z)|_{p,\sigma}\le h^{1/p}|Z|_{p,\rho}. \tag{4.9}
\end{equation}
For even $p\ge2$, suppose $\sigma=S\otimes I_B/y$, $X_0=A\otimes I_B/y$, $\mathrm{Tr}_B X_1=0$. Then
\begin{equation}
|X_0+X_1|_{p,\sigma}^2
 \le |X_0|_{p,\sigma}^2+(p-1)|X_1|_{p,\sigma}^2 . \tag{4.10}
\end{equation}
Additional direct summands with zero increment are allowed.

\textbf{Proof.} A completely positive map has a representation $\sum K_i ZK_i^*$, obtained by decomposing its positive matrix of blocks $[{\cal B}(E_{ij})]_{ij}$ into column outer products and reshaping the columns. For $Q=\operatorname{supp}\sigma$, the sum of positive squares of $(I-Q)K_i\rho^{1/2}$ vanishes. Each factor vanishes, so both spaces can be compressed to their supports. On the strip $0\le\Re z\le1$ consider
\[
T_z(X)=\sigma^{-(1-z)/2}
 {\cal B}(\rho^{(1-z)/2}X\rho^{(1-z)/2})
 \sigma^{-(1-z)/2}.
\]
Imaginary powers are unitary on support. At real part zero the remaining map is subunital and completely positive, hence an operator norm contraction. Indeed stacking the Kraus operators of its adjoint writes it as $V^*(X\otimes I)V$ with $V^*V\preceq I$. At real part one apply this argument to the adjoint and use trace duality for the bound $h$. These estimates persist under identity amplification and extraction of rectangular corners.

For $1<p<\infty$ take an input of unit $p$-norm and a dual matrix of unit $p'=p/(p-1)$-norm in the bilinear trace pairing. Replace their positive singular values $s,t$ by $s^{pz},t^{p'(1-z)}$, keeping zeros zero. The resulting analytic pairing has boundary bounds $1,h$ by H\"older. Dividing by $h^z$ and multiplying by $e^{\epsilon(z^2-1)}$, apply the maximum principle on expanding rectangles and send $\epsilon\downarrow0$. The pairing at $1/p$ is bounded by $h^{1/p}$. Substitute $X=\rho^{-\theta/2}Z\rho^{-\theta/2}$ to prove (4.9). The case $h=0$ is trivial.

After weighting, the old term $U$ has an identity factor on $B$ and the increment $V$ still has zero partial trace there. Use Hermitian dilation $H(U)=\left(\begin{smallmatrix}0&U\\U^*&0\end{smallmatrix}\right)$, and similarly for $V$. Thus $\mathrm{Tr}H(U)^{p-1}H(V)=0$. Put $A(t)=H(U)+tH(V)$, $B'=H(V)$, $u=\mathrm{Tr}A(t)^p$. Cyclicity and H\"older yield
\[
u''=p\sum_{i=0}^{p-2}\mathrm{Tr}B'A(t)^iB'A(t)^{p-2-i}
 \le p(p-1)\|B'\|_p^2 u^{1-2/p}.
\]
The $(u')^2$ contribution to $(u^{2/p})''$ is nonpositive, leaving at most $2(p-1)\|B'\|_p^2$. If $A(t_0)=0$, the squared norm is exactly $(t-t_0)^2\|B'\|_p^2$. Integrate from zero to one using the vanishing first derivative and cancel the common dilation factor $2^{2/p}$. This proves (4.10). $\square$

\subsubsection{Correlated Choi slots}

A channel ${\cal N}$ is completely positive and trace preserving. Its normalized Choi matrix is $J=({\rm id}\otimes{\cal N})(\Phi_a)$, where $\Phi_a=\phi_a\phi_a^*,\ \phi_a=a^{-1/2}\sum_i|ii\rangle$. Thus $J_{ij}={\cal N}(E_{ij})/a$, and channels correspond to $J\succeq0,\ \mathrm{Tr}_{\rm out}J=I_a/a$ by Kraus decomposition. A test uses the same memoryless channel $T$ times forward, padding as needed, with arbitrary intervening channels, memory and final effect $0\preceq E\preceq I$. Retaining Kraus indices purifies the operations. Expanding in interface bases leaves finitely many memory vectors per finite history, so compression to their spans suffices.

\textbf{Theorem 4.10 (Causal derivatives for rectangular channels).} Put $a=a_0,\ b=b_0,\ u=I/(ab)$. For acceptance $f$, use relative coordinates
\[
D^\ell f(J_*)[Z]:=D^\ell_{H=0}\big[f(J_*+H/(ab))\big][Z].
\]
If $J_*\succeq\beta u,\ 0<\beta\le1$, then for even $p\ge2$ and any complex joint tensor with $\mathrm{Tr}_{B_i}Z=0$ on every slot,
\begin{equation}
|D^\ell f(J_*)[Z]|\le
 2\sqrt{\ell!}\left(a_0^{2/p}\sqrt{pT}/\beta\right)^\ell
 \|Z\|_\infty . \tag{4.11}
\end{equation}

\textbf{Proof.} Separate linearity gives a complex polynomial of degree at most $T$. Symmetrize $Z$ by averaging whole-slot permutations. This preserves the derivative and trace conditions without increasing the norm.

First take $J_*=u$. Attach $\ell$ unused slots with signal $\rho_0\otimes Z/(ab)^\ell$ and reference $\rho_0\otimes u^{\otimes\ell}$. After $t$ calls let $Z_j(t)$ sum over all increasing choices of $j$ calls that consumed the first $j$ slots. Other calls discard the input and output $I_b/b$. Use the unperturbed state $\rho_t$ tensored with the remaining mixed slots as reference. Unused output traces remain zero since no operations have touched them.

For memory $M$, input $X$ and slot $AB$, use the completely positive compression
\[
{\cal B}(V)=a^2\langle\phi_a|_{XA}V|\phi_a\rangle_{XA}.
\]
On $V_{MX}\otimes J_{AB}$ this gives $a\sum_{ij}V_{ij}^M\otimes J_{ij}^B$, exactly Choi substitution. Linearity includes correlated slots. It takes $\rho_{MX}\otimes u$ to $\rho_M\otimes I_b/b$ and ${\cal B}^*(I)=a^2\Phi_a\otimes I$, so (4.9) costs $a^{2/p}$. This factor is sharp for maximally mixed reference on $XAB$ and signal $\Phi_a\otimes H_B$, even with traceless $H_B$.

At layer $j$ the propagated $Z_j$ has a mixed output factor. Consumption from $Z_{j-1}$ has zero fresh output trace with the same reference. Apply (4.10) before further processing, then (4.9). Squared weighted norms obey
\[
b_j(t+1)\le b_j(t)+(p-1)a^{4/p}b_{j-1}(t),\qquad
 b_0(0)=\|Z\|_p^2/(ab)^{2\ell/p}\le\|Z\|_\infty^2 .
\]
Higher layers start at zero. Pascal induction gives $b_\ell(T)\le\binom T\ell[(p-1)a^{4/p}]^\ell\|Z\|_\infty^2$ without assuming orthogonality of histories. No slots remain, so the effect costs at most $\sqrt{b_\ell(T)}$. The derivative counts all injections, giving exactly $\ell!$ orders per subset.

Freeze $J_*=\beta u+(1-\beta)J'$, omitting $J'$ if $\beta=1$. Preselect branches independently and place $H/(\beta ab)$ on mixed calls. Averaging recovers the polynomial by multilinearity. For each string the other calls are known operations, so the cost is $\beta^{-\ell}$. Apply Lemma 4.8's factorial inequality. Hermitian dilation even allows leading constant one. $\square$

Locally it suffices to realize the differential as ${\cal S}(H)/(ab)$ on a constant-probability mixed branch, allowing fixed processing and bypasses. Include inverse branch probability in ${\cal S}$ and require zero total output trace. The background may be singular elsewhere. Freeze this representation anew at each point and differentiate only the affine circuit. For a fair output flag, trace both blocks of $Y\oplus(-Y)$ together. For a physical segment $Y\oplus(-{\cal E}Y)$, ${\cal E}Y=\mathrm{Tr}_yY\otimes I_y/y$, gives the same differential if the second processor ignores the output. It compensates the exact input marginal with norm at most $1/y$ for unit projectors.

\subsubsection{Retaining the variance of a low-rank output}
\label{app:indist-lowrank}

\textbf{Lemma 4.11.} In the local model let $b=b_1q,\ a^{2/p}=O(1)$ and
\[
{\cal S}(H)={\cal S}_1(H)\otimes |1\rangle\langle1|
                     +{\cal S}_0(H)\otimes I_q/q .
\]
Assume every mixed tensor product of $\ell$ maps chosen from ${\cal S}_0,{\cal S}_1$ has induced operator norm at most $C^\ell$. For $\ell\le k$, the acceptance polynomial $F$ in the underlying variable satisfies
\begin{equation}
|D^\ell F[Z]|\le\sqrt{\ell!}
       \left(C\sqrt{p(T/q+pk)}\right)^\ell\|Z\|_\infty . \tag{4.12}
\end{equation}

\textbf{Proof.} Fix the mixed positions as above. Symmetrize $Z$ and expand into binary words, storing only $ab_1$-dimensional slots divided by $ab_1$ each. Each word starts with weighted norm at most $C^\ell\|Z\|_\infty$. At layer $j$ group by the unused suffix $w$, summing all consumed prefixes and time choices first. Let $d_j(t)$ be the maximum weighted norm over suffixes. The two incoming groups are $1w,0w$. Immediately after consumption the weighted block $i$ equals
\[
q^{-1/p}(U+V_i),\qquad
 V_i=\mathbf{1}_{i=1}V^{(1)}+V^{(0)}/q .
\]
Indeed the stored denominator lacks $q$, so the two insertions use $\mathbf{1}_{i=1}/q,1/q^2$ before weighting by $q^{1-1/p}$. Here $\|U\|_p\le d_j$, $\|V^{(h)}\|_p\le a^{2/p}d_{j-1}$. For every common prefix and choice of times all previous operations left this slot untouched. Thus $\sum_i\mathrm{Tr}_{b_1}V_i=0$ by the combined trace condition, since the weights are scalar on $b_1$.

Expand $\mathrm{Tr}[(U+V_i)^*(U+V_i)]^{p/2}$. Linear terms vanish after averaging blocks because $U$ has an identity factor on $b_1$. For $h\ge2$, the sum of $h$-th powers of the increment norms costs at most $((1+1/q)^h+(q-1)/q^h)(a^{2/p}d_{j-1})^h$. H\"older on each word and contraction after the addition give
\[
d_j(t+1)^p\le d_j^p+q^{-1}\sum_{h=2}^p\binom ph d_j^{p-h}(C d_{j-1})^h .
\]
After dividing out the common initial bound, use $B_j(t)=(A p s/q)^{j/2}/\sqrt{j!}$, $s=t+pkq$. Then $CpB_{j-1}/B_j=C\sqrt{pjq/(As)}\le1$. Since $\sum_{h\ge2}z^h/h!\le z^2$ on $[0,1]$, the relative increase required in $B_j^p$ is at most $C^2pj/(As)$, while the actual increase is at least $pj/(2s)$. Large $A$ proves the induction, with $B_0=1$. Multiply the final bound by $\ell!$ as before. $\square$

\subsubsection{Finite-order integration by parts}

\textbf{Theorem 4.12 (One-direction replacement).} Take $k=\lceil C_A L\rceil,\ p=2\lceil L\rceil,\ K=4k^2,\ 0<\alpha\le C$. Let $R\ge D_0^{c_0}$ and write
\[
X=z\Theta(gg^*),\qquad z=\alpha t/R,\qquad
 I=[-\alpha/R,\alpha K/R],\qquad Z_*=\alpha K/R .
\]
Use any of the following laws, viewing matrices as vectors.

\begin{itemize}
\item $g$ has $R$ independent standard complex Gaussian entries, with a length cutoff.
\item $g$ is uniform on the radius-$\sqrt R$ sphere.
\item $R=n^2,\ g=\sqrt n\,\operatorname{vec}(U)$ for Haar $U$, and $\Theta=\Gamma$.
\end{itemize}

For vector laws fix $\Theta={\rm id}$ or one output transpose on $R=xy$. Assume calls are affine in $X$ and satisfy the local model throughout $I$ on retained directions, with $\|{\cal S}^{\otimes\ell}\|_{\infty\to\infty}\le C^\ell$ and $q=1$, or Lemma 4.11. For acceptance $F(X)$, replacing the independent marker of Lemma 4.1 costs negligible error if
\begin{equation}
T\le c R^2 q/(\alpha^2 L^6). \tag{4.13}
\end{equation}
Under (4.7) with constant $b$ in the raw variable $zgg^*$, the Gaussian single-copy budget is $cR^2/(\alpha^2L^5)$.

\textbf{Proof.} Write $B=C\sqrt{pT}$ or $C\sqrt{p(T/q+pk)}$ for the derivative base, and $B=b\sqrt T$ in (4.7). The Choi differential ${\cal S}(H)/(a_0b_0)$ is separate from the normalization $1/R$ in $z$.

Normalize a marker-independent cutoff $0\le\chi\le1$ by $Z_\chi=\mathbb{E}\chi$. Cut Gaussian length between $3\sqrt R/2$ and $2\sqrt R$. For either vector law optionally cut $\|\operatorname{mat}g\|_\infty$ between $C\sqrt{\max(x,y)}$ and twice that. Use smooth transitions with bounded gradient, smoothing the norm by convolution within a slightly wider band. Lemma 4.3's nets and exponential radius tails give $\Pr(\chi\ne1)\le\xi=e^{-D_0^{c_1}}$ for some $c_1>0$, by Gaussian normalization on the sphere. With the matrix cutoff, Schmidt decomposition gives $\|(gg^*/R)^\Gamma\|_\infty=\|\operatorname{mat}g\|_\infty^2/R\le C/\min(x,y)$ throughout the support. For uncut compact laws take $\chi=1,\xi=0$.

For a partial matching $E$ of $\ell$ rows to $\ell$ columns put $r=\ell-|E|$ and
\[
Q_E=\left[\prod_{(u,v)\in E}\delta_{i_u j_v}
             \prod_{u\ {\rm free}}g_{i_u}
             \prod_{v\ {\rm free}}\bar g_{j_v}\right]_{\mathbf i,\mathbf j}.
\]
Its norm is $\|g\|_2^{2r}$. After transposition in every slot it is $\|\operatorname{mat}g\|_\infty^{2r}$. Indeed a matched pair gives identities in opposite directions on the two factors, and free vectors become matrices or adjoints. Every row and column factor occurs once. Independent permutations of rows and columns exhibit a tensor product, even for loops. Replacing one free vector by $v$ replaces its norm factor by $\|v\|_2$ or $\|\operatorname{mat}v\|_\infty$, respectively.

This common choice of transposition is essential. For ${\cal L}(Y)=(Y-{\cal E}Y)\oplus(Y^\Gamma-{\cal E}Y)$, the crossed two-slot matching is $F_x\otimes F_y$, with $F_d$ the swap. The mixed output block of ${\cal L}^{\otimes2}$ is
$F_x\otimes(y\Phi_y-I/y)$, of norm $y-1/y$ for $y\ge2$, since transposing one side of the swap gives $y\Phi_y$. Both blocks have zero output trace. Sums and flags are allowed after the common $\Theta$ with the stated tensor bounds. In particular ${\cal E}\Gamma={\cal E}$ and ${\cal E}$ is a unital completely positive contraction under all amplifications.

Set
\[
M_{\ell,E}(z)=Z_\chi^{-1}\mathbb{E}\chi
 D^\ell F(X)[\Theta^{\otimes\ell} Q_E].
\]
At order zero this is the desired mean. For a closed matching $r=0$, differentiating the evaluation point appends a free slot, so
\begin{equation}
M_{\ell,E}(z)=M_{\ell,E}(0)+\int_0^z M_{\ell+1,E^+}(u)\,du . \tag{4.14}
\end{equation}
Expand all slots in fixed matrix units.

\textbf{Gaussian recursion.} Only $r=0,1$ are needed. For $r=1$ extract the unique free $g_i$. With $\partial_{\bar g_i}=(\partial_{\Re g_i}+{\rm i}\partial_{\Im g_i})/2$, differentiation of the density gives $\mathbb{E}g_i H=\mathbb{E}\partial_{\bar g_i}H$. Consequently
\begin{equation}
M_{\ell,E}=M_{\ell,E^c}+zM_{\ell+1,E^a}+e_{\ell,E}. \tag{4.15}
\end{equation}
Differentiating the free conjugate closes the pair in $E^c$. Hitting the evaluation point inserts $z\Theta(g e_i^*)$, joining the old row to the new column and leaving the new row free in $E^a$. Differentiating $D^\ell F$ gives one $D^{\ell+1}F$, since all time injections have already been counted. Hitting $\chi$ removes that multiplier and replaces the free row by $\partial_{\bar g}\chi$. Stop on this term. Its norm estimate uses the gradient factor explicitly. Equations (4.7), (4.11) or (4.12) therefore give
\[
|M_{\ell,E}|\le CR\sqrt{\ell!}B^\ell,\qquad
 |e_{\ell,E}|\le CR^2\xi\sqrt{\ell!}B^\ell .
\]
Only one pair ever opens.

\textbf{Spherical and unitary recursions.} Put $h=R$ on the sphere and $h=n$ on the unitary group. The identities are
\begin{equation}
\begin{aligned}
 \mathbb{E}g_i H&=\mathbb{E}\partial_{\bar g_i}H
 -R^{-1}\sum_j\mathbb{E}g_i g_j\partial_{g_j}H,\\
 \mathbb{E}g_{ab}H&=\mathbb{E}\partial_{\bar g_{ab}}H
 -n^{-1}\sum_{xy}\mathbb{E}g_{xb}g_{ay}\partial_{g_{xy}}H .
 \end{aligned} \tag{4.16}
\end{equation}
Here $\partial_g$ reverses the sign of ${\rm i}$ in $\partial_{\bar g}$. For an orthonormal Hermitian basis $H_s$ in trace inner product, completeness gives $\sum_s(H_s)_{au}(H_s)_{xv}=\delta_{av}\delta_{ux}$. Differentiate left multiplication by $e^{{\rm i}tH_s}$ using $D_sg={\rm i}H_sg$. Then
\[
\sum_s D_s^2g=-ng,\quad
 \sum_s D_sg_{ab}D_s\bar g_{xy}=n\delta_{ax}\delta_{by},\quad
 \sum_s D_sg_{ab}D_sg_{xy}=-g_{xb}g_{ay},
\]
using $g^*g=nI$ in matrix form. Invariance gives $\sum_s\mathbb{E}D_s[(D_sg_{ab})H]=0$, proving the second identity. Restrict to the first column in dimension $R$ for the first. Only the combined vector field is tangent. No positivity is required off the manifold.

Normalize $V_{\ell,E}=M_{\ell,E}/h^{(r-1)_+}$. For unitaries allow free matrix entries to connect different vertices. A transposed vertex has matrix unit $E_{ac}\otimes E_{db}$, so $g_{ab}$ connects a row to a column and $\bar g_{cd}$ connects the opposite pair. Each such matrix has norm $\sqrt n$. Thus the preceding tensor argument gives $|V_{\ell,E}|\le Ch\sqrt{\ell!}B^\ell$ for both laws. Equation (4.14) holds for $V$ since the first two normalizers are one.

For $r>0$ extract free row $u$. On the sphere (4.16) gives exactly
\begin{equation}
(1+(r-1)/R)V_{\ell,E}
 =a_r\sum_v V_{\ell,E+(u,v)}
 +zV_{\ell+1,E_1}-zV_{\ell+1,E_2}+e_{\ell,E},
 \qquad a_1=1,\quad a_{r>1}=1/R . \tag{4.17}
\end{equation}
The first derivative closes with each free column $v$ or joins to the new column as in (4.15). The negative derivative hits each of the $r-1$ remaining rows identically or appends a free slot by $\sum g_j\partial_{g_j}(gg^*)=gg^*$. The change of normalizer absorbs $1/R$ in the latter case. Cutoff hits replace one row by the gradient or multiply by $-\sum g_j\partial_{g_j}\chi/R$, giving the same error bound as above.

For unitaries use $n$ in the normalizers and keep the $r-1$ terms on the right with coefficient $-1/n$ each. They exchange $g_{ab}g_{xy}$ for $g_{xb}g_{ay}$. Closing with $\bar g_{cd}$ sets $a=c,b=d$. A positive evaluation hit connects the extracted indices to the new conjugate and leaves a new $g$. A negative hit inserts $E_{xc}\otimes E_{dy}$ with $g_{xb}g_{ay}\bar g_{cd}$. Every port is still used once, and the coefficients after normalization are $z,-z$. Thus the enlarged finite family is closed.

\textbf{Polynomial approximation.} Set the order-$k$ approximants to zero. Descend in $\ell$, first integrating the next approximant in (4.14) with the exact constant at zero, then solving for $r=1$ using that closed value. For $r\ge2$ the same-order absolute row sum is at most $(2r-1)/h\le1/2$ for $h\ge4k$. The remaining linear system has inverse of maximum row norm at most two by the geometric series. This argument excludes the unit coefficient from $r=1$ to $0$. Drop cutoff errors. Integration and multiplication by signed $z$ give a single polynomial of degree below $k-\ell$ at every lower level.

Take suprema only on $I$. If the next error is $E_{\ell+1}$, integration costs $Z_*E_{\ell+1}$, the two new slots cost at most $2Z_*E_{\ell+1}$, and the same-order solve costs an absolute factor. Hence $E_\ell\le C Z_*E_{\ell+1}+C\max_E|e_{\ell,E}|$, with no cutoff term at zero order. Iteration using $\sqrt{\ell!}\le k^{\ell/2}$ gives
\[
E_0\le CR\,s^k+CR^2\xi\sum_{\ell=1}^k s^\ell,\qquad
 s=C Z_*\sqrt k B .
\]
This is a uniform error estimate even if cutoff errors have nonzero low derivatives. Under (4.13), $s\le C'\sqrt c+O(\alpha L^4/R)$ since $K^2kp=O(L^6)$. For (4.7) use $K^2k=O(L^5)$. Choose $C_A$ large and $c$ small so $s\le1/4$. Moment matching and $1-Z_\chi\le\xi$ finish the proof, uniformly even for arbitrarily small $\alpha>0$. $\square$

\textbf{One direction versus zero.} Use only untruncated direction laws satisfying the local model and derivative bounds along the entire segment $0\le t\le1$. In particular, the compact Haar laws require no cutoff when the bounds hold on their full support. At $z=0$ the upward terms vanish. One free pair closes and the remaining row sums are at most $1/2$, so order-$j$ constants cost $C\sqrt{j!}B^j$ by the closed tensor bound. Each descent increases degree by one at constant cost. Thus for $t=1$ versus zero the gap is at most $\sum_{j=1}^{k-1}s^j+CRs^k$ with $Z_*=\alpha/R$, below $1/3$ for $T\le cR^2/(\alpha^2L^2)$ in the ordinary case.

\subsubsection{Wide inputs and rare output branches}

Let $x\ge y,\ D=xy\ge D_0^{c_0}$, and take independent local Haar projectors $A_i,B_i$. Use a qubit reference and output with $\sigma=I_4/4,\ \tau=(I_4+2\Phi_2)/6$. Consider the $2x\to2y$ channel family
\[
DJ=\tau\otimes I_D+
 \alpha\sum_{i=1}^{mD}t_i
 (\sigma\otimes A_i\otimes B_i-\tau\otimes A_i\otimes I_y/y).
\]
Both qubit output traces equal $I_2/2$ and $\tau\succeq I/6$. By (4.3) the negative unweighted sum has norm $O(m)$ when $y\gtrsim L$, and the marginal estimate bounds the compensation by $O(m+K/y)$. Reinsertion costs at most one negative projector and $K/y$ in compensation. Thus $\alpha(m+K/y)\le c$ ensures a constant mixed fraction uniformly over the segment. For $y\lesssim L$ the unweighted extension suffices with $m=1$. For the current column $i$, fix $B_i$ and diagonalize it. The Haar vector defining $A_i$ remains uniform in dimension $x$. The relative maps of Lemma 4.11 are $4\sigma\otimes H$ and $-4\tau\otimes H$, divided by the mixed fraction. Their tensor norms multiply. Theorem 4.12 with $R=x,\ q=y$ yields
\[
T\le c\,x^2 y/(\alpha^2L^6).
\]
For $u=\varepsilon^{-2}$, $m=\max\{1,\lfloor\min(c_1y/L,c_2u)\rfloor\}$, $\alpha=C\varepsilon/\sqrt m$, we have $m\gtrsim\min(y,u)/L$, giving at least
\[
c\,x^2yu\min(y,u)/L^7 .
\]
Choose $c_2$ small and then $0<\varepsilon\le c\min(1,y/L^2)$ with $c$ small enough that $c_2u\ge1$. For $y\ge L/c_1$ the floor is at least one and retains at least half its argument. For $y<L/c_1$ take $m=1$ and use the unweighted extension above, which suffices since $\min(y,u)/L\le1/c_1$. In both cases $\alpha m\le C\sqrt{c_2}$ and $\alpha K/y=O(\varepsilon L^2/y)$, meeting the positivity condition. Property lower bounds also require the certificates in Lemma 4.2.

\textbf{An explicit rare branch.} For comparison consider the $x\to q$ Choi matrix $(I+\alpha t A\otimes Z)/(xq)$, with $A$ a hidden Haar projector and $Z=Z_+-Z_-$ traceless, $0<s_0=\mathrm{Tr}Z_\pm=O(1)$. Set $r=1+\lceil K\rceil$. Suppose $0<\alpha\le1/4$ and $Z_++(r-1)Z_-\preceq I$. With probability $\lambda=rs_0/q\le1$ use
\[
(I+\alpha t A\otimes\operatorname{diag}(1,-1/(r-1),\ldots,-1/(r-1)))/(xr).
\]
Its relative minimum eigenvalue is at least $3/4$ on $[-1,K]$ and can be negative at $-K$. Prepare $Z_+/s_0$ on symbol one and $Z_-/s_0$ otherwise. The weighted constant term is $I_x\otimes(Z_++(r-1)Z_-)/(xq)$ and the change is exactly $\alpha t A\otimes Z/(xq)$. On inactivity discard the input and prepare $(I-Z_+-(r-1)Z_-)/(q(1-\lambda))$. Omit zero-probability branches. The Choi identity includes entangled inputs. For $q=4y,\ Z=\sigma\otimes B-\tau\otimes I_y/y$ and a unit projector $B$, the eigenvalues on its range are $1/4-d/y$ and elsewhere $-d/y$, for $d=1/2,1/6,1/6,1/6$. Thus for $y\ge2$, $s_0=1-1/y,\ \|Z_-\|_\infty=1/(2y)$, sufficient when $2y\ge K$. For $y=1$ the negative eigenvalue is $-1/4$, violating the spectral condition for $K>4$.

Preselect independent coins for all padded calls, independently of $A,t$. For $T\le c'x^2q/(\alpha^2L^8)$, the mean active count is at most $T'/4$, $T'=cx^2/(\alpha^2L^6)$. The probability of exceeding $T'$ is at most $2^{-T'}e^{T'/4}$ by the generating function at two. Average (4.13) over remaining strings. Conditioning on actual hits of the unknown direction would lack this independence. With $q\asymp y,\ m\asymp\min(y/L^2,u)$ this argument guarantees only an $L^{10}$ denominator uniformly. The $L^7$ bound uses the block average in (4.12).

%% file: appendices/app_D.tex
\section{Proofs for Bipartite Separability and PPT Testing}
\label{app:bipartite}

\noindent\textit{Proof strategy.}---We establish all six rectangular cells of Theorem~\ref{thm:bipartite}, the adaptive single-copy ordering reversal, and the large-gap and interior bounds. On the upper-bound side, an unbiased single-copy matrix-vector multiplication primitive implements preconditioned power iteration on $\rho^{\Gamma}$ in $O(D^2 b u L^2)$ copies. On the lower-bound side, grouped Gaussian integration by parts, matrix Freedman concentration, and Brascamp--Lieb conditional posterior bounds separate SEP and PPT across collective, preassigned, and adaptive access, even under a PPT input promise, while Schur--Weyl and $SU(b')$ log-Sobolev estimates resolve the maximal-distance endpoint and interior strips.

On $d\times d$ systems with $\varepsilon=c_0d^{-\alpha}$, fixed $c_0>0$ and fixed $0<\alpha<1/2$, separability testing is cheaper by a positive power of $d$ than PPT testing under both collective and predetermined measurements as $d\to\infty$. Classical feedback between single copies reverses the order by a positive power of $d$.

\subsection{The six-cell rectangular phase diagram}

Let $2\le a\le b,D=ab$, $\Gamma=T_B$ on $\mathbb C^a\otimes\mathbb C^b$, $P_x=xx^*$. SEP is the convex hull of pure product states. PPT means $\rho^\Gamma\succeq0$. Minimize $\Delta_{\rm tr}(\rho,\sigma)=\|\rho-\sigma\|_1/2$ over $\sigma$ in the target to define distance. Minimize the number of i.i.d. copies for accepting members and rejecting inputs at distance $\ge\varepsilon$, each with probability $\ge2/3$. C permits collective measurements. N and A permit joint POVMs within each copy and shared randomness. N fixes the design in advance, A allows classical feedback.

\textbf{Theorem 5.1.} For an absolute $\varepsilon_0>0$ and $0<\varepsilon\le\varepsilon_0$, set
\[
L=\log(2D),\quad u=\varepsilon^{-2},\quad h=\min(a,u),\quad
 B_0=Dbhu,\quad F_0=DB_0,\quad \gamma=\max(a/b,1/a).
\]
Entries give matching orders or [lower, upper] scales up to powers of $L$ only.

\begin{center}
\small
\begin{tabular}{@{}lrrr@{}}
\toprule
Target & C & N & A \\
\midrule
SEP & $B_0$ & $F_0$ & $[\gamma F_0,F_0]$ \\
PPT & $D^2u$ & $D^3u$ & $D^2bu$ \\
SEP on PPT inputs, $D\ge7$ & $B_0$ & $F_0$ & $[\gamma F_0,F_0]$ \\
\bottomrule
\end{tabular}
\end{center}

On $2\times2,2\times3$ the SEP test restricted to PPT inputs costs zero. The adaptive SEP gap $\min(b/a,a)$ is polylogarithmic when $a$ or $b/a$ is, including $a=3$. Upper bounds are log-free except for $L^2$ in adaptive PPT. For $a\ge D^\xi$ with fixed $\xi>0$, collective SEP costs $\Theta_\xi(B_0)$, in particular $\Theta(B_0)$ when $a=b=d$. Square PPT lower bounds in table order lose at most $L^4,L^{10},L^5$. Both square single-copy SEP lower bounds include $\min(d^5u^2/L^{14},d^6u/L^{18})$, and N also admits $d^5u/L^{10}$.

Appendix~\ref{app:entropy} gives collective SEP cost $O(D(a+b)u^2)$ and tomography to $\varepsilon/4$ in $O(D^2u)$, proving both C upper bounds. We use the telescoping argument of Lemma 4.2 for successive replacements. We derive the individual comparisons below, including the grouped differentiation identity (7.4) of Appendix~\ref{app:multipartite}. Throughout, $c,C$ denote local positive constants. Local embeddings preserve distances by contractivity, since replacing leakage locally gives a property-preserving left inverse. POVMs compress to the image. Write $\|\cdot\|,\|\cdot\|_2$ for operator and Hilbert--Schmidt norms.

\subsection{Adaptive PPT testing}

\subsubsection{Unbiased multiplication and power iteration}

Put $M=\rho^\Gamma$. For pure input matrix $\Psi$ and vector $v$ with matrix $V=\sum s_j u_j w_j^*$ in thin singular value decomposition (A indexes rows),
\[
(Mv)_{i\mu}=\sum_{l,\nu}\Psi_{i\nu}\bar\Psi_{l\mu}V_{l\nu},
 \qquad \operatorname{mat}(Mv)=\Psi V^{\mathsf T}\bar\Psi .
\]
Apply the Kraus maps $K_j\Psi=(\Psi\bar w_j\oplus\Psi^{\mathsf T}\bar u_j)/\sqrt2$. Orthonormality gives $\sum K_j^*K_j\preceq I$. Complete by failure, returning zero. On branch $j$ measure the Haar POVM $qP_z\,dz$ on $A\oplus B$, $q=a+b$, returning the vectorized
$Z=2s_j(q+1)z_Az_B^*$.
Write $\omega_j=K_j\rho K_j^*$. The density is $qz^*\omega_jz$ including success probability. By symmetric-power invariance $\int P_z^{\otimes r}dz=\sum_{\pi\in S_r}U_\pi/[q(q+1)\cdots(q+r-1)]$. Order two gives mean $\sum 2s_j(\omega_j)_{AB}=\Psi V^{\mathsf T}\bar\Psi$, extending by linearity to mixed inputs.

For $\|U\|_2=1$ put $U^*$ in the lower off-diagonal block of $H$, zero elsewhere. In order three only the pairing of $H,H^*$ and both three-cycles survive. Thus
\[
\mathbb E|\langle U,Z\rangle|^2=
 4\frac{q+1}{q+2}\sum s_j^2\mathrm{Tr}\omega_j(I+HH^*+H^*H)
 \le4\langle v,(\rho_A\otimes I+I\otimes\rho_B^{\mathsf T})v\rangle ,
\]
since $HH^*+H^*H\preceq I$ and $2\mathrm{Tr}\omega_j=u_j^*\rho_Au_j+w_j^*\rho_B w_j$.

Estimate the marginals in operator norm to $1/(4r)$ in dimension $r=a,b$. The Haar output $X=(r+1)P_z-I$ has mean $\rho_i$, norm $r$, and $\mathbb EX^2=I+(r-1)(I+\rho_i)$. Matrix Bernstein at half tolerance followed by operator-norm projection onto states costs $O(b^3L)$ with failure below $.01$. On success set
\[
J=I+a\widehat\rho_A\otimes I+bI\otimes\widehat\rho_B^{\mathsf T},
 \qquad C=J^{-1/2},\qquad F=I-CMC/2 .
\]
Then $J,J^\Gamma\succeq I$, $\mathrm{Tr}J=3D$ and $a(\rho_A\otimes I+I\otimes\rho_B^{\mathsf T})\preceq2J$. Multiplying at $Cy$ then applying $C$ gives covariance $\preceq8\|y\|^2I/a$. Since $\|M\|\le\|\rho\|_2\le1$, $F\succeq I/2$. On YES $F\preceq I$. If $CMC\succeq-\eta I$, then $(\rho+\eta J^\Gamma)/(1+3D\eta)$ is PPT within $3D\eta/(1+3D\eta)$. Thus NO forces $\|F\|>1+\eta/2$ for $\eta=\varepsilon/(4D)$.

Start with $y_0\sim\mathcal{CN}(0,I)$. Subtract half the average of $m$ fresh outputs at each step, giving $y_{j+1}=Fy_j+\xi_j$ with conditionally centered error of covariance $\preceq8\|y_j\|^2I/(am)$. For $R_j=\mathrm{Tr}F^{2j}$ and $e_j=\mathbb E\|y_j-F^jy_0\|^2$, propagated noises are orthogonal in mean square to each other and the initial term. Hence
\[
e_t\le\frac8{am}\sum_{j<t}(R_j+e_j)R_{t-1-j},
 \qquad e_t/R_t\le(1+32b/m)^t-1
\]
by induction using $R_jR_k\le DR_{j+k}$ by similarly ordered powers and $R_{t-1}\le4R_t$. Choose $t=\lceil cDL/\varepsilon\rceil,m=\lceil c'bt\rceil$ with large constants so $e_t/R_t<10^{-7}$ and on NO $R_t\ge10^8D$. Reject above norm $10\sqrt D$. On YES $R_t\le D$ and Markov suffices. On NO $\|F^ty_0\|^2/R_t$ is a convex combination of mean-one exponentials. Jensen bounds its Laplace transform at $1000$ by $1/1001$, hence its lower tail at $.001$ by $e/1001$. Markov bounds noise above $.01\sqrt{R_t}$ by $.001$. Thus $mt=O(D^2buL^2)$.

Switching sides only conjugates input and output since $\rho^{T_A}=\bar M$. Even uniform marginals give $1/a+1/b$ in the moment bound. The matching lower bound $\widetilde\Omega(D^2bu)$ below excludes $\widetilde O(D^2au)$ even for arbitrary tests in A, for instance at $b=a^2$.

\subsubsection{Common priors for lower bounds}

Take $k=\lceil40L\rceil$. First let $a\ge k^{100}$. Reserve a qubit on each side, leaving $n=\lfloor a/2\rfloor,p=\lfloor b/2\rfloor,N=np$. Use Gaussian vectors $\mathcal{CN}(0,I_r/r)$. Write $\phi_r=r^{-1/2}\sum_{i=1}^r|ii\rangle$ and $\Phi_r=P_{\phi_r}$. Set
\[
\tau=(I+2\Phi_2)/6,\quad \sigma=I/4,\quad R=I/2-\Phi_2 .
\]
By Haar averaging $\tau=\int P_z\otimes\bar P_z\,dz$, and $K=R^\Gamma$ is the antisymmetric projection, $\tau^\Gamma=(I-K)/3$, $\mathrm{Tr}R\sigma=1/4$. With $U$ partial transpose on the residual $p$-factor use the trace-one matrix
\begin{equation}
\rho=N^{-1}[\tau\otimes(I-\beta I\mathrm{Tr}Z/N)+\beta\sigma\otimes U(Z)],
 \qquad Z=\sum_i t_iP_i . \tag{5.1}
\end{equation}
For the PPT lower bound take $\lambda N$ independent Gaussian columns $P_i=P_{y_i}$ of dimension $N$, rounding down to complete groups, $\lambda$ small, $\beta=C_1\varepsilon$. For the predetermined PPT design only, add $\zeta I+G$ to $Z$, where $G=\sum_{r=1}^{N^2} g_r F_r$ has independent real Gaussian coordinates $g_r\sim\mathcal N(0,\nu^2/N)$ in a real Hilbert--Schmidt orthonormal basis $\{F_r\}$ of $N\times N$ Hermitian matrices, independent of all other latent variables, with $0<\nu\ll\zeta\ll1$. A sphere net and Gaussian tails give $\|G\|,\|U(G)\|\le C\nu<\zeta$ except with probability $e^{-\Omega(N)}$ by orthogonal invariance.

\textbf{Marks.} For C draw independently from the positive (NO) or negative (YES) parts of $b_x/b_{-1}$ normalized to probability, $b_x=\prod_{z\ne x}(x-z)^{-1}$ on $-1,0,1,2,3,4j^2$ ($1\le j\le k$). Interpolation matches moments through $k+3$. Small-node ratios are $\Theta(1)$ by product convergence. At $4j^2$ the four other small nodes give $O(j^{-8})$, the remaining ratio bounded by
$2(k!)^2\prod_{i\le k}(1+1/(4i^2))/[(k-j)!(k+j)!]$.
Thus second moments are bounded, with constant mass at $-1$ for NO and $2$ for YES, hence positive common mean bounded away from zero.

For single copies start each YES group at $0,1,2,3,7/2,4j^2$ with multiplicities $m_i=k^r$ on the first five and $\lceil k^r j^{-8}\rceil$ otherwise. Use $r=8$ here, $r=3$ for SEP. Group size is $m=\Theta(k^r)$. With zero indexed by 0 solve
\[
t_i'=-\frac{m_0}{m_i}\frac{\prod_{j\ne0}(t_0-t_j)}{\prod_{j\ne i}(t_i-t_j)} .
\]
Then $t_0=-\theta$ at time $\theta$, and $\sum m_it_i't_i^{j-1}=0$ for $1\le j<l=k+5$ by interpolation. The same factorial bound gives bounded initial speeds. Moving nodes by at most $1/10$ changes products by bounded factors since inverse spacings have bounded row sums. Thus a fixed terminal time $\theta_*\in(0,1/4]$ is reached with other nodes $\ge3/4$. Time zero and the terminal time define YES and NO priors, respectively. Counting repetitions, $\sum|t_i|=O(m)$ since rounding adds $O(k^3)$, and for $r=8$ also $\sum t_i^2=O(m)$.

\textbf{Physicality.} We show $\|U(\sum t_iP_i)\|=O(1)$ with failure $e^{-\Omega(k^4)}$ at any fixed time, also for a deleted column, independent hybrids and the negative-index sum with unit weights. Random marks satisfy $\sum(|t_i|+t_i^2)=O(N)$ with this accuracy by Hoeffding. For even $j\asymp k^4$ let $\xi$ be a full cycle, $\#\pi$ count cycles and $g_\pm=j+1-\#\pi-\#(\xi^{\pm1}\pi)\ge0$ by transposition length. In the normalized trace moment, Wick pairing $\pi$ leaves $\#(\xi\pi),\#(\xi^{-1}\pi)$ free local indices since one trace runs backwards. Each cycle of length $v$ sums column weights to at most $CN(Ck^2)^{(v-2)_+}$ in absolute value. Including $N^{-j-1}$ bounds the term by
\[
C^j n^{-g_+}p^{-g_-}(Ck^2)^{j-2\#\pi+f}
\]
for $f$ fixed points. Deleting them preserves the deficits. The remaining two products differ by a squared full cycle with at most two cycles. The length triangle inequality gives $g_++g_-\ge j-2\#\pi+f$, trivial also for identity. Half the deficits absorb the weights. For $s\ge j$, $\sum_\pi s^{-g_+}\le C^j$ is the normalized square Wishart moment at entry variance $1/s$, bounded by integrating the Gaussian norm tail $e^{-csx^2}$ above a constant from two sphere nets. Use $s=\lfloor\sqrt n\rfloor$ and Markov.

Hence $\rho\succeq cI/N$ and its compensating factor is $\succeq I/2$ for small $\beta$. YES has $Z\succeq0$ and is PPT. For NO let $B=\sum_{t_i<0}P_i$, $W=R\otimes U(B)$. Then $W^\Gamma\succeq0$, $\|W\|=O(1)$ and $N\mathrm{Tr}W\rho=\beta\mathrm{Tr}BZ/4$. The negative self terms contribute $\le-c\lambda N$ to $\mathrm{Tr}BZ$ by concentration of counts and norms. Positive cross terms have expectation $O(\lambda^2N)$ since independent overlaps average $1/N$. Noise and shift cost at most $2\zeta\mathrm{Tr}B$. Taking $\lambda,\zeta$ small and applying Markov gives, with probability at least $.98$,
$\Delta_{\rm tr}(\rho,\mathrm{PPT})\ge-\mathrm{Tr}W\rho/(2\|W\|)\ge c'\beta$.
Choose $C_1$ large then $\varepsilon_0$ small.

\subsubsection{Collective and single-copy lower bounds}

\textbf{Collective comparison.} Replace the columns one at a time. Fix the other columns and denote the state with the current column omitted by $\rho_-$. On a good background $\rho_-\succeq\omega I/q$ for an absolute $0<\omega<1$, where $q$ is the physical dimension after restriction, $q\asymp N$. Split off this mass and put
\[
Z_P=\sigma\otimes U(P)-(\mathrm{Tr}P/N)\tau\otimes I,\qquad
 \eta_{t,P}=I/q+\frac{\beta t}{\omega N}Z_P .
\]
The channel that keeps its input with probability $\omega$ and otherwise prepares $(\rho_--\omega I/q)/(1-\omega)$ sends $\eta_{t,P}$ to the desired state. Its tensor power acts on the whole average with the same background on both sides.

Restrict the fresh Gaussian vectors to norms at most two. For a full column in the long-side regime $a\ge k^{100}$ also restrict its largest Schmidt coefficient to $C/\sqrt n$. The latter bound follows by applying sphere nets to its $n\times p$ matrix of independent entries of variance $1/N$. These restrictions cost $e^{-\Omega(k^4)}$ in probability and are independent of the mark. For the full column $\|U(P)\|\le C/n$ by Schmidt decomposition. For the product columns below, and for the short-side construction with $U$ the identity, $U(P)\succeq0$ and the only negative mark is $-1$. Consequently the $\eta_{t,P}$ are physical for small enough $\beta$, since the compensation in $q\eta_{t,P}$ is $O(\beta k^2/N)$. Use a single fixed state as fallback on physically invalid draws.

Write $\mu=\nu_{\rm NO}-\nu_{\rm YES}$ for the signed difference of the mark laws. With $P,P'$ independent under the restricted direction law, let $\Delta=\int\mathbb E_P\eta_{t,P}^{\otimes T}\,d\mu(t)$. Since $\mathrm{Tr}Z_P=0$,
\[
q\mathrm{Tr}(\eta_{t,P}\eta_{t',P'})
 =1+\frac{q\beta^2tt'}{\omega^2N^2}\mathrm{Tr}(Z_PZ_{P'}).
\]
Cauchy--Schwarz on the $q^T$ singular values and the tensor-product trace identity therefore give
\[
\begin{aligned}
 \|\Delta\|_1^2
 &\le q^T\mathrm{Tr}(\Delta^2)\\
 &=\iint\mathbb E_{P,P'}\big[q\mathrm{Tr}(\eta_{t,P}\eta_{t',P'})\big]^T
                 \,d\mu(t)\,d\mu(t')\\
 &=\sum_{j=0}^T\binom Tj
   \left(\frac{q\beta^2}{\omega^2N^2}\right)^j
   \left(\int t^j\,d\mu(t)\right)^2
   \mathbb E_{P,P'}\big(\mathrm{Tr}Z_PZ_{P'}\big)^j .
\end{aligned}
\]
This expands the four signed pairings of the two averages. The terms of degree $j<k$ vanish, and $|\int t^j\,d\mu|\le2(Ck^2)^j$. Hilbert--Schmidt isometry of $U$ and the norm restrictions give $|\mathrm{Tr}Z_PZ_{P'}|\le C(\mathrm{Tr}PP'+1/N)$. Given a vector of norm at most two, its squared overlap with an independent untruncated Gaussian of dimension $r$ is exponential with $j$th moment bounded by $j!(4/r)^j$. Conditioning the second vector on the cutoff costs a bounded factor. For product columns bound the first overlap by a constant and apply this estimate to the second. Hence
\[
\mathbb E|\mathrm{Tr}Z_PZ_{P'}|^j\le C^jj!/P_*^j,\qquad
 P_*=N\ \text{for full columns},\qquad P_*=p\ \text{for products}.
\]
Using $\binom Tj\le T^j/j!$ yields
\begin{equation}
\|\Delta\|_1^2\le
 4\sum_{j\ge k}\left(\frac{CT\beta^2 k^4}{NP_*}\right)^j . \tag{5.2}
\end{equation}
For $T\le cNP_*/(\beta^2 k^4)$ the ratio can be made arbitrarily small. Taking square roots and summing over polynomially many replacements still gives $o(1)$ since $k\ge40L$. Bad backgrounds and discarded directions cost at most the sum of their probabilities in the decision gap. This follows by telescoping the unconditional means of a $[0,1]$-valued decision. Conditioning either endpoint on its promise costs at most its failure probability. In particular the PPT construction proves the collective lower bound $\Omega(N^2u/k^4)$ in this regime.

\textbf{Grouped Gaussian integration by parts.} We give the argument for (7.4) of Appendix~\ref{app:multipartite} in the form used here and in Appendix~\ref{app:bipartite}. Conditional on the other factors, the columns $y_i$ in a group are independent circular complex Gaussians with coordinate variance $1/P_*$. The contribution to the state is $\sum_i\sum_v t_{iv}L_v(y_i y_i^*)$, where the $L_v$ are fixed Hermiticity-preserving linear maps shared in the group. They include all scale factors. Dots denote path derivatives of the coefficients. For a smooth function $F$ of the state, form matrices of commuting scalar differential operators by
\[
(\mathcal D_v)_{ab}F=dF[L_v(E_{ba})],\qquad
 D_i=\sum_v t_{iv}\mathcal D_v,\qquad
 \dot D_i=\sum_v\dot t_{iv}\mathcal D_v ,
\]
using matrix units and complex-linear extension from Hermitian directions. Matrix products retain their order. The group's contribution to the derivative of $F$ is $\sum_i y_i^*(\dot D_i F)y_i$.

Let $\chi$ be a $C^{2l}$ cutoff in the latent variables, independent of path time. For a matrix $U_0$ of constant-coefficient differential operators, integrate the rightmost $y_{ib}$ against its Gaussian density, replacing it by $P_*^{-1}\partial_{\bar y_{ib}}$ on the other factors. Differentiating the left conjugate closes the chain, while differentiating the state inserts $\sum_c y_{ic}\sum_v t_{iv} L_v(E_{cb})$. Thus
\[
\begin{aligned}
 \mathbb E\chi y_i^*(U_0 F)y_i
 &=P_*^{-1}\mathbb E\chi\,\mathrm{Tr}(U_0F)
  +P_*^{-1}\mathbb E\chi y_i^*(U_0D_i F)y_i\\
 &\quad+P_*^{-1}\sum_{a,b}\mathbb E
  [(\partial_{\bar y_{ib}}\chi)\bar y_{ia}(U_0F)_{ab}].
\end{aligned}
\]
At order $j$ the closed terms for the whole group have the operator coefficient
\[
\sum_i\mathrm{Tr}(\dot D_iD_i^{j-1})
 =\frac1j\partial^{\rm coeff}\mathrm{Tr}\sum_iD_i^j .
\]
Indeed scalar derivatives commute, so the trace can be cycled, and $\partial^{\rm coeff}$ acts only on the coefficients. All terms act on the same function at the same realized state. The right side is zero if the group sums of all degree-$j$ monomials in the coefficients are constant. If it vanishes for $1\le j<h$, iteration leaves
\[
P_*^{1-h}\sum_i\mathbb E\chi\,y_i^*(\dot D_iD_i^{h-1}F)y_i
\]
and terms in which a derivative hit $\chi$. In the scalar case $D_i=t_i\mathcal D$ the vanishing conditions are exactly $\sum_i t_i't_i^{j-1}=0$. We use $h=l=k+5$ here. For PPT the common map is the perturbation in (5.1), including $\beta/N$ and the trace correction, and $P_*=N$. For products we hold the shared first factor fixed and $P_*=p$.

For a single-copy protocol, condition on its random seed and refine each conditional POVM to $qP_e\,d\mu_j(e)$, where $\|e\|=1$ and $\int P_e\,d\mu_j=I/q$. This refinement may retain the original label. At a fixed record the successive reference kernels are independent of the state, including when the design uses feedback. Write $h_j=q\mathrm{Tr}(P_e\rho)$ for the density at the observed effect, $\mathscr L=\prod_{j\le T}h_j$ for the likelihood and $f\in[0,1]$ for the terminal decision. The acceptance probability $F$ integrates $f\mathscr L$ against the reference law. For fixed finite $T$ this is a polynomial in the entries of the state. Differentiation at a fixed record followed by integration is justified by the bounded effects and the finite product rule. If the direction in the group matrix is $H$, write
\[
d\log h_j[H]=\mathrm{Tr}(A_jH),\qquad
 A_j=\mathcal D h_j/h_j=\beta B_e/h_j,\qquad
 \int B_e\,d\mu_j=0 .
\]
The last equality follows from tracelessness of the perturbation, so the score has conditional mean zero under the actual outcome law.

Each $h_j$ is affine in the state. Dividing an order-$h$ derivative of the likelihood by $\mathscr L$ therefore gives a sum over ordered assignments to $h$ distinct times. Let $z_j=2e^{i\phi_j}$ be independent of everything else with angle density $(1+\cos\phi)/(2\pi)$. Then $\mathbb Ez_j=1$ and $\mathbb Ez_j^r=0$ for integers $r\ge2$. Expanding the product of the phased score sums, with the same phases in every factor, leaves exactly these assignments after phase averaging. There is no factorial divisor. For different maps use the corresponding score in each ordered position. For the scalar marks the derivative of the cutoff-weighted average is consequently a sum over columns of
\begin{equation}
\frac{t_i't_i^{l-1}}{P_*^{l-1}}
 \mathbb E\left[\chi f\, y_i^*\left(\sum_{j\le T}z_j A_j\right)^l y_i\right] , \tag{5.3}
\end{equation}
up to a total error $o(D^{-20})$ justified next. The expectation includes the record drawn from the state at the current path point.

\textbf{A cutoff valid for the whole path.} Take a common good set in the underlying Gaussian variables, including the independent Hermitian noise when present. Require the norm and trace bounds used for physicality with slack, and in the product construction below include the bounds for replacing one vector. At any fixed path time their failure probabilities are $e^{-\Omega(k^4)}$. Intersect first with polynomial norm balls for all variables, using the Gaussian tails. There are polynomially many columns and constraints. On these balls the state, the matrices in the constraints and their path derivatives are bounded by fixed powers of $D$, by the mark and velocity bounds and the explicit linear embeddings. The constraints are polynomially Lipschitz in the latent coordinates as well. A time mesh of spacing $D^{-C}$ therefore suffices, with $C$ large, to retain half the slack simultaneously along the path. The union bound still costs $e^{-\Omega(k^4)}$. A neighborhood of radius $r_0=D^{-C'}$ of this set retains positive slack, in particular $h_j\ge c>0$ for every effect. These estimates are uniform in $\varepsilon$.

In the real coordinate space of dimension $d_g=D^{O(1)}$, convolve the indicator of the $r_0/2$-neighborhood with $2l+2$ uniform ball densities of equal radii $r_0/(4(2l+2))$. The resulting $0\le\chi\le1$ is one on a neighborhood of the good set and supported inside the enlarged set. A directional derivative of one ball density has total variation at most $d_g$ divided by its radius by the surface-to-volume formula. Assign each of at most $2l$ derivatives to a different ball, leaving two convolutions for continuity. The derivative cost is at most $(C d_g l/r_0)^{2l}=e^{O(k^2)}$. Every differentiated cutoff is supported on a shell of probability $e^{-\Omega(k^4)}$.

For clarity, the likelihood cost on that shell is controlled even if $T$ is arbitrarily large. The unmarked coordinate scores on the enlarged support are bounded by $C\beta$ in the scalar applications below, as follows also from the formulas for $B_e$. At a fixed physical state each real or imaginary phased coordinate sum is a sum of centered, conditionally bounded increments. The conditional exponential moment is at most $\exp(C\lambda^2\beta^2)$ per step by the exponential chord bound. Iteration and integration of its tail give moment root $C\beta\sqrt{Tj}$ in order $j\ge2$. The phase formula and H\"older therefore bound the integrated absolute order-$j$ coordinate derivative of the likelihood by $(C\beta\sqrt{Tj})^j$, with the same estimate for $j=1$ by the second moment. For its normalized derivative in $L^2$ use order $2j$ instead. For the scalar paths considered here $T\beta^2\le D^{O(1)}$. Through order $2l$ this costs $e^{O(k^2)}$ even after polynomial factors per derivative and the $D^{O(l)}$ index sums. The normalized Gaussian density derivatives used below have the same $e^{O(k^2)}$ bound in $L^2$ by the translation calculation for the fixed design. Hence all terms differentiating $\chi$ are $o(D^{-20})$ in total by Cauchy--Schwarz. This argument uses the likelihood only on the physical support. Elsewhere one can assign a fixed fallback state, since removing the cutoff in a bounded endpoint decision costs at most the bad-set probability. It also permits discarding record or parameter exceptions of probability $e^{-Bk^2}$ for a sufficiently large absolute $B$ by the doubled moment estimate.

\textbf{A matrix martingale bound.} We use the predictable quadratic variation form of matrix Freedman's inequality (Tropp, \emph{Freedman's inequality for matrix martingales}, 2011). Here is the trace-exponential argument. For Hermitian martingale differences $X_j$ of dimension $d_{\rm mat}$ adapted to a filtration, let $\mathbb E_{j-1}$ denote conditional expectation given the past. Put $W_j=\mathbb E_{j-1}X_j^2$, $S_s=\sum_{j\le s}X_j$ and $V_s=\sum_{j\le s}W_j$. If $\|X_j\|\le M$ and $0<\lambda M\le1$, scalar Taylor bounds and functional calculus give
\[
\log\mathbb E_{j-1} e^{\lambda X_j}
 \preceq\log(I+C\lambda^2W_j)\preceq C\lambda^2 W_j .
\]

We recall why the Lieb concavity used here holds. For fixed Hermitian $H$, the map $A\mapsto\mathrm{Tr}\exp(H+\log A)$ on positive definite matrices equals
\[
\sup_{Y>0}\{\mathrm{Tr}(YH)+\mathrm{Tr}Y-
                  \mathrm{Tr}[Y(\log Y-\log A)]\}.
\]
The maximizer is $Y=\exp(H+\log A)$, by the trace tangent inequality for $t\log t$ (apply the scalar inequality in the two eigenbases with weights equal to squared overlaps). To see joint convexity of the last trace before its minus sign, let $L_A$ and $R_Y$ be left and right multiplication on Hilbert--Schmidt space. They are commuting positive operators. The integral for $-\log$ applied to $L_A R_Y^{-1}$ on $Y^{1/2}$ gives
\[
\mathrm{Tr}[Y(\log Y-\log A)]
 =\int_0^\infty\left[
  \langle Y,(L_A+tR_Y)^{-1}Y\rangle-\frac{\mathrm{Tr}Y}{1+t}
 \right]dt .
\]
The inverse quadratic form $\langle v,B^{-1}v\rangle$ is jointly convex by maximizing $2\operatorname{Re}\langle v,w\rangle-\langle w,Bw\rangle$ over $w$. The integrand is thus jointly convex. Maximizing the resulting jointly concave variational expression over $Y$ proves the claimed concavity.

In particular $Z_s=\mathrm{Tr}\exp(\lambda S_s-C\lambda^2 V_s)$ is a nonnegative supermartingale. Indeed $H=\lambda S_{s-1}-C\lambda^2 V_s$ is known at time $s-1$. Conditional Jensen applied to $A=e^{\lambda X_s}$ gives
\[
\mathbb E_{s-1} Z_s\le
 \mathrm{Tr}\exp(H+\log\mathbb E_{s-1}e^{\lambda X_s})\le Z_{s-1}
\]
by monotonicity of trace exponential. At the first $s\le T$ with $\lambda_{\max}(S_s)\ge t$ and $\|V_s\|\le V$, the trace is at least $\exp(\lambda t-C\lambda^2 V)$. Bounded stopping and $Z_0=d_{\rm mat}$ give the upper-tail bound $d_{\rm mat}\exp(-\lambda t+C\lambda^2 V)$. Taking $\lambda$ a small constant times $t/(V+Mt)$ and applying the result to both signs controls the norm.

Enlarge the filtration to reveal each fresh phase with its outcome. The Hermitian real and imaginary parts of $z_jA_j$ are centered differences, with jumps at most twice those of $A_j$ and conditional squares bounded by $4\mathbb E_{j-1}A_j^2$. Thus if $\|A_j\|\le M$ and $\|\sum_{j\le T}\mathbb E_{j-1}A_j^2\|\le V$ almost surely, the two signs and two parts give
\begin{equation}
\Pr\left\{\max_{s\le T}\left\|\sum_{j\le s}z_jA_j\right\|>t\right\}
 \le4d_{\rm mat}\exp[-ct^2/(V+Mt)]. \tag{5.4}
\end{equation}
The same proof works for ordinary sums. When necessary we omit a step predictably before including its conditional square would violate the bound. Only the norm of the sum of conditional squares is needed. Integrating (5.4) gives an order-$l$ moment root at most $C(\sqrt{lV}+lM)$ since $l\gtrsim\log(2d_{\rm mat})$. Indeed the tail at $C(\sqrt{Vx}+Mx)$ is at most $4d_{\rm mat}e^{-x}$, and one can integrate starting at $x=\log(4d_{\rm mat})$. The crude bounds $M=O(\beta)$ and $V=O(T\beta^2)$ also give the doubled moment control used above. We condition on separation and validity only after the comparison. A loss at most $.02+o(1)$ at each endpoint still leaves a contradiction to the required decision gap $1/3$.

For PPT write $M_e=\mathrm{Tr}_{\rm flag}[(\sigma\otimes I)P_e]$, $c_e=\mathrm{Tr}[(\tau\otimes I)P_e]$. Then
\[
B_e=(q/N)(U(M_e)-c_e I/N),\qquad \int M_e d\mu_j=I/q .
\]
For a pure projector $P$ on the residual space, write $P_A,P_B$ for its two partial traces. Schmidt expansion gives $U(P)^2=P_A\otimes P_B^{\mathsf T}$. By convexity of the square and $\mathrm{Tr}M_e\le1$,
$U(M_e)^2\preceq I_n\otimes(\mathrm{Tr}_n M_e)^{\mathsf T}$.
Integration gives $nI/q$ on the right. Since $h_j\ge c$ on the cutoff support, at every history $\mathbb E_{j-1} A_j^2\preceq C\beta^2 I/p$ and $\|A_j\|\le C\beta$. Thus the order-$l$ moment root in (5.4) is bounded by
\[
C(\sqrt{kT\beta^2/p}+k\beta)
 \le C(\sqrt c\,N/k^2+k\beta)
 \quad\text{if}\quad T\le cN^2p/(\beta^2k^5).
\]
This is an arbitrarily small multiple of $N/k^2$ for small $c$ and large $D$. Since $|t_i|\le Ck^2$, $|t_i'|\le C$ and the column norms on the support are bounded, (5.3) then costs at most $Ne^{-l}$ per column. Summing and integrating over the constant path length proves the adaptive PPT lower bound.

\textbf{Derivative transfer for a fixed design.} Fix the design coins in N and use the independent Hermitian noise $G$ of (5.1). Its variance in each real Hilbert--Schmidt coordinate is $\nu^2/N$. All derivatives in (5.3) before the phase expansion act on the group matrix, which enters the state by the same map as $G$. They are therefore derivatives in $G$. Work on the real space of $N\times N$ Hermitian matrices, with orthonormal basis $F_r$, and complexify coefficient tensors when necessary. Let $|B)(B|$ denote the positive operator $H'\mapsto B\,\mathrm{Tr}(BH')$. Set
\[
H=C\beta^2\sum_{j=1}^T\int |B_e)(B_e|\,d\mu_j,\qquad
 P_{\le}=1_{[0,N]}(H),\qquad P_{>}=I-P_{\le},\qquad
 H_*=P_{\le} H P_{\le}+(N/\nu^2)P_{>} .
\]
The design is fixed, so these operators are independent of $G$ and of the record. The lower bound on $h_j$ makes $H$ a majorant of the sum of the score second moments on the cutoff support. Also $\|B_e\|_2\le C$ by the formula above and Hilbert--Schmidt isometry of $U$. Hence
\[
\mathrm{Tr}H\le CT\beta^2,\quad
 N\operatorname{rank}P_{>}\le\mathrm{Tr}H,\quad
 \|H_*\|\le C_\nu N,\quad
 \mathrm{Tr}H_*\le C_\nu T\beta^2 .
\]

Expand the $l$ derivative slots into the two spectral subspaces. For a fixed choice with $j$ low and $r=l-j$ high slots, transfer the high derivatives by integration by parts in the real variable $G$ to $\chi$ times its density $\varphi$. Terms differentiating $\chi$ are negligible by the shell bounds above. In the remaining term the high slots give the tensor
\[
R_r=(-1)^r\varphi^{-1}\nabla_{>}^{\otimes r}\varphi,\qquad
 \mathbb E_G |R_r)(R_r|\preceq r![(N/\nu^2)P_{>}]^{\otimes r}.
\]
Indeed for high vectors $x,y$ the integrated product of the density ratios $\varphi(G-x)/\varphi(G)$ and $\varphi(G-y)/\varphi(G)$ is $\exp(N\langle x,y\rangle/\nu^2)$ by completing the square. Differentiating $r$ times in each argument gives the sum of the $r!$ pairing permutations, equivalently $r!$ times the symmetrizer on this tensor power. This bounds all orders of the Gaussian derivatives used on the shell as well.

Given the full latent variables, the low slots give $U_j=\mathscr L^{-1}\nabla_{\le}^{\otimes j}\mathscr L$. Conditional on these variables the records in a fixed design are independent, and
\[
\mathbb E_{\rm rec}|U_j)(U_j|\preceq
 j!(P_{\le} H P_{\le})^{\otimes j}.
\]
To see this, expand into injective assignments to times. Two different time sets leave a single centered independent score, so their cross expectation is zero. For a given set, Cauchy--Schwarz bounds the square of the sum over its orderings by $j!$ times the sum of squares. Each ordered second moment factors over times. Dropping the distinctness restriction in this positive sum gives the asserted tensor power. Both tensor bounds include order zero with value one.

For any coefficient tensor $A'$ independent of $G$ and the outcomes, first integrate the record at fixed $G$, treating $R_r$ as fixed. Use $|f|\le1$ and Cauchy--Schwarz, then integrate over $G$ using $0\le\chi\le1$ and the bound on $R_r$. More explicitly, the squared norm of the contraction against $R_r$ in the high slots is first measured with the low quadratic form $j!(P_{\le} H P_{\le})^{\otimes j}$. Its expectation is bounded by inserting $r![(N/\nu^2)P_{>}]^{\otimes r}$ in the high slots. The support indicator can be dropped in this nonnegative bound. This gives at most
$\sqrt{j!r!\langle A',H_*^{\otimes l}A'\rangle}$
for the absolute contribution after averaging. No independence of the record and $R_r$ is required. Summing the $2^l$ choices costs at most $2^l\sqrt{l!\langle A',H_*^{\otimes l}A'\rangle}$.

For the chain in (5.3), condition also on the column $y_i=y$. The coefficients are $A'_{r_1\ldots r_l}=y^*F_{r_1}\cdots F_{r_l}y$. Write
\[
K_0=\sum_{r,s}(H_*)_{rs} F_r\otimes\overline{F_s},\qquad
 \|K_0\|_2^2=\mathrm{Tr}H_*^2\le\|H_*\|\mathrm{Tr}H_* .
\]
Expanding the quadratic form gives the matrix element of $K_0^l$ at $y\otimes\bar y$ by symmetry of the real matrix $H_*$. It is bounded by $\|y\|^4\|K_0\|_2^l$. Thus the absolute expectation in (5.3) is bounded, up to the negligible shell error, by
\[
2^l\sqrt{l!}\,\mathbb E\|y_i\|^2
      (\|H_*\|\mathrm{Tr}H_*)^{l/4}.
\]
Including the marks and $N^{1-l}$, each term is at most a constant times
\[
N\left[\frac{C_\nu k^{5/2}(NT\beta^2)^{1/4}}{N}\right]^l
\]
apart from the shell error. For $T\le c_\nu N^3/(\beta^2 k^{10})$ the bracket is at most $C_\nu c_\nu^{1/4}$, which can be made smaller than $e^{-1}$. Summing, integrating the path derivative and averaging the seed prove the predetermined PPT lower bound. A design selected from the record would lack the deterministic spectral projections and conditional independence used in this proof.

\subsection{Reversal of the complexity order}

A polynomial advantage means a factor of at least $D^c$ for some fixed $c>0$ as $D\to\infty$. In C and N the PPT/SEP ratio scales as $a/h=\max(1,a\varepsilon^2)$ up to powers of $L$. In A the SEP/PPT ratio lies between $\gamma h$ and $h$, again up to powers of $L$. Enlarging YES shrinks NO, so inclusion alone gives no comparison.

Within the small-gap range, for $a=D^{v+o(1)},\varepsilon=D^{-w+o(1)}$ write $z=\min(v,2w)$. The PPT/SEP exponent in C and N is $(v-2w)_+$. The SEP/PPT exponent in A has lower and upper bounds $z+\max(2v-1,-v)$ and $z$. Since $z\le v$, adaptive PPT advantage is guaranteed if $z>1-2v$ and requires $z>0$. Simultaneous reversal thus has the windows
\[
1-2v<2w<v\ \text{ sufficient},\qquad 0<2w<v\ \text{ necessary}.
\]
The sufficient window opens at $v>1/3$. The intervening region is unresolved.

For $a=b=d$ and $\varepsilon=c_0d^{-\alpha}$ with fixed $0<c_0\le\varepsilon_0$ and fixed $\alpha\ge0$, the following table gives the exponents in $d$ as $d\to\infty$.

\begin{center}
\small
\begin{tabular}{@{}lrr@{}}
\toprule
Model & SEP & PPT \\
\midrule
C & $\min(3+4\alpha,4+2\alpha)$ & $4+2\alpha$ \\
N & $\min(5+4\alpha,6+2\alpha)$ & $6+2\alpha$ \\
A & $\min(5+4\alpha,6+2\alpha)$ & $5+2\alpha$ \\
\bottomrule
\end{tabular}
\end{center}

Here ``cheaper'' means cheaper by a positive power of $d$. SEP is cheaper in C and N precisely for $0\le\alpha<1/2$. PPT is cheaper in A precisely for $\alpha>0$, by exponent $\min(2\alpha,1)$. Simultaneous reversal occurs exactly for $0<\alpha<1/2$. For every fixed $\alpha>0$, any fixed $c_0>0$ eventually gives a gap in the range of Theorem 5.1. At equal exponents the table alone gives no strict ordering.

\subsection{Separability under single-copy measurements}

\subsubsection{A predetermined test}

For the Haar outcome $X=(D+1)P_z-I$, let $H_0=H-I\mathrm{Tr}(H)/D$ for Hermitian $H$. Since $\mathrm{Tr}X=1$, the third Haar moment gives
\[
\operatorname{Var}(\mathrm{Tr}HX)=\operatorname{Var}(\mathrm{Tr}H_0X)
 \le\mathbb E(\mathrm{Tr}H_0X)^2
 =\frac{D+1}{D+2}\left(\mathrm{Tr}H_0^2+2\mathrm{Tr}(\rho H_0^2)\right)
 \le3\|H_0\|_2^2 .
\]
The covariance of $X$ has norm $O(1)$ and trace $O(D^2)$. Independent $m$-sample means have inner product estimating purity with variance $O(1/m+D^2/m^2)$ by centering. Use another mean for $\mathrm{Tr}\rho\sigma$. At $g=\varepsilon^2/(10D)$ and $m=Cb/g^2$, Bernstein with range $O(D)$ gives error $g$ on two local $1/10$-nets of combined size $e^{O(b)}$. Each quadratic form extension costs $(1-2/10)^{-1}$ by the triangle inequality. Thus linear error on SEP is below $2g$ by convexity and purity error below $g$ by Chebyshev, jointly with probability above $.9$. Minimize estimated $\mathrm{Tr}\rho^2-2\mathrm{Tr}\rho\sigma+\mathrm{Tr}\sigma^2$ on SEP. The true minimum is zero on YES and $\ge4\varepsilon^2/D$ on NO by Cauchy--Schwarz. Threshold halfway. The same samples also give tomography, since $\mathbb E\|\bar X-\rho\|_1^2\le D\mathbb E\|\bar X-\rho\|_2^2\le CD^3/m$. Choosing the cheaper procedure gives $O(F_0)$ for SEP, and tomography alone gives $O(D^3u)$ for PPT in N.

\subsubsection{A separability witness on PPT inputs}

For $a\ge k^{100}$ take in (5.1) $P_i=P_{x_g}\otimes P_{y_i}$ with independent Gaussian vectors in dimensions $n,p$, sharing $x_g$ within group $g$. Use $\lfloor sN/m\rfloor$ groups and
\[
s=\min(c_2 n/k^4,c_3u),\qquad \beta=C_1\varepsilon/\sqrt s .
\]
For C use $m=1$ and replace $k^4$ here by one. Choose $C_1$ large, then $c_3,\varepsilon_0$ small and $D$ large so $s$ exceeds a sufficiently large constant and $\beta s$ is small.

For fixed subsets $J$, also after $U$, with failure $e^{-\Omega(k^4)}$,
\begin{equation}
\Big\|\sum_{i\in J}(P_i-I/N)\Big\|\le C\sqrt s . \tag{5.5}
\end{equation}
Indeed in the normalized even trace moment of order $j\asymp k^4$, the two Wick permutations $\pi,\zeta$ have no common fixed point by centering. Their $c\le j/2$ joint orbits each require one group label, each $\zeta$-cycle one column label. Multiply $(sN/m)^c m^{\#\zeta}$ by $n^{\#(\xi\pi)}p^{\#(\xi\zeta)}N^{-j-1}$ for free indices to obtain
$s^c n^{c-\#\pi}(m/p)^{\#\zeta-c} n^{-g_+(\pi)}p^{-g_+(\zeta)}$.
Use the two Wishart sums and Markov. Bounded weights cost their maximum magnitude, and independent marks may be fixed first.

By (5.5) for negatives and $\sum|t_i|\mathrm{Tr}P_i=O(sN)$ from Gaussian tails and mark bounds, (5.1) is physical with slack. This persists for single copies under changing one $x_g$ or $y_i$ to any vector of norm $\le2$. Drop positive terms, use (5.5) outside that group and $\|\sum_{i\in g}P_{y_i}\|=O(1)$ by Gaussian norm tails inside. Compensation changes by $O(\beta mk^2/N)$. Thus cutoff hypotheses hold with $c\le h_j\le Ck^2$ by (5.5) on all columns.

YES is separable. On single-copy NO the sums for nodes one and zero each equal $\mu I+O(\sqrt s)$ in operator norm, $\mu=\lfloor sN/m\rfloor k^3/N\asymp s$. Thus $Z\succeq(\mu/2-C\sqrt s)I$ using weights $3/4,-1/4$. For C truncate positive marks at a large constant. The second moment bound leaves positive mean, hence Hoeffding and weighted (5.5) give the same positivity. Both endpoints are PPT.

Let $J$ index the negatives, $M=|J|\asymp sN$, $Q_i=P_i-I/N$, $B=b_0I+\sum_{i\in J} Q_i$ for small fixed $b_0>0$. We prove nonnegativity on Schmidt rank at most two. For unit $v$ set
$Z_i(v)=\sqrt N\langle v,x_g\otimes y_i\rangle$, $f_i(v)=\min(|Z_i(v)|^2,H^2)$, $H=C\log(2n)$.
Conditioning on $x_g$ and using Minkowski on the conditional variance gives $\|Z_i(v)\|_{L^q}\le Cq\|v\|$ for $q\ge2$. Thus $\mathbb Ef_i(v)\ge1-n^{-4}$. For increments the $q$th absolute moment is at most
$(CqH)^{q-2}C^q\|v-w\|^q$.
Indeed use the untruncated square difference for two factors and $2H|Z_i(v-w)|$ for the rest, then Cauchy--Schwarz with eighth moments.

Partition $J$ into $\le m$ lists with distinct groups within each. For list length $M_j$, Bernstein bounds the centered increment sum by $C\|v-w\|(\sqrt{M_jt}+Ht)$ except with probability $2e^{-t}$. Net two singular values and four local vectors at radii $2^{-l}$ with log sizes $O(pl)$. From zero join successive approximants at distance $O(2^{-l})$, using $t=Cpl$ on all such pairs. Summation and continuity bound the uniform centered sum divided by $N$ by
\[
C(\sqrt{mMp}+mHp)/N=O(\sqrt{ms/n}+mH/n)<b_0/2
\]
outside probability $O(me^{-cp})$ for small $c_2$ and large $n$. Truncation costs $O(sn^{-4})$, proving the claim.

Conjugate the second party of any product vector and contract the qubits with the antisymmetric vector. The result is a difference of two products. Thus $W=R\otimes U(B)$ is nonnegative on SEP and $\|W\|\le C\sqrt s$ by (5.5). In $\mathrm{Tr}BZ$ self terms give $\le-csN$ by norm concentration, the scalar term costs $O(b_0sN)$, and same-group distinct terms cost $O(sNm/p)$ in absolute expectation by conditioning on $x_g$. Across groups replace $\mathrm{Tr}Q_iP_j$ by $\mathrm{Tr}Q_iQ_j$. The correction sums $\mathrm{Tr}P_i-1$ with coefficients $O(s)$, of variance $O(s^2msN/n)$ by group independence. Centered pairs are uncorrelated unless their unordered group pairs coincide. Gaussian fourth moments give unweighted second moment $O(N^{-2})$, so counting $2m^2$ partners gives variance $O(m^2k^4s^2)$. Both are $o((sN)^2)$. Thus with high probability
\[
\Delta_{\rm tr}(\rho,\mathrm{SEP})\ge-\beta\mathrm{Tr}BZ/(8N\|W\|)\ge c\beta\sqrt s\ge\varepsilon .
\]

\textbf{Collective cost.} Equation (5.2) gives $\Omega(Npsu/k^4)$. For $a\ge D^\xi$ with fixed $\xi>0$, replace only the collective moment-matching order by a fixed $k_0\ge8$ with $\xi k_0/2>3$. Keep the concentration moments of order $\asymp L^4$ and their tail estimates. On the norm cutoff,
\[
|\mathrm{Tr}Z_PZ_{P'}|\le C\big(|x^*x'|^2+1/n\big)\big(|y^*y'|^2+1/p\big).
\]
For $j\ge k_0$ retain $k_0$ powers of the first factor and bound the others by a constant to the corresponding power. The first factor contributes $O_{k_0}(n^{-k_0})$ besides this exponential factor, and the second contributes at most $C^jj!/p^j$. With $T\le c_{k_0}Np/\beta^2$, the expansion giving (5.2) now costs $O_{k_0}(n^{-k_0/2})$ in trace norm per replacement. This absorbs $O(sN)\le O(D^{3/2})$ replacements. On squares $k_0=8$ already suffices for the $O(n^3)$ replacements. Thus the collective lower bound is $\Omega_\xi(B_0)$ in this range.

\subsubsection{Predetermined and adaptive lower bounds}

Absorb $U$ by conjugating $y_i$. Compress $M_e$ against $x$ or $y$ to get $M_x=(x^*\otimes I)M_e(x\otimes I)$ or $M_y$ on the opposite side. Put $f_x=\mathrm{Tr}M_x,f_y=\mathrm{Tr}M_y,f_{xy}=y^*M_xy$. In (5.3), $B_e=(q/N)(M_x-c_e\|x\|^2 I/N)$. Since $M_x^2\preceq f_x M_x$, predictable square variation is bounded by
\begin{equation}
C\beta^2\left(TI/N^2+\sum_j\int f_x M_x\,d\mu_j\right). \tag{5.6}
\end{equation}
Always $\int M_xd\mu_j=\|x\|^2 I/q$. Thus $f_x\le4$ gives variation $O(\beta^2T/N)$, proving via (5.3)--(5.4) a first adaptive budget $cp^2N/(\beta^2 k^{14})$.

For fixed effects in N the Gaussian quadratic form $f_x$ exceeds $K/n$, $K=C_Bk^2$, with probability $\le e^{-3Bk^2}$ by diagonalization. Integrating over the average design and applying Markov bounds exceptional mass by $e^{-Bk^2}$ for all groups outside prior probability $e^{-Bk^2}$. Hence (5.6) is $O(\beta^2TK/(nN))$. At $T\le cpN^2/(\beta^2k^{10})$ the moment root is $o(p/k^2)$, proving the N bound.

\textbf{Stopping rule.} Pad to $T=\lfloor c nN^2/(\beta^2 k^{14})\rfloor$. Monitor prefix sums both at observed effects and integrated against reference measures, using $U_0=C k^2T/N$. Indices range over every pair within each group.
\begin{equation}
\begin{array}{c|c}
 \text{summand}&\text{norm limit}\\
 M_x,\ M_{y_i}&U_0\\
 f_xM_x,\ f_{y_i}M_{y_i}&2KU_0/n,\ 2KU_0/p\\
 f_{xy_i}M_x,\ f_{xy_i}M_{y_j}&2K^2U_0/N
\end{array} \tag{5.7}
\end{equation}
The first row follows for reference measures by integration and for observations by Freedman with failure below $e^{-2Bk^2}$, since increments are bounded with conditional first and second moments $O(k^2/N)I$ in matrix order by $h_j\le Ck^2$, and $T/N\gg k^2$.

For the score in (5.6) before mark multiplication, stop its ordinary and phased sums at $\eta p/k^2$, and the ordinary score for $P_x$ at $\eta n$, with $\eta$ small. The latter numerator uses $\sum_i t_i(M_{y_i}-c_e\|y_i\|^2I/N)$. Until (5.7) fails the respective variations are bounded by
\[
C'_B\beta^2Tk^4/(nN)\le C'_Bcp^2/k^{10},\qquad
 C'_B\beta^2Tk^{10}/(pN)\le C'_Bcn^2/k^4
\]
by weighted Cauchy--Schwarz and $\sum|t_i|=O(k^3)$, where $C'_B$ is an adjusted constant depending only on $B$ (absorbing absolute factors and powers of $C_B$ from $K=C_Bk^2$ and $U_0=Ck^2T/N$). Increments are $O(\beta k^3)$. Include a step only if the previous prefix is good and the updated reference sums pass (5.7). This predictable stopping makes the probability of a first score violation below $e^{-2Bk^2}$ by (5.4).

\textbf{Conditional concentration.} Fix a prefix, phases and all variables except $z=x$ or $y_i$ of dimension $r=n$ or $p$. Given a good realization $z_0$ on the cutoff support, enlarge the slice to $\|z\|\le2$ and the observed third-row bounds quadratic in $z$, retaining only those with $M_{y_j}$ for $x$ and $M_x$ for $y_i$. Testing on vectors shows convexity. Single-vector replacement ensures $h_j(z)=d_j+z^*C_jz\ge c'$ throughout. On this slice
\[
\left\|\sum_j C_j(h_j(z)^{-1}-h_j(z_0)^{-1})\right\|
 \le C\beta^2 k^6(K^2U_0/N+U_0/N+T/N^2)\le C'_Bcn/k^2 .
\]
Indeed bound reciprocal changes by density changes and expand both numerators, each with total absolute weights $O(k^3)$. Overlap times compression uses the third row at $z,z_0$, explaining the cross indices. A compensation times a compression or overlap uses the first row for fixed opposite variables, tested on $z,z_0$ for overlaps. Two compensations give $T/N^2$.

At $z_0$, $\|\sum C_j/h_j\|\le C\eta r$ including the $O(k^2)$ mark for $y_i$. Hence this norm stays below $r/2$. In real coordinates $-r\|z\|^2+\sum\log h_j(z)$ has Hessian $\preceq-rI$ since gradient outer products enter negatively. The restricted posterior is symmetric. The Brascamp--Lieb variance inequality (H. J. Brascamp and E. H. Lieb, \emph{On extensions of the Brunn--Minkowski and Pr\'ekopa--Leindler theorems, including inequalities for log concave functions, and with an application to the diffusion equation}, J. Funct. Anal. \textbf{22}, 366--389, 1976, Theorem 4.1) on each linear exponential tilt bounds the second derivative of the log moment generating function by $1/r$ for unit directions. Integration gives subgaussian tails, with convex boundaries obtained by convex distance penalties. By diagonalization any fixed $H\succeq0$ satisfies $z^*Hz\le K\mathrm{Tr}H/r$ outside mass $e^{-3Bk^2}$.

Multiply by the enlarged slice mass, retaining the good-prefix indicator only on the left. Empty slices contribute zero and masses integrate to at most one by physicality. Thus for any next effect $f_x\le K/n,f_y\le K/p,f_{xy}\le K f_y/n\le K^2/N$ outside that exceptional order, first fixing $y$ for the joint bound. Integrate over the next reference law, including $h_j\le Ck^2$ for observations. Expected exceptional mass or count through first failure is at most $CTk^2e^{-3Bk^2}$ per constraint. By Markov each is below $TD^{-10}$ except with probability $e^{-2Bk^2}$. Normal terms use the first row times these thresholds and exceptions are bounded. Thus neither later row can fail first, without a union bound over $T$.

Substitution of the phased threshold in (5.3) proves the second budget. Together they give $\Omega(\max(p^2N,nN^2)su/k^{14})=\widetilde\Omega(\gamma F_0)$. At scale $pN^2/\beta^2$ the $x$-variance estimate grows as $np$ apart from logarithms while curvature needs $n^2$.

\subsubsection{Short sides}

For $a<k^{100}$ and large $D$ use a constant register with $n=1,N=p\asymp b$, $U$ identity. Keep the qubits for PPT. For promised SEP choose a full-rank separable boundary $\tau$ with $\tau^\Gamma>0$ on $2\times4$, and a supporting functional $R$ vanishing there and nonnegative on SEP. The maximally mixed $\sigma$ is interior since local basis projectors and signed real and imaginary pair superpositions span and average with positive weights to local identities. Thus $\mathrm{Tr}R\sigma>0$. The last separable point on the segment from $\sigma$ toward any PPT entangled state has both strict positivities since it precedes the endpoint.

For the $2\times4$ endpoint we use P. Horodecki's PPT entangled state and range criterion (1997, \emph{Separability criterion and inseparable mixed states with positive partial transposition}). Normalize the following matrix to trace one.
\[
\begin{pmatrix}tI&tS\\tS^*&\operatorname{diag}(c,t,t,c)+q(e_0e_3^*+e_3e_0^*)\end{pmatrix},
\quad S=\sum_{i=0}^2e_ie_{i+1}^*,\quad 0<t<1,\ c=(1+t)/2,\ q=\sqrt{1-t^2}/2 .
\]
Before and after $T_A$ the Schur complements are $cP_{(1,0,0,z)},cP_{(z,0,0,1)}$, $z=q/c$. A separable summand and its partial conjugate must belong to the respective ranges. With zero upper block the lines intersect trivially. Otherwise write $(x,wx),(x,\bar w x)$. The range equations include $wx_1=x_0,wx_2=x_1,wx_3-x_2=zwx_0,\bar w x_1=x_2,\bar w x_2=x_3$. If $x_1\ne0$ then $|w|=1$, contradicting the third equation. Otherwise $x=0$.

For $3\times3$ we use the Tiles unextendible product basis of Bennett et al. (1999, \emph{Unextendible Product Bases and Bound Entanglement}, which also introduces the Pyramid construction). Take the normalized projection onto the orthogonal complement of the five mutually orthogonal products
\[
e_0(e_0-e_1),\ (e_0-e_1)e_2,\ e_2(e_1-e_2),\ (e_1-e_2)e_0,\ {\mathbf1}{\mathbf1},
\]
with tensor signs suppressed and $\mathbf1=(1,1,1)^{\mathsf T}$. It is invariant under partial transpose and has no product in its range since any three factors on either side are independent by determinants.

On the short-side branch use $\lambda p$ full columns at $\beta=C_1\varepsilon$ without noise, inheriting (5.1) with $N=p$ and $U=\mathrm{id}$. Impose the common good event $\sum_i|t_i|\|y_i\|^2\le C\lambda p$ and $\|B_-\|\le C$, which fails with probability $e^{-\Omega(k^4)}$ by Gaussian length concentration together with the grouped-mark $\ell_1$ bound (single-copy path) or second-moment mark truncation and concentration (collective path), plus Gaussian tails for the negative-mark sum $B_-$. Controlling both the trace-compensation scalar and $B_-$ gives $p\rho\succeq(1-C\beta\lambda)\tau\otimes I-C\beta\|\sigma\|I$ and likewise $p\rho^\Gamma\succeq(1-C\beta\lambda)\tau^\Gamma\otimes I-C\beta\|\sigma^\Gamma\|I$, preserving positivity and strict PPT for SEP once $\varepsilon_0$ is chosen sufficiently small. The distance proof applies since contracting B's auxiliary factor against $B_-\succeq0$ gives product positivity of $R\otimes B_-$. As $M_e^2\preceq M_e$, conditional variance is $O(\beta^2/p)$. Thus (5.2)--(5.4) yield scales $p^2u/k^4,p^3u/k^5$, sufficient for $a<k^{100}$.

In bounded dimensions use $\rho_0=\tau,\rho_1=\tau+t(\tau-\sigma)$ with the appropriate register, qubits for unrestricted tests. Small $t=C\varepsilon$ preserves positivity and any required strict PPT, giving distance $\ge t\mathrm{Tr}R\sigma/(2\|R\|)$. Weighted Cauchy--Schwarz yields
\[
4\Delta_{\rm tr}(\rho_1^{\otimes T},\rho_0^{\otimes T})^2
 \le(1+t^2\mathrm{Tr}[(\tau-\sigma)^2\tau^{-1}])^T-1 ,
\]
giving $\Omega(u)$ uniformly over finite exceptions. The Peres--Horodecki theorem (M. Horodecki, P. Horodecki, and R. Horodecki, \emph{Separability of mixed states: necessary and sufficient conditions}, Phys. Lett. A \textbf{223}, 1--8, 1996, Theorem 3) gives PPT $=$ SEP on $2\times2,2\times3$. This proves Theorem 5.1.

\subsection{Large gaps and exact endpoints}

\textbf{Theorem 5.2.} For either unrestricted property put $\ell=\lfloor b/a\rfloor$, $R=1-1/a$, $\delta=R-\varepsilon$. Maximum distance is $R$, so $\delta<0$ costs zero. Throughout
\[
0\le\delta\le c\min\{\max(a^{-2},b^{-1}),\ell^{-1/2}\}
\]
the costs are $\Theta(\ell)$ in C and $\Theta(\ell\sqrt D)$ in A and N without logarithms. At $\delta=0$ C costs exactly three copies if and only if $\ell=1$. When $\ell=1$ and $0<\delta\le10^{-7}(2-b/a)/(b(a+1))$, C costs four for $a=2$ and three for $a\ge3$.

\subsubsection{Extremizers and stability}

For $\psi=\sum_i\sqrt{p_i}|ii'\rangle$ in Schmidt form take $v_i=\sqrt{p_i}|ii'\rangle$ with uniform index, padding to $a$. The separable state $a\mathbb EP_{v_i}=P_\psi/a+a\operatorname{Cov}(v_i)$ gives distance at most $R$. Equality requires the remainder orthogonal to $\psi$, hence $\operatorname{Var}(p_i)=0$. By convexity every unit vector in a maximizing support is maximally entangled, since its projector can be removed with weight the smallest positive eigenvalue. Write an orthonormal support basis as $(I\otimes V_j)\phi_a$ using the normalized Bell vector. Every combination satisfies $(\sum z_jV_j)^*(\sum z_jV_j)=\|z\|^2I$. Polarization yields $V_i^*V_j=\delta_{ij}I$, so joining the orthogonal ranges gives exactly
\[
(I\otimes V)(\Phi_a\otimes\tau)(I\otimes V)^*,
 \qquad V:\mathbb C^a\otimes\mathbb C^r\hookrightarrow B,\quad r\le\ell .
\]
Conversely replacing $\tau$ by $I_r$ gives a projection whose $T_A$ is bounded above by $I/a$ since $\Phi_a^{T_A}$ is swap divided by $a$. Its expectation separates these states from PPT by $R$.

Write $q=\mathrm{Tr}\rho^2$, $u_B=\mathrm{Tr}\rho_B^2$. PPT implies $\rho\preceq I\otimes\rho_B$ and symmetrically on A, by applying after partial transpose the map $X\mapsto\mathrm{Tr}(X)I-X^{\mathsf T}$ with Choi matrix $I-F\succeq0$ for swap $F$. Thus YES gives $u_B\ge q$. Endpoint NO gives $q\ge1/\ell,u_B=q/a$.

For an interior NO instance with target $\mathcal F\in\{\mathrm{SEP},\mathrm{PPT}\}$, compact convex minimax in the effect formula for trace distance gives $0\preceq E\preceq I$ with $h+t\le1/a+\delta$, where $h=\max_{\sigma\in\mathcal F}\mathrm{Tr}E\sigma,t=1-\mathrm{Tr}E\rho$. A top eigenvector has squared product overlap $\ge1/a$, so $h\ge(1-t)/a,t\le2\delta$. For $0<z<1$ and $P=1_{[1-z,1]}(E)$, mass outside is at most $2\delta/z$ and each unit direction inside has maximum Schmidt weight $\le H=h/(1-z)$. Thus $PZP\preceq HP$ for $Z=P_v\otimes I$ with $v$ Haar on A. For $X=PXP\succeq0$ average $\mathrm{Tr}XZXZ\le H\mathrm{Tr}X^2Z$ by the second Haar moment to obtain
\begin{equation}
\mathrm{Tr}X_B^2\le((a+1)H-1)\mathrm{Tr}X^2 . \tag{5.8}
\end{equation}
For $0<\delta\le1/16$ take $z=8\delta,X=P$. Cauchy--Schwarz gives $r=\operatorname{rank}P\le b((a+1)H-1)=O(\ell+D\delta)$ and $q\ge(3/4)^2/r$.

For $\delta\le c/b$ reshape an orthonormal range basis as $b\times a$ matrices $V_i$. Every unit combination satisfies $\|V^*V-I/a\|_2^2\le H-1/a=d_0=O(\delta)$. Polarization at $V_i\pm V_j,V_i\pm iV_j$ gives $\|V_i^*V_j\|_2\le2\sqrt{d_0}$ off diagonal. Hence
$r^2/b\le\mathrm{Tr}(\sum V_iV_i^*)^2\le rH+4r(r-1)d_0$,
giving $r=O(\ell)$ for small $c$.

Put $R'=\ell+D\delta$, replaced by $\ell$ when $\delta\le c/b$. If $\delta\le c/a,\delta\sqrt{R'}\le c$, take $z=1/64$ in (5.8), making its coefficient $\le.55$. Split a purification by $P,I-P$ and reshape across B versus the rest. The Schatten 4-norm triangle inequality and the Hilbert--Schmidt bound on the second piece give
$u_B^{1/4}\le(.55q)^{1/4}+\sqrt{128\delta}\le(3q/4)^{1/4}$
for small $c$ since $q\ge c_0/R'$. On the strip $R'=O(\ell)$ by $D/a^2=b/a$ or the improved bound.

Estimate each purity $p$ to $.02\max(p,c_0/R')$ with failure below $.1$. Reject if $\widehat q\ge.9c_0/R'$ and $\widehat u_B<.87\widehat q$. In C measure the average of all pair swaps on $m$ copies of $\omega$. Disjoint pairs cancel in variance, a shared index contributes $\mathrm{Tr}\omega^3\le p$, identical pairs at most one, giving $O(p/m+m^{-2})$. Thus $m=CR'$ suffices.

In N reuse one Haar basis per batch of $m$ copies in dimension $n$. Return $(n+1)J-1$ for collision fraction $J$. For basis probabilities $p_i$ put $S_j=\sum p_i^j$. Pair counting gives conditional variance $O(n^2[S_2/m^2+(S_3-S_2^2)/m])$. Haar moments give $\mathbb ES_2=(1+p)/(n+1)$ and $\mathbb ES_3=(1+3p+2\mathrm{Tr}\omega^3)/((n+1)(n+2))$, proving unbiasedness and $\mathbb E(S_3-S_2^2)\le\mathbb E\sum p_i(p_i-1/n)^2=O(p/n^2)$. With $X=\omega-I/n$ the fourth moment of $p_i-1/n$ is $(3(\mathrm{Tr}X^2)^2+6\mathrm{Tr}X^4)/[n(n+1)(n+2)(n+3)]$. Cauchy--Schwarz on $\sum(p_i-1/n)^2$ bounds variance of the conditional mean by $O(p^2)$. For $m=\lceil R'\sqrt n\rceil$ a constant number of independent batches suffices by Chebyshev. Thus the wider conditions give costs $O(R')$ and $O(R'\sqrt D)$.

\subsubsection{Lower bounds from a hidden auxiliary system}

Restrict B to $b'=a\ell$, $d=ab'\asymp D$. Test $I/d$ against $\rho_U=(I\otimes U)(\Phi_a\otimes I_\ell/\ell)(I\otimes U)^*$ for Haar $U\in SU(b')$. Put $Y=d\rho_U$, $\mathbb EY=I$. We use the logarithmic Sobolev inequality
$\operatorname{Ent}(e^f)\le(C/b')\mathbb E e^f\|\nabla f\|^2$
by the Bakry--\'Emery criterion (D. Bakry and M. \'Emery, \emph{Diffusions hypercontractives}, S\'eminaire de Probabilit\'es XIX, Lecture Notes in Math. \textbf{1123}, 177--206, 1985)~\cite{BakryEmery1985} since the real Hilbert--Schmidt metric has Ricci tensor minus one quarter of the Killing form, hence $b'/2$ times the metric. Integrating the derivative of $s^{-1}\log\mathbb E e^{sf}$ gives centered log moment bound $Cs^2\operatorname{Lip}(f)^2/b'$.

In C the squared trace norm difference of averaged powers is bounded by $\mathbb EZ^T-1$, $Z=d\mathrm{Tr}\rho_I\rho_U$, by expanding $d^T$ times squared Hilbert--Schmidt norm and using invariance. Bell contraction gives $\sqrt Z=\sqrt d\|\mathrm{Tr}_a U\|_2/(a\ell)$ of Lipschitz constant $\le\sqrt{b'}/\ell$. Since $\mathbb E\sqrt Z\le1$ and $\log Z\le2(\sqrt Z-1)$ the bound is $e^{CT^2/\ell^2}-1$, proving $\Omega(\ell)$.

For feedback we need
\begin{equation}
\log\mathbb E e^{\mathrm{Tr}H(Y-I)}\le C\mathrm{Tr}H^2/\ell
 \quad(H=H^*,\ \|H\|\le c\ell). \tag{5.9}
\end{equation}
Stack the $a$ columns of auxiliary index $j$ into $w_j$. Then $Y=a\sum P_{w_j}$, so $f=\mathrm{Tr}HY,g=\sqrt{\mathrm{Tr}H^2Y}$ satisfy $\|\nabla f\|^2\le4ag^2,\operatorname{Lip}(g)\le\sqrt a\|H\|$ by differentiation. Integrating the subgaussian tail gives $\mathbb E\exp(c\ell(g-\mathbb Eg)^2/\|H\|^2)\le2$. The entropy inequality $\mathbb E_\nu X\le K+\log\mathbb E e^X$ for relative entropy $K$ gives $\mathbb E_\nu g^2\le2\mathrm{Tr}H^2+C\|H\|^2(K+1)/\ell$. For density proportional to $e^{sf}$, $0\le s\le1$, log-Sobolev gives $K_s\le Cs^2\mathbb E_s g^2/\ell$. Absorb the $K_s$ term and integrate $K_s/s^2$ to prove (5.9). For $\bar Y=\mathbb E_\nu Y$ apply entropy duality with $H=c'\ell(\bar Y-I)(\bar Y+I)^{-1}$. Small $c'$ absorbs the quadratic term, giving
\[
\mathrm{Tr}(\sqrt{\bar Y}-I)^2\le\sum_{\lambda\in\operatorname{spec}\bar Y}
 (\lambda-1)^2/(\lambda+1)\le CK/\ell .
\]

Under the null path law $Q$ including the seed, rank-one refinement gives observed projectors $P_i$ of conditional mean $I/d$. The mixture likelihood is $L_j=\mathbb E_U W_j$, $W_j=\prod_{i\le j}\mathrm{Tr}P_iY$. For $T\le c_*\ell\sqrt d$ put $H_j=\sum_{i\le j}P_i-jI/d$. Stop at $T$ or first violation of
\[
1/2\le L_j\le2,\qquad \sum_{i,k\le j,\ i\ne k}\mathrm{Tr}P_iP_k\le\eta^2\ell^2,
 \qquad \mathrm{Tr}H_j^2\le MT .
\]
The last two violations cost at most $c_*^2/\eta^2+1/M$ under $Q$ by monotonicity and terminal mean $T(T-1)/d$ of the overlap sum, and Doob's inequality for squared martingale norm with terminal mean $\le T$.

Before stopping, the Gram matrix has off-diagonal Frobenius norm $\le\eta\ell$, so $\|H_j\|\le1+\eta\ell+c_*\ell/\sqrt d$. Posterior density $W_j/L_j$ has entropy at most $\log\mathbb E W_j^2-2\log L_j\le C(1+MT/\ell)$ by Jensen and (5.9). Indeed use $\log x\le x-1$ at large $\ell$ with test matrix $2H_j$ and small $\eta,c_*$ since $\mathrm{Tr}(Y-I)=0$. For bounded $\ell$ use $2\log x\le C_\alpha+\alpha(x-1)$ with small fixed $\alpha$, paying $O(T)=O(T/\ell)$.

The next likelihood ratio is $\mathrm{Tr}P_{j+1}\bar Y$. Square-root concavity bounds conditional squared Hellinger distance by $d^{-1}\mathrm{Tr}(\sqrt{\bar Y}-I)^2\le C(1/\ell+MT/\ell^2)/d$. Append identical dummy outcomes after stopping. Telescoping $2-2\mathbb E_Q\sqrt{L_j}$ sums these increments weighted by $\sqrt{L_j}\le\sqrt2$ before stopping. Thus $H_{\rm stop}^2\le C(c_*/\sqrt d+Mc_*^2)$. A likelihood violation costs at most $H_{\rm stop}^2/(1-1/\sqrt2)^2$ in null probability including overshoots. Full path total variation is at most $H_{\rm stop}+Q(\text{early stop})$ since lost common mass is at most the null mass of stopped prefixes. Take $M$ large then $c_*$ small to make this less than $1/3$.

\subsubsection{The three-copy criterion and the transition to four}

Average rejection effects over local unitaries. On two copies the four local symmetry sectors are scalar. Pure products force the doubly symmetric coefficient to be at most $1/3$. Pure maximally entangled inputs have masses $(1\pm1/a)/2$ on doubly symmetric and doubly antisymmetric sectors, so rejection is at most $2/3-1/(3a)$.

Let $\Pi_{S,m}$ project onto the symmetric power of system $S$. Use
$E_3=\Pi_{AB,3}-(2/3)\Pi_{A,3}\Pi_{B,3}$,
a positive contraction by range inclusion. On pure states the joint copies are symmetric, so projecting A onto symmetry already forces B symmetry. Thus rejection is $1-2h_3/3$, where $h_m$ is the symmetric probability of the A marginal. Uniform Schmidt weights give $h_3=\binom{a+2}3/a^3\le1/2$.

Put $A_0=\rho_A\otimes I,\ B_0=I\otimes\rho_B,\ w=\mathrm{Tr}\rho^3$. The 36 permutation pairs in $36\langle\Pi_{A,3}\Pi_{B,3}\rangle$ contribute
\[
\begin{aligned}
 &1+3(q+\mathrm{Tr}\rho_A^2+\mathrm{Tr}\rho_B^2)
 +2(w+\mathrm{Tr}\rho_A^3+\mathrm{Tr}\rho_B^3)
 \\ &+6\mathrm{Tr}\rho A_0B_0+6\mathrm{Tr}\rho^2(A_0+B_0)
 +2\mathrm{Tr}[(\rho^\Gamma)^3].
 \end{aligned}
\]
The first groups count identity, one-sided and equal permutations. Unequal transpositions identify one A and one B index at a common copy, yielding $A_0B_0$. A transposition paired with a cycle leaves one marginal and two joined copies. Opposite cycles reverse B indices. On PPT inputs $A_0,B_0\succeq\rho$, so for $\rho v=pv,\ p>0$, the expectations of both support inverses are $\le1/p$ by comparison to $pP_v$. Jensen on their joint spectrum for $1/(xy)$ gives $\langle A_0B_0\rangle_v\ge p^2$. Each square expectation is also at least $p^2$. Thus the sum is at least $1+9q+24w+2q^2$, using $\mathrm{Tr}[(\rho^\Gamma)^3]\ge q^2$ by Cauchy--Schwarz. As $\langle\Pi_{AB,3}\rangle=(1+3q+2w)/6$,
\[
1/3-\langle E_3\rangle\ge(10-18q+6w+2q^2)/54\ge(1-q)/27 .
\]
This proves sufficiency for $\ell=1$.

For $\ell\ge2$ restrict to $b'=2a$. Compare locally twirled third powers of $\Phi_a\otimes I_2/2$ and $I/(2a^2)$. Label the A, B and simultaneous permutation sectors by $\lambda,\mu,\nu\in\{+,0,-\}$, respectively trivial, standard and sign. Their characters on identity, transpositions and three-cycles are $(1,1,1),(2,0,-1),(1,-1,1)$. Thus $f=(1,2,1)$ are their dimensions and the tensor multiplicities $g_{\lambda\mu\nu}$ are zero or one by character multiplication. By Schur--Weyl duality and simultaneous permutation invariance both states are scalar on these triple sectors. Write $d_\lambda(n)=f_\lambda n^3 R_\lambda(1/n)$ for the unitary multiplicities obtained by taking character inner products with $n^{\#\pi}$, where
\[
6R_\pm(z)=(1\pm z)(1\pm2z),\qquad 6R_0(z)=1-z^2 .
\]
The respective probabilities are
\[
p_{\lambda\mu\nu}=\frac{d_\lambda(a)d_\nu(2)f_\mu g_{\lambda\mu\nu}}{(2a)^3},
 \qquad q_{\lambda\mu\nu}=\frac{d_\lambda(a)d_\mu(2a)f_\nu g_{\lambda\mu\nu}}{(2a^2)^3}.
\]
The second is the dimension fraction. For the first, simultaneous permutation fixes the Bell copies and acts only on the auxiliary system. Move the real symmetric A central projector through the Bell vectors to their partners. Tracing A leaves the partners and auxiliary system maximally mixed, with $\lambda,\nu$ coupled to $\mu$, giving the first fraction.

Set $x=1/a$. On nonzero sectors $p-q$ has sign $R_\nu(1/2)-R_\mu(x/2)$. Positive contributions are all $\nu=+$, totaling $1/2-R_+(x^2/2)$, and possibly $(0,-,0)$. Summing gives trace distance
\[
1/3-x^2/4-x^4/12+(1-x^2)(-1+6x-2x^2)_+/36<1/3
\]
since $11x^2-6x+1>0$. Thus the required decision gap is impossible.

Finally suppose $b<2a$. Put $l=(2-b/a)/(b(a+1)),\ c_0=10^{-7}$, and $0<\delta\le c_0l$. Use $z=l/2$ in the spectral projection $P$ preceding (5.8). It captures mass at least $1-4c_0$, and $H-1/a\le(\delta+z/a)/(1-z)<l$. With $r=\operatorname{rank}P$, Cauchy--Schwarz and (5.8) with $X=P$ give
\[
r^2/b=(\mathrm{Tr}P_B)^2/b\le\mathrm{Tr}P_B^2
 \le ((a+1)H-1)r,\qquad
 0<r\le b((a+1)H-1)<b/a+b(a+1)l=2 .
\]
Thus $P$ has rank one. Its direction $\chi$ has largest Schmidt weight at most $(1/a+\delta)/(1-2\delta)\le1/a+3\delta$ using the top eigenvalue of $E$. The leading eigenpair $(\lambda,\psi)$ of $\rho$ satisfies $\lambda\ge1-4c_0,\ \lambda(1-|\langle\psi,\chi\rangle|^2)\le4c_0$. Comparing all product effects gives $p_{\max}(\psi)<1/a+10^{-3}$. For $a\ge3$, $h_3\le(1+3p_{\max}+2p_{\max}^2)/6<0.39$, sufficient even after multiplying rejection by $\lambda^3$.

For $a=2$ choose a pure NO with unequal weights $p,1-p$ sufficiently near equality by continuity. Their doubly symmetric mass $1-2p(1-p)>1/2$ forces rejection below $2/3$ for any three-copy test since the twirled effect is scalar there with coefficient $\le1/3$ by pure products. Instead use $E_3$ with probability $999/1000$ and $\Pi_{AB,4}-\Pi_{A,4}\Pi_{B,4}$ otherwise. The latter is bounded by $I-\Pi_{A,4}$ since within joint symmetry A symmetry forces B symmetry. Its expectation is at most $1-\lambda_{\max}(\rho_A)^4\le4(1-q)$ on PPT, absorbed by the slack above. At equal weights $h_4=5/16$, so rejection exceeds $2/3$ by $1/48000$. For weights $1/2\pm x$, summing symmetric monomials gives $h_3=1/2+2x^2,\ h_4=5/16+(5/2)x^2+x^4$. Since $|x|<10^{-3}$ for $\psi$ and $\rho^{\otimes4}\succeq\lambda^4 P_\psi^{\otimes4}$, rejection loses at most $3\cdot10^{-6}+16c_0<1/48000$. This proves Theorem 5.2.

\subsubsection{Interior bounds}

For all $0<\varepsilon<R$ put
\[
p=1+\frac{\log b}{\log a}=\frac{\log D}{\log a},\qquad
 L_\delta=C_*L/\delta .
\]
There are absolute constants $c,C_*,K>0$ such that both unrestricted targets satisfy
\[
\displaystyle
 T_{\rm C}\ge c\,\frac{Db\,\delta^{19}}{p^9},\qquad
 T_{\rm A}\ge c\,\frac{D^2\max(a,b/a)}{L_\delta^K},\qquad
 T_{\rm N}\ge c\,\frac{D^2 b}{L_\delta^K}.
\]
In each construction the YES states are separable and the NO states are far from PPT. When $\varepsilon$ and $\delta$ are bounded below by positive constants the following table uses the convention of Theorem 5.1, with constants allowed to depend on the two margins.

\begin{center}
\small
\begin{tabular}{@{}lrrr@{}}
\toprule
Target & C & N & A \\
\midrule
SEP & $Db$ & $D^2b$ & $[D^2\max(a,b/a),D^2b]$ \\
PPT & $[Db,D^2]$ & $[D^2b,D^3]$ & $[D^2\max(a,b/a),D^2b]$ \\
\bottomrule
\end{tabular}
\end{center}

The upper bounds follow from Theorem 5.1 by monotonicity in the gap. Use that theorem wherever it is stronger. For fixed $a$ both rows give $b^2,b^3,b^3$ up to powers of $L$. If $b\le a^B$ for fixed $B$, then $p\le1+B$ and the collective SEP cost is $\Theta_B(ab^2)$ without logarithmic losses, with constants also depending on the margins. The endpoint strip in Theorem 5.2 is sufficient. A matching formula for all joint scalings remains open.

We first establish the single-copy bounds by differentiating a path of states. The last subsection proves the stated collective bound by a separate construction.

\subsubsection{Interior lower bounds by Gaussian interpolation}

\textbf{Interpolation.} In this construction put $P=L_\delta$, $k=\lceil40L\rceil$. Use $s=\lceil CP\rceil$ when $a\ge P^{A_0}$ and $s=a$ otherwise, with $A_0$ a sufficiently large absolute exponent. We write $Q$ for bounds by fixed powers of $P$ that may increase from line to line. In particular $s$, $k$, and $1/\delta$ are at most such powers. The register matrix is
\[
J(x,y)=xI/s^2+y(I+s\Phi_s)/(s(s+1)).
\]
Its trace is $x+y$. Both basis rays are separable, since the second is the average of $P_z\otimes\bar P_z$ over unit vectors. In each group move $n$ principal columns along $\xi(t)=(1-(s+1)t,(s+1)t)$ for $0\le t\le1$. Then $J(\xi(t))=(1-t)I/s^2+t\Phi_s$ is positive throughout.

Add one compensating column per point of a tensor grid of $k+1$ Chebyshev--Lobatto points on each axis of $[h,1]^2$, multiplied by $R_0$, where
\[
h=ck^{-4},\qquad R_0=Ck^{12}(s+1)^2/\delta,\qquad
 n=\lceil300(k+1)^2R_0/\delta\rceil .
\]
We construct a path preserving the sums over each group of every mixed monomial of total degree $2$ through $k$, and the trace of each individual column.

Here are details of the interpolation bound needed for this path. Use polynomials of degree at most $k$ in each variable in unit coordinates. The one-variable cardinal functions on the original interval are bounded by two. Indeed at angles $j\pi/k$ the cosine basis of orders $0,\ldots,k$ is orthogonal under half weights at both endpoints and unit weights elsewhere. Its squared lengths are $k$ at orders $0,k$ and $k/2$ otherwise, so the expansion of any cardinal function has absolute coefficient sum at most two. Tensor interpolation thus costs at most $4(k+1)^2$ on $[h,1]^2$. Suppose the rescaled nodes each move by at most $h/2$ in each coordinate. On $[0,1+h]^2$ the coordinate derivatives are bounded by $2k^2$ times the supremum there, by Markov's polynomial inequality. Clamping to $[h,1]^2$ and comparing original with moved values therefore costs at most $Ck^2 h$ times this supremum at each evaluation. The total error factor is at most $Ck^4 h<1/2$ for small $c$. Absorption proves the interpolation bound $Ck^2$ from the new nodal values, and injectivity implies invertibility by the dimension count.

Represent $f\mapsto f(\xi(t)/R_0)-f(0)$ by weights $\alpha_i$ on the moving unit grid. Iterating the derivative bound in the finite Taylor expansion at zero bounds this difference by $(\exp(2k^2(2s+1)/R_0)-1)\|f\|_\infty$ on the enlarged square, even for a negative first coordinate. The interpolation estimate gives $\sum_i|\alpha_i|\le Ck^4(s+1)/R_0$. Set the physical grid velocities to
\[
\dot y_i=-\dot x_i=-n(s+1)\alpha_i .
\]
The weights depend smoothly on the nodes as long as the interpolation matrix is invertible. The speed in unit coordinates is bounded by $C n k^4(s+1)^2/R_0^2\le C' k^6(s+1)^2/(\delta R_0)<h/2$ on increasing the constant in $R_0$. Thus the solution continues to time one with positive coordinates. For a physical monomial $m_0$ of degree $2$ through $k$, use $f(z)=(\partial_y-\partial_x)m_0(R_0 z)$, with derivatives in physical coordinates. Since $f(0)=0$, the grid derivative of the monomial sum cancels the principal derivative exactly. All traces are constant, and the compensating traces sum to at most $2(k+1)^2R_0\le n\delta/100$ per group. Column counts per group, coordinates and velocities are bounded by $Q$.

\textbf{States and separation.} Take independent complex Gaussian matrices $Y_i$ of size $b\times s$ with entry variance $1/b$. In the regime $a\ge P^{A_0}$ use independent $a\times s$ Gaussian matrices $X_g$ of entry variance $1/a$, one per group and shared by its columns. Otherwise set $X_g=I_a$. Let $d'=D$ in the random-$X$ regime and $d'=b$ in the fixed-$X$ regime. Take
\[
M=n\left\lfloor\frac{d'}{n P^{A_2}}\right\rfloor,\qquad
 w=(1-\delta/4)/M,\qquad \mathcal C(Z)=Z-I\mathrm{Tr}(Z)/D .
\]
Here $M$ counts the principal columns and $A_2$ is an absolute constant chosen large after the interpolation parameters. The state, with the sum running over both kinds of columns, is
\[
\rho_t=I/D+w\sum_i\mathcal C[(X_{g(i)}\otimes Y_i)J_i(t)(X_{g(i)}\otimes Y_i)^*].
\]
We may assume $b>P^{A_3}$ for an arbitrarily large fixed exponent $A_3$ chosen after the polynomial losses below. Indeed if $b\le P^{A_3}$, then $D^2b\le P^{5A_3}$, so a single required copy suffices for both claimed single-copy lower bounds on increasing $K$. Both promises are nonempty. In particular $M\asymp d'/P^{A_2}$ and the total number of columns is $O(M)$.

Let $\theta=\delta/10^4$. Whenever the operator norms of all factors are at most $1+\theta$, the total uncentered added trace is at most
$(1-\delta/4)(1+\delta/100)(1+\theta)^4\le1-\delta/8$.
Thus throughout the path $\rho_t\succeq\delta I/(8D)$, and initially it is separable. Use $I/D$ outside these norm balls. The Gram errors $\|X_g^*X_g-I\|,\|Y_i^*Y_i-I\|$ are at most $\theta/2$ except with probability $e^{-\Omega(L^4)}$. Indeed a fixed unit vector has squared image norm the average of $r$ mean-one exponentials for row count $r$, giving a tail $2e^{-cr\theta^2}$ by exponential Markov. A $1/4$-net of size at most $9^{2s}$ controls the Gram norm within a factor two. The row assumptions absorb the nets and all column counts. This argument also applies to the concatenations used below when the number of columns is small compared with $r\theta^2$.

If $X_g=I_a$, the concatenation of the principal $Y_i$ is within $\theta$ of an isometry in operator norm, by the same estimate and polar decomposition since $Ms\ll b\theta^2$. Its isometric blocks define $M$ orthogonal Bell vectors, whose span projection captures at least $(1-\delta/4)(1-\theta)^2$ on $\rho_1$. The projection has PPT expectation at most $1/a$ by the extremizer argument of Appendix~\ref{app:bipartite}. This proves distance greater than $R-\delta$.

For random $X$ put $v_i=(X_{g(i)}\otimes Y_i)\phi_s$ for principal columns, $S=\sum_i P_{v_i}$ and $G=(v_i^*v_j)_{ij}$. The diagonal entries of $G$ are within $5\theta$ of one. The expectation of the off-diagonal squared Hilbert--Schmidt norm divided by $M$ is $O(M/D+n/b)$. Indeed different groups give independent vectors with second moment $I/D$. Within a group, conditional on $X_g$, the second moment is $X_gX_g^*\otimes I/(sb)$, whose squared Hilbert--Schmidt norm is $\mathrm{Tr}[(X_g^*X_g)^2]/(s^2 b)$ with expectation $O(1/b)$ by Gaussian fourth moments. Since $M/D+n/b$ can be taken arbitrarily small compared with $\delta^2$, Markov and Cauchy--Schwarz give $\sum_j|\lambda_j(G)-1|\le M\delta/20$ with probability at least $.99$. Thus $\mathrm{Tr}[S\min(S,I)]\ge M(1-\delta/10)$, by $\lambda\min(\lambda,1)\ge1-2|\lambda-1|$ for $\lambda\ge0$.

Now fix $X_g$ and independently restrict each $Y_i$ to its norm ball. With $F_s$ the swap, the independent summands of $S^{T_A}$ are
\[
Z_i=(\bar X_g\otimes Y_i)(F_s/s)(\bar X_g\otimes Y_i)^* .
\]
Their norms are at most $2/s$. Unitary invariance gives $0\preceq\mathbb E Z_i\preceq C\bar X_g X_g^{\mathsf T}\otimes I/(sb)$. The same upper bound holds for $\mathbb E Z_i^2$ by bounding the middle Gram matrix in the square by $CI$ and using $\mathbb E Y_iY_i^*\preceq CsI/b$. A pair of sphere nets for the concatenated $X_g$ gives $\|\sum_g X_gX_g^*\|\le C(1+Ms/(na))$ with high probability. Thus both the summed mean norm and the variance norm are bounded by $v=C(n/(sb)+M/D)$. Matrix Bernstein gives with probability at least $.99$
\[
\|S^{T_A}\|\le v+C\sqrt{vL}+CL/s\le\delta/4 ,
\]
by the choices of $s$, $A_2$ and the lower bound on $b$. The cost of removing the norm restrictions is negligible. For every PPT state $\sigma$, $\mathrm{Tr}[\min(S,I)\sigma]\le\mathrm{Tr}(S^{T_A}\sigma^{T_A})\le\delta/4$, whereas the effect captures at least $(1-\delta/4)(1-\delta/10)$ on $\rho_1$. This again gives distance greater than $R-\delta$.

\textbf{Comparison along the path.} To apply the grouped Gaussian calculation leading to (7.4) in Appendix~\ref{app:multipartite}, as proved in Appendix~\ref{app:bipartite} above, put $g_i=\sum_{j=1}^s |j\rangle\otimes Y_i|j\rangle$. It has $sb$ coordinates of variance $1/b$, so the integration-by-parts parameter is $P_*=b$. Conditional on $X=X_g$, the maps on $g_i g_i^*$ for the registers $I/s^2,\Phi_s$, before centering, are respectively
\[
L_0(Z)=XX^*\otimes\mathrm{Tr}_s Z/s^2,\qquad
 L_1(Z)=(X\otimes I)Z(X\otimes I)^*/s .
\]
In particular $L_0(I)=L_1(I)=XX^*\otimes I_b/s$. Write $J_i=c_{i0}I/s^2+c_{i1}\Phi_s$, with $c_{i0}=x_i+y_i/(s+1)$ and $c_{i1}=s y_i/(s+1)$. The coefficients and their derivatives are bounded by $Q$. Use $\mathcal D_v$ for the derivatives in $\mathcal C L_v$, and set $D_i=c_{i0}\mathcal D_0+c_{i1}\mathcal D_1$, leaving $w$ outside these operators. At order one
\[
\mathrm{Tr}(\dot D_i F)
 =dF\big[\mathcal C(\dot c_{i0} L_0(I)+\dot c_{i1}L_1(I))\big]=0 ,
\]
because $\dot c_{i0}+\dot c_{i1}=\partial_t(x_i+y_i)=0$ for each column. This handles the linear trace separately from the higher moment conditions. For $2\le j<k$,
\[
\sum_{i\in g}\mathrm{Tr}(\dot D_iD_i^{j-1})
 =j^{-1}\partial^{\rm coeff}\mathrm{Tr}\sum_{i\in g}D_i^j=0
\]
by cyclicity and matching of the degree-$j$ mixed monomials. Consequently the remaining derivative is the sum over columns of
\[
w^k b^{1-k}\mathbb E\chi\,g_i^*(\dot D_iD_i^{k-1}F)g_i
\]
up to negligible errors. Here $F$ denotes the acceptance probability at the state. The simultaneous cutoff of Appendix~\ref{app:bipartite} can be one for Gram errors at most $\theta/2$ and supported where they are at most $\theta$. In the present comparison we take $T\le D^4$. All parameters and inverse density bounds are polynomial in $D$ in the nontrivial range $b>P^{A_3}$. Hence even direct differentiation of order $O(k)$ costs $e^{O(L^2)}$ including coordinate sums, absorbed by the shell probability $e^{-\Omega(L^4)}$.

For completeness, the collective estimate from this path follows by expanding a chain into its two maps at each position. Before applying the maps the inserted tensor for endpoints $g_i$ is
\[
\sum_{r_0,\ldots,r_k}\overline{(g_i)_{r_0}}(g_i)_{r_k}
             \bigotimes_{j=1}^k E_{r_j r_{j-1}} .
\]
Its Hilbert--Schmidt norm is $\|g_i\|^2(sb)^{(k-1)/2}$ by orthogonality. Since $\|g_i\|^2\le Cs$ and the centered maps have Hilbert--Schmidt operator norms bounded by $Q$, the norm after insertion is at most $Q^k b^{(k-1)/2}$. In differentiating $\Omega=\rho_t^{\otimes T}$, each ordered assignment to distinct slots uses $\rho_t$ in every untouched slot. For the sum $Y$ of these insertions and an effect $E$, Cauchy--Schwarz gives $|\mathrm{Tr}EY|^2\le\mathrm{Tr}(Y^*\Omega^{-1}Y)$ since $\mathrm{Tr}(\Omega E^2)\le1$. Different slot sets are orthogonal in this form by tracelessness in an unmatched slot. Each set has at most $k!$ orderings and the inverse costs at most $(8D/\delta)^k$ in the squared norm. Multiplying by $\sqrt{\binom Tk}\,k!(8D/\delta)^{k/2}$, the coefficient $w^kb^{1-k}$ and the number of columns bounds the total by
\[
D^{O(1)}\left[\frac{Q\sqrt{Ta}}{M}\right]^k
\]
apart from negligible errors. This gives a collective budget $M^2/(aQ')$ for a sufficiently large fixed power $Q'$ of $P$. We will remove the resulting dimension logarithms by changing the collective prior below.

\textbf{Single-copy scores.} For an observed rank-one effect write $p_e=\mathrm{Tr}(P_e\rho_t)$, so the outcome law at that history is $D p_e\,d\mu_j(e)$ with $\int P_e\,d\mu_j=I/D$. For either map $L_v$ define its centered score before the coefficient and weight by
\[
A_{v,e}=U_{v,e}-V_{v,e},\qquad
 U_{v,e}=\frac{L_v^*(P_e)}{p_e},\qquad
 V_{v,e}=\frac{L_v^*(I)}{D p_e} .
\]
Both unsigned terms are positive. Conditional on all latent variables and the past, completeness gives
\[
\mathbb E_{j-1}U_{v,e}=\mathbb E_{j-1}V_{v,e}
 =L_v^*(I)\preceq QI .
\]
Indeed the denominators cancel against the measurement density. These identities hold for every conditional choice of POVM. The maps give $\|L_v^*(P_e)\|\le Q\|(X^*\otimes I)e\|^2$, as follows by taking a partial trace of the compressed rank-one operator for $L_0$ and using that operator itself for $L_1$. Both $L_v^*(I)$ have norm at most $Q$. With $p_e\ge\delta/(8D)$, the unsigned terms thus have norm at most $Qb$ on $\|(X^*\otimes I)e\|^2\le Q/a$. The corresponding maps for $X_g$ in any column use the same formulas with the sides interchanged and the other factor $Y_i$ held fixed. The score in the shared variable is the weighted sum over its group.

\textbf{An unconditional adaptive bound.} First impose no overlap conditions at all. On the cutoff support $\|(X^*\otimes I)e\|^2\le(1+\theta)^2$ for every possible outcome and history. Consequently
\[
\|U_{v,e}\|,\|V_{v,e}\|\le QD,\qquad
 \mathbb E_{j-1}A_{v,e}^2
 \preceq2\mathbb E_{j-1}(U_{v,e}^2+V_{v,e}^2)
 \preceq Q'D I .
\]
The first matrix inequality follows from $(U+V)^2\succeq0$ and the second from $U^2\preceq\|U\|U$ and the equal conditional means, likewise for $V$. Applying (5.4) in dimension $sb$ with jump $QD$ and summed variation at most $Q'DT$ gives
\[
\left(\mathbb E\left\|\sum_{j\le T}z_j A_{v,e_j}\right\|^k\right)^{1/k}
 \le Q''(\sqrt{DT}+D)
\]
uniformly in the latent variables on the support. Here and below powers of $k$ are included in the polynomial bounds. The phase expansion of the chain uses the same phases for both maps. Submultiplicativity and H\"older with $k$ factors bound each ordered product by the product of its moment roots without any independence requirement between factors. Since $w\le1/M$, $\|g_i\|^2\le Cs$ and the $2^k$ coefficient products cost at most $Q^k$, the absolute derivative summed over columns is at most
\[
D^{O(1)}
 \left[\frac{Q(\sqrt{DT}+D)}{bM}\right]^k
 =D^{O(1)}
 \left[\frac{Q(\sqrt{aT/b}+a)}{M}\right]^k
\]
up to negligible error. In the random-$X$ regime take
\[
T\le\frac{b^2 M^2}{D Q'}=\frac{(b/a)M^2}{Q'} .
\]
Choose $Q'$ a sufficiently large power of $P$. The first part of the bracket is then as small as desired. The second is $Qa/M\le C QP^{A_2}/b$, also as small as desired by the choice of $A_3$. Equivalently, if $M$ were too small compared with $Qa$, then $b$ would be polynomially bounded in $P$ and the one-copy bound would apply. Since $k\ge40L$, integration over $[0,1]$ gives $o(1)$ in the decision gap. This proves the $b/a$ term for arbitrary feedback, using only conditional moments at the current history.

If $X=I_a$, the bound $\|(X^*\otimes I)e\|^2\le Q/a$ holds automatically since $a=s\le P^{A_0}$. Replace $D$ by $b$ in the jump and per-step second moment bounds. The chain now costs
\[
D^{O(1)}\left[\frac{Q(\sqrt{T/b}+1)}{M}\right]^k .
\]
This proves the budget $bM^2/Q'$ in both single-copy models for fixed $X$.

\textbf{Controlling overlaps for random $X$.} It remains to prove the budgets $bM^2/Q'$ in N and $aM^2/Q'$ in A. In N only the first bound below is needed. For feedback we use all three, for every column with its own group. Set $H_0=C s L^4$ here with a sufficiently large constant, and call an effect good when
\[
\|(X_g^*\otimes I)e\|^2\le H_0/a,\qquad
 \|(I\otimes Y_i^*)e\|^2\le H_0/b,\qquad
 \|(X_g^*\otimes Y_i^*)e\|^2\le H_0^2/D .
\]
These thresholds are fixed before choosing the copy budget. For a fixed unit vector $e$, the first squared norm is a positive quadratic form in the entries of $X_g$ with trace $s$. Diagonalization and the exponential tail of a squared complex Gaussian coordinate give failure $e^{-\Omega(L^4)}$ under the prior, even after a union bound over coordinates and groups. Integrating against each predetermined reference law preserves this estimate. Multiplication by $D p_e\le D$ bounds the observed failure probability on the physical support. For feedback we prove the corresponding assertion below, since the effect can depend on the previous record.

We detail the stopping argument for the two designs. Fix a path time. Given the parameters and history, let $\pi_j$ be the conditional probability that the next effect fails a required bound. Stop before a step if $\pi_j>\eta=e^{-cL^4}$ for a small fixed $c>0$. Stop after the step if a bad effect was observed or a sum described next exceeds its threshold. For each column and each map, monitor the ordinary and phased sums of $A_{v,e}$ for $Y_i$, and the ordinary sums for the corresponding $X_g$ derivatives in A. Also monitor sums of each unsigned term for both variables in A. Use all prefixes. For a variable with row count $r=b$ or $a$, the signed sums have threshold
\[
Q_1(\sqrt{rT}+r),
\]
and the unsigned sums have threshold $Q_1(T+\sqrt{rT}+r)$, with a fixed polynomial $Q_1$ chosen below. For the $X_g$ scores we monitor the individual maps per column, so summing over a group will cost only a polynomial factor.

On included steps truncate bad increments to zero and center conditionally. On good effects each unsigned term has norm $\le Qr$ and its conditional mean after truncation is $\preceq QI$. Its conditional square is therefore $\preceq Qr I$ after enlarging $Q$. The same jump and second moment orders hold after centering, for signed differences and for phased sums by boundedness of the phases. For the signed sums the change of conditional mean due to truncation is bounded by $QD\eta$ per included step, since the unconditional jump bound is $QD$. For the unsigned sums simply restore their means of size at most $QT$ in total. Inclusion before observing the next effect is predictable. Thus (5.4), with tail parameter a sufficiently large multiple of $L^4$, proves that the probability of a first sum violation on good observations is $e^{-\Omega(L^4)}$ after taking a union bound over the polynomially many sums. The term $QDT\eta$ is negligible. In N the integrated fixed-effect estimate already bounds $\mathbb E[\mathbf1_{\rm active}\pi_j]$ on the support, where the indicator refers to a prefix before the next prediction check. Markov's inequality and $T\le D^4$ control both prediction and observation failures.

\textbf{Conditional overlap estimates for feedback.} Assume $T\le aM^2/Q'$ with $Q'$ a sufficiently large power of $P$. For a fixed prefix before any violation, fix the record, the phases, and all Gaussian matrices except one, denoted by $Z$ with $r$ rows. If there is a realization $Z_0$ on the cutoff support with this good prefix, enlarge its allowed set to the operator norm ball $\|Z\|\le1+\theta$ intersected with all recorded overlap constraints involving $Z$. Each is a norm bound on a linear or conjugate-linear function of $Z$, so this slice is convex and symmetric in the real coordinates. Drop the Gram, prediction and sum constraints on the slice. Throughout it the other factors remain in their norm balls and $p_e(Z)\ge\delta/(8D)$ for every effect.

For a recorded effect $e_j$ the probability has the form $p_j(Z)=d_j+\langle z,C_j z\rangle$, where $z$ vectorizes $Z$ and $C_j$ is Hermitian. Indeed the affected columns enter through the maps above or their side-interchanged versions. On the slice each affected unweighted contribution before centering is $O(Q/D)$ by the joint overlap bound and $\|J_i\|\le Q$. Its trace correction is also $O(Q/D)$ by the norm balls. The change affects at most the columns of one group, whose size is bounded by $Q$. It follows that
\[
\left|\frac{p_j(Z_0)}{p_j(Z)}-1\right|\le Q/M .
\]
At $Z_0$, $C_j/p_j(Z_0)$ is a sum of the signed scores with coefficients $w c_{iv}$. On changing denominators, dominate each signed difference in both orders by its two unsigned terms and take the absolute coefficient bounds. The monitored prefix sums therefore imply, uniformly on the enlarged slice,
\[
\left\|\sum_j C_j/p_j(Z)\right\|
 \le\frac{Q}{M}\left\{\sqrt{rT}+r+\frac{T+\sqrt{rT}+r}{M}\right\}
 \le r/2 .
\]
For the last inequality use $r\ge a$, $T\le aM^2/Q'$ and $M$ larger than any fixed polynomial required here. All constants in the sum thresholds and the overlap tests were chosen before $Q'$ and $A_3$.

The density in this variable, prior times prefix likelihood on the enlarged slice, is proportional to
\[
\exp\left(-r\|z\|^2+\sum_j\log p_j(Z)\right).
\]
Its logarithm has real Hessian $\preceq-rI$. In fact the quadratic parts contribute twice the real representation of the last matrix sum, and the outer products of gradients enter with negative signs. This density is even. As in Appendix~\ref{app:bipartite} the Brascamp--Lieb variance inequality on each linear tilt bounds the second derivative of the log moment generating function of a real unit linear functional by $1/r$. One can impose the convex restriction by convex distance penalties or by the convex-domain form of the inequality. Integration from zero, using symmetry, gives tail $2e^{-rt^2/2}$ at level $t$. Thus for a positive quadratic form of trace $\tau$ in the complex coordinates, diagonalizing and bounding real and imaginary parts of each coordinate gives an upper bound $C'\tau L^4/r$ outside mass $e^{-c'L^4}$. The exponent constant can be made large by increasing $C'$.

For a fixed next effect the two individual forms have trace $s$. With $Y_i$ fixed and satisfying its next individual bound, the joint form in $X_g$ has trace $s\|(I\otimes Y_i^*)e\|^2\le sH_0/b$. First charge failure of the individual bounds, then apply the joint estimate in $X_g$ with this trace. The chosen thresholds follow. To justify this procedure for the actual prefix event, multiply each normalized slice bound by the enlarged slice mass. On the left keep only the original good-prefix indicator and the cutoff support. Slices with no such realization contribute zero. On the right integrate the enlarged masses against the other variables, the phases and the prefix reference law. Their integral is at most one because the enlarged slices consist of physical states and the unrestricted prefix likelihood integrates to one for each such state. The next reference law depends only on the fixed history, so the same reasoning allows integration over that law before the history is averaged. The observed density costs at most $D$. After summing over columns this gives $\mathbb E[\mathbf1_{\rm active}\pi_j]\le e^{-c''L^4}$ on the support, for $c''>c$. Markov at $\eta$ and the union bound over $T\le D^4$ now control predicted and observed failures. Together with the stopped sum bounds, the total exception probability is $e^{-\Omega(L^4)}$.

\textbf{Conclusion for single copies.} Outside these exceptions the phased sums for $Y_i$ cost at most $Q(\sqrt{bT}+b)$. On exceptions the crude cost $(QDT)^k$ times the polynomial contraction factors is $e^{O(L^2)}$, absorbed by the failure probability. Inserting the good bound in the grouped derivative as before gives
\[
D^{O(1)}\left[\frac{Q(\sqrt{T/b}+1)}{M}\right]^k+o(1),
\]
uniformly along the path. The bracket is sufficiently small for $T\le bM^2/Q'$ in N and $T\le aM^2/Q'$ in A. Integrating and conditioning the two endpoints on their promises changes the $o(1)$ decision gap by less than $.05$, which excludes a test with gap $1/3$.

For random $X$ the two independent estimates for feedback apply to the same path, so the larger budget is available. Up to fixed powers of $P$, the budgets in C, N and A are respectively $M^2/a$, $bM^2$ and $\max(a,b/a)M^2$. Here $M\asymp D/P^{A_2}$. For fixed $X=I_a$ the collective budget is $M^2/a$ and the budget for each single-copy model is $bM^2$, with $M\asymp b/P^{A_2}$ and $a\le P^{A_0}$. The missing factor $a^2$ in $M^2$ is then at most $P^{2A_0}$. The exponent $A_3$ can be fixed last, since all lower requirements on $b$ or $M$ are by fixed powers of $P$ and $M\gtrsim b/P^{A_2}$ once whole groups fit. Taking a common absolute $K$ large enough for these powers and the case $b\le P^{A_3}$ proves
\[
T_{\rm A}\ge c\,D^2\max(a,b/a)/L_\delta^K,\qquad
 T_{\rm N}\ge c\,D^2b/L_\delta^K .
\]

\subsubsection{A collective interior bound without extra logarithmic losses}

We prove, for every $0<\varepsilon<R$ and either unrestricted target,
\[
T_{\rm C}\ge c\,Db\,\delta^{19}/p^9,\qquad
 \delta=1-1/a-\varepsilon,\qquad p=\frac{\log D}{\log a}.
\]
The construction uses independent local isometries with orthogonal blocks. Their overlaps will supply the small factor needed to sum the replacement errors even when the matching order stays bounded.

\textbf{Parameters.} It suffices to treat $Db\,\delta^{19}/p^9$ larger than a sufficiently large absolute constant. Otherwise the claim follows from the one-copy lower bound, since a product state and a maximally entangled state belong to opposite promises. In particular $D$ can be taken large and $\delta\ge D^{-2/19}$ since $Db\le D^2$. In this proof choose fresh parameters
\[
\begin{aligned}
 s&=\min(a,\lceil C_0/\delta\rceil),&
 n&=\lfloor a/s\rfloor,& m&=\lfloor b/s\rfloor,\\
 d_0&=nms^2,& M&=\lfloor c_0\delta^2 nm\rfloor,&
 k&=\left\lceil C_1\frac{\log(2D)}{\log(2n)}\right\rceil,\qquad
 R_0=C_2 k^4s^2/\delta .
\end{aligned}
\]
The constants $C_0,C_1,C_2$ are sufficiently large and $c_0$ is sufficiently small, all absolute. Work on local subspaces of dimensions $ns$ and $ms$ and extend states by zero at the end. Since $a/(2s)\le n\le a/s$ and $b/(2s)\le m\le b/s$, we have $d_0\asymp D$, $m\gtrsim\delta\sqrt D$ and $M\asymp\delta^2D/s^2\gtrsim\delta^4 D$. The last quantity grows polynomially, justifying the floor. Also $k=O(L)$ and
\[
\frac{\delta M}{R_0}\gtrsim\frac{D\delta^8}{L^4}
 \ge\frac{D^{3/19}}{L^4},\qquad
 m\delta^2\gtrsim\sqrt D\,\delta^3\ge D^{7/38}.
\]
These uniform bounds will absorb all polynomial union bounds. The relation $a<2ns$ gives
\[
k\le C p\,\frac{\log a}{\log(2n)}
 \le C p\left(1+\frac{\log s}{\log(2n)}\right)
 \le C p\log(C/\delta).
\]

\textbf{Two laws for one register.} Use again
\[
J(x,y)=xI/s^2+y(I+s\Phi_s)/(s(s+1)),\qquad
 \xi_{\rm Y}=(1,0),\qquad \xi_{\rm N}=(-s,s+1).
\]
Thus $\mathrm{Tr}J=x+y$, $J(\xi_{\rm Y})=I/s^2$ and $J(\xi_{\rm N})=\Phi_s$. On the square $K_0=[0,R_0]^2$ the register lies in the separable cone by the Haar representation of its two basis rays.

Consider the real polynomials $f$ of total degree at most $k$ whose homogeneous linear part is a multiple of $x+y$. Give this finite-dimensional space the supremum norm on $K_0$. The functional $\Lambda(f)=f(\xi_{\rm N})-f(\xi_{\rm Y})$ kills constants and the allowed linear part. Markov's polynomial inequality on an interval of length $R_0$ bounds a coordinate derivative by $2k^2/R_0$ times the supremum. Iterating in the two coordinates gives
\[
\|\partial_x^u\partial_y^v f\|_\infty
 \le(2k^2/R_0)^{u+v}\|f\|_\infty .
\]
Use the finite Taylor expansion at the origin, valid also at $\xi_{\rm N}$ outside the square. Since the two points have coordinate absolute sums at most $2s+1$, the terms of degree at least two yield
\[
\|\Lambda\|\le2\sum_{j\ge2}
      \frac{(2k^2(2s+1)/R_0)^j}{j!}
 \le C k^4s^2/R_0^2 .
\]

The dual unit ball is the convex hull of the two signs of all point evaluations on $K_0$. Indeed this hull is compact in finite dimension and its polar is exactly the original unit ball, so separation gives the assertion. Representing $\Lambda$ by such a finite convex combination times its norm gives a finite signed measure $\lambda=\lambda^+-\lambda^-$ supported on $K_0$, with $\int f\,d\lambda=\Lambda(f)$. Since $\Lambda(1)=0$, the two masses are equal to some $h\le Ck^4s^2/R_0^2$. With $\delta_\xi$ denoting a point mass, define
\[
\mu_{\rm Y}=\frac{\delta_{\xi_{\rm Y}}+\lambda^+}{1+h},\qquad
 \mu_{\rm N}=\frac{\delta_{\xi_{\rm N}}+\lambda^-}{1+h}.
\]
The defining identity for $\lambda$ makes the two laws agree on every mixed monomial of degrees $2,\ldots,k$ and on the linear trace $x+y$. Call the point-mass component principal and the other component compensating, retaining this label in the sampling. Under either law the probability of a compensating column is at most $h$ and its unconditional contribution to expected trace is at most $2R_0h\le\delta/10^4$, on choosing $C_2$ sufficiently large.

\textbf{Orthogonal local blocks.} For each column independently draw Haar unit vectors $u_j\in\mathbb C^n$ and $w_l\in\mathbb C^m$, $1\le j,l\le s$, independent also of one another and of the register. Draw an independent uniform permutation $\pi$ of $\{1,\ldots,s\}$. Define the local isometries
\[
U|j\rangle=|j\rangle\otimes u_j,\qquad
 W|j\rangle=|\pi(j)\rangle\otimes w_{\pi(j)} .
\]
Write $A=(U\otimes W)J(x,y)(U\otimes W)^*$ and $V=A-\mathrm{Tr}(A)I/d_0$. For $I/s^2$ the mean of the embedded register is $I/d_0$. For $\Phi_s$ the independent phases kill off-diagonal Bell terms, and the permutation sends the second block paired with a given first block uniformly over all $s$ choices. Each block direction has mean projector equal to the local identity divided by its dimension. Hence
\[
\mathbb E[A\mid x,y]=(x+y)I/d_0,\qquad \mathbb E[V\mid x,y]=0 .
\]
For fixed isometries $V$ is linear in the two coordinates. For $2\le j\le k$ the tensor $V^{\otimes j}$ is homogeneous of degree $j$, so its two expectations agree by moment matching. The conditional mean just computed gives equality for $j=1$ as well.

\textbf{Physicality in every replacement.} Draw $M$ independent columns and put
\[
\rho=I/d_0+\alpha\sum_{i=1}^M V_i,\qquad
 \alpha=(1-\delta/4)/M,\qquad \beta=\delta/8 .
\]
Use $I/d_0$ as a common fallback if the coefficient $1-\alpha\sum_i\mathrm{Tr}A_i$ of the identity state would be negative. Every YES draw is then separable. In any mixture obtained by replacing a subset of the columns by the other law, and also after deleting a column, the number and total trace of compensating columns are each at most $\delta M/32$ except with probability $O(\exp(-c\delta M/R_0))$. In fact either statistic is a sum of independent nonnegative variables $Z_i\le2R_0$ with $\sum_i\mathbb E Z_i\le\delta M/10^4$. The chord bound
\[
\mathbb E\exp(Z_i/(2R_0))
 \le 1+(e-1)\mathbb E Z_i/(2R_0)
\]
followed by exponential Markov at $\delta M/32$ proves the estimate. On this event the total trace is at most $M(1+\delta/32)$, leaving identity weight at least $1-(1-\delta/4)(1+\delta/32)\ge\beta$. For the state $\rho_-$ formed by deleting a column the same bound holds, with $\alpha$ unchanged. Since $2R_0\alpha<\beta$ by the parameter estimates, every possible fresh column can now be inserted without triggering the fallback. Thus the comparison on a good background uses the exact unconditioned moment identities.

\textbf{Distance of the NO states.} Condition on the register labels and let $l\ge(1-\delta/32)M$ be the number of principal columns. They give independent unit vectors $v_i=(U_i\otimes W_i)\phi_s$. Put $S=\sum_{i=1}^l P_{v_i}$, $G=(v_i^*v_j)_{i,j\le l}$, and define the effect $E=\min(S,I)$ by spectral calculus. Isotropy gives
\[
\mathbb E\|G-I_l\|_2^2=l(l-1)/d_0 .
\]
Here the norm is Hilbert--Schmidt. Since $l/d_0\le c_0\delta^2/s^2$, Markov and Cauchy--Schwarz give $\sum_j|1-\lambda_j(G)|\le l\delta/16$ with probability at least $.995$ for small enough $c_0$. The nonzero spectra of $S$ and $G$ agree and $\mathrm{Tr}G=l$. Thus
\[
\mathrm{Tr}(SE)
 =l-\sum_{\lambda_j(G)<1}\lambda_j(G)(1-\lambda_j(G))
 \ge l-\sum_j(1-\lambda_j(G))_+\ge l(1-\delta/16).
\]
All other contributions to the state are positive on the trace event above. It follows that
\[
\mathrm{Tr}(E\rho)\ge(1-\delta/4)(1-\delta/32)(1-\delta/16)
 \ge1-\delta/2 .
\]

To control PPT expectations, partial transpose each principal projector on B. It is the conjugation of the swap divided by $s$ by $U_i\otimes\bar W_i$. Thus, in both orders,
\[
\pm P_{v_i}^{\Gamma_B}\preceq
 s^{-1}(U_iU_i^*)\otimes(\bar W_i W_i^{\mathsf T}).
\]
The right side is diagonal in the pairs of local blocks. Summing and taking norms gives
\[
\|S^{\Gamma_B}\|\le\frac1s\max_{j,l'}
 \left\|\sum_{i=1}^l P_{u_{ij}}\otimes P_{\bar w_{il'}}\right\|.
\]
The maximum is over $s^2$ pairs. We give the uniform bounds needed in each of the two regimes.

\emph{When $s<a$}, each block sum consists of at most $nm$ independent product projectors with independent Haar factors. We prove it has norm bounded by an absolute constant, with failure at most $D^{-10}$ per block for large $D$. Pad to $nm$ terms using independent positive summands. Exchange the two factors for convenience and denote the dimension-$n$ projectors by $B_i$. For a fixed unit vector $v$, $n v^*B_i v$ has $j$th moment $n^j j!/(n)_j\le j!$, where $(x)_j=x(x+1)\cdots(x+j-1)$. The Haar formula follows by writing a standard complex Gaussian vector as its independent length and direction. The squared length has moment $(n)_j$ and a squared coordinate has moment $j!$. Thus $\mathbb E\exp(n v^*B_i v/2)\le2$. Exponential Markov at a sufficiently large multiple of $m$ for $\sum_i v^*B_i v$ and a $1/4$-net of size $9^{2n}$ give
\[
\left\|\sum_i B_i\right\|\le C m
\]
except with probability $e^{-c nm}$.

Fix these projectors on this event. Realize the other Haar vectors by normalizing independent $\mathcal{CN}(0,I_m/m)$ vectors $g_i$. For $Z=\sum_i g_i g_i^*\otimes B_i$, use a trace moment of integer order $r=\lceil C L\rceil\le m$. Let $\gamma$ be a full cycle on $r$ letters. Wick expansion gives
\[
\mathbb E_g\mathrm{Tr} Z^r
 =\sum_{\pi\in S_r}m^{\#(\gamma\pi)-r}
   \mathrm{Tr}\!\sum_{1\le i_1,\ldots,i_{\#\pi}\le nm}
       B_{i_{c(1)}}\cdots B_{i_{c(r)}} ,
\]
where $c(j)$ labels the cycle of $\pi$ containing $j$ and $\#\pi$ counts cycles. Indeed each Gaussian pairing identifies the column labels on its cycles, leaves one free row index per cycle of $\gamma\pi$ and contributes $m^{-r}$.

For any pattern of these repeated indices the absolute trace on the right is at most $n(Cm)^{\#\pi}$. To verify this, read the matrix word from right to left. A singleton acts by $\sum_i B_i$. At the first occurrence of a repeated index introduce a separate auxiliary register by $v\mapsto\sum_i B_iv\otimes |i\rangle$. At intermediate occurrences apply $B_i$ controlled by that register, with norm at most one. At the last occurrence apply the adjoint of the introducing map. This sums exactly over that index even when occurrences of other indices interlace. The introducing map and its adjoint together cost $\|\sum_i B_i^2\|=\|\sum_i B_i\|\le Cm$. Taking the trace costs at most another factor $n$.

Consequently
\[
\mathbb E_g\mathrm{Tr} Z^r
 \le nm\,C^r\sum_{\pi\in S_r}m^{\#\pi+\#(\gamma\pi)-r-1}
 \le nm\,(C')^r .
\]
For the last inequality the displayed permutation sum is $m^{-1}\mathbb E\mathrm{Tr}(GG^*)^r$ for a square $m\times m$ Gaussian matrix with entry variance $1/m$, by the same pairings. Two $1/4$-nets give $\Pr(\|G\|>x)\le e^{-cmx^2}$ above an absolute constant, by the scalar Gaussian tail on each pair of net vectors. Integration gives $\mathbb E\|G\|^{2r}\le C^r+r!/(cm)^r\le (C')^r$ for $r\le m$. Markov now bounds $\|Z\|$ by an absolute constant with failure at most $D^{-12}$ by choosing the constant large enough. The squared Gaussian column lengths are all at least $1/2$ except with probability $nm e^{-cm}$, so normalization increases the positive sum by at most a factor two in matrix order. Since $m$ grows polynomially in $D$, this proves the claimed per-block bound. A union bound over $s^2$ blocks gives
\[
\|S^{\Gamma_B}\|\le C/s\le\delta/4
\]
with probability $1-o(1)$ on choosing $C_0$ large.

\emph{When $s=a$}, we have $n=1$ and $l\le c_0\delta^2m$. Each block sum is a sum of $l$ Haar projectors in dimension $m$. Use an $m\times l$ independent complex Gaussian matrix $G'$ of entry variance $1/m$ before normalizing its columns. For any unit vector $x\in\mathbb C^l$, $\|G'x\|^2$ is an average of $m$ mean-one exponentials. Exponential Markov using their moment generating function $(1-t)^{-1}$ gives
\[
\Pr\{|\|G'x\|^2-1|>u\}\le2e^{-c m u^2}\qquad(0<u<1).
\]
Taking $u=\delta/64$ and a $1/4$-net of size $9^{2l}$ bounds $\|G'^*G'-I_l\|$ by $\delta/32$ except with probability $2e^{-c'\delta^2m}$ for sufficiently small $c_0$. If $D_g$ is the diagonal of $G'^*G'$, then
\[
\|D_g^{-1/2}G'^*G'D_g^{-1/2}-I_l\|
 \le\frac{2(\delta/32)}{1-\delta/32}\le\delta/4 .
\]
This is the Gram error after normalization. The block sum and this normalized Gram matrix have the same nonzero eigenvalues. Since $m\delta^2\ge cD^{7/38}$, a union bound proves $\|S^{\Gamma_B}\|\le(1+\delta/4)/a\le1/a+\delta/4$ with probability $1-o(1)$.

In both cases, for any PPT state $\sigma$, including on the original larger space, extend $E$ and $S$ by zero and use
\[
\mathrm{Tr}(E\sigma)\le\mathrm{Tr}(S\sigma)
 =\mathrm{Tr}(S^{\Gamma_B}\sigma^{\Gamma_B})
 \le1/a+\delta/4 .
\]
A local embedding conjugates the second isometry under partial transpose and preserves the norm. The order $E\preceq S$ was used before transposing, so no order preservation by partial transpose is needed. By the effect characterization of trace distance we obtain
\[
\Delta_{\rm tr}(\rho,\mathrm{PPT})\ge1-1/a-3\delta/4>\varepsilon
\]
with failure probability below $.02$ for large $D$.

\textbf{Collective comparison and the exponents.} Fix a good background $\rho_-$ with the current column deleted. Put
\[
\omega=I/d_0+(\alpha/\beta)V .
\]
This is a state for every possible column, because $A\succeq0$, $\mathrm{Tr}A\le2R_0$ and $2R_0\alpha<\beta$. The channel retaining the input with probability $\beta$ and otherwise preparing $(\rho_- -\beta I/d_0)/(1-\beta)$ sends $\omega$ to $\rho_-+\alpha V$. For this replacement it suffices by trace-norm contractivity to compare the two averages of $\omega^{\otimes T}$.

Take independent $V,V'$ from either pair of laws and use primes for the second set of isometries. The singular values of $U^*U'$ are the moduli of the inner products in matching first-side blocks. For $W^*W'$ the two permutations only permute the rows and columns of the corresponding diagonal matrix. By positivity of the registers,
\[
\mathrm{Tr}(AA')\le
 (2R_0)^2\max_j|\langle u_j,u'_j\rangle|^2
            \max_l|\langle w_l,w'_l\rangle|^2 .
\]
Indeed for the overlap operator $B=U^*U'\otimes W^*W'$ we have $\mathrm{Tr}(J B J' B^*)\le\mathrm{Tr}J\,\mathrm{Tr}J'\,\|B\|^2$. The centering subtracts $\mathrm{Tr}A\,\mathrm{Tr}A'/d_0$, at most $(2R_0)^2/d_0$. Bound each maximum to the $j$th power by the sum of the corresponding powers and use independence across the two sides and the Haar formula above. For $j\ge1$ this yields
\[
\mathbb E|\mathrm{Tr}(VV')|^j
 \le s^2(CR_0^2)^j\,\frac{j!}{(n)_j}\frac{j!}{(m)_j} .
\]
The scalar correction is absorbed since $j!/(r)_j\ge r^{-j}$ for $r\ge1$.

Let $\Delta$ be the difference of the two averaged $T$-copy states of $\omega$, and let $\mu$ denote the signed difference of the two laws of $V$. Tracelessness gives $d_0\mathrm{Tr}(\omega\omega')=1+d_0(\alpha/\beta)^2\mathrm{Tr}(VV')$. As in (5.2),
\[
\begin{aligned}
 \|\Delta\|_1^2
 &\le d_0^T\mathrm{Tr}\Delta^2\\
 &=\sum_{j=0}^T\binom Tj [d_0(\alpha/\beta)^2]^j
       \iint(\mathrm{Tr}VV')^j\,d\mu(V)\,d\mu(V')\\
 &\le4s^2\sum_{j>k}
    \left[\frac{CTd_0 R_0^2}{\beta^2 M^2 m}\right]^j
          \frac{j!}{(n)_j}.
\end{aligned}
\]
Indeed the double integral is the squared Hilbert--Schmidt norm of $\int V^{\otimes j}\,d\mu(V)$ and vanishes through degree $k$. For the other terms bound each of the four pairings in absolute value and use $\binom Tj\le T^j/j!$, $(m)_j\ge m^j$ and $\alpha\le1/M$.

For
\[
T\le c\,\frac{\beta^2 M^2m}{d_0R_0^2 k}
\]
the bracket is at most $1/(4k)$. The ratio $j!/(n)_j$ is nonincreasing in $j$ and $k!/(n)_k\le(k/n)^k$. Summing the geometric tail thus gives $\|\Delta\|_1^2\le Cs^2(4n)^{-k}$, also for $n=1$. The total change in any decision probability over the $M$ replacements is at most
\[
CM s(4n)^{-k/2}+CM\exp(-c\delta M/R_0)=o(1).
\]
Indeed $(4n)^{-k/2}\le(2D)^{-C_1/2}$, $M\le D$ and $s\le\sqrt D$, so a sufficiently large absolute $C_1$ suffices. This comparison kept the independent laws intact. Conditioning the NO endpoint on the distance event now costs less than $.02$, and the YES endpoint is separable throughout. The resulting gap is less than $1/3$, contradicting the required success probabilities.

Finally $M\gtrsim\delta^2 D/s^2$, $m\gtrsim b/s$, $d_0\asymp D$, $\beta=\delta/8$ and $R_0=C_2 k^4 s^2/\delta$. Hence the budget just proved satisfies
\[
\frac{\beta^2 M^2m}{d_0 R_0^2 k}
 \gtrsim\frac{Db\,\delta^8}{s^9 k^9}
 \gtrsim\frac{Db\,\delta^{17}}{p^9\log^9(C/\delta)}
 \gtrsim\frac{Db\,\delta^{19}}{p^9}.
\]
The second inequality uses $s\le C/\delta$ and $k\le C p\log(C/\delta)$. The last follows from $\sup_{0<t\le1} t^2\log^9(C/t)<\infty$. All comparison constants are absolute. This proves the collective interior bound for both targets.

%% file: appendices/app_E.tex
\section{Mixed-State Schmidt-Number Testing}
\label{app:schmidt}

\noindent\textit{Proof strategy.}---Extending bipartite separability ($\mathrm{SEP}=\mathcal S_1$) to arbitrary mixed-state Schmidt number $1\le r<a$, we combine the log-free dictionary engine (re-derived here with an explicit weighted swap kernel) and full-space rigidity witnesses at low Schmidt number with Schur--Weyl purification heterodyning, many-position coherent perturbations, and a common-plane witness lemma near maximal Schmidt number ($r>a/2$, distinguishing $s\ge 5$ from $1\le s\le 4$ and resolving the three-regime $r=d-1$ square law and exact endpoint $\Theta(br/s)$).

\subsection{Master Schmidt-number theorem}

On $\mathbb C^a\otimes\mathbb C^b$ identify vectors with coefficient matrices. Set
\[
2\le a\le b,\quad D=ab,\quad 1\le r<a,\quad s=a-r,\quad f=s/a=1-t,\quad t=r/a,
\quad L=\log(2D),\quad \ell=\lfloor b/a\rfloor,\quad g=1/r-1/a .
\]
Write $P_x=|x\rangle\langle x|$, $\Phi_j=P_{I_j/\sqrt j}$, $\omega_j=I_j/j$ and $\tau$ for trace. Subscripts $1,2$ denote trace and Frobenius norms. The unsubscripted norm is the operator norm. The Schmidt number is the least $r$ with $\rho\in\mathcal S_r=\mathrm{conv}\{P_x:\|x\|_2=1,\ \mathrm{rank}\,x\le r\}$. Use $\Delta_{\rm tr}(\rho,\sigma)=\|\rho-\sigma\|_1/2$, minimized over the second argument for sets. Let $T=T_{\mathcal S_r}^{\rm coll}(\varepsilon)$ be the minimum number of independent copies permitting a joint measurement distinguishing membership from distance at least $\varepsilon>0$ with worst-case success at least $2/3$. Computation is unrestricted. Auxiliary letters are local to each construction.

\textbf{Theorem 6B.1.} For absolute $c,c'>0$ the following hold. Tildes cost at most $L^4$ on the lower side alone.

1. For fixed $c_0>0$, if $f\ge c_0,\ \varepsilon\le cf$,
   $T=\widetilde\Theta_{c_0}(\min\{rab^2/\varepsilon^4,D^2/\varepsilon^2\})$.
   For $a/r\ge D^\xi$ with fixed $\xi>0$ this is $\Theta_\xi$ without logarithms.
2. For $r>a/2,\ s\ge5,\ \varepsilon\le cf$,
\[
L^{-4}(D^2/\varepsilon+f^3D^2/\varepsilon^2)
   \lesssim T\lesssim D^2/\varepsilon+fDs(b-r)/\varepsilon^2 .
\]
   The upper bound holds for $0<\varepsilon\le f$ and all $s$. For $s<5$ the lower bound holds with $f^5$ replacing $f^3$. For $s\ge5$ the quadratic coefficients have ratio $a(b-r)/(bs)=1+r(b-a)/(bs)$, giving matching orders up to logarithms when $b-a=O(s)$, including squares. For $s\ge5$ the two sums change dominant terms at $f^3$ and $f^2(b-r)/b$, respectively, whenever these values lie in the stated range. For $s\le4$ the corresponding crossover for this lower sum is $f^5$. Take the maximum of this lower bound and the two-state bound $T\gtrsim tf/\varepsilon^2$ below. For all $s\ge1$ here, $f^2(b-r)/b\le\varepsilon\le cf$ gives $\widetilde\Theta(D^2/\varepsilon)$. For $a=b=d,\ s=1$,
\[
T=\begin{cases}
    \Theta(1/(d\varepsilon^2))&\varepsilon\le d^{-14},\\
    \widetilde\Theta_\eta(d^4/\varepsilon)&d^{-3}\le\varepsilon\le(1-\eta)/d,\\
    \Theta(d^2)&0\le1/d-\varepsilon\le c'/d^2 .
   \end{cases}
\]
   These rows are for sufficiently large $d$, with fixed $0<\eta<1$ in the middle row. Gaps remain between these sufficient ranges and for long rectangles.
3. For every $r<a$, $T(f)=\Theta(\ell/g)=\Theta(br/s)$. Above $f$, or for $r=a$, the alternative is empty.

Positive-part duality and compact convex minimax give $\Delta_{\rm tr}(\rho,\mathcal S_r)=-\min_W\tau(W\rho)$ over $W=\max_{\sigma\in\mathcal S_r}\tau(P\sigma)I-P$, $0\le P\le I$. Truncating a top eigenvector to $r$ Schmidt terms gives the maximum at least $t\|P\|$. Thus
\[
-fI\le W\le I,\qquad W^2\le(1-f)W+fI.
\]
Any Hermitian form nonnegative on rank at most $r$ witnesses distance at least its negative expectation divided by spectral width by rescaling to an effect. Local compressions preserve rank bounds, so witnesses extend by zero.

For $\varepsilon\le f$, $T\gtrsim tf/\varepsilon^2$. Compare square states of weights $t,t+\varepsilon$ on $\Phi_a$, uniform on its complement. The first is the $U\otimes\bar U$ average of $\Phi_r$ since conjugation on traceless matrices is irreducible (phases isolate off-diagonal units, permutations and plane rotations generate all such units and diagonal differences). The second is separated by $\Phi_a$ by truncation. On $n$ copies chi-square divergence is $(1+\varepsilon^2/(tf))^n-1$, whose square root bounds twice the distance by Cauchy--Schwarz. Success requires distance at least $1/3$.

\paragraph*{The upper bound of Appendix~\ref{app:entropy}.}

Appendix~\ref{app:entropy} gives the log-free bound
\[
T\lesssim\min\{rab^2/\varepsilon^4,D^2/\varepsilon^2\}.
\]
For the first term, local depolarization retains at least one eighth of every trace distance and places the image of $\mathcal S_r$ in the convex hull of $\exp(O(rb))$ fixed states. Learning a member in a weighted quadratic norm and verifying the estimate on fresh copies costs $O(D)$ times this log size divided by $\varepsilon^4$. The proof appears in Subsection~\ref{app:schmidt-I}. Appendix~\ref{app:entropy} proves the tomography term. Appendix~\ref{app:schmidt} gives the stronger bound $O(fD^2/\varepsilon^2)$ by averaging over the purifying environment.

\subsection{Full-space witnesses and moment matching}

First take $G\le k=r\le a/(3G)$ for a large fixed $G$. Put
\[
q=\lfloor a/(3Gk)\rfloor,\quad h=\lfloor b/(3Gk)\rfloor,\quad
 p=\lfloor k/G\rfloor,\quad n=pkh,\quad H=Gqn .
\]
Each side carries a label of size $q,h$ respectively and $G$ groups of three $k$-blocks numbered $0,1,2$. Write $F=(M^g_{12})_g$ for these blocks of a coefficient matrix $M$ including labels.

\paragraph*{Rigidity.}

For $S=01,02,012$ in each group retain the numbers in $S$ on both sides. For each pair of labels let $N$ be the entire resulting slice. Set
\[
W_S=\sum_N(\|N\|_2^2-|\tau N|^2/k).
\]
For rank at most $k$ each term equals $\|N-(\tau N/k)P\|_2^2$ for any rank $k$ projection containing its columns. Set $W=W_{012}$. To $W_{01}+W_{02}$ add squared Frobenius norms of all intergroup blocks, all three diagonal errors from $\alpha_g I$ with $\alpha_g=\tau(M^g_{00})/k$ per slice, and residuals of $M^g_{10},M^g_{20}$ from the diagonal and Fourier-diagonal algebras respectively. Call the result $E$. Both forms are label invariant of norm $O_G(1)$ by trace Cauchy--Schwarz.

For a choice of group, unit labels $u,v$, unitaries $U,V$ in these algebras and $z\ge0$, let $F^0$ have only that block $zuv^*\otimes UV^*$. We claim, for suitable choices and the corresponding label compression $X$ of the chosen group's $M^g_{00}$,
\[
\|X-zI\|_2^2\le C_GE,\qquad \|F-F^0\|_2^2\le CW+C_GE
\]
with absolute $C$. Indeed the compression to number $0$ in every group approximates $\bigoplus_g\alpha_g\otimes I_k$ within $O(\sqrt E)$, collecting label coefficients into matrices. Rank at most $k$ and $k$-fold repetition of singular values leave only one leading label term $zuv^*$ up to this error.

Rotate to these labels. For $l=|S|$ the main slice satisfies $\|N-lzP\|_2^2\le2W_S+C_GE$ by diagonal trace errors. Other slices have total squared norm $\le W_S+C_GE$. In $T=lzP$ all intergroup blocks thus cost $O(W_S)+O_G(E)$ in squared norm. So do all other groups together since positivity gives $\|P_{gg}\|_2^2\le l\sum_i\|P_{gi,gi}\|_2^2$ by Gram factorization and Cauchy--Schwarz.

For $l=2$ the principal $00$ equation in $T^2=2zT$ gives $\|T_{i0}^*T_{i0}-z^2I\|_2\lesssim_G z\sqrt E$ using $\|T\|\le2z$ on one factor of each error. Projecting onto the prescribed algebra contracts both norms and costs $O_G(\sqrt E)$. Rounding moduli costs the same by $z||x|-z|\le||x|^2-z^2|$. This gives $zU,zV$ and reverse adjoints. For $l=3$,
\[
zT_{12}-T_{10}T_{02}=(T_{11}-zI)T_{12}+T_{12}(T_{22}-zI)+T_{1,\rm out}T_{{\rm out},2}.
\]
Using $\|T\|\le3z$ bounds errors including product replacement by $Cz\sqrt W+C_Gz\sqrt E$. Divide by $z$, using slice bounds directly if zero.

Let $B$ be Hermitian on the first $p$ internal rows of each signal block, extended by zero, with zero group diagonal. Require
\[
\langle Y,BY\rangle\ge-\delta\|Y\|_2^2\quad(\mathrm{rank}\,Y_g\le2k),
 \qquad \|(BF^0)_g\|\le C_G z
\]
for all models, the latter in coefficient matrix norm. For fixed $b_0>0,\delta\le b_0/(4C)$,
$\mathcal W=b_0W+C'_GE+\langle F,BF\rangle$
is a witness for large $C'_G$. The model self-term vanishes. Each group of $F-F^0$ has rank at most $2k$ by subadditivity, so the squared remainder costs at most $\delta(CW+C_GE)$. For $z>0$ retain singular values of $X$ above $z/2$ in $D_+$ of size $k-j$, so $jz^2\lesssim_GE$. Adjoining another $F_g$ preserves the rank bound. In the retained singular bases the enlarged matrix is $\left(\begin{smallmatrix}D_+&C_g\\ A_g&F_g\end{smallmatrix}\right)$. Its Schur complement gives $\mathrm{rank}(F_g-L_g)\le j$ with $L_g=A_gD_+^{-1}C_g$ for connecting blocks controlled by $E$, hence $\|L_g\|_1\le2E/z$. The first $j$ singular values give $\|F_g\|_1\le2\|L_g\|_1+\sqrt j\|F_g\|_2$. Duality bounds the cross term by $C_G(E+\sqrt E\|F-F^0\|_2)\le b_0W/2+C''_GE$, as required. Nonlocal projection onto the signal could increase rank. Bounding leakage by a square root would require signal of order $\sqrt\varepsilon$ instead of $\varepsilon$.

Choose a uniform group and independent Haar unit labels $u,v$. In that group place $[I,U,V]_{\rm col}[I,U,V]_{\rm col}^*/(3\sqrt k)$ using vertical concatenation and independent uniform phases in both bases, tensored with $uv^*$. Every restriction is slice-wise proportional to a rank $k$ projection. Averaging the pure projectors gives a member $\omega$ with witness expectation zero. Global phases isolate block $12$. Row phases cancel correlations between distinct rows and Fourier orthogonality gives within-row covariance $I/k$ for $UV^*$. Hence the retained signal reduces $\omega$ with block $\mu I_H/H,\ \mu=p/(9k)$.

\paragraph*{Random operators.}

Take $M=mqn$ independent columns $x_i=G^{-1/2}\bigoplus_g u_{ig}\otimes y_{ig}$ with independent Haar factors of sizes $q,n$, where $m=1$ or $2\le m\le c_{\rm norm}q$. Each $y_{ig}$ is a $p\times kh$ matrix, so the full rank is at most $Gp\le k$. For any fixed subset $I$ take $B=\mathrm{off}\sum_I P_i$, deleting group diagonals of the sum of $P_i=P_{x_i}$.

\textbf{Random operator lemma.} For any fixed $b_0$ and admissibly small $\delta$, choose $G$ sufficiently large and then $c_{\rm norm}$ (depending on $G$) sufficiently small. Except with probability $O_G(n^{-10})$ both witness conditions hold and
\[
\left\|\sum_{i\in I}(P_i-I_H/H)\right\|\le C\sqrt m,\qquad
 \|B\|\le 2C\sqrt m,\qquad \left\|\sum_{i\in I}P_i\right\|\lesssim m .
\]
The restricted lower bound is uniform in the input tuple. Restricting to the first $p$ rows within each label preserves its group rank bounds. The estimates need only hold for a fixed subset because the marks selecting it are independent of directions. Subsection~\ref{app:schmidt-II} proves the lemma and the concentration estimates used below. In particular $\mathbb E P_x^{\otimes j}=\sum_{\pi\in S_j}\pi/(d)_j$ on the complex unit sphere of dimension $d$, with $(d)_j=d(d+1)\cdots(d+j-1)$.

\paragraph*{Moment matching and Poisson comparison.}

For $w\ge10$ and integer $l\ge1$ use the nodes $0,1,w,2w,4wj^2$ ($1\le j\le l$), optionally adjoining $-1$. Divide interpolation weights $\prod_{y\ne x}(x-y)^{-1}$ by the leftmost weight. Normalize positive and absolute negative parts separately to laws N and Y. The Lagrange interpolation formula for monomials, comparing leading coefficients, matches moments through $l+2$, or $l+3$ with the extra node. Signs alternate. Without it Y is at least one, positive N values at least $w$, and means bounded. With it Y is nonnegative, N assigns $-1$ probability at least absolute $p_0>0$, second moments are bounded and the common mean is $O(1/w)$. Indeed weights at $0,1$ are bounded by convergence of $\prod_j(1+O(j^{-2}))$. At each of $w,2w$ the weight is $O(1/w)$ without the extra node and $O(1/w^2)$ with it. At $4wj^2$ separating fixed nodes gives bounds $C/(wj^6)$ without the extra node or $C/(w^2j^8)$ with it, times
$\prod_{i\ne j}i^2/|i^2-j^2|=2(l!)^2/((l-j)!(l+j)!)\le2$,
the shift costing at most $\prod_i(1+1/(4wi^2))$. Sum on Y for the small mean.

Use $\mathcal P_\nu(A)=e^{-\nu\tau A}\bigoplus_{j\ge0}\nu^j A^{\otimes j}/j!$ for positive $A$. This gives a Poisson number of copies of $A/\tau A$ with mean $\nu\tau A$. When $\tau A\ge1/2$ extract the first $\lfloor\nu/4\rfloor$ copies, failing with probability $\le e^{-\nu/16}$ by Chernoff. Thus distance below $0.1$ between averaged outputs for priors satisfying opposite promises with probability $0.97$ implies $T\gtrsim\nu$ by the required acceptance gap, using $T\ge1$ for bounded $\nu$.

Change independent marks one at a time from Y to N and sum the distances by the triangle inequality. In a single replacement let $A=A_0+\beta tP$, $P$ a random state on a reducing block $\alpha I$ of $A_0$. For $\Omega=\mathcal P_\nu(A_0)$ blockwise summation gives
\[
\tau[\mathcal P_\nu(A)\Omega^+\mathcal P_\nu(A')]
 =\exp\{\nu\tau(AA_0^+A'+A_0-A-A')\}
 =\exp\{\nu\beta^2tt'\tau(PP')/\alpha\}.
\]
Invert on the \textbf{reference} support, zero on its kernel. Updated supports can shrink, and no commutation of updates is needed. A common positive summand can first be split off to expose a scalar block. Independent Poisson outputs for two summands recover the sum by uniform interleaving, by the conditional binomial count law. For the difference $J$ of two conditional averages, $\|J\|_1^2\le\tau(J\Omega^+J)$ by Cauchy--Schwarz against its sign. Truncate degrees first and pass by absolute convergence. For independent directions and marks matching through $l$, $|t|\le B$, expanding the kernel gives
\[
\|J\|_1^2\le4\sum_{j>l}(\nu\beta^2 B^2/\alpha)^j\mathbb E[\tau(PP')^j]/j!
\]
since mark moment differences enter squared. A Haar line in dimension $d'$ gives overlap moment $j!/(d')_j$, including fixed lines with $d'=1$. Base $\nu\beta^2 B^2/(\alpha d')\le1/4$ and $l=\lceil CL\rceil$ suffice after summing \textbf{square roots} over at most $D$ such changes. Promise failures are charged separately.

For the independent columns of the random operator lemma take signed marks with $w=10$ and
\[
A=\omega+(\mu\lambda/H)\sum_{i=1}^M t_i P_i,\qquad \lambda m\le c_{\rm pos} .
\]
In every hybrid use $\omega$ if positivity or $\tau A\ge1/2$ fails. Condition only on variables other than the changing column. Conditional on their marks the negative projector sum has norm $O_G(m)$ except with probability $O_G(n^{-10})$ by the norm proof. Negative updates act only on the uniform branch. Thus the remaining matrix dominates $3\omega/4$, every update is legal for small $c_{\rm pos}$, and splitting off the residual leaves $\alpha=\mu/(2H)$. This remains true up to constants for directions tensored with a fixed bounded-dimensional state if $\omega$ dominates the corresponding uniform branch of mass $\mu$.

By convexity over groups and sphere moments the overlap moment is at most $(j!)^2/[(q)_j(n)_j]$. With $B=4wl^2$ the series is bounded by
\[
4\sum_{j>l}\left(C_G\nu\mu\lambda^2 l^4/(Hn)\right)^j j!/(q)_j .
\]
Choose base $1/4$ and $l=\lceil C\log(2n)\rceil$. Summing square roots and exceptional probabilities over $M\le n^3$ changes gives $o(1)$. If $q\gtrsim n^\xi$ a large constant $l=l(\xi)$ works since $j!/(q)_j$ decreases from $O_l(q^{-l-1})$ on this tail.

Y yields members. On N let $I=\{i:t_i=-1\}$. Self-overlaps $\tau(P_i\mathrm{off}(P_i))=1-1/G$. Other overlaps are centered conditional on either column by isotropy, with second moment $O_G(H^{-2})$ by sphere moments. Distinct unordered pairs are uncorrelated, giving weighted cross variance $O_G(M\sum t_i^2/H^2)$. With high probability $|I|\ge p_0 M/2,\sum t_i^2=O(M)$ by bounded-variable concentration, hence $\tau A=O_G(1)$. Fix $b_0\ll p_0$ before $G$. On signal vectors $W=1,E=0$. Thus
$\sum_j t_j\tau(BP_j)=-(1-1/G)|I|+o(M)$
with high probability by Chebyshev, whereas $b_0|\sum_j t_j|\le b_0\sqrt{M\sum_j t_j^2}$. Consequently
\[
\tau(\mathcal W A)\le-c_{{\rm sep},G}\mu\lambda m,\quad
 \|\mathcal W\|\lesssim_G\sqrt m,\quad
 \Delta_{\rm tr}(A/\tau A,\mathcal S_r)\gtrsim_G\mu\lambda\sqrt m .
\]
Fix $c_{\rm pos}$ small for positivity and the threshold $c_{\rm norm}$ from the random operator lemma above, then take $A_G$ large, $c_{\rm count}\le\min\{c_{\rm norm},c_{\rm pos}^2/(4A_G^2)\}$, and $\varepsilon/\mu\le c_{\rm pos}/(2A_G)$. Set $m=\max(1,\lfloor c_{\rm count}\min(q,\mu^2/\varepsilon^2)\rfloor)$ and $\lambda=A_G\varepsilon/(\mu\sqrt m)$, so $\lambda m\le A_G(\varepsilon/\mu+\sqrt{c_{\rm count}})\le c_{\rm pos}$. Thus $T\gtrsim_G\mu Hnm/(\varepsilon^2 l^4)$, giving Theorem 6B.1(1) since $H\asymp_G D,n\asymp_G rb,\mu\asymp_G1,q\asymp_G a/r$.

\textbf{Bounded ranks.} For separability round local sizes down to $2q,2n$. Use $G=1,H=qn$ and product Haar label projectors $P_i$. With second-side transpose $\Gamma$, take
\[
\omega=(I+2\Phi_2)/6\otimes I_H/H,\quad
 R=I_4/2-\Phi_2,\quad C=b_0 I+\sum_I(P_i-I_H/H).
\]
The first factor averages $P_{x\otimes\bar x}$ by sphere moments. Use directions $I_4/4\otimes P_i^\Gamma$, $\mu=1/2$, and witness $R\otimes C^\Gamma$. Since $R^\Gamma$ projects onto the antisymmetric line, contracting a product leaves a difference of two label products. Thus positivity of $C$ on rank two suffices.

For large $q$ apply the heavy-column proof of Subsection~\ref{app:schmidt-II} (with at most $J$ heavy columns) to squared overlaps minus conditional means. Heavy terms cost at most $J/n$ below and four above. Total conditional mean differs from $|I|/H$ by at most
\[
n^{-1}\|\sum_I(P_{u_i}-I_q/q)\|
 \lesssim[\sqrt{M(q+\log(2n))}+q+\log(2n)]/(qn)
\]
by Bernstein at scale $C/q$ on a quarter net. This is arbitrarily small for small $m/q$ and large $q,n$. The same two-point net extension for rank two suffices. For bounded $q$ take $m=1,M=\lfloor cH\rfloor,c<b_0$, dropping the positive sum. Conjugating Haar factors preserves the norm estimate. Now $\tau(RI_4/4)=1/4$, background expectation vanishes, and centered overlaps $\tau(P_iP_j)-1/H$ have self-term $1-1/H$ and the same conditional centering and variance bounds. The preceding comparison therefore applies. Bounded $n$ means bounded dimensions here and above, covered by the two-state bound. Appendix~\ref{app:schmidt} lifts this result to $r<G,\ r\le a/(3G)$.

\subsection{High Schmidt number}

\paragraph*{Purification and normal directions.}

From $j$ copies one can produce a purification power averaged over a \textbf{common} Haar unitary on a sufficiently large environment. Indeed in the Schur--Weyl decomposition on both sides, simultaneous permutation invariance pairs equal diagrams with the two permutation factors in their unique invariant maximally entangled line by self-duality and Schur's lemma. The environment twirl kills interdiagram terms and makes the environment unitary factor uniform. Thus measure the input diagram, retain its unitary factor, restore the fixed permutation pair and supply the uniform environment factor. This recovers the average from the marginal alone.

Draw $j\sim\mathrm{Pois}(n)$, aborting above $100n$ at cost $\le0.01$. In symmetric Fock space the ideal state is the environment average of $P_{c(\sqrt n\psi)}$ for purification $\psi$, where
$c(z)=e^{-\|z\|_2^2/2}\bigoplus_{j\ge0}z^{\otimes j}/\sqrt{j!}$.
Global phase kills unequal degrees. With environment dimension $D$ measure $P_{c(z)}\,dz/\pi^{D^2}$ compressed to the sampled degree. Gaussian monomial orthogonality gives normalization and $|\langle c(z),c(w)\rangle|^2=e^{-\|z-w\|_2^2}$. Reshape, divide by $\sqrt n$ and multiply by the adjoint. Right invariance gives the law of $XX^*$ with $X=\sqrt\rho+G/\sqrt n$ for independent standard complex Gaussian entries of $G$. Only the product is observed.

Bures distance $d_B=\sqrt{2-2\|\sqrt\rho\sqrt\sigma\|_1}$ minimizes Euclidean purification distance by polar decomposition. Expanding an optimal witness on aligned purifications gives $\varepsilon\le2\sqrt f\,d_B+d_B^2$ between promises since $\tau(\rho W^2)\le f$ on the alternative. Thus $d_B\ge\varepsilon/(3\sqrt f)$. Normalizing $X$ gives purification error at most $2\|G\|_2/\sqrt n$, so nearest-set testing costs $O(fD^2/\varepsilon^2)$ by Markov. For squares with $s=1,\varepsilon=c/a$ this is $O_c(a^5)$, excluding the $f$-independent extrapolation of Theorem 6B.1(1) which predicts $a^6$ up to logarithms.

Reject if $\min_W\tau(WXX^*)<-\varepsilon/2$. For alternatives the fixed optimal witness has linear variance at most $2f/n$ and quadratic error at most $\|G\|_2^2/n$. For members fix a weighted decomposition $Y=(y_i)=\sqrt\rho V$, $YY^*=\rho$, into rank at most $r$ vectors. Pad with zeros and extend the polar factor to $VV^*=I_D$ even for singular $\rho$. Write $E=GV/\sqrt n$. For rank $r$ projections containing the column and row spaces of $y_i$ split error columns as
\[
e_i=P_i e_i+(I-P_i)e_iQ_i+u_i,\qquad u_i=(I-P_i)e_i(I-Q_i).
\]
For either tangent term $v$, $y_i+4v$ has rank at most $r$, so $2\Re\langle v,Wy_i\rangle\ge-\langle y_i,Wy_i\rangle/4-4\|v\|_2^2$. With $w=\tau(W\rho),U^2=\sum\|u_i\|_2^2$ expansion simultaneously gives
\[
\tau(WXX^*)\ge w/2-5\|E\|_2^2-2U\sqrt{w+f}\ge-7\|E\|_2^2-2\sqrt f U .
\]
Normal dimension $s(b-r)$ and column covariance $\|V_{:i}\|_2^2I/n$ give $\mathbb E U^2=Ds(b-r)/n,\mathbb E\|E\|_2^2=D^2/n$. Markov and Chebyshev prove the upper bound.

\paragraph*{Random spectral support.}

Take $f$ sufficiently small. Use $h=\ell$ column labels on a square, $m=r,\ l_0=1-s/m,\ 0<x\le1$,
\[
Z=s+mx^2l_0^2,\quad v=(I_s\oplus xl_0I_m)/\sqrt Z,\quad u=x^2sl_0/Z.
\]
Let $\Pi,F$ project respectively onto $v$ and the traceless second block, each times all labels, $H=(m^2-1)h\asymp D$. For a Haar rank $s$ projection $Q$, $(I_s\oplus x(I_m-Q))/\sqrt Z$ has rank $r$, mean $v$ and centered squared norm $u$. Irreducibility gives uniform traceless covariance. Thus $\Pi/h+uF/H$ belongs to the member cone, as does any positive increment on $F$ by row support.

In a Haar basis of $F$ replace its eigenvalues by $ut_i/H$, reserving $k=\lfloor H/w\rfloor$ marks equal to $w$, others sampled from the unsigned interpolation pair with $l=\lceil CL\rceil$. Normalize by trace. Y gives members. On N, Markov bounds the block mass by $Cu$ and support rank by $CH/w$ with probability $0.99$. Its support projection $R$ conditionally satisfies with probability $0.99$
\[
\gamma=\sup_{\mathrm{rank}\,X\le s,\ \|X\|_2=1}\|RX\|_2^2\lesssim1/w+f.
\]
Indeed lengths have tail $2e^{-cHy^2}$ above $\sqrt{\mathrm{rank}(R)/H}+y$. A constant precision rank net costs log size $O(s(a+b))=O(fH)$, splitting errors into two rank $s$ terms as before.

For rank at most $r$ write $X=V+J,V=\Pi X$. Choose a rank $s$ left projection $Q_X$ killing $X$. By the smallest $s$ singular values of $V$ and duality against the image of $Q_X$,
\[
\sqrt{l_0u}\|V\|_2\le\|Q_XJ\|_2\le\|(I-R)J\|_2+\sqrt\gamma\|RJ\|_2 .
\]
Weighted Cauchy--Schwarz gives the witness $I-\Pi-R+\lambda R-\beta\Pi$, $\lambda=\sqrt{f+1/w},\beta=l_0u/(1+\gamma/\lambda)$. Thus distance is at least
$(\beta-Cu\lambda)/[(1+\beta)(1+Cu)]\ge u[1-C'(\sqrt f+1/\sqrt w)]$
since $u$ increases from zero to $f(1+O(f))$.

Fix other nonreserved columns. Haar invariance leaves a uniform line among the changing and reserved positions. Set them all to $w$ in the reference. Then $d'=k+1,\alpha=uw/H$, update coefficient $u/H$, mark $t_i-w$ bounded by $4wl^2$. Since $wd'\ge H$, take $\nu\asymp H^2/(uw^2 L^4)$. Fix large $w$ then small $f$ and take $u=2\varepsilon$ for $T\gtrsim D^2/(\varepsilon L^4)$. For $\delta=1-\varepsilon/f\ge C\sqrt f$ take $x=1,w=C'/\delta^2$ for distance at least $f(1-\delta)$ and $T\gtrsim\delta^4D^2/(fL^4)$. Choose $C'$ large then $C$ large so $H/w\ge2$ by $Hf\gtrsim1$.

\paragraph*{Coherent perturbations in many positions.}

For $s\ge6$ put $k=\lfloor s/6\rfloor,d=r+6k,m=\lfloor(d-k)/(8k)\rfloor$. For $s=5$ use $k=1,d=a,m=\lfloor d/8\rfloor$. Put $h=\lfloor b/d\rfloor,n=k^2h,H=2m^2n$. Since $d>12k$ or respectively $d\ge11$, $k\asymp s,m\asymp a/s,n\asymp f^2D,H\asymp D$. Compress locally to $d\times dh$ with $h$ column labels.

In the internal space use one block $A$ (omit for $s=5$) and $m$ left and $m$ right positions. Each position has main blocks $D_g$ and auxiliaries $C_g$, $g=1,2$. All blocks have size $k$, with unused space as padding. Signal $F$ consists of left main rows to right main columns of equal index, including labels. Choose a uniform left-right pair and index $g$. In the identity clear $C_g,D_{3-g}$ at both positions. On $A$ and the two selected $D_g$ put
$P_*=[I,U,V]_{\rm col}[I,U,V]_{\rm col}^*/3$
with the phases of Appendix~\ref{app:schmidt}. For $s=5$ use the projection onto $(1,e^{i\theta})/\sqrt2$ with uniform phase. Rank loss is $6k$ or five. Divide by $\sqrt r$, attach a uniform unit label and average pure projectors to get $\omega\in\mathcal S_r$. The same phase covariance gives a reducing signal block $\mu I_H/H$, with $\mu=k/(9r)$ or $1/(4r)$, both comparable to $f$.

\textbf{Witness lemma.} Let $B$ be Hermitian of norm at most two, acting separately on each pair and coupling only opposite indices. Suppose it maps $UV^*$ times any unit label on either index to a coefficient matrix of norm $\le C_0$ on the other. For $k=1$ this is automatic. There is a bounded witness with zero background expectation and compression $b_0I+B$ on $F$, constants depending only on $C_0$.

The proof in Subsection~\ref{app:schmidt-III} controls two kinds of rank-preserving rotations, into cleared coordinates and into other positions. It also gives a counterexample to dropping either correction. A bounded norm independent of $m$ allows all $m^2$ pairs to carry signal simultaneously.

\paragraph*{Separation in the position construction.}

Per pair take $q=\lfloor c_4n\rfloor$ columns of an independent Haar basis in dimension $2n$. For $N=m^2q$ total projectors use signed marks of Appendix~\ref{app:schmidt} with $l=\lceil CL\rceil$ and
$A=\omega+(\mu\lambda/H)\sum t_iP_i,\ 0<\lambda\le1/2$.
Orthogonality gives positivity and trace at least $1/2$. On Y each addition uses only $2k\le r$ rows. On N use $B=\mathrm{off}R$ per pair for its negative-column projection $R$, deleting index diagonals and zeroing pairs failing the output condition.

Conditional on marks a fixed model and rank-one output test give a centered Haar function of Lipschitz constant $2\sqrt k$. The tail $4e^{-cnC_0^2/k}$ covers the phase, label and output nets of Subsection~\ref{app:schmidt-II} of log size $O(k+h+kh)=O(n/k)$. For $j>0$ negative columns put $Z=\tau(R\,\mathrm{off}R)$. Self-terms are $2x(1-x)$ with first-index mass $x$ of beta law $(n,n)$ by Gaussian normalization. Distinct terms equal $-2|\langle v_{i,1},v_{l,1}\rangle|^2$ by orthogonality. Completing the basis makes every row sum zero, so
\[
0\le Z\le j/2,\qquad \mathbb E Z=j\frac n{2n+1}\frac{2n-j}{2n-1}.
\]
Markov on $j/2-Z$ gives $\Pr(Z<j/8)=O(j/n)$. Choose $c_4$ small and $C_0$ large. Weighting failures by $j$ and applying Markov retains at least half the negative columns in good pairs with probability $0.99$. Since nonnegative marks contribute nonpositively and at least $p_0N/2$ marks are negative with probability $0.99$, $\sum t_i\tau(BP_i)\le-c_5N$ except with probability $0.02$. Fix the lemma's $b_0$, then choose $w$ for mean below $c_5/(4(1+b_0))$. Chebyshev gives $\sum t_i\le c_5N/(2(1+b_0))$ with probability $0.99$ for large $N$. Thus $\tau A\le2$ there and $N/H\asymp1$ gives normalized distance at least $c_6\mu\lambda$ on the intersection.

Conditioning only on other used columns and marks gives $d'=2n-q+1,\alpha=\mu/H,\beta=\mu\lambda/H$. With $\lambda=\varepsilon/(c_6\mu)\le1/2$, Poisson comparison yields
\[
T\gtrsim Hn/(\mu\lambda^2 L^4)\asymp f^3D^2/(\varepsilon^2 L^4).
\]
For bounded $n$ use one fixed equal-mass column per pair. Negative self-terms have magnitude $1/2$, bounded $k$ gives the output bound and $N/H=1/(2n)$ stays bounded below. Rechoose constants and take $d'=1$. If also $N$ is bounded then $D$ is bounded and the two-state bound suffices.

For $s\le4$ compress to $d=r+1,h=\lfloor b/d\rfloor$ labels. Average pure projectors of $(I-P_z)/\sqrt r,\ z=(e_1+e^{i\theta}e_2)/\sqrt2$ over uniform phase and append $\omega_h$. The $12$ coordinate times labels is a reducing block of mass $\mu=1/(4r)$. Use the same updates with $H=h$ and $\lfloor h/2\rfloor$ Haar columns there. The witness $(I-(d/r)\Phi_d)\otimes R$ with negative-label projection $R$ is nonnegative by label contraction and truncation. It vanishes on the background and pairs only with negative updates. Thus distance is $\gtrsim\mu\lambda$ with high probability by the same count and trace bounds. Indeed the negative expectation before normalization is $\mu\lambda\,\mathrm{rank}(R)/h$. With $d'\asymp h$ this gives $T\gtrsim\mu h^2/(\varepsilon^2 L^4)\asymp f^5D^2/(\varepsilon^2 L^4)$, covered for bounded $h$ by the two-state bound.

These bounds imply the spectral lower bound too for $f$ bounded below and $\varepsilon\le cf$. Taking the maximum gives at least half the sum. For $a/(3G)<r\le a/2$ compress the first side to $r+\lfloor r/2\rfloor$ for $r\ge10$. This retains a constant fraction of $D$ with constant relative deficit. If $a/(3G)<r<10$, the first dimension is bounded and the one-coordinate construction gives the required order with $h\asymp_G b$. For $a/r\ge D^\xi$, large $D$ forces $q\gtrsim_G D^\xi$ in Appendix~\ref{app:schmidt}, including after fixed-rank lifting. Finitely many dimensions use the two-state bound.

\paragraph*{One missing rank on a square.}

Let $a=b=d,r=d-1$. In the member decomposition write $y_i=\sqrt{p_i}x_i$ with unit singular matrices $x_i$, ignoring zeros. For unit left and right null vectors $u_i,v_i$ put $n_i=u_iv_i^*,q_i=\langle x_i,Wx_i\rangle,a_i=\langle n_i,Wx_i\rangle$. Then
\[
\|Wx_i-a_i n_i\|_2\le2\sqrt{q_i},\qquad |a_i|^2\le f+q_i .
\]
Indeed varying either tangent block by any complex multiple of a unit vector preserves singularity. Quadratic positivity bounds the directional coefficient by $\sqrt{q_i}$. The second bound uses the witness square inequality. At rank $\le d-2$ the first bound holds for the entire vector $Wx_i$ since varying either the rows in a hyperplane containing the column space or the remaining row preserves singularity. Every witness and convex combination has at most one negative eigenvalue since the homogeneous determinant on a complex two-plane has a nontrivial zero.

\textbf{Common plane lemma.} For each $0<u\le1$, the columns $a(W)=(\sqrt{p_i}a_i(W))_i$ of all witnesses satisfying $\tau(W\rho)\le u$ lie within squared Euclidean distance $C[(fu)^{1/5}+u]$ of a single complex subspace of dimension at most two. Subsection~\ref{app:schmidt-IV} proves this using matrix pencils on compressed squares. The subspace depends on the fixed decomposition and $u$ alone, so it is independent of the observation noise.

Contract columns of $GV$ with $n_i$ to form $\zeta$. Its covariance is at most identity by contraction and $\mathbb E\|\zeta\|_2^2\le D$ by column variances. The fixed plane thus costs expected squared norm at most two. Cauchy--Schwarz on tangent, plane and residual bounds the expected supremum of absolute linear noise by
\[
Cn^{-1/2}[D\sqrt u+\sqrt{f+u}+\sqrt D((fu)^{1/10}+\sqrt u)].
\]
Apply Markov at $u/8$ for $u=\varepsilon,2\varepsilon,\ldots$ capped at one. Probabilities sum geometrically since numerator powers are at most $1/2$. Beyond the first layer $\tau(W\rho)>u/2$. Bounding quadratic noise once at $\varepsilon/8$ and retaining the alternative estimate gives
$T\lesssim D^2/\varepsilon+[f+D(f\varepsilon)^{1/5}]/\varepsilon^2$.
For $\varepsilon\le f^4/D^5=d^{-14}$ both $D^2\varepsilon$ and $D(f\varepsilon)^{1/5}$ are at most $f$, proving the first row by the two-state bound. For $\varepsilon\ge d^{-3}$ the general upper bound is $O(d^4/\varepsilon)$. The spectral lower bound applies through $cf$, then its extension with $\delta\ge\eta$ covers the middle row.

\subsection{Rectangular endpoint and boundary checks}

\paragraph*{Equality and the centered swap kernel.}

For unit $x$ retain a uniform $r$-subset of its $a$ Schmidt coordinates, padding by zeros, to obtain $v$. Then $\mathbb E v=tx$ and
$t^{-1}\mathbb E P_v=tP_x+t^{-1}\mathrm{Cov}(v)\in\mathcal S_r$.
The positive remainder has trace $f$, giving distance at most $f$. Equality requires its support orthogonal to $x$, so all subsets have equal weight. Exchanging coordinates gives uniform weights. Conversely $\Phi_a$ separates by $f$.

Convexity extends the bound to mixtures. Every support vector can be peeled off with positive weight by the minimum positive eigenvalue. Thus equality forces every support direction maximally entangled. Write an orthonormal basis as $(I\otimes V_i)|I_a/\sqrt a\rangle$. Every $\sum z_iV_i$ is an isometry times $\|z\|_2$. Polarization gives $V_i^*V_j=\delta_{ij}I$. Thus precisely the farthest states are
\[
(I\otimes V)(\Phi_a\otimes\sigma)(I\otimes V)^*,\qquad
 V:\mathbb C^a\otimes\mathbb C^l\hookrightarrow\mathbb C^b,\quad l\le\ell ,
\]
with $V$ isometric and $\sigma$ any label state. Indeed replacing $\sigma$ by identity gives a projection of expectation $\le t$ on members by truncation per label slice. Mixed examples exist exactly for $b\ge2a$.

Let $F_B,F_{AB}$ swap the indicated systems. The centered kernel, contraction and mean are
\[
H=F_B-F_{AB}/r,\qquad Z=I\otimes\rho_B-\rho/r,\qquad w=\tau(\rho Z).
\]
Members satisfy $\rho\le rI\otimes\rho_B$ by Cauchy--Schwarz on Schmidt terms and convexity, so $0\le Z\le I$. On endpoint alternative support $Z$ acts as $-gI\otimes\sigma$, so $w=-g\tau(\sigma^2)\le-g/\ell$. Both sides have $\tau(\rho Z^2)\le|w|$. By the pair variance formula in Subsection~\ref{app:schmidt-I} the all-pairs average has variance $O(|w|/n+1/n^2)$. Reject below $-g/(2\ell)$. Margin $\gtrsim|w|+g/\ell$ gives $O(\ell/g)$ copies by Chebyshev.

\paragraph*{Hidden environment.}

On $AE$, $\dim E=\ell$, compare $I/(a\ell)$ with
\[
\gamma=(r\ell)^{-1}\sum_i P_i\otimes UP_{e_i}U^*
\]
for independent Haar rank $r$ projections $P_i$ and independent Haar basis $U$. Apply the Schur--Weyl channel with purifying system $B$, possible since $b\ge a\ell$, then discard $E$. The uniform input purifies into a maximally entangled pair and a purified uniform label, giving endpoint states after discarding $E$. For the second input each hidden-basis outcome on $E$ has reduced state $P_i/r$ on $A$, hence gives Schmidt rank $r$. Contraction reduces the lower bound to indistinguishability on $AE$.

Let $h=\min(r,s)$ and let $X_i$ be centered rank $h$ projections from $P_i$ or complements, with independent copies $Y_j$. Relative label bases give $p_{ij}=|V_{ij}|^2$ for Haar $V$. Expanding $(a\ell)^n\tau[(\mathbb E\gamma^{\otimes n})^2]$ gives chi-square divergence plus one relative to uniform,
\[
\mathbb E\left(1+\frac a{r^2\ell}\sum_{ij}p_{ij}\tau(X_iY_j)\right)^n .
\]
For traceless Hermitian $B$,
\[
\mathbb E e^{z\tau(X_iB)}\le e^{Cz^2h\|B\|_2^2/a^2},\qquad |z|\|B\|\le ca .
\]
Reveal frame columns successively. With $l$ dimensions remaining the conditional expectation increment is a centered spherical quadratic times $(a-h)/(l-1)$ by averaging the remaining $h-a+l-1$ columns on the new complement. The centered compression $B'$ has norms at most $2\|B\|,\|B\|_2$. Jensen over an independent Gaussian squared radius of mean $l$ bounds its conditional exponential moment by $\det(I-z'B'/l)^{-1}$, $|z'|\le|z|$. Use $-\log(1-x)-x\lesssim x^2$ for $|x|\le1/2$, $l\ge a/2$, and iterate.

Take $n\le c_1\ell/g$, so $z=na/(r^2\ell)\le2c_1a/h$. For $B_i=\sum_j p_{ij}Y_j,\|B_i\|\le1$, exponentiating and conditioning gives upper bound $\mathbb E e^{Cc_1^2 F^2}$ with $F^2=\sum_i\|B_i\|_2^2/h$. Given $V$, centering gives $\mathbb E F^2\le A=\sum p_{ij}^2$. Doubly stochastic $p$ contracts Euclidean norm, so $F$ is $2/\sqrt h$-Lipschitz in the generating unitaries. Also $\sqrt A$ is 2-Lipschitz with $\mathbb E A=2\ell/(\ell+1)$ by sphere moments, constant for $\ell=1$. Concentration first above $\sqrt A$, then for $\sqrt A$, gives uniform subgaussian tails. Integration yields $1+O(c_1^2)$. For small $c_1$ distance is below $1/3$. This proves $T\gtrsim\ell/g\asymp br/s$ also for smaller gaps.

\paragraph*{Stability.}

For $r\ge a/2$ put $\delta=1-\varepsilon/f$. The endpoint order persists when $0\le\delta\le c'\min(\sqrt{f/b},a/b)$. For pure $x$ at distance $f(1-v)$ an optimal effect can be a projection $P_y$. Replace a positively separating $P$ by $PP_xP/\langle x,Px\rangle\le P$ preserving its value at $x$, then scale up. For zero distance take $y=x$. Thus the bottom $s$ Schmidt probabilities of $y$ sum to at least $f(1-v)$ by truncation, and after rephasing $\|x-y\|_2^2\le2fv$. If total positive excess over uniform is $m$ on $l$ coordinates, bottom deficit is at least $sm/(a-l)$ for $l\le r$, or $rm/l$ by top excess otherwise. Both are at least $fm$, hence $m\le v$. Expanding the marginal around $y$ using $\|y\|^2\le1/a+v,\|y_A-I/a\|_2\le2v$ gives $\|x_A-I/a\|_2\lesssim v+\sqrt{fv/a}$.

For standard complex Gaussian $z$ put $x=\sqrt\rho z,N=\|x\|_2^2,Y=\mathrm{Tr}_B P_x-NI/a$. Weighting normalized vectors by $N$ decomposes $\rho$, so on alternatives $\mathbb E Nv\le\delta$ by convexity. Thus $\mathbb E\|Y\|_2\lesssim\delta+\sqrt{f\delta/a}$. Real coordinates have fourth moment bounded by a constant times second moment squared by diagonalizing and expanding independent centered exponentials. Summing by Cauchy--Schwarz and interpolating first and fourth moments gives $\mathbb E\|Y\|_2^2\lesssim(\mathbb E\|Y\|_2)^2$. The two Gaussian pairings give
\[
\mathbb E\|Y\|_2^2=\|\rho_A-I/a\|_2^2+e,\quad
 e=\tau(\rho_B^2)-u/a\lesssim\delta^2+f\delta/a,\quad u=\tau(\rho^2).
\]
On a purification $e=\|\rho_{AE}-I/a\otimes\rho_E\|_2^2$. Moving marginal actions to complements gives $\tau(\rho Z^2)\le2e+2g^2u$. Indeed on the purification the difference between the $B$ marginal action and $1/a$ times the $AB$ marginal action has squared norm at most $e$ by the displayed Frobenius identity. In this band $e\ll f/b,u\ge a(1/b-e)\ge a/(2b)$. Hence $w=e-gu\le-gu/2\le-f/(4b)$ and the swap test at $-f/(8b)$ uses $O(b/f)=O(br/s)$ copies. For $s=1,a=b=d$ the absolute deficit allowed is $c'/d^2$.

\paragraph*{Boundary checks and lifting.}

At $r=1$, $\mathcal S_1=\mathrm{SEP}$, so the branches are $ab^2/\varepsilon^4,D^2/\varepsilon^2$ and the endpoint costs $\Theta(b/(a-1))=\Theta(\ell)$. At $r=a/2$ the low-rank estimate and the formal continuation of the high-rank bounds agree up to logarithms for $0<\varepsilon\le cf$ at $\widetilde\Theta(D^2/\varepsilon^2)$ while the endpoint costs $\Theta(b)$. The formal crossover $\varepsilon^2=r/a$ matters only inside the proved interval.

Embed dimensions $\lfloor a/r\rfloor,\lfloor b/r\rfloor$ and append $\Phi_r$ per copy. Products lift to rank $r$. Project a unit rank-at-most-$r$ vector $M$ onto the ancillary direction to obtain $X\otimes I_r/\sqrt r$ with squared residual $e$. Singular-value repetition and best rank approximation give $\sum_{i>1}\sigma_i(X)^2\le e$. In singular bases of $X$, for $e\le1/(100r)$ the leading $r$-square block has inverse norm $\le2\sqrt r$ since $\sigma_1^2\ge1-2e$. Off-diagonal blocks have Frobenius norm $\le\sqrt e$. The vanishing Schur complement bounds the remaining corner by $2\sqrt r\,e$ in that norm. Contracting back puts $X$ within $2\sqrt r\,e$ of a product. Thus for any optimal separability witness $Z$ of norm at most one, $Z\otimes\Phi_r+C_r(I-I\otimes\Phi_r)$ is nonnegative on such $M$, using the trivial bound one for larger $e$. Its width is bounded for fixed $r$, so distance loses only a fixed factor. Pulling measurements back through independent ancillary preparation preserves collective, predetermined single-copy and classically adaptive single-copy protocols. In particular, for fixed $r$ and $a\ge2r$ the cost in each model dominates the separability cost at gap $C'_r\varepsilon$ in the reduced dimensions, whenever that promise is nonempty. For $r>1$ the ancillary state has negative partial transpose, so the reduction carries no positive-partial-transpose promise.

\subsection{Supplementary proof I}
\label{app:schmidt-I}

\paragraph*{Proof of the log-free upper bound.}

We prove the $O(rab^2/\varepsilon^4)$ branch. Independently replace each side by $\omega_j=I_j/j$ with probability $1/2$. On traceless inputs the inverse is $4I-2R_A-2R_B$ for full replacements $R_A,R_B$, both trace contractions on Hermitians. Thus alternative outputs are separated from the positive definite member image $K$ by $\delta=\varepsilon/8$.

Round $h(m+u)$ ($m$ integral, $0\le u<1$) unbiasedly to endpoints of $h[m,m+1]$ or $h[m-1,m+2]$, choosing the latter with probability $(1/2-u(1-u))/2$. Variances differ by $2h^2$, giving variance $h^2/2$. Independent real and imaginary rounding gives $\mathbb E P_{\tilde x}=P_x+h^2I_j$. For $\|x\|_2\le2h\sqrt j$ there are $e^{O(j)}$ outcomes by summing $e^{25j-\|z\|_2^2}$ over $\mathbb Z^{2j}$.

In a Schmidt expansion $\sum\sqrt{\lambda_i}u_i\otimes v_i$ omit zero weights and independently round $\sqrt{\lambda_i}u_i$ and $v_i$ for each retained $i$ with squared steps $w_i/a,1/b$, where $w_i=\lceil b\lambda_i\rceil/(4b)$. For the resulting sum $Z$, put $V=\sum w_iP_{v_i},w=\sum w_i$. Cross terms are unbiased, so four times the output equals
$\mathbb E P_Z+\omega_a\otimes B$, $B=\rho_B-V+(1-w)\omega_b$.
Since $V\le(\rho_B+\omega_b)/4,w\le1/2$, $B\ge\tau(B)\omega_b/4$. Thus normalized $B$ mixes $(4P_v+\omega_b)/5$, obtained by rounding unit vectors at $h^2=1/(4b)$ and trace normalization. Weight normalized outcomes by probability times squared norm. Counting $b$ scales per term gives a dictionary of size $M\le e^{Crb}$.

Fix a finite prior $p_i$ on $\rho_i=\sum_j w_{ij}\sigma_j\in K$ in this dictionary. For $k$ copies put $A_i=\rho_i^{\otimes k},B=\mathbb E A_i,A=\mathbb E(A_i\otimes\rho_i)$. Condition these averages on a label sampled with probabilities $w_{ij}$ to obtain $B_j,X_j$, marginal $a_j>0$ after omissions. For $\mathcal D(X,Y)=\tau[X(\log X-\log Y)]$,
$\chi_k=\sum_j a_j\mathcal D(B_j,B)\le-\sum_j a_j\log a_j\le\log M$ by $B\ge a_jB_j$ and log monotonicity. Measure effects $E_l=p_l\mathcal L_B(A_l)$ where $\mathcal L_B(H)=\int_0^\infty(B+uI)^{-1}H(B+uI)^{-1}du$ is the log derivative. They sum to identity and $q_{il}=p_i\tau(A_iE_l)$ is symmetric.

For reference $\sigma\ge\omega_D/2$ set $G=2(L_\sigma+R_\sigma)^{-1}$ using left and right multiplication, $Q(X)=\tau(XG(X))$. The integral $G(X)=2\int_0^\infty e^{-u\sigma}Xe^{-u\sigma}du$ preserves positivity. Multipliers $g_{ij}=2/(\sigma_i+\sigma_j)\le2D$ give $\|G(X)\|_2^2\le2DQ(X)$ and $\|X\|_1^2\le Q(X)$ by weighted Cauchy--Schwarz against the sign. Put $H_j=G(\sigma_j)\le2DI,\ V=\mathbb E Q(\rho)$. The supporting plane of $\mathcal D$ at $(A,B\otimes I)$ evaluated at $(X_j,B_j\otimes(I+hH_j))$ gives
\[
\begin{aligned}
 \chi_{k+1}-\chi_k&\ge\sum_{i,j}p_iw_{ij}\tau[\rho_i\log(I+hH_j)]-h\sum_{i,l,j}q_{il}w_{ij}\tau(\rho_lH_j)\\
 &\ge h\sum_{i,l}q_{il}Q(\rho_i-\rho_l)/2-Dh^2V .
\end{aligned}
\]
Indeed the gradients are $\log A-\log(B\otimes I)+I,-\sum E_l\otimes\rho_l$ and $\log(1+x)\ge x-x^2/2$ for $x\ge0$. Joint convexity follows by integrating $\langle X,(L_Y+uR_X)^{-1}X\rangle-\tau(X)/(1+u)$ over $u>0$. Simultaneous diagonalization gives the log formula, and the first term is the supremum over $Z$ of $2\Re\langle Z,X\rangle-\langle Z,(L_Y+uR_X)Z\rangle$.

The posterior mean $\hat\rho_l=\sum_i q_{il}\rho_i/p_l\in K$ minimizes conditional quadratic risk. Thus the risk is at most $\sum_{i,l}q_{il}Q(\rho_i-\rho_l)$ by comparison with reporting $\rho_l$. Average uniformly over $0\le k<N$ and optimize $h$ using $\chi_0=0$ to get risk $\le4\sqrt{DuV/N}$, $u=\max(1,\log M)$. Start at $\sigma=\omega_D$. In rounds $j=1,\ldots,J=\lceil\log_2\log_2(2D)\rceil$ use the conditional prior, $N=\lceil Du2^{j-J}\rceil$, then $\sigma'=(\sigma+\hat\rho+2\omega_D)/4$. Inverse order gives $Q_{\sigma'}\le4Q_\sigma,Q_{\sigma'}(\hat\rho)\le4$. Thus unconditional moments satisfy $V_j\le8+32\sqrt{2^{J-j}V_{j-1}}$ by Jensen. Here $V_j=\mathbb E Q_{\sigma_j}(\rho)$ with the updated reference. Since $V_j\ge1,V_0\le D$, iteration gives $V_J\le40^2\,2^{\sum_{i\ge0}i/2^{i+1}}D^{2^{-J}}\le6400$. A final $CDu/\delta^4$ copies give risk $\le\delta^2/100$.

On $m=\lceil CD/\delta^2\rceil$ fresh copies measure the spectral resolution of the unordered-pair average of
\[
H=\sum g_{ij}|ij\rangle\langle ji|-G(\hat\rho)\otimes I-I\otimes G(\hat\rho)+Q(\hat\rho)I.
\]
For any symmetric kernel with contraction $Z=\mathrm{Tr}_2[H(I\otimes\rho)]$, variance is
\[
[2\mathrm{Var}_{\rho^{\otimes2}}H+4(m-2)\mathrm{Var}_\rho Z]/[m(m-1)].
\]
Disjoint pairs factor and the $2(m-2)$ pairs sharing one site contract to $\tau(\rho Z^2)$ in either order. Here mean is $w=Q(\rho-\hat\rho)$ and variance $O(Dw/m+D^2/m^2)$ since $\|H\|\le8D$ and $Z=G(\rho-\hat\rho)$ modulo scalars. Accept below $2\delta^2$. Markov gives $w\le\delta^2$ with prior probability at least $0.99$ while alternatives always give $w\ge4\delta^2$. Chebyshev gives error below $1/10$ for large $C$. For any weighted finite input list use its conditional membership prior. Without membership mass always reject. Minimax over acceptance effects on the fixed total budget gives a single test for each finite list. The constraints are closed in the compact effect interval, so the finite intersection property gives one test for all inputs.

\textbf{Sparse representation.} When recording weights in a compression $A=Q\rho Q$, append $\pm1$ with half weights to each compressed unit atom and whiten by $(A+xI)^{-1/2}\oplus1$. The resulting second moment $M\le I$ has $\tau M\le1/x+1$. For both initial barrier gaps use $uI$ with $u=C_1(1/x+1)$ so each inverse-gap potential $\tau(M/u)\le1/C_1$. The added coordinate matters even for $A=I/D,x=2/\sqrt D$, where $1+D/(1+Dx)>1/x$. The entropy proof needs no sparsification, but this initialization also gives a direct weight bound for a sparse approximation. Write $M=\sum P_v$ with weights absorbed into columns. For current gaps $U,L$ with potentials at most $\phi=1/C_1$, shift to $U'=U+(1+\alpha)M,L'=L-(1-\alpha)M$, $\alpha=1/50$. Both stay positive since $M\le\phi L$. Denote the potential decrease and increase by $\Delta_U,\Delta_L$. By the rank-one inverse formula one may subtract $wP_v$ from $U'$ and add it to $L'$ provided
\[
v^*U'^{-1}v+\frac{v^*U'^{-1}MU'^{-1}v}{\Delta_U}
 \le 1/w\le\frac{v^*L'^{-1}ML'^{-1}v}{\Delta_L}-v^*L'^{-1}v .
\]
Summing over columns, the left sum is at most $\phi+1/(1+\alpha)$, the right at least $1/(1-\alpha)-\phi/(1-\phi)$. Indeed the derivative of $\tau(MU^{-1})$ in direction $-M$ is $\tau[(MU^{-1})^2]$ and increases in that direction by diagonalization. Large $C_1$ therefore gives a strict choice. After $\lceil50u\rceil$ steps the two positive gaps sandwich the average within $\alpha+1/50<1/20$ of $M$ in operator norm. The last coordinate bounds total weight before whitening by two.

\subsection{Supplementary proof II}
\label{app:schmidt-II}

\paragraph*{Proof of the random operator lemma.}

Use the sphere moment $\mathbb E P_x^{\otimes j}=\sum_{\pi\in S_j}\pi/(d)_j$ in complex dimension $d$, by Gaussian pairing divided by the radial moment $(d)_j=d\cdots(d+j-1)$. We use the Lipschitz tail $2e^{-cdv^2/K^2}$ about the mean for $K$-Lipschitz functions on products of unit spheres or phase-invariant functions of independent Haar unitaries in Euclidean product metric. Briefly, the sphere has Ricci curvature $2d-2$ and on $SU(d)$, $\mathrm{Ric}(X,X)=\sum_i\|[X,E_i]\|_2^2/4=d\|X\|_2^2/2$ by diagonalizing $X$ and summing over an orthonormal basis. Products retain the minimum curvature $\kappa$. Bochner's identity and the maximum principle give $|\nabla P_tu|\le e^{-\kappa t}P_t|\nabla u|$ for heat flow. Integrating entropy dissipation $\int|\nabla P_tu|^2/P_tu$ and applying weighted Cauchy--Schwarz gives the Bakry--\'Emery logarithmic Sobolev inequality (Bakry and \'Emery, 1985) $\mathrm{Ent}(u)\le\int|\nabla u|^2/u\,/(2\kappa)$. For $u=e^{zF}$ integrate the resulting derivative bound on $z^{-1}\log\mathbb E e^{zF}$ and apply Chernoff.

Use the independent columns, subset and notation of Appendix~\ref{app:schmidt}. The product concentration bound is used for $d\ge2$. For a single vector in dimension one, boundedness suffices for the scalar estimates. Constants in the following estimates are independent of the chosen subset.

\textbf{Norm.} Except with probability $O_G(n^{-10})$, $\|\sum_I(P_i-I_H/H)\|\le C\sqrt m$, hence $\|B\|\le2C\sqrt m$. Indeed for even $d\asymp\log(2n)$, subtract an independent copy by Jensen, insert independent signs by symmetry and apply the Schatten triangle inequality. The trace moment is at most $2^d$ times the signed moment. Surviving cyclic words have $j\le d/2$ indices, each occurring evenly. Expanding inner products averages $G^d$ group choices.

Small-factor inner products form directed edges on (index, group) vertices. Unbalanced graphs vanish by phases. A balanced graph with $v$ vertices and $c$ components has expectation in $[0,q^{c-v}]$. Remove loops and induct per connected component. Eliminating a vertex of indegree $l$ sums port matchings divided by $(q)_l$. Fix one internal matching per remaining component by balance. Each other matching differs by a permutation $\pi$ whose cycles join their ports. Thus at most $\#\pi$ components remain, counting cycles. Induction gives $q^{1-v}\sum_\pi q^{\#\pi}/(q)_l=q^{1-v}$ as upper bound. Merging equal indices makes the graph connected, giving $q^{1-j}$.

For large factors replace $(n)_l$ by $n^l$ and drop group restrictions in the nonnegative pairing sum. Each permutation $\pi$ fixes indices along its $l=\#\pi$ cycles and contributes $n^{\#(\gamma\pi)-d}$ from free coordinates along cyclic shift $\gamma$. Joining cycles by pairwise mergers bounds assignment weight by
\[
\sum_{j\le\min(l,d/2)}d^{2(l-j)}(mqn)^jq^{1-j}\le2qm^{d/2}n^l
\]
since $d^2/n<1/2$ eventually. Summing $n^{l+\#(\gamma\pi)-d}$ gives $\mathbb E\tau((ZZ^*)^d)$ by pairing for a square $n$-dimensional Gaussian with entry variance $1/n$. Two quarter nets give $\Pr(\|Z\|>C+v)\le e^{-cnv^2}$ by scalar testing. Integration bounds the original moment by $qn(C\sqrt m)^d$. Markov proves the claim. For $m=1$ dropping the positive sum and applying this estimate separately with one group gives $B\ge-CI/G$.

\textbf{Restricted negativity.} For $m>1$ condition on all $u$'s. Reshape a Frobenius unit tuple into $q\times n$ matrices $T_g$, setting $a_{ig}=\|T_g^*u_{ig}\|_2^2$. Every $l$-column submatrix of the $u$'s has squared norm at most
$C[1+(l/q)\log(eM/l)+\log(2n)/q]$
except with probability $O_G(n^{-12})$. Indeed scalar tests are subgaussian of scale $C/\sqrt q$ by sphere moments and independence. Quarter nets cost $e^{C(q+l)}$ by volume packing, subsets $(eM/l)^l$. Dividing by $l$ bounds the $l$-th largest $a_{ig}$. Squaring and summing yields $O(1+M/q^2)$ since $\sum_l\log^2(eM/l)=O(M)$.

For a small positive threshold $u$, at most $J=C_G(1+\log(2n)/q)/u+C_G M e^{-cuq}$ columns have any $a_{ig}>u$ by this order bound. For fixed threshold $u$, $J\log(eM/J)$ is arbitrarily small compared with $n$ for large $q,n$, since $M/n\le q^2$. Every such subset of $y$'s has norm at most two per group with exponentially high probability. For unit coefficients the combination norm is 1-Lipschitz with second moment one, so concentration covers a quarter net and all subsets. Entrywise multiplication by the $u_{ig}$ Gram matrix preserves the Gram bound by positivity and unitality. Thus heavy contributions lie between $-4/G$ and four by dropping the positive sum or its diagonal.

The remaining off-diagonal terms are conditionally centered of exponential scale $C_G\max_g a_{ig}/n$ by multiplying subgaussian overlaps. Indeed for centered summands with absolute moments at most $j!b_i^j$, summing the exponential series bounds the log moment generating function of their sum by $2z^2\sum b_i^2$ for $|z|\max b_i\le1/2$. Here the moment bound follows by Cauchy--Schwarz on the two factors and sphere moments. Optimizing the exponential bound gives the Bernstein tail for a fixed test at $\eta$
\[
2\exp[-c_G\min\{\eta^2 n^2/(1+mn/q),\eta n/u\}].
\]
A $\zeta$-net for ranks $\le2k$ in the original $qp\times kh$ shapes costs log size $O_G(n\log(C/\zeta))$ by packing singular values and frames in operator norm since $k(qp+kh)\lesssim_G n$. Include normalized nonzero sums, differences and combinations with $\pm i$ of \textbf{two} net points. Polarization bounds net bilinear forms by a constant. Net errors split by singular values into two admissible tuples of total norm $\le\sqrt2\zeta$. Thus the restricted bilinear supremum satisfies $R\le C+2\sqrt2\zeta R$ and the quadratic lower bound is $-4/G-\eta-2\sqrt2\zeta R$. Choose $G$ large, then $\eta,\zeta$ small, then $u,c_{\rm norm}$ small to cover the net and force large $q$ for $m>1$.

For fixed unit input and output in different groups the same tail with $u=1,\eta=A/\sqrt k$ has exponent at least $c_G A n/k$ for $A\ge1$. Use the truncated model divided by $z\sqrt k$ and a rank-one output test. Constant precision nets for labels, phases in maximum norm and output factors cost log size $O_G(q+h+k+qp+kh)=O_G(n/k)$. Multilinearity up to conjugation extends the estimate by replacing factors one at a time, since the polydisc supremum occurs on the phase torus by coordinatewise maximization. Large $A$ proves the output condition as $n/k=ph\gtrsim_G\sqrt n$.

\subsection{Supplementary proof III}
\label{app:schmidt-III}

\paragraph*{Proof of the witness lemma for many positions.}

Use the blocks of Appendix~\ref{app:schmidt}, with $M$ the full $d\times dh$ coefficient matrix and $M_v$ its $d\times d$ slices in the column label. In formulas involving one slice suppress $v$ and write $M$ for that slice.

For rank at most $r$ choose one rank $r$ projection $P$ containing all columns of $M$. Per slice put $z=\tau M/r,\ p_g=\tau(M[C_g])/k,\ t_g=z-p_g,\ \bar g=3-g$, brackets indicating compression. Sum all forms over slices and sums marked $g$ over positions and both indices. Set $\alpha=2/3$ or $1/2$ respectively. Let
\[
e=\sum_{\rm slices}(\|M\|_2^2-r|z|^2)+E
   =\sum_{\rm slices}\|M-zP\|_2^2+E .
\]
Here $E$ sums squared errors from diagonal targets
\[
A:zI/3,\quad C_g:p_gI,\quad D_g:(z-\alpha t_g-t_{\bar g})I,\quad
 \text{padding}:zI .
\]
Allow $F$, its reverse and connections between $A$ and mains. Penalize all other off-diagonal blocks by squared norm. For main rows to $A$ penalize also squared residuals from the diagonal algebra on the left and Fourier-diagonal algebra on the right. Define
\[
J_*=\Re\sum_g\overline{t_g}
 [\tau(M[D_{\bar g}]-p_g I+\alpha t_{\bar g} I)-\alpha k t_{\bar g}/2].
\]
With $\mathcal D$ all mains set $J_2=0$ for $s=5$, otherwise
\[
\begin{aligned}
 J_2={}&4\Re(\bar z\tau(M[A]))+4k|z|^2/3
 -3(\|M_{A,\mathcal D}\|_2^2+\|M_{\mathcal D,A}\|_2^2)\\
 &+\sum_g[2\Re(\overline{t_g}\tau(M[D_g]-zI))
 +2k|t_g|^2/3+k\Re(\overline{t_g}t_{\bar g})].
\end{aligned}
\]
All forms have bounded norm since $d/r<2,\ \sum_g k|t_g|^2\lesssim\|M\|_2^2$ and each block occurs boundedly often. Substitution gives zero on background vectors and only the identity from $e$ on pure signal vectors.

Rotate labels to concentrate $z\ge0$ in the first slice. Scalar forms are invariant and the output assumption covers all labels. Other slices cost at most $e$ in squared norm. Comparing with $zI$ using $\|I-P\|_2^2\le6k$ gives
\[
\sum_g k|t_g|^2+\|F(M)\|_2^2+|J_*|+|J_2|\lesssim e+kz^2 .
\]
Assume first $e\ll kz^2$ with sufficiently small ratio. Write $Q=I-P,\xi=\sqrt e/z$. Each auxiliary column of $zP$ approximates $p_g$ times its basis vector with total squared error $O(e)$. Individual squared error is $P_{jj}|z-p_g|^2+(1-P_{jj})|p_g|^2$. Thus round $t_g$ to $z\theta_g,\theta_g\in\{0,1\}$ with $\sum k|t_g-z\theta_g|^2=O(e)$. Diagonal targets for $Q$ are now $2/3,\theta_g,\alpha\theta_g+\theta_{\bar g},0$ respectively to total squared error $O(\xi^2)$. Since $Q\le I$ no position is selected twice, and $\|Q\|_2^2\le6k$ bounds the selection count $l$ by a constant.

Remove $A$ and, at each selection, both mains and the selected auxiliary. On remainder $T$, $\|Q[T]\|_2=O(\xi)$ since this holds within each of left mains, right mains and remaining coordinates by penalties, then across them by the positive Gram inequality of Appendix~\ref{app:schmidt}. Thus $\tau(Q[T])\lesssim\sqrt k\,\xi$ by rank. Counting removed traces gives $6=2/3+8l/3+O(\xi/\sqrt k)$ or $5=5l/2+O(\xi)$, forcing $l=2$.

Let $N,C'$ comprise cleared mains and auxiliaries respectively. In $J_*$ round the outer $t_g$ multiplying the trace at cost $O(e)$ since the trace is a diagonal residual. The ordered products cancel the linear terms $\alpha kz\Re t_{\bar g}$ at each selection. Thus on the first slice $M=zP+Y,\ PY=Y$,
\[
J_*=z\Re\tau(M[N]-M[C'])+O(e)\ge z^2\tau(P[N])/2-O(e).
\]
Indeed $z^2\tau(P[C'])\lesssim e$ by whole-column control and $|\tau(Y[S])|\le\sqrt{e\tau(P[S])}$. Hence $K=C_1e+J_*\ge e$ for large $C_1$ in both branches by the crude bound above. If $K\gtrsim kz^2$ that bound suffices throughout. Otherwise $\eta=\sqrt K/z\ll\sqrt k$. All rows and columns of $P$ on $N,C'$ have combined Frobenius norm $O(\eta)$.

Write $S=A\oplus X_1\oplus X_2$ for common and selected mains, $H_1=P[S],Y_1=P_{S,T}$. In Schatten norm notation,
\[
H_1Y_1=O_2(\eta),\qquad H_1-H_1^2=Y_1Y_1^*+R=O_2(\eta).
\]
Indeed $P^2=P,P[T]=I+O_2(\eta),Y_1^*Y_1\le Q[T]$, and the omitted product through $N,C'$ has $0\le R\le I,\|R\|_2^2\le\tau R=O(\eta^2)$ even when $\eta>1$.

For three blocks write $A_{ij}$ for blocks of $3H_1$. Diagonals are $I+O_2(\eta)$, hence $A_{ij}=A_{il}A_{lj}+O_2(\eta)$ for distinct indices. For $B'=A_{01},C''=A_{02}$,
\[
(I-C''C''^*)B'=O_2(\eta),\qquad B'B'^*+C''C''^*=2I+O_2(\eta).
\]
Thus $(B'B'^*-I)B'=O_2(\eta)$ and likewise for $C''$. Singular values above one control positive parts of both deviations from identity, then the sum controls negative parts. Polar decomposition puts both within $O_2(\eta)$ of unitaries, hence also $A_{12}$. The penalties force opposite sides and equal indices since $\eta\ll\sqrt k$. Projecting $A_{10},A_{20}$ into their algebras and rounding moduli gives $H_1=P_*+O_2(\eta)$.

To control $y=\|Y_1\|_2$ round $t_g$ in $J_2$. Half the linear coefficient at $t_g$ is $\tau(M[D_g]-zI)+k(2t_g/3+t_{\bar g})$. Its squared sum divided by $k$ is $O(e)$, so rounding costs $O(e)$. The internal constant at $zP_*$ vanishes and differentiation gives $2z\Re\tau(N_*M[S])$, where $N_*$ has form $\|y_1-Ux\|^2+\|y_2-Vx\|^2$ and kills $P_*$. Internal quadratic errors are $O(K)$. Thus
\[
J_2=z^2(2\tau(N_*Y_1Y_1^*)-6\|(Y_1)_A\|_2^2)+O(K+zy\sqrt K).
\]
Indeed $\tau(N_*H_1^2)=O(\eta^2)$ and $\tau R=O(\eta^2)$. The $PY=Y$ error costs $Cz\sqrt{e\tau(N_*H_1)}$. Replacing both external squared blocks by those of $zP$ costs $O(K+zy\sqrt K)$, with auxiliary and padding connections controlled by $E$.

Now $P_*Y_1=O_2(\eta)$ since $\|Y_1\|\le1$. Each column has at least one penalized main row block. Thus up to total error $O_2(\eta)$ columns are $(x,-Ux,0)$ or $(x,0,-Vx)$. Each contributes $(2\cdot5-6)\|x\|^2$, twice its squared length. Young's inequality gives $K'=C_2K+J_2\ge K+c z^2y^2$ for large $C_2$, and $K'\ge K$ in the crude branch.

For $s=5$, $H_1$ has two diagonal entries $1/2+O(\eta)$. Approximate idempotence forces off-diagonal modulus $1/2+O(\eta)$, hence opposite sides and equal indices. One row entry per column is penalized, so $H_1Y_1=O_2(\eta)$ and the diagonal lower bounds give $y=O(\eta)$. Take $K'=K$.

Together these bounds give $\|F(M)-F^0\|_2^2\lesssim K'$ for the selected block of $zP_*$ with first label. Its image under $B$ lies on the opposite index with rows $I$ and columns $J$ in $N$, including all column labels. Hence
\[
\|M_{I,J}\|_1\le\|P_{I,:}\|_2\|M_{:,J}\|_2\lesssim(\sqrt K/z)(\sqrt K+\sqrt e).
\]
The output condition bounds the cross term by $O(K)$ by trace duality. The self-term vanishes and the squared remainder costs $O(K')$. Hence $CK'+\langle F,BF\rangle$ proves the lemma, including the crude branch. Indeed on pure $F$ only the positive multiple of $e$ survives in $CK'$, giving the same $b_0$ for every pair. Polarization defines the Hermitian operator and convexity extends positivity to all members.

\textbf{Rank-preserving obstruction.} Take $k=1,m=2,U=V=1$, selecting index one at the first left and right positions. Rotate the main vectors $v,w$ at the second right position in the projection image into orthogonal kernel directions $(A-X_L)/\sqrt2,N_L$, with sines $x,y$. Here $X_L,N_L$ are selected and cleared left coordinates. Diagonals on $A,X_L,N_L,v,w$ change by $x^2/2,x^2/2,y^2,-x^2,-y^2$. The $A,X_L$ entry decreases by $x^2/2$. Swapping indices between first left and second right gives
\[
e=3x^4/2+2y^4,\quad J_*=y^2,\quad J_2=2x^2+3x^4/2,\quad
 \langle F,BF\rangle=-\sqrt2xy\sqrt{(1-x^2)(1-y^2)} .
\]
Omitting $J_2$ take $(x,y)=(u,u^2)$, omitting $J_*$ reverse them. A negative cubic dominates any fixed multiple of the remaining quartics.

\subsection{Supplementary proof IV}
\label{app:schmidt-IV}

\paragraph*{Proof of the common plane lemma.}

Use the decomposition, normal coefficients and quadratic estimates of the square case in Appendix~\ref{app:schmidt}. All constants below are uniform in the length of the decomposition.

For three witnesses let $A_i=(a_i(W_l))_{l=1}^3,b_i=\|A_i\|_2$. Call rows good if all three $q_i\le\theta^8,\ 0<\theta\le1/2$. For good rows,
\[
b_j^2\mathrm{dist}(A_i,\mathrm{span}\{A_j,\overline A_j\})^2
 \lesssim\theta^2(b_i^2+b_j^2).
\]
A row of size $O(\theta)$ or a unit-coefficient relation up to $O(\theta)$ with the second row or its conjugate suffices by the Gram determinant. Lower rank gives the former. Put $\alpha^2=1-|\langle n_i,n_j\rangle|^2,\ \kappa=\max(|\langle n_i,x_j\rangle|,|\langle n_j,x_i\rangle|)$.

\begin{itemize}
\item If $\alpha\le\theta$, both kernel angle sines are at most $\theta$. Replacing $x_j$ by $x'_j=(I-P_{u_i})x_j(I-P_{v_i})$ costs at most $2\theta$, with change along $n_j$ at most $\theta^2$ since only the double projection survives. Thus each quadratic on $x'_j$ is $O(\theta^2)$. On the compressed square of size $d-1$ the determinant gives unit coefficients $c,e$ with $X=cx_i+ex'_j$ of rank $\le d-2$. Each witness is positive on this pencil by the common kernel, hence its quadratic on $X$ is $O(\theta^2)$. The lower-rank estimate and replacement back give $cA_i+e\langle n_i,n_j\rangle A_j=O_2(\theta)$ with coefficient norm bounded below.
\item If $\kappa\ge\theta^3$, Hermitian symmetry gives $\langle x_j,n_i\rangle A_i-\langle n_j,x_i\rangle\overline A_j=O_2(\theta^4)$. Normalize coefficients.
\item Otherwise choose a convex combination $W$ making both moduli at least $c$ times their row norms. Join vertices maximizing the respective moduli. Each affine function reaches $b/\sqrt3$ or more at one end, so the interval below $cb$ has length $\le2c/(1/\sqrt3-c)$. For $X=[x_i,x_j],b_*=\min(b_i,b_j)$,
\[
\|X^*WX\|\lesssim\theta^4+b_*\kappa,\qquad
   \sigma_2(WX)\ge c'\alpha b_*-C\theta^4 .
\]
Use both bounds on the off-diagonal entry and the normal Gram determinant divided by trace to lower bound the smaller squared singular value. Since $(W^2-W)_+$ has rank at most one, testing in the kernel of its compression gives $\sigma_2(WX)^2\le\|X^*WX\|$. Thus $\theta^2 b_*^2\lesssim\theta^4+b_*\theta^3$, as needed.
\end{itemize}

For $\tau(W\rho)\le u$ the columns $a(W)=(\sqrt{p_i}a_i(W))_i$ lie within squared distance $O((fu)^{1/5}+u)$ of one fixed complex plane of dimension at most two. Indeed for any triple the bad rows have mass $\le3u/\theta^8$ and squared contribution $O(fu/\theta^8+u)$. Sum the pair estimate with weights $p_ip_j$ on good rows and divide by $\sum_{\rm good}p_j b_j^2$ to select a row plane with squared error $O(\theta^2)$, trivial for zero denominator. Taking $\theta=(fu)^{1/10}$ bounds the third singular value squared as claimed, using boundedness if $\theta>1/2$. Now successively choose three columns farthest from the preceding span, possible by compactness. A zero distance gives exact containment in the preceding span. Otherwise their QR triangular factor is a decreasing positive diagonal times a unit upper triangular matrix with entries of modulus at most one by maximality. The latter has bounded inverse, hence the third distance is at most a constant times the third singular value. The first two columns give the common plane.

%% file: appendices/app_F.tex
\section{Proofs for Multipartite and Many-Qubit Entanglement Testing}
\label{app:multipartite}

\noindent\textit{Proof strategy.}---For fixed $k$ parties, maximizing blocks are protected against splits across arbitrary partition families via four mechanisms: when no allowed block contains all active sites, an active-centered star uses Pyramid-UPB qutrit leaves to preserve all-cut PPT whenever every leaf of the maximizing block has dimension at least $3$ (covering all $q$-block partitions and site-balanced bipartitions via the largest, necessarily active sites, as well as every family in equal dimensions), star edges are omitted altogether for a single prescribed cut (likewise preserving all-cut PPT), and a qubit Bell-star fallback (without a PPT promise) handles arbitrary families whose maximizing block contains an inactive qubit leaf; when an allowed block contains all active sites, the Pyramid-UPB PPT star protects only the active sites (each of dimension $\ge L^{110}\ge 3$) while each remaining inactive site carries a single label qubit paired with a symmetric-support all-cut PPT exterior state---yielding the three-tier hierarchy $\mathrm{SEP}_k\ll\mathrm{BISEP}_k\ll\mathrm{PPT}_k$ and shifted feedback reversal window. For growing $n$ qubits, a noncommutative collective selection POVM with nested projections matches a Pauli-weight-tuned product prior to produce the three-branch phase transition, while Hermite moment-matched finite laws under Pauli partial-transpose basis changes construct simultaneous all-cut PPT ensembles separated by a multi-cut witness at constant distance $2^{-31}$.

For a fixed number of parties, the largest allowed block determines the collective cost of testing partition separability. Classical feedback reverses the ordering of full separability and all-cut PPT testing in an open precision window. For growing qubit systems a Pauli-weight transition intervenes before tomography becomes optimal in exponential order.

Write $P_v=vv^*$ for a column $v$, $\|\cdot\|$ for operator norm, $\|\cdot\|_2$ for Hilbert--Schmidt norm, and
\[
\Delta_{\rm tr}(\rho,\sigma)=\tfrac12\|\rho-\sigma\|_1,\qquad
 \Delta_{\rm tr}(\rho,K)=\min_{\sigma\in K}\Delta_{\rm tr}(\rho,\sigma),\qquad u=\varepsilon^{-2}.
\]
$T_K$ counts independent copies for membership versus distance at least $\varepsilon$, with worst-case success $2/3$. Superscripts $\rm coll,ad,na$ indicate a joint measurement, single-copy measurements with classical feedback, and measurements fixed in advance. Single-copy positive operator-valued measures (POVMs) may jointly measure all parties. Randomization and classical computation are unrestricted.

\subsection{Fixed-party collective hierarchy}

\textbf{Theorem 7.1.} Fix $k\ge3$, $2\le d_1\le\cdots\le d_k$, $d_S=\prod_{i\in S}d_i$, $D=d_{[k]}$, $L=\log(2D)$. For a nonempty family of partitions into at least two blocks set
\[
C_{\mathcal F}=\operatorname{conv}\{P_{\otimes_{U\in\pi}v_U}:\pi\in\mathcal F,\ \|v_U\|=1\},\quad b=\max_{\pi\in\mathcal F,U\in\pi}d_U .
\]
Let $\mathcal P_S$ require a positive partial transpose (PPT) under $\Gamma_S$, which transposes every register in $S$ in the computational basis. Complementary masks differ by full transposition. Write $\mathrm{PPT}_k$ for the intersection over all nontrivial cuts. For $0<\varepsilon\le c_k$ and any nonempty family $\mathcal G$ of nontrivial cuts, identified up to complementation,
\[
T^{\rm coll}_{C_{\mathcal F}}=\widetilde\Theta_k(\min(Db u^2,D^2u)),\qquad
 T^{\rm coll}_{\cap_{S\in\mathcal G}\mathcal P_S}=\widetilde\Theta_k(D^2u).
\]
Tildes hide powers of $L$ only. The first upper bound is log-free, as is its matching lower bound in equal dimensions. For large $D$ the separability lower bound permits both endpoints to be all-cut PPT for the family of all $q$-block partitions ($2\le q\le k$), site-balanced bipartitions, any prescribed cut, and every family in equal dimensions.

Mixtures may change partition between summands. All $q$-block partitions give $b=\prod_{j=q}^k d_j$ by leaving the smallest $q-1$ sites separate. Thus full separability $\mathrm{SEP}_k$ uses $d_k$, biseparability $\mathrm{BISEP}_k$ uses $D/d_1$. For site balance multiply the largest $\lceil k/2\rceil$ dimensions. At $d_i=d,\ \varepsilon=c_0d^{-\alpha}$ with fixed $0<c_0\le c_k$ and fixed $\alpha\ge0$, the power for a largest block of $j$ sites is $\min(k+j+4\alpha,2k+2\alpha)$. PPT has power $2k+2\alpha$. Substituting $j=1,k-1$ gives the following hierarchy by positive powers of $d$
$\mathrm{SEP}_k\ll\mathrm{BISEP}_k\ll\mathrm{PPT}_k$
exactly for $0\le\alpha<1/2$. When $\alpha\ge1/2$, the BISEP and PPT exponents coincide and all three coincide from $(k-1)/2$ onward.

\subsubsection{Collective upper bounds}

Appendix~\ref{app:entropy} gives the log-free collective bounds for product hulls. In block notation the cost is
$O_k(\min\{Du^2\max_{\pi}\sum_{U\in\pi}d_U,D^2u\})$,
hence $O_k(\min\{Db/\varepsilon^4,D^2/\varepsilon^2\})$. For qubit products its uniform bound is $O(2^n n\log(2n)/\varepsilon^4)$. To check the parameters, a local unit sphere has an $r$-net of size at most $(1+2/r)^{2d_U}$ by disjoint balls. At local mesh $2^{-j}/(2k)$ telescope vectors and then projectors. The log covering costs are $O_k(b(j+1))$ and $O(n(j+\log(2n)))$. The partition choice costs $O_k(1)$ per atom. Appendix~\ref{app:multipartite} gives the independent weight-sensitive argument and the universal tomography proof.

\subsubsection{Common ingredients for the lower bounds}

Subsection~\ref{app:multipartite-proofs} below establishes the matrix tail estimate (7A.1), Gaussian pairing bound (7A.2), and random-column estimate (7.1). We use $C_k,c_k$ for adjustable positive constants depending only on the number of parties.

For large $D$ retain data only at sites of dimension $\ge L^{110}$, reserving constant label factors and rounding down. Active factors have size $\ge L^{100}$ and product $N\ge D/L^{O_k(1)}$. Extend witnesses by zero since local compression preserves all product and PPT cones. A witness nonnegative on $K$ gives $\Delta_{\rm tr}(\rho,K)\ge-\operatorname{Tr}W\rho/(2\|W\|)$.

Use a list of $\Theta(m_0)$ real marks with $m_0=h_{\rm mom}^{12},\ h_{\rm mom}=\lceil20L\rceil$, evolving at bounded speeds over $[0,\delta]$ with constant power sums through degree $h_{\rm mom}-1$. Exactly $m_0$ marks move from zero to $-\delta$. Others remain positive. The scalar path in Subsection~\ref{app:multipartite-proofs} below gives maximum magnitude $K=O(h_{\rm mom}^2)$, squared sum $O(m_0)$ and uniformly positive truncated mean. The null and alternative laws sample a uniform position at times zero and $\delta$, respectively.

\subsubsection{Collective separability prior}

For $m$ bounded away from zero draw $M=mN\le N^2$ independent Haar product projectors $P_i$ on active blocks of an allowed partition and independent endpoint marks. With failure $O(D^{-20})$, even for mixed laws and a deleted column, the squared marks sum to $O(M)$ and the truncated marks sum to $\Omega(M)$ by (7A.1). For deterministic $\sum_i w_i^2=O(M),\ |w_i|\le K$, assume either uniformly bounded weights or a transpose splitting some block into two active parts. Then
\begin{equation}
\|\sum_i w_i(P_i^\Gamma-I/N)\|\le C_k\sqrt{\max(1,m)} .\tag{7.1}
\end{equation}
This holds with failure $e^{-\Omega(L^4)}$, including Gaussian product vectors with each active block covariance equal to identity divided by dimension.

With full-rank label $\tau$ of size $g=O_k(1)$ and $\sigma=I/g$ use
\begin{equation}
\rho=(1-a\operatorname{Tr}Z/N)\tau\otimes I/N+(a/N)\sigma\otimes Z,
 \qquad Z=\sum t_iP_i .\tag{7.2}
\end{equation}
For splits use (7.1) directly. Elsewhere discard large positive marks first. Simultaneously $Z^\Gamma\succeq-C_kI$ for bounded $m$, and $Z^\Gamma\succeq0$ for $m\ge m_*(k)$. Small $a\max(1,m)$ ensures deleted backgrounds dominate $\beta I/(gN)$ for fixed $\beta>0$. Reset invalid draws to a fixed state.

Replace one column law at a time given the others. For a good background the state is a channel applied to
$I/(gN)+at V(P)/(\beta N)$, $V(P)=\sigma\otimes P-\tau\otimes I/N$.
This is positive since $t\ge-\delta,\ K=o(N)$ and $a$ is small. The channel retains it with probability $\beta$ and otherwise outputs the normalized background remainder. For a largest data block $p$, independent columns give
$\mathbb E|\operatorname{Tr}VV'|^j\le C_k^j j!/p^j$
by bounding the overlap by $C(\operatorname{Tr}PP'+1/N)$ and using $j!/(p)_j$ on that block. Thus for the difference $H$ of averaged $T$-fold program states, expanding the overlap to power $T$ cancels matched terms and gives
\[
\|H\|_1^2\le(gN)^T\operatorname{Tr}H^2\le4\sum_{j\ge h_{\rm mom}}(C_k Ta^2K^2/(Np))^j .
\]
A sufficiently small ratio makes the sum of square roots and bad-background probabilities over $M$ replacements $o(1)$. In equal dimensions with multiple blocks take $h_{\rm mom}=12k$ instead. Retaining order $h_{\rm mom}$ in every other block gains $O_k((p/N)^{h_{\rm mom}})=O_k(D^{-12})$ in the squared bound. Thus $T\gtrsim_k Np/(a^2 K^2)$. Always condition on promises after comparison. Failure $0.02$ per endpoint changes acceptance gap by at most $0.04$, versus the required $1/3$.

For $J=\{i:t_i=-\delta\}$ put $B=\theta I+\sum_J(P_i-I/N)$. With high probability $|J|\gtrsim M$ and
\begin{equation}
\operatorname{Tr}BZ=\theta\sum t_i-\delta(1-1/N)|J|
 +\sum_{i\in J,j\ne i}t_j(\operatorname{Tr}P_iP_j-1/N)\le-c_kM .\tag{7.3}
\end{equation}
Take $\theta$ small. Conditional cross variance is $O_k(M^2/N^2)$ since the second overlap moment is at most $2^k/N^2$ and distinct unordered pairs are uncorrelated by conditioning on a shared column. For small $m$ one may use $B_-=\sum_J P_i$ by taking $\theta=|J|/N$.

\subsubsection{Protecting a block against all cuts}

Protect sites $U$ containing an active center $u_0\in U$ by a star of $|U|-1$ ancillary pairs joining $u_0$ to each leaf $u\in U\setminus\{u_0\}$. In the PPT star each edge uses the complementary projector $G_e$ to five real orthonormal products $v_j\otimes v_{2j}$, where $v_j$ normalizes $(\cos(2\pi j/5),\sin(2\pi j/5),\sqrt{\cos(\pi/5)})$ modulo five. These products form the Pyramid unextendible product basis (UPB) of Bennett et al. (1999), \emph{Unextendible Product Bases and Bound Entanglement}. Indeed $v_j\perp v_{j\pm2}$ and any three are independent by noncollinearity. Each factor can therefore annihilate at most two local vectors. By compactness $G_e$ has maximum product overlap $1-\eta<1$. Append independent $G_e/4$, invariant under either transpose. For $G=\bigotimes G_e$ replace any witness valid on partitions keeping $U$ intact by
\[
W=W_0\otimes I+\|W_0\| I\otimes(I-G)/\eta .
\]
Tracing out edge registers preserves separability on intact partitions. Because the star connects $U$, any split product has mixed product marginal on a broken edge, so $G\preceq G_e\otimes I$ makes the penalty cover the worst negative value. This single witness covers the hull with constant norm loss and zero penalty on both priors. Without a PPT promise one may instead use a Bell star centered at $u_0$, taking $G_e$ to be a Bell projector ($\eta=1/2$) and appending Bell pairs across all $|U|-1$ edges.

Suppose no allowed block contains every active site. Protect a block $U$ attaining $b$ and sample on a partition containing it. For $D\ge D_0(k)$, any block $U$ attaining $b$ contains at least one active site $u_0$, since a block of solely inactive sites has dimension $<L^{110k}<D^{1/k}\le d_k\le b$. In the PPT star centered at $u_0$, every leaf $u\in U\setminus\{u_0\}$ has degree one and needs only a single qutrit register ($3\le d_u$), while the active center $u_0$ has dimension $\ge L^{110}\gg 2\cdot 3^{k-1}$ and accommodates all $|U|-1$ qutrit edge registers plus its label qubit. For the lower bound without a PPT promise, if $U$ contains an inactive site of dimension two, use the Bell star centered at $u_0$ instead (each leaf needs only dimension $2\le d_u$). For the symmetric families take the largest sites, necessarily active in $U$, and for a prescribed cut omit edges. On one active site inside and one outside place labels
\[
\Phi=P_{(|00\rangle+|11\rangle)/\sqrt2},\quad \tau=(I+2\Phi)/6,\quad R=I/2-\Phi .
\]
By Haar averaging $\tau=\int P_z\otimes P_{\bar z}\,dz$, $R^{\Gamma_U}$ is the singlet projector, $\operatorname{Tr}R\tau=0,\operatorname{Tr}R\sigma=1/4$. Thus the null is separable on the generating partition, and both sides are PPT for $m\ge m_*$ with PPT edges.

Use $W_0=R\otimes B$. Alone it gives $-\theta/2$ on Bell labels and maximally mixed data across a cut keeping both labels together. Every intact allowed partition contains $U$ as an entire block by maximality. Conjugate that block and contract the labels with the singlet. The resulting data vector tests $B^{\Gamma_U}$ and lies in a tensor product of at most two-dimensional subspaces per block by the label slices. Normalized directions have log covering size $C_k b_1\log(C_k/r)$ at radius $r$ by covering orthonormal frames and a coefficient sphere of dimension $\le2^k$, where $b_1\le b$ is the largest allowed data block.

Subsection~\ref{app:multipartite-proofs} below proves $B^{\Gamma_U}$ is nonnegative on all these directions for $m_*\le m\le c_kN/b_1$. No lower bound on the contraction length is needed.

By (7.1) and (7.3) the witness has norm $O_k(\sqrt m)$ and expectation $\le-c_k am$. Take $a=C_k\varepsilon/\sqrt m$, $m=\lfloor\min(c_k N/b_1,c'_ku)\rfloor$, enlarging $C_k$ then shrinking $c'_k$. Each block misses an active site so $m\ge m_*$ for large $D$ and small gaps. Since $p\ge b/L^{O_k(1)}$ this proves the bound, with constant losses for equal dimensions. A Bell pair with a spectator shows that BISEP can fail PPT. Conversely the BISEP alternatives are genuinely multipartite entangled and bound entangled across every cut. PPT persists under tensor powers and local Kraus operations by conjugating transposed factors, limiting Bell overlap to $1/2$ by transposing $\Phi$.

If an allowed block contains all active sites, protect just them and contract them to a center in intact partitions. Give each of the $s\ge1$ remaining sites one label qubit and the center $h_{\rm lab}-s$ at one active site, $h_{\rm lab}=\max(6,s+1)$. We need a strictly PPT boundary point of this reduced hull.

The symmetric-support lemma in Subsection~\ref{app:multipartite-proofs} below gives an exterior all-cut PPT state after grouping.

The maximally mixed $\sigma$ is interior since products of small signed traceless basis perturbations of its factors span and average to it. The last member $\tau$ toward the exterior state retains positive identity weight. A supporting $R$ vanishes there with $\operatorname{Tr}R\sigma>0$. Only finitely many reduced families occur. Use (7.2) with one Haar block, $M=\lfloor cN\rfloor,\ a=C_k\varepsilon$. Strict margins and the lower bounds on $Z^\Gamma$ preserve every PPT condition. Null data stay inside the center block. Filtering there by $\sqrt{B_-}$ then discarding data validates $R\otimes B_-$ on intact partitions. Apply the PPT star and the negative pairing above to get distance $\gtrsim_k a$ and cost $\gtrsim_k N^2u/L^4$, sufficient since $D/b\le L^{110k}$. The PPT lower bound and the bounded-dimensional cases follow jointly with Theorem 7.2.

\subsection{Single-copy testing and reversal under feedback}

\textbf{Theorem 7.2.} In the same small-gap range, for nontrivial cuts $S$ only, put $P=d_k,\ B=D/d_1,\ x_S=\min(d_S,d_{S^c}),\ y_S=D/x_S$, and
\[
F(z)=D^2u\min(zu,D),\quad G(z)=D^2uz,\quad
 h_*=\max_j d_j/\prod_{i<j}d_i,\quad X=\max_S x_S,\quad
 H=\max\{X\min(u,X), (D/d_1^2)\min(u,d_1)\}.
\]
Entries give matching orders up to powers of $L$, or lower and upper bounds in brackets.

\begin{center}
\small
\begin{tabular}{@{}lrr@{}}
\toprule
Property & Fixed design & Classical feedback \\
\midrule
$\mathcal P_S$ & $G(D)$ & $G(y_S)$ \\
${\rm PPT}_k$ & $G(D)$ & $G(B)$ \\
${\rm SEP}_k$ & $F(P)$ & $[h_*F(P)/P,F(P)]$ \\
${\rm BISEP}_k$ & $F(B)$ & $[G(H),F(B)]$ \\
\bottomrule
\end{tabular}
\end{center}

Thus the hardest cut for adaptive PPT isolates a smallest party. For equal dimensions at $\varepsilon=c_0d^{-\alpha}$ with fixed $0<c_0\le c_k$ and fixed $\alpha\ge0$, the SEP power after subtracting $2k+2\alpha$ is $\min(1+2\alpha,k)$ in both models. The corresponding PPT powers are $k$ and $k-1$. Consequently SEP costs strictly less collectively and with fixed designs, but strictly more with feedback, in each case by positive powers of $d$ precisely when
\[
(k-2)/2<\alpha<(k-1)/2 .
\]
At $\alpha=(k-2)/2$ the adaptive single-copy exponents tie (while SEP still beats PPT collectively and with fixed designs), and at $\alpha=(k-1)/2$ both the collective and fixed-design exponents tie (while PPT still beats SEP with feedback). The adaptive BISEP interval has ratio at most $d$ in equal dimensions and closes for even $k,\ \alpha\ge k/4$ by $X=d^{k/2}$.

\subsubsection{Upper bounds}

The Haar POVM in dimension $p$ returns an unbiased matrix estimate with directional variance at most three times the squared Hilbert--Schmidt norm. By the Haar estimates in Subsection~\ref{app:multipartite-proofs} below, two independent batch means suffice to estimate the minimum squared Hilbert--Schmidt distance over the product hull to accuracy $\varepsilon^2/D$ using $O_k(D^2bu^2)$ copies. Haar tomography gives $O(D^3u)$, and the same product-net argument gives $O(n\log(2n)4^nu^2)$ for qubit SEP.

For each tested cut $A|B'$ of sizes $x\le y$, estimate each marginal to operator error reciprocal to its dimension, assigning total failure below $1/20$. Find states $\sigma_A,\sigma_{B'}$ within these errors of the estimates, requiring internal all-cut PPT for the intersection problem. Reject on infeasibility. True null marginals qualify by partial trace. Set
\[
J=I+x(\sigma_A\otimes I+I\otimes\sigma_{B'}^{\mathsf T}),\quad
 C=J^{-1/2},\quad M=C\rho^{\Gamma_{B'}}C .
\]
Then $\|M\|\le\|\rho\|_2\le1$. With $r$ tested cuts (one or all) and $\gamma=\varepsilon/(4rD)$, if all $M\succeq-\gamma I$, add $\gamma\sum J^{\Gamma_{B'}}$ to $\rho$. Each term repairs its own cut and is positive under every required transpose. Since $\operatorname{Tr}J\le3D$, normalization costs at most $3rD\gamma<\varepsilon$. Hence an alternative must fail preprocessing or have a bad eigenvalue.

By the power iteration argument in Subsection~\ref{app:multipartite-proofs} below, a single-copy measurement estimates $Mw$ without bias with covariance $\preceq C_k\|w\|^2 I/x$. Apply $\ell=\lceil C_kL/\gamma\rceil$ noisy steps of $I-M$ from a Gaussian start, with $C_k(D/x)\ell$ new copies per step. The null is contractive and a bad eigenvalue gives gain at least $(1+\gamma)^\ell$. The second-moment estimate separates these cases with error below $1/(10r)$. Marginal estimation costs $O_k(y^3)$, giving total $O_k(yD^2uL^2)$ per cut.

\subsubsection{A common comparison for Gaussian priors}

We give the differentiation argument also needed in Appendix~\ref{app:multipartite}. In each group let independent $z_i\sim{\mathcal{CN}}(0,I/p)$ enter the state through $\sum_{i,v}t_{iv}L_v(P_{z_i})$, where conditional on the remaining factors each $L_v$ is a fixed Hermiticity-preserving, traceless linear map ($\operatorname{Tr}L_v(X)=0$ for all $X$). Write $f$ for acceptance probability and
$(\mathcal D_v)_{ab} f=df[L_v(E_{ba})]$
using matrix units and complex-linear extension. Put $D_i=\sum_v t_{iv}\mathcal D_v$. Assume $\sum_i t_i^{\otimes j}$ constant within each group for $1\le j<h$. Integration by parts, replacing $z_{ib}$ by $p^{-1}\partial_{\bar z_{ib}}$, gives
\[
\mathbb E z_i^*(Uf)z_i=p^{-1}\mathbb E\operatorname{Tr}(Uf)
         +p^{-1}\mathbb E z_i^*(UD_i f)z_i .
\]
The derivative hits the left conjugate or inserts $\sum_c z_{ic}\sum_v t_{iv}L_v(E_{cb})$ on the right. Starting with $U=\dot D_i$, all trace terms vanish on summation since
$\sum_i\operatorname{Tr}(\dot D_iD_i^{j-1})=j^{-1}\partial^{\rm coeff}\operatorname{Tr}\sum_iD_i^j=0$.
Every ordered coefficient is a tensor moment and scalar derivatives commute, permitting cyclic rotation under the trace. Consequently
\begin{equation}
\partial\mathbb E f=p^{1-h}\sum_i\mathbb E z_i^*(\dot D_iD_i^{h-1} f)z_i .\tag{7.4}
\end{equation}
This identity holds for smooth bounded tests with bounded derivatives. We justify its application to acceptance probabilities by smooth truncation.

For fixed history write the POVM as $d M\,d\nu$ in physical dimension $d$, with $\operatorname{Tr}M=1,\ \int M\,d\nu=I/d$. The density $l=d\operatorname{Tr}M\rho$ has matrix score $S_{tv}=\mathcal D_v l/l$ of conditional mean zero, since $(\mathbb E_{t-1}S_{tv})_{ab}=d\int\operatorname{Tr}[M L_v(E_{ba})]\,d\nu=\operatorname{Tr}L_v(E_{ba})=0$. Differentiate the product of affine densities at fixed record. Only ordered assignments to distinct times remain. They equal the phase average of
$\prod_{j=1}^h(\sum_t\omega_t S_{tv_j})$
with the same independent phases in every factor, $\omega_t=2e^{i\phi_t}$, density $(1+\cos\phi_t)/(2\pi)$. Their first moment is one and all higher positive integer moments vanish. Multiply by the acceptance indicator and average. Formula (7A.1) on real and imaginary parts, followed by H\"older, bounds each factor in $L^h$, preserving the matrix order.

For collective tests at $\rho\succeq cI/d$ suppose the traceless maps $L_v$ have Hilbert--Schmidt operator norm at most $a/d$, $p\le d$. Then
\begin{equation}
\|\mathcal D_{v_1}\cdots\mathcal D_{v_h} f\|
 \le\sqrt{h!}(C a\sqrt T)^h .\tag{7.5}
\end{equation}
For the scalar mark path specified in Appendix~\ref{app:multipartite} and constructed in Subsection~\ref{app:multipartite-proofs} below with $h=\lceil20L\rceil$ (more generally, any scalar mark path matching through degree $h-1$ with $\max_{i,\theta}|t_i(\theta)|=O_k(L^2)$, $\sum_i\int|\dot t_i(\theta)|\,d\theta\le D^{O_k(1)}$, and polynomially bounded maps and ambient dimension), $p\ge L^{100}$, polynomially many columns, $Ta^2\le D^{O_k(1)}$, and $a=O_k(1)$ (more generally $aL^3/p=O_k(L^{-\eta})$ for a fixed $\eta>0$), Subsection~\ref{app:multipartite-proofs} below proves the following criterion. Suppose the path dominates $cI/d$, unmarked scores have norm $O_k(a)$ and the sum of predictable scalar bounds on their conditional squares is $\le p^2/L^{12}$, allowing failure $e^{-\Omega(L^4)}$. Then (7.4) yields endpoint acceptance gap $o(1)$.

\subsubsection{Isolating one cut}

On one label qubit per party use the Greenberger--Horne--Zeilinger (GHZ) projector $K=P_{(|0^k\rangle+|1^k\rangle)/\sqrt2}$, $g=2^k,\ \tau=(I-K^{\Gamma_S})/(g-1)$, $E=I/g$. On the target cut the transpose has kernel projector $K$. Every inequivalent transpose, including the physical matrix, dominates $I/(2g-2)$ since every nontrivial GHZ split has two equal Schmidt weights. Take one active data block on the retained dimensions of Appendix~\ref{app:multipartite}, $p=N,\ J=\lfloor c_0N/m_0\rfloor$ independent groups of marks acting on independent $z_i\sim{\mathcal{CN}}(0,I/N)$, and
\begin{equation}
Z=\sum_i t_iP_{z_i},\quad Y=Z+\eta(C_0I+G_0),\qquad
 \rho=N^{-1}[(1-a\operatorname{Tr}Y/N)\tau\otimes I+a E\otimes Y^{\Gamma_S}].
\tag{7.6}
\end{equation}
The independent Hermitian Gaussian $G_0$ has real orthonormal coordinates of variance $1/N$. Its law is transpose invariant on every subset, so a sphere net gives simultaneous norm bound $C_0$ with exponentially small failure.

On cut $T'$ the data transpose is $S\triangle T'$. Treat all data as one Gaussian block. On a genuine data split, equation (7.1) and the mean give bounded norm. For a trivial data transpose, $Z\succeq-\delta P_0$ up to full transposition, with $P_0$ the zero-node column sum of bounded norm by (7.1). These estimates hold along the path by a $D^{-10}$-mesh, bounded speeds and column norms at most two by exponential tails. Since $|\operatorname{Tr}Y|=O(N)$, small $a$ preserves strict positivity on the retained physical space and every other cut. Initially $Y\succeq0$, giving all-cut PPT. Finally $W=K^{\Gamma_S}\otimes P_0^{\Gamma_S}$ has bounded norm, is nonnegative on $\mathcal P_S$, and pairs to $a\operatorname{Tr}P_0Y/(gN)$. Since $\operatorname{Tr}P_0^2\ge\sum_{i\text{ at node }0}\|z_i\|^4$, the negative term in $\operatorname{Tr}P_0Y$ is at most $-\delta Jm_0/2$ by column length concentration. The remaining columns contribute in expectation $O(c_0Jm_0)$ by independence, and noise at most $2\eta C_0\operatorname{Tr}P_0$. Take $c_0,\eta$ small and apply Markov to get distance $\gtrsim_k a$ with probability $0.99$. Set $a=C_k\varepsilon$.

Equation (7.5) applies with amplitude $O_k(a)$ by Hilbert--Schmidt isometry. In (7.4) each order costs $O_k(L^2\sqrt{hT}a/N)=O_k(L^{-5/2})$ at $T\le N^2/(a^2L^{10})$, proving the collective PPT lower bound for any family containing $S$. For one copy, with $A=\operatorname{Tr}_{\rm label} M/g,\ c_M=\operatorname{Tr}M(\tau\otimes I)$, the score is
\[
S_t=ga(A^{\Gamma_S}-c_MI/N)/l .
\]
For a pure projector the square of its partial transpose is the tensor product of its marginals with the transposed side conjugated, by Schmidt decomposition. Bound the smaller marginal by identity and integrate the larger using POVM completeness. Convexity of the matrix square extends this to subnormalized mixtures. Hence $\int(A^{\Gamma_S})^2d\nu\preceq C I/y'$ for larger retained side $y'$, even if the other has size one. Since $l\ge c_k$, the conditional square is at most $C_k a^2 I/y'$, proving the adaptive lower bound at $T=N^2y'/(a^2L^{13})$. Taking $S=\{1\}$ gives $y_S=D/d_1$ and hence $\widetilde\Theta_k(D^3/(d_1\varepsilon^2))$ with the simultaneous repair. The alternatives still pass every inequivalent cut.

For a fixed design the extra Gaussian term permits transferring derivatives in high-variance directions to its density. Subsection~\ref{app:multipartite-proofs} below gives the stronger budget $T=N^3/(a^2L^{16})$. Restoring discarded factors costs only powers of $L$, proving both PPT rows.

\subsubsection{Product priors and the feedback dimension factor}

Use retained factors $n_1\le\cdots\le n_b=p,\ N=pq$, here indexing individual sites. In each group share the first $b-1$ independent circular Gaussian vectors $v_i$ of covariance $I/n_i$ among all columns, with independent last vectors $z_l$. Let $P_{gl}$ be their product outer products. Use (7.6) with $Y=\sum_{g,l}t_l P_{gl}$, no data transpose, the Bell label $\tau$ of Appendix~\ref{app:multipartite} on the last and one other active site, and $E=P_{|01\rangle}$. Choose
\[
s=\min(cq/L^{20},c'u),\quad J=\lfloor sN/m_0\rfloor,\quad
 \mu=Jm_0/N,\qquad a=C_k\varepsilon/\sqrt s .
\]
Here $g$ indexes groups and $l$ indexes columns. First suppose $q>1$, so $s$ can be kept above a large constant.

The shared-column estimates in Subsection~\ref{app:multipartite-proofs} below give $c_k\le l_t\le C_k L^2$ along the path. The initial state is fully separable. Writing $P_0$ for the sum at the moving zero node, the alternative witness $R\otimes(P_0-\mu I+\theta I)$ has norm $O_k(\sqrt s)$ and expectation $\le-c_k as$ for small fixed $\theta$. Thus the gap is $\gtrsim_k a\sqrt s$. For $q=1$ use the one-site construction in the same proof with $a=C_k\varepsilon$.

We next bound how much the measurements can reveal. Fix a column and put $A=\langle01|M|01\rangle$. Contract $A$ against the vectors on subset $I$ and trace the rest to obtain $f_I$. Write $n_I=\prod_{i\in I}n_i$. Leaving only $i$ open gives $A_{il}\succeq0$ with trace $f_{\hat i}$, $\hat i$ denoting all other factors, and $\int A_{il}d\nu\preceq C_k I/N$. Writing $v_{jl}$ for the factor vectors and $c_M$ as in the preceding score, the score for the outer product of vector $i$ is
\[
S_{it}=\frac{4a}{l_t}\sum_{l\ {\rm affected}}t_l
 (A_{il}-c_M I\textstyle\prod_{j\ne i}\|v_{jl}\|^2/N).
\]
Here $l_t$ denotes the density. For (7.4) take one last-factor term without its mark.

Control a suffix of factors of minimum dimension $n_*$, leaving product $R_*$ uncontrolled. Use the suffix maximizing $n_*/R_*$, put $H_0=100(k+1),\ \zeta=e^{-L^4}$, and pad to
\[
T=\left\lfloor N^2n_*/(a^2R_* L^{3H_0+100})\right\rfloor\ge N^{3/2}.
\]
For every column and subset $I$, let $U,V$ be its uncontrolled and controlled parts. Require on each prefix, for both reference measures and observed point masses $\kappa_t$,
\begin{equation}
\sum_t\int(f_I-L^{H_0} f_U/n_V)_+\,d\kappa_t\le T\zeta .\tag{7.7}
\end{equation}
Using $A_{il}^2\preceq f_{\hat i}A_{il}$, insert the bound for $f_{\hat i}$ plus excess, integrate by completeness and use bounded norms on excess. The $O(L^{12})$ terms and $O(L^2)$ weights give jump $O_k(aL^{14})$ and total predictable scalar variance
\begin{equation}
V_i\le C_k a^2 L^{H_0+30}T R_* n_i/N^2.\tag{7.8}
\end{equation}
The trace correction contributes only $O_k(a^2 L^{28}T/N^2)$. For fixed designs take every factor controlled and only the reference constraint. For a fixed effect each successive ratio adding a factor is a Gaussian quadratic form of a trace-one positive matrix, with $j$-th moment at most $j!/n_i^j$ by convexity. Zero denominators give zero. H\"older and $j=\lceil L^4\rceil$ make expected excess $e^{-\Omega(L^4\log L)}$. Integration and Markov give (7.7) without a union over time. Equation (7.8) for the last factor therefore permits $T=N^2p/(a^2 L^{H_0+60})$.

For feedback, (7A.3) bounds the norm of the sum of observed positive matrices by $O_k(TL^2/N)$. In (7A.4) this removes a factor $n_i$ from the score variation, preserving posterior curvature and closing (7.7) by first crossing. Equation (7.8) then gives $V_b\le C_kn_*p/L^{2H_0+70}$, sufficient for (7.4). Substituting $a,s$ gives $F(P)$ for fixed designs and $h_* F(P)/P$ with feedback up to powers of $L$, since the best retained suffix ratio agrees with $h_*$ up to discarded factors. If the maximizing site was discarded, its ratio was at most $L^{110}$ and the first retained ratio is at least one. The proof also applies with two parties.

\subsubsection{The sharp rectangular reduction}

For a chosen cut reserve one label qubit at every site on each nonsingleton side. Append the product $P$ of the internal GHZ projectors to a rectangular input $\rho$, splitting the two data factors locally within their sides. Denote the embedding by $E$. If $d=\Delta_{\rm tr}(\rho,{\rm SEP}_{S})$, then
\[
d/2\le\Delta_{\rm tr}(E\rho,{\rm BISEP}_k)\le d .
\]
Tensoring a nearest state gives the upper bound. Trace duality and convex minimax give an effect $F$ with $d=\operatorname{Tr}F\rho-h,\ h=\max_{\mathrm{SEP}_S}\operatorname{Tr}F\sigma$. Set $c=(1-2h)_+$. Padding can first be removed locally by projecting onto the embedded subspace and resetting the complement to a fixed local state, preserving every separable cut. The effect $(F+cI)\otimes P/(1+c)$ has expectation at most $(h+c)/(1+c)$ on the main cut by discarding labels, and at most $1/2$ on every other cut by a split GHZ factor. Thus the gap is $d/(1+c)$. For dimensions $(m,2m,2m)$ take a maximally entangled data pair on sites 1 and 2 with pure spectator. Its input distance is $1-1/m$ by projection and dephasing. The output distance is $1/2$ by dephasing the appended Bell pair and testing the output projector, whose largest Schmidt weights are $1/m,1/(2m),1/2$. The ratio tends to $1/2$, proving optimality.

Pulling each POVM back through $E$ preserves feedback. For the extreme cut the second dimension is $\prod_{j>1}\lfloor d_j/2\rfloor\ge B/3^{k-1}$. If smaller than $d_1$, then $d_1^2\le B<3^{k-1}d_1$, a bounded system. In general the retained sides are within fixed factors of $x_S,y_S$. If a side collapses to one, then $d_1=O_k(1)$ and the extreme cut already suffices. In particular, with $b'=\prod_{j>1}\lfloor d_j/2\rfloor$,
\[
T_{\mathrm{BISEP}_k}^{\rm ad}(\mathbf d,\varepsilon)\ge
 T_{\mathrm{SEP}_2}^{\rm ad}(d_1,b',2\varepsilon).
\]
Use the rectangular result at $2\varepsilon$, shrinking $c_k$ accordingly. Since $h_*=\max(x_S,y_S/x_S)$ for two factors, the adaptive lower bound is $G$ evaluated at $\max(x_S,D/x_S^2)\min(u,x_S)$. Its two terms maximize at $X,d_1$, respectively. The fixed-design bound follows at $d_1$. These labels need not preserve PPT.

Subsection~\ref{app:multipartite-proofs} below covers bounded dimensions by mixing two GHZ phases.

\subsection{The Pauli-weight phase transition}

\textbf{Theorem 7.3.} Let $D=2^n$. Uniformly for large $n$ and $0<\varepsilon\le c$ with absolute $c>0$,
\[
T_{\mathrm{SEP}_n}^{\rm coll}=2^{\pm o(n)}\mathcal F_n(u),\qquad
 \mathcal F_n(u)=u\max_{0\le w\le n}\binom nw\min(u,3^w).
\]
The upper loss is polynomial in $n$. The lower loss is at most $2^{O(\sqrt{n\log n})}$ and is polynomial for $u\le3^{(3/4-\eta)n}$ at fixed $\eta>0$.
For $u=2^{\beta n+o(n)},\ A=\log_2 3$, the limiting base-two exponent per qubit is
\[
E(\beta)=
 \begin{cases}
 1+2\beta&0\le\beta\le A/2,\\
 2\beta+H_2(\beta/A)&A/2\le\beta\le3A/4,\\
 2+\beta&\beta\ge3A/4.
 \end{cases}
\]
Indeed the binomial probability at its mode gives $2^{nH_2(w/n)}/(n+1)\le\binom nw\le2^{nH_2(w/n)}$, where $H_2(x)=-x\log_2 x-(1-x)\log_2(1-x)$. Maximize $H_2(x)+\min(\beta,Ax)$ and add $\beta$. The two unrestricted maxima occur at $3/4$ for the tilted entropy and $1/2$ for the ordinary entropy. Between them the maximum is at the join. Values and slopes agree at both seams since $H_2'(x)=\log_2((1-x)/x)$. In particular
\[
\varepsilon=2^{-n/2}\quad\Longrightarrow\quad
 \log_2 T=[2+H_2(1/\log_2 3)]n+O(\log n)
 =2.949955527188\ldots\,n+O(\log n).
\]
Substitution of $b=2$ and $u=D$ in the fixed-party formula would give exponent three, contradicting this upper bound even up to polynomial factors in $n$.

For Bloch product projectors $P_x$ let $\Pi_w$ project onto Pauli strings with exactly $w$ nonidentity factors. Write $L_w=\binom nw3^w$, $p_w=\binom nw/D$, and $K_w(x,y)=\operatorname{Tr}P_y\Pi_wP_x$. The Pauli expansion in Subsection~\ref{app:multipartite-proofs} below gives $\operatorname{rank}\Pi_w=L_w$ and $\|\Pi_wP_x\|_2^2=p_w$. Their ratio $D3^w$ determines which part of the covering argument is cheaper.

\subsubsection{Collective selection and verification}

We give the measurement details. Among at most $M$ candidates each with at most $M$ Hermitian checks $X$ of norm $\le R$ and variance $\le v$, suppose one candidate has every mean $\le0$. With probability $1-\xi$ one can return a candidate with all means below $\delta>0$, using
$t=O(1+\xi^{-2}\log(2M)(v+R\delta)/\delta^2)$ copies.
For $0<\xi<1/4$, the selection proof in Subsection~\ref{app:multipartite-proofs} below constructs a single POVM for these generally noncommuting checks.

This also proves the $O(D^2u)$ tomography bound used above. Halve a known trace-norm radius $r$, starting at two. Cover states in the ball at radius $r/16$ with $33^{D^2}$ points by volume. For each pair $A,B$ test the predicted expectations of $\pm\operatorname{sgn}(A-B)$ to tolerance $r/16$, with $\delta=r/16$. Comparison to a nearest point gives error below $r/2$. Stop below $\varepsilon/2$ and test nearest-set distance. Failure budgets $c2^{-j/2}$ counting backwards sum to a small constant and costs sum geometrically.

Take $u\le3^n$, since otherwise $\mathcal F_n\ge D^2u/(n+1)$. Write $z=\varepsilon/[1000(n+1)],\ G=z^2/[100D(n+1)],\ x_j=2^{-j}$. We first construct nested projections $Q_0=I,\ldots,Q_n$ on null inputs, with rank removed at step $j$ at most $8/x_j$ and
\[
\|(Q_j\rho Q_j-x_jI)_+\|_2^2\le4jG .
\]
The construction of nested projections in Subsection~\ref{app:multipartite-proofs} below costs $\operatorname{poly}(n)/G$ copies. Reject whenever an imposed rank or budget is exceeded.

Set $Q_{n+1}=0,\ \mathcal L_j(A)=Q_j A Q_j-Q_{j+1}A Q_{j+1}$. This Hilbert--Schmidt projection retains cross terms. Its output rank is at most twice the rank removed, hence at most $32/x_j$. At $x=x_j,\ w=z\sqrt x$, cover nulls to Hilbert--Schmidt error $w/100$. For $3^i\le u$ cover the entire unit ball in the corresponding sum of spaces. For the remaining weights average $O(1+p/w^2)$ product projectors rounded to $w/1000$, then take the projection onto those weights, $p=\sum_{3^i>u}p_i$, since mean squared error is at most $p$ divided by sample count. The identity $\sum_{3^i\le u}L_i+Dpu=\sum_i\binom ni\min(3^i,u)$ bounds the log size by
\[
{\rm poly}(n)(1+\sum_{3^i\le u}L_i+Dpu)
 \le{\rm poly}(n)\mathcal F_n(u)/u .
\]
Compress and project onto $0\preceq B\preceq xQ_j,\ \operatorname{Tr}B\le1$, then apply $\mathcal L_j$. Nonexpansion and spectral clipping error $\le0.2w$ give a candidate within $w/4$ of the true layer. Compare candidates separated by at least $2w$ along their normalized difference $V$, using both signs, tolerance and gap $w/4$. Since $\|V\|\le2x/w$, variance is at most $x+0.2w\|V\|$, by pairing $V^2$ against the compressed state. Selection thus costs ${\rm poly}(n)\mathcal F_n(u)$ and returns $C_j$ within $3w$ by comparison to the good candidate.

Require a single $\sigma\in\mathrm{SEP}_n$ satisfying $\|\mathcal L_j(\sigma)-C_j\|_2\le3w$ at every layer, using each layer's own $w$. Reject if infeasible. Independently measure the average over unordered copy pairs of
\[
(Q_j^{\otimes2}-Q_{j+1}^{\otimes2}){\rm SWAP}
 -C_j\otimes I-I\otimes C_j+\|C_j\|_2^2 I .
\]
Its mean is $v=\|\mathcal L_j\rho-C_j\|_2^2$, variance $O(v/t+1/t^2)$ on $t$ copies. Disjoint pairs are uncorrelated, sharing one copy gives the variance of $\mathcal L_j\rho-C_j$ by partial expectation, and the kernel is bounded. Thus $O(n/w^2)$ copies separate $v\le9w^2$ from $v\ge36w^2$ with sufficiently small total error. If every layer is below the latter threshold the feasible state's trace norm error is at most $\sum_j9w\sqrt{32/x_j}<2\varepsilon$. This proves soundness even when the estimation guarantees fail on alternatives. Use failure probabilities inverse polynomial in $n$ for the successive searches and verify with fresh samples conditional on the record. All costs fit since $Du\le(n+1)\mathcal F_n(u)$.

\subsubsection{A matching product-state prior}

Reserve two Bell labels as in Appendix~\ref{app:multipartite}, leaving $q=n-2,\ N=2^q$. Use $p_j,L_j,K_j$ for these $q$ sites. Write $\omega=\tau\otimes I/N$. The random sign construction in Subsection~\ref{app:multipartite-proofs} below gives $T=\Omega(Du)$ for every sufficiently small gap.

Round $\log_3u$ clipped to $[q/2,3q/4]$ to a nearest even $w$. Set
$H_*=\min(L_w,Np_wu),\ M=\lfloor H_*/q^{16}\rfloor,\ m=M/N$.
Then $\mathcal F_n\asymp uH_*$ by the two binomial modes, bounded adjacent ratios near the optimum and convolution with two extra sites costing at most 36. If $m<q^{12}$ the baseline suffices. Otherwise choose $l=1$ for $u\le3^{q/2}$, and elsewhere the largest $l\le w$ with $s=\sum_{1\le j<l}L_j\le M/q^{12}$. Put $P=\sum_{j\ge l}p_j$. We have
\[
P/p_w\le 2^{O(\sqrt{q\log q})}.
\]
Indeed in the first case $p_w\gtrsim1/q$, and otherwise $H_*\asymp L_w$. Multiplying $L_{j-1}/L_j=j/[3(q-j+1)]$ backwards $b$ times from $w$ gives at most $Ce^{-cb^2/q}$ by summing the log ratios. Thus $O(\sqrt{q\log q})$ steps suffice, each increasing $p_j$ by at most four, and the upper tail is $O(qp_w)$. Below $3/4$ by any fixed fraction only $O_\eta(\log q)$ steps are needed.

Take nodes $-1,0,1,Bj^2$, $B=1000,\ 1\le j\le h=20q$. Put $b_x=\prod_{y\ne x}(x-y)^{-1}$. Normalize the positive and negative parts of $b_x/b_{-1}$ separately as alternative and null. Taking the leading coefficient in Lagrange interpolation matches moments through $h+1$. The ratio at 1 is $\prod_j[(Bj^2+1)/(Bj^2-1)]\le1.01$. At $Bj^2$ the absolute ratio is
$4\prod_i(1+1/(Bi^2))(h!)^2/[(B^2j^4-1)(h-j)!(h+j)!]$.
Thus negative mass $\pi\ge1/4$, common mean $0<c\le\mu\le\pi/20$ by the first large node and summing $5/(Bj^2)$ on the null side, and $|t_i|\le K=Bh^2$.

Draw all marks and product directions independently. Set
\[
Z_x=2I/N+\Pi_{\ge l}P_x,\qquad
 \rho=\omega+(a/N)\sum_{i=1}^M t_i(\sigma\otimes Z_{x_i}-2\omega).
\]
Let $\phi(x)$ collect the functions $3^{j/2}\prod_{r\in S}x_{r,b_r}$ for strings of weights $1\le j<l$. They are orthonormal and $\|\phi(x)\|^2=s$. Integration against uniform product measure gives
\[
\sum t_i Z_{x_i}=\sum t_iP_{x_i}
  +\int P_y\sum t_i(1-\langle\phi(x_i),\phi(y)\rangle)\,dy .
\]
The compensating density in the integral lies between $\mu M/2$ and $2\mu M$ with failure $O(N^{-10})$. Indeed marks concentrate by (7A.1), and the centered kernel sum has summands bounded by $Ks$ with variance $\le K^2s$. The exponent $\gtrsim M/(K^2s)\gtrsim q^8$ beats a local $1/(8q)$-net, which suffices by separate affinity as each linear coefficient is bounded by the supremum. For $s=0$ this sum vanishes. Also (7A.1) gives $\|\sum t_i(P_{x_i}-I/N)\|\le m$ with exponent $\gtrsim m/K^2$. These bounds hold for mixtures and deleted columns. Thus for $am$ small the null has a separable decomposition and backgrounds dominate $I/(12N)$. Restoring any column is safe since $\|Z_x\|\le3$ and $aK=o(1)$.

For $f_x(y)=K_w(x,y)/p_w$ and any index set $J$ independent of directions, the even-weight kernel bound in Subsection~\ref{app:multipartite-proofs} below gives $\inf_y\sum_{i\in J}f_{x_i}(y)\ge-1$ with high probability.

Take $J=\{i:t_i=-1\}$ and $B_0=p_wI+\sum_J\Pi_wP_{x_i}$. Thus $R\otimes B_0$ is nonnegative on products. Local invariance and trace give $\mathbb E(\Pi_wP_x)^2=p_wI/N$, so (7A.1) gives $\|B_0\|\le C(qp_w+\sqrt{qmp_w})=O(\sqrt{qmp_w})$. Its witness expectation times $4N/a$ is
\[
2p_w\sum t_i-p_w|J|+\sum_{i\in J,j\ne i}t_j K_w(x_i,x_j).
\]
The first terms give at most $-\pi Mp_w/2$ with high probability. The remainder has conditional variance at most $2K^2 M^2p_w^2/L_w$ by unordered-pair orthogonality. Thus distance is $\gtrsim a\sqrt{mp_w/q}$. Choose $a=C\varepsilon\sqrt{q/(mp_w)}$, so $am\le Cq^{-15/2}$.

Replace one mark at a time, fixing the remaining background $\omega'$ and the current direction. Write the state as $\omega'+tV$. Orthogonality gives $b=\operatorname{Tr}V(\omega')^{-1}V\le Ca^2(P+1/N)/N$. The cross kernel with inverse background is $1+btt'$ by tracelessness. As in the baseline the squared trace norm of the difference of averaged powers is at most
$4\sum_{j\ge h+2}(TbK^2)^j$
by moment cancellation. Make the ratio at most $1/4$. Summing square roots and bad-background probabilities over $M\le N^2$ costs $o(1)$. Endpoint conditioning gives $T\gtrsim N/(a^2 P K^2)\asymp Mu p_w/(qK^2 P)$, proving Theorem 7.3.

\textbf{Polynomial factors.} Abbreviate $\mathcal F=\mathcal F_n(u)$. For the upper bound use $L_i,p_i$ on all $n$ sites and let $M$ denote the list size in the selection bound. For $u>3^n$, $\mathcal F\ge D^2u/(n+1)$ by summing the shell sizes, so tomography costs $O((n+1)\mathcal F)$. Otherwise $\log(1/G)=O(n)$, $G^{-1}=O(n^3Du)$ and $Du\le(n+1)\mathcal F$. Use failure budgets $\xi=c/n^2$ for the $O(n^2)$ searches and scalar remeasurements, with $c$ sufficiently small.

In the nested construction $l=O(n)$ and $\eta^{-2}=O(n^2)$. Each approximation uses $O(n^3/x)$ product atoms. Local nets of mesh $c\eta x/n$ cost $O(n^2)$ in log cardinality per atom, since $x\ge1/D$. Enumerating up to $D$ ranks adds only $O(n)$, so $\log(2M)=O(n^5/x)$ for the search list. With gap $\delta=c/l=\Omega(1/n)$ and $v+R\delta=O(nx/G)$, the selection bound gives
\[
O\bigl(n^4(n^5/x)(nx/G)n^2\bigr)=O(n^{12}/G)
\]
copies per search. The scalar remeasurement fits the same bound by Chebyshev. The total is $O(n^{14}/G)=O(n^{18}\mathcal F)$.

At each layer $w^2\asymp x/(n^2u)$ and $1/x\le D$. The ball net costs $O(n\sum_{3^i\le u}L_i)$ in log cardinality and the rounded tail costs $O(n^2(1+p/w^2))$. Since
\[
\sum_{3^i\le u}L_i+Dpu=\sum_i\binom ni\min(3^i,u)\le(n+1)\mathcal F/u,
\]
the combined log cardinality is $O(n^5\mathcal F/u)$, also for pairs. With $v+R\delta=O(x)$ and $\delta=w/4$, selection costs $O(n^4(n^5\mathcal F/u)x/w^2)=O(n^{11}\mathcal F)$ per layer, hence $O(n^{12}\mathcal F)$ in total. Verification uses $\sum_{j=0}^n O(n/(z^2x_j))=O(n^3Du)$ copies. The full upper bound therefore fits $O(n^{24}\mathcal F)$.

For the lower bound return to the product prior on $q=n-2$ data sites, where $H_*\asymp\mathcal F/u$. If $m<q^{12}$ then $H_*<q^{16}(Nq^{12}+1)=O(Nq^{28})$, so the baseline $\Omega(Du)$ gives $\Omega(q^{-28}\mathcal F)$. Otherwise $M\asymp H_*/q^{16}$ and $K=O(q^2)$, so the last comparison gives $T\gtrsim q^{-21}\mathcal F p_w/P$. The tail ratio bound thus gives, in both cases,
\[
T\gtrsim n^{-60}2^{-C\sqrt{n\log(2n)}}\mathcal F .
\]

\subsection{Exponential separation at fixed qubit gap}

\textbf{Theorem 7.4.} Put $D=2^n$. For sufficiently large $n$ and $0<\varepsilon\le2^{-31}$, absolute constants suffice in
\[
\begin{aligned}
 T_{\mathrm{SEP}_n}^{\rm coll}&=O(2^n n\log(2n)u^2),&
 T_{\mathrm{PPT}_n}^{\rm coll}&\ge2^{2n-O(\sqrt{n\log n})},\\
 T_{\mathrm{SEP}_n}^{\rm ad}&\le T_{\mathrm{SEP}_n}^{\rm na}
 =O(4^n n\log(2n)u^2),&
 T_{\mathrm{PPT}_n}^{\rm na}&\ge T_{\mathrm{PPT}_n}^{\rm ad}
 \ge2^{3n-O(\sqrt{n\log n})}.
 \end{aligned}
\]
Thus at fixed $0<\varepsilon\le2^{-31}$ the PPT costs are $4^{n+o(n)}$ collectively and $8^{n+o(n)}$ in either single-copy model. The SEP upper bounds are those of Appendix~\ref{app:entropy} and Appendix~\ref{app:multipartite}. We prove the lower bounds with a single constant-distance pair of priors.

\subsubsection{Partial transposes as changes of basis}

Use $m$ of the $n$ qubits as a register $F$, leaving $B$. Put $d=2^m,\ N=d^2$. Let $U_v$ be Pauli strings on $F$ indexed modulo phase by $v\in(\mathbb F_2^2)^m$, and ${\rm Ad}_U X=UXU^*$. On one qubit
\[
Y X^{\mathsf T}Y=\tfrac12(\operatorname{Ad}_{\sigma_x}
 +\operatorname{Ad}_{\sigma_y}+\operatorname{Ad}_{\sigma_z}-{\rm id})(X)
\]
by evaluation on the Pauli basis, with $Y=\sigma_y$. Thus conjugated transposition on $S\subseteq F$ sends coefficients of $\sum_v t_v{\rm Ad}_{U_v}$ to $H_S t$, with $H=\mathbf{1}\mathbf{1}^{\mathsf T}/2-I_4$ on $S$ and identity elsewhere. These symmetric orthogonal matrices preserve ones and multiply by symmetric difference. Let $\mathcal A=\{H_S e_v\}$, $L_0=dN,\ |t|_*=\max_{a\in\mathcal A}|a^\top t|$. This union of $d$ bases satisfies
\[
\sum_a aa^\top=dI,\qquad \sum_b|a^\top b|^{j-1}=(1+2^{3-j})^m
 \le J=(3/2)^m\quad(j\ge4),
\]
since bases differing at $l$ sites have $4^l$ overlaps of magnitude $2^{-l}$ per row.

\subsubsection{Exact tensor moments with small coordinates}

Fix $\eta=2^{-12},\ \lambda=4$, an even order $k\ge4$ local to this proof and $m=\lceil C_m k\log(2k)\rceil$. We build coefficient vectors $t_i(\theta)$, $0\le\theta\le\pi/2$, with constant tensor sums through order $k$. For the minimal qualifying multiple $P$ of $2L_0$ constructed in Appendix~\ref{app:multipartite}, the first $P$ are equally repeated $\pm\lambda\sin\theta\, a$ over $\mathcal A$. All others will satisfy $|t_i|_*\le\eta$.

The Hermite construction in Subsection~\ref{app:multipartite-proofs} below gives length $M_0=O_\eta(P)$, $\log M_0=O_\eta(k^2\log(2k))$, squared norm sum at most $17P$, and coordinates and speeds bounded by four in every basis. A cosine term fixes the second moment. Moving groups of columns in fixed directions corrects the higher moments.

\subsubsection{A spectral estimate retaining the common Gaussian column}

Let $D=dab,\ a\le b$ be the data split, allowing $a=1$. For independent $g_i\sim{\mathcal{CN}}(0,I_D/D)$ put
\[
Z_s=\sum_{i,v}s_{iv}({\rm Ad}_{U_v}(P_{g_i}-I/D))^{\Gamma_a}.
\]
If $\sum s_{iv}^2\le D\eta^2,\ |s_{iv}|\le K\eta,\ 1\le K\le a,\ b/(NK)\ge2q$ for even $q$, then
\begin{equation}
\Pr(\|Z_s\|>324\eta)\le D e^{-q}.\tag{7.9}
\end{equation}
Subsection~\ref{app:multipartite-proofs} below counts the joint label constraints. Replacing $I/D$ in the centering by $\|g_i\|^2I/D$ amounts to trace removal $\Pi X=X-I\operatorname{Tr}X/D$ and costs a factor at most two.

\subsubsection{Simultaneous positivity and distance}

Take $k$ the largest even integer below $c\sqrt{n/\log(2n)}$ with $c$ small enough that $M_0\le D^{1/3}$. Thus $m=O(\sqrt{n\log n})$. Put $\delta=2^{-29}$, repeat the table $\lfloor\delta D/P\rfloor$ times with independent columns and denote the total first-group count by $P_*\in[\delta D/2,\delta D]$. Total energy is $\le17\delta D<D\eta^2$. Fix $A\subset B$ of size 14 and set
\[
L_v=\Gamma_A\circ{\rm Ad}_{U_v}\circ\Pi,\qquad
 X(\theta)=\sum_{i,v}t_{iv}(\theta)L_v(P_{g_i}),\qquad
 \rho(\theta)=(I+X(\theta))/D .
\]
For every mask $T'$, after conjugation the coefficients are $H_{T'\cap F}t_i$ and the data transpose is $A\triangle(T'\cap B)$. Replace the entire mask by its complement if needed to transpose the smaller data side, changing the coefficient basis as well. This preserves spectrum. For $q=2n^3$ the larger side satisfies $b/(NK)\ge2^{(n-5m)/2}/K\ge2q$ for all constants used. Initially use (7.9) with $K=1$, valid even for an empty data transpose. Orthogonality preserves the squared norm sum. Since $648\eta<1/4$, a union bound over the $2^{n-1}-1$ nontrivial cuts and the physical class gives
\[
\Pr\{\forall T',\ \rho(0)^{\Gamma_{T'}}\succeq3I/(4D)\}
 \ge1-D^2e^{-q}.
\]
For each fixed intermediate or final time the physical side has $a=2^{14}=\lambda/\eta$, allowing $K=\lambda/\eta$. Thus $\Pr(\|X(\theta)\|>1/4)\le De^{-q}$ uniformly pointwise.

At the endpoint let $\mathcal I$ index the $s=P_*/2$ negative columns $-\lambda a_i,\ a_i=H_{S_i}e_{v_i}$. Sum the witnesses
\[
W_i=\sum_v(a_i)_v({\rm Ad}_{U_v}P_{g_i})^{\Gamma_A}
 =Y_{S_i}({\rm Ad}_{U_{v_i}}P_{g_i})^{\Gamma_{A\cup S_i}}Y_{S_i}^*,
 \qquad W=\sum_{i\in\mathcal I} W_i ,
\]
where $Y_S$ denotes the product of Pauli $Y$'s. Each $W_i$ satisfies $W_i^{\Gamma_{A\cup S_i}}\succeq0$ by unitary conjugation. These cuts are nontrivial since $A$ and $B\setminus A$ are nonempty. Therefore $\operatorname{Tr}W\sigma\ge0$ for every $\sigma$ in the intersection. By (7.9) at $K=1/\eta$ and energy $s$, $\|W-sI/D\|\le324\eta$ with high probability, so $\|W\|\le1$.

Write $C_i=\Pi W_i$ and $X_j$ for column contributions. For negative columns $X_i=-4C_i$. Trace and Hilbert--Schmidt isometry yield
\[
D\operatorname{Tr}W\rho=\sum_{i\in\mathcal I}
 [\|g_i\|^2-4(1-1/D)\|g_i\|^4]
 +\sum_{i\in\mathcal I,j\ne i}\operatorname{Tr}C_i X_j .
\]
The first sum is $(-3+o(1))s$ by exponential length tails. The second has mean zero and variance $\le2sD^{-2}N\sum_j\|t_j\|^2=O(N)$. Indeed Wick gives covariance $D^{-2}\Pi$ for $C_i$. Cauchy--Schwarz gives $\mathbb E\|X_j\|_2^2\le N\|t_j\|^2$, and only identical or reversed pairs contribute. As $N=D^{o(1)}$, the cross term is at most $\delta D/8$ in absolute value with probability tending to one. Thus the expectation is $\le-\delta/2$ since $s\ge\delta D/4$. The distance to the intersection is at least $\delta/4=2^{-31}$.

\subsubsection{Indistinguishability along the path}

Let $h=k+1$. Apply (7.4) with $p=D$ and state maps $L_v/D$. In the region $I+X\succeq I/2$ the $h$-th root of the derivative bound (7.5) is $B_T=C\sqrt{hT}$. For feedback refine each effect to $w_z P_z$ with unit $z$. Its score is
\[
S_{tv}=\frac{U_v^*P_z^{\Gamma_A}U_v-I/D}{D\langle z,\rho z\rangle}.
\]
It is conditionally centered, of norm at most four. The squared transpose is bounded by $I_A\otimes\operatorname{Tr}_A P_z$, whose weighted sum is $2^{14}I$. Thus conditional squares are $\preceq C2^{14}I/D$. By the common-phase calculation and (7A.1) take $B_T=C(\sqrt{T(n+h)/D}+n+h)$.

To justify (7.4) globally multiply acceptance as a function of $X$ by the indicator of $I+X\succeq5I/8$ smoothed by $h+2$ ball convolutions of total radius $1/32$. It agrees with acceptance near $I+X\succeq3I/4$ and vanishes outside the half-margin region. The ball-density derivative bound in Subsection~\ref{app:multipartite-proofs} below under ``Collective derivatives and the variance criterion'' and insertion of at most $h$ matrices of trace norm at most one into distinct slots give a global derivative bound $e^{O(h\log D)}$ including index contractions for $T\le D^3$. The exceptional contribution at each time is therefore $e^{-n^3+O(n^2)}$ by Cauchy--Schwarz, (7.9) and $\mathbb E\|g_i\|^4\le2$. No simultaneous event over continuous time is needed.

Coordinates and speeds have $\ell_1$ norms at most $4N$, and there are $O_\eta(D)$ columns. Hence (7.4) bounds the absolute derivative of mean smoothed acceptance by
\[
C_\eta D^2(C_\eta NB_T/D)^h+o(1).
\]
For $p'=2$ collectively and $p'=3$ with feedback take $T=\lfloor D^{p'}/(N^2 n^4D^{8/h})\rfloor$. The parenthesis is at most $D^{-3/h}$, since the square-root term costs $O(\sqrt{n+h}\,n^{-2}D^{-4/h})$ and the additive term is $D^{-1+o(1)}$. Integration over $[0,\pi/2]$ gives an $o(1)$ gap. Smoothed acceptance lies in $[0,1]$ and agrees with actual acceptance on both promised endpoint events, so conditioning costs $o(1)$. This contradicts the required gap. Finally $4m+4\log_2 n+8n/h=O(\sqrt{n\log n})$, proving both lower bounds. Fixed designs are included in the feedback model. The construction establishes the fixed-gap exponents without specifying an optimal dependence on a vanishing PPT gap.

\subsection{Supplementary proofs for multipartite testing}
\label{app:multipartite-proofs}

\subsubsection{Matrix concentration and random columns}

A Hermitian martingale with differences $X_t$ bounded by $B$ in norm and conditional squares bounded by $v_t I$ satisfies, in dimension $p$, up to stopping before $\sum v_t>V$,
\begin{equation}
\Pr(\max_j\|\sum_{t\le j}X_t\|>x)\le2p\exp[-c\min(x^2/V,x/B)].\tag{7A.1}
\end{equation}
Indeed $\mathbb E_{t-1}e^{\theta X_t}\preceq e^{C\theta^2v_t}I$ by expansion for $|\theta|B\le1$. Golden--Thompson makes the trace exponential of the scaled sum minus its scalar compensator a supermartingale. Stop at first crossing and optimize both signs. Integrating gives $L^h$ norm $O(\sqrt{V l}+Bl)$, $l=h+\log(2p)$. For completeness, the trace inequality $\operatorname{Tr}e^{A+B}\le\operatorname{Tr}e^Ae^B$ follows by a product limit. First triangularize $PQ$ for positive $P,Q$. Squared diagonal entries are bounded by the diagonal of $(PQ)^*PQ$, so Jensen gives $\operatorname{Tr}(PQ)^{2j}\le\operatorname{Tr}(P^2Q^2)^j$. Iterate on $e^{A/2^l},e^{B/2^l}$ and take the product limit.

For even $r$, $\gamma=(1\ldots r)$, let $c(\pi)$ count cycles and $e_\pm=r+1-c(\pi)-c(\gamma^{\pm1}\pi)$. Transposition length $r-c(\pi)$ gives $e_\pm\ge0$ and $e_++e_-\ge r-2c(\pi)$ using the quotient $\gamma^2$. For a standard circular complex Gaussian square matrix $G$ of size $z\ge2r$,
\begin{equation}
\sum_\pi z^{-e_+}=z^{-1}\mathbb E\operatorname{Tr}(GG^*/z)^r\le108^r. \tag{7A.2}
\end{equation}
Pair unbarred entries with barred ones, leaving $c(\pi)$ column and $c(\gamma\pi)$ row indices. Pairing follows from $\mathbb E g^a\bar g^b=\mathbf{1}_{a=b}a!$. Two $1/4$-nets give $\Pr(\|G\|>t\sqrt z)\le9^{4z}e^{-zt^2/4}\le e^{-zt^2/8}$ for $t\ge10$, giving $100^r+(8/z)^r r!$ by integration. Dividing Gaussian moments by the independent squared-radius moment $(z)_j=z\cdots(z+j-1)$ of a sum of unit exponentials gives $\mathbb E P_v^{\otimes j}=\sum_{\pi\in S_j}U_\pi/(z)_j$ for Haar $v$, with $U_\pi$ permuting factors.

\textbf{Proof of (7.1).} Symmetrize the even trace moment $r\asymp L^4$ by independent copies and signs. Jensen and the triangle inequality cost $2^r$ and leave only even multiplicities. In a block $z=ab$ a word with $l$ letters of multiplicities $h_i$ contributes
\[
\sum_{\pi\ {\rm preserving\ letters}}a^{c(\gamma\pi)}b^{c(\gamma^{-1}\pi)}
 /\prod_i(z)_{h_i},
\]
since transposition reverses one trace connection. Bound the denominator below by $z^r$ (exact for Gaussian vectors of covariance $I/z$). Extract $z^{1-l}$, leaving $a^{-d_+}b^{-d_-}$ with $d_\pm=r+1-l-c(\gamma^{\pm1}\pi)$. Number letters by first occurrence. Assigning actual labels to this canonical word costs $(CM)^l K^{r-2l}$ by the squared sum. Absorb $K^{r-2l}$ in half the deficits of one split block since $d_++d_-\ge r-2l,\ a,b\ge K^2$, or pay $C_k^r$ for bounded marks. The sum of $Z^{-d_+}$ over canonical words and preserving permutations is $\le2\cdot108^r$ for $Z\gg r^2$ by grouping (7A.2) at $\lfloor Z\rfloor$ by equal column indices, since $\prod_{i=0}^{l-1}(1-i/\lfloor Z\rfloor)\ge1/2$. Retain one active side per block, even at square-root dimension, and sum words independently after bounding $N^{1-l}M^l\le N\max(1,m)^{r/2}$. Markov proves (7.1).

\subsubsection{A scalar path with constant moments}

For any $h\ge8$ use the initial nodes $0,\ldots,6,16j^2$ ($1\le j\le h-7$), with multiplicities $m_0=h^{12}$ at small nodes and $\lceil m_0j^{-12}\rceil$ elsewhere. With current positions $t_i$, multiplicities $m_i$ and $b_i=\prod_{l\ne i}(t_i-t_l)^{-1}$ evolve
$\dot t_i=-m_0b_i/(m_i b_0)$.
The coefficient of degree $h-1$ in the interpolation formula for $x^{j-1}$ vanishes. Thus $\sum m_i\dot t_i t_i^{j-1}=0$ for $1\le j<h$. At square nodes $|b_i/b_0|=O(j^{-12})$ from six extra denominators and
$\prod_{l\ne j}l^2/|l^2-j^2|=2(r!)^2/[(r-j)!(r+j)!]$ for $r=h-7$. Other ratios are bounded by convergent products. Moving nodes by $\le1/4$ changes bounds by constant factors since reciprocal spacings have bounded row sums. Thus speeds stay bounded on a fixed interval $[0,\delta]$, only the zero node becomes negative, ending at $-\delta$. Maximum magnitude $K=O(h^2)$, group size and sum of squares are $O(m_0)$. Sampling a position uniformly at either endpoint matches moments through $h-1$ and gives a constant probability of a negative mark under the alternative. At the null, the contribution from node 1 alone bounds the mean away from zero. Bounded second moments uniformly control the tail mean by $C/R$ above threshold $R$.

\subsubsection{Uniform positivity on the contracted directions}

For the frame directions of Appendix~\ref{app:multipartite} and $m\le c_kN/b_1$ positivity follows uniformly. Given marks, $X_i(v)=Nv^*P_i^{\Gamma_U}v$ is nonnegative of mean one and third moment $\le6^k$ by whole-block conjugation and Haar moments. Clip at $A\sqrt m$. The bias in $N^{-1}\sum_J X_i$ is $\le6^k/A^2$. Clipped differences have second moment $\le C_k\|v-w\|^2$ by factoring squared amplitudes and Cauchy--Schwarz. Apply (7A.1) to centered increments over consecutive $2^{-j}$-nets within $3\cdot2^{-j}$ and the initial net. Union with tail parameter $C_k b_1(j+1)$ gives bounds
\[
C_k[2^{-j}\sqrt{mb_1(j+1)/N}+A\sqrt m\,b_1(j+1)/N]
\]
with joint probability $0.999$. Sum to mesh $c_k\theta/\sqrt m$ and extend the original form by (7.1). The sum costs $O_k(\sqrt{c_k}+Ac_k\log^2(2m)/\sqrt m)$. Large $A$ then small $c_k$ make total loss below $\theta$.

\subsubsection{An exterior PPT state in symmetric support}

On the symmetric subspace of $h\ge6$ qubits the cone positive under every transpose including identity has dual consisting of compressions of $\sum_T Y_T^{\Gamma_T}$ with $Y_T\succeq0$ on the product of the symmetric side spaces. Outputs are supported there by real symmetric projections. The average coherent projector on $z^{\otimes h}$ becomes positive definite there since for $z=(1,x+iy)=(1,w)$ the coordinates $\bar w^i w^j$ are independent polynomials. Pairing with this average bounds each $\operatorname{Tr}Y_T$ along convergent sums, proving closedness and hence equality by separation. Every dual form on these vectors is a real sum of squares by diagonalization. Yet $1+x^4y^2+x^2y^4-3x^2y^2$ is nonnegative by arithmetic--geometric mean, representable since both complex degrees are $\le6$, and cannot be such a sum. Each polynomial squared would have degree $\le3$ and be constant on both axes, leaving only $xy,x^2y,xy^2$ besides constants, impossible for the negative $x^2y^2$ coefficient. Separation and trace normalization yield an all-PPT state outside the coherent hull. A biseparable decomposition in symmetric support would have each component there. Across its product cut two qubits have marginal $\xi\otimes\xi$ with swap expectation $\operatorname{Tr}\xi^2=1$, forcing identical pure factors. Thus the exterior state remains outside after grouping.

\subsubsection{Haar estimates and fixed designs}

The Haar POVM $pP_z\,dz$ in dimension $p$ returns $Y=(p+1)P_z-I$. The second and third Haar moments give $\mathbb EY=\rho$ and, for $H=H^*$ with $H_0=H-I\operatorname{Tr}H/p$,
\[
\mathbb E(\operatorname{Tr}H_0Y)^2
 =\tfrac{p+1}{p+2}(\operatorname{Tr}H_0^2+2\operatorname{Tr}\rho H_0^2)
 \le3\|H_0\|_2^2 .
\]
Since $\operatorname{Tr}Y=1$, for every Hermitian $H$ we have $\operatorname{Var}(\operatorname{Tr}HY)=\operatorname{Var}(\operatorname{Tr}H_0Y)\le3\|H_0\|_2^2\le3\|H\|_2^2$. For rank-one projectors the $j$-th moment of the corresponding expectation of $Y+I$ is at most $2^j(j+1)!$ by the same permutation formula, giving sample mean tails $2e^{-ctv^2}$ at $v\le1$ by exponential series. Thus a $1/4$-net gives operator error $v$ in $O(p/v^2)$ copies. Also $\mathbb E\|\bar Y-\rho\|_2^2=O(p^2/t)$, giving trace tomography in $O(p^3u)$.

In dimension $D$ take two independent $t$-sample means $Y_1,Y_2$. Their trace product estimates purity with variance $O(1/t+D^2/t^2)$ by expanding around $\rho$ and conditioning on one centered error. Let $g=1/(4Du)$. The atom nets above at local radius $1/(8k)$ control the supremum of absolute product expectations within a factor two, since fixing the other vectors gives a compression of norm at most that supremum. With $t=Cg^{-2}$ times the log net size, purity and all linear terms $\operatorname{Tr}Y_1\sigma$ have error at most $g$ with probability $0.95$. Minimize
$\operatorname{Tr}Y_1Y_2-2\operatorname{Tr}Y_1\sigma+\operatorname{Tr}\sigma^2$
over the hull and compare with $8g$. The minimum squared Hilbert--Schmidt distance is zero or at least $16g$ by $\|A\|_1\le\sqrt D\|A\|_2$. This proves the $F$ bounds and $O(n\log(2n)4^nu^2)$ for qubit SEP.

\subsubsection{Implementing the adaptive power iteration}

In the notation of the simultaneous PPT repair in Appendix~\ref{app:multipartite}, for $v=Cw=\sum s_j a_j\otimes b_j$ in Schmidt form, send a pure input of coefficient matrix $\Psi$ through Kraus maps
$\Psi\mapsto(\Psi b_j,\Psi^{\mathsf T}\bar a_j)/\sqrt2$.
Orthonormality bounds the sum of effects by $I$, with zero output for the remainder. Vectorize the upper right block of the direct-sum Haar estimate times $2s_j$. Averaging over branches gives
$\sum_j s_j\Psi b_j a_j^{\mathsf T}\bar\Psi$, exactly the coefficient matrix of $\rho^{\Gamma_{B'}}v$, extending by linearity. The traceless off-diagonal moment bound on real and imaginary parts gives directional second moment at most a constant times
$\sum s_j^2\Pr(j)=\langle v,(\rho_A\otimes I+I\otimes\rho_{B'}^{\mathsf T})v\rangle/2$.
Since each true marginal is bounded above by its candidate plus twice the estimation tolerance, multiplying the output by $C$ estimates $Mw$ with covariance $\preceq c\|w\|^2 I/x$.

Starting at standard complex Gaussian $w_0$, iterate $w_{j+1}=Qw_j+\xi_j,\ Q=I-M$, with centered error from $t=C_k(D/x)\ell$ fresh copies per step and $\ell=\lceil C_k L/\gamma\rceil$. Put $b_j=\operatorname{Tr}Q^{2j},\ u_j=D+b_j$. Adjoin $D$ ones to the spectrum. Nonnegative covariance of increasing powers gives $u_i u_{j-1-i}\le2D u_{j-1}\le4Du_j$. Orthogonality of centered updates gives
\[
\mathbb E\|w_j-Q^jw_0\|^2\le \frac c{xt}\sum_{i<j}b_{j-1-i}\mathbb E\|w_i\|^2
 \le u_j[(1+4cD/(xt))^j-1],
\]
by induction using $\mathbb E\|w_i\|^2=b_i+\mathbb E\|w_i-Q^iw_0\|^2$.
Under the null $b_\ell\le D$, while a bad eigenvalue gives $b_\ell\ge(1+\gamma)^{2\ell}\gg D$. When $b_\ell>0$ the normalized ideal squared norm $\|Q^\ell w_0\|^2/b_\ell$ is a weighted mean of unit exponentials with Laplace transform at most $1/(1+t')$ at $t'>0$, so its lower tail at $\delta$ is at most $e\delta$. Markov's inequality now separates the cases at a large constant times $D$, with error below $1/(10r)$ by enlarging the batch constant. Marginal costs $O_k(y^3)$ fit in $O_k(D^2yuL^2)$.

\subsubsection{Collective derivatives and the variance criterion}

To prove (7.5), fix an arbitrary acceptance effect. Between unit vectors $u',w$, a derivative inserts into ordered distinct slots the image under $\bigotimes L_{v_j}$ of
$\sum\bar u'_{i_0}w_{i_h}\bigotimes_{j=1}^h E_{i_j i_{j-1}}$,
of squared norm before applying the maps equal to $p^{h-1}$ by orthogonality. For the sum $Y$ of insertions and $\Omega=\rho^{\otimes T}$, weighted Cauchy--Schwarz bounds the squared effect pairing by $\operatorname{Tr}Y^*\Omega^{-1}Y$. Different slot sets are orthogonal since an unmatched slot traces to zero. Each term costs at most $(d/c)^h(a/d)^{2h}p^{h-1}$, with at most $T^h$ assignments and factor $h!$ by Cauchy--Schwarz within a set.

For fixed $k$ use the scalar path of Appendix~\ref{app:multipartite} with $h=\lceil20L\rceil$. In both fixed-party constructions $T a^2\le D^{O_k(1)}$. On the good Gaussian event the whole path dominates $cI/d$ and each unmarked score has norm $O_k(a)$. Multiply acceptance by a parameter-independent cutoff in the Gaussian variables, one on that event and supported in its $D^{-C_k}$-neighborhood. Polynomially bounded maps and column counts preserve half the margin there. Convolve the indicator of the half-neighborhood with $2h+2$ uniform ball densities of total radius one quarter the neighborhood width. By the surface-to-volume ratio, a unit directional derivative of a ball density has total variation at most dimension divided by radius. Assign derivatives to different balls, leaving two for continuity. Through order $2h$ the cost is $e^{O_k(L^2)}$. Terms hitting the cutoff in integration by parts occur only off the good event of failure $e^{-\Omega(L^4)}$. Coordinate derivatives of order $j$ cost at most $(C a\sqrt{Tj})^j$ by the phase formula and scalar bounded-difference tails (the exponential chord bounds each centered moment generating function by $e^{C\theta^2a^2}$), or by (7.5). Thus even $D^{O_k(h)}$ contractions cost $o(1)$ there. The same estimate removes exceptional records by Cauchy--Schwarz with doubled moments. Hence (7.4) holds with the cutoff retained inside expectations and negligible error. In particular if the sum of predictable scalar square bounds is $\le p^2/L^{12}$ except with this failure probability, stop before exceeding it. The phase sums cost $O(p/L^{11/2}+aL)$ per factor, so multiplying by $O(L^2/p)$ per order in (7.4) gives $O_k(L^{-7/2}+aL^3/p)=O_k(L^{-\min(7/2,\eta)})$ under $p\ge L^{100}$ and $aL^3/p=O_k(L^{-\eta})$ (in particular for $a=O_k(1)$), beating any polynomial number of columns.

\subsubsection{Fixed designs on the isolated cut}

For a fixed design let $\mathcal H=c_k^{-1}\sum_t\int |l S_t)(l S_t|\,d\nu_t$ on real Hermitian space, using Hilbert--Schmidt outer products and $c_k\le l$. It is deterministic, dominates summed score covariance and has trace $O_k(Ta^2)$. In (7.4) split each derivative slot at eigenvalue $N$ with projections $P_\le,P_>$. Transfer high derivatives to the Gaussian density of $\eta G_0$. Its order $b$ density derivative divided by density has second moment bounded by $b![(N/\eta^2)P_>]^{\otimes b}$, by comparing coefficients of the integrated product of two translated density ratios $e^{N\langle x,y\rangle/\eta^2}$. Cutoff derivatives remain negligible. Conditional on the entire prior, the order $j$ low likelihood derivative divided by likelihood has second moment bounded by $j!(P_\le\mathcal H P_\le)^{\otimes j}$. Indeed unequal time sets have a lone centered independent score, and equal sets cost at most $j!$ by Cauchy--Schwarz before allowing repeated times in the variance bound. Integrate records first and the Gaussian second to avoid assuming independence of the Hermite tensor and the record. For coefficient tensor $A'$ the cost is therefore at most
$2^h\sqrt{h!\langle A',\mathcal K^{\otimes h} A'\rangle}$
where $\mathcal K=P_\le\mathcal H P_\le+(N/\eta^2)P_>$. For a Hermitian orthonormal basis $F_i$, the coefficients in (7.4) are $z^*F_{i_1}\cdots F_{i_h}z$. The quadratic form contracts the $h$-th power of $\sum\mathcal K_{ij}F_i\otimes\bar F_j$ against $z\otimes\bar z$. Since $\|\mathcal K\|=O_k(N)$ and $\operatorname{tr}\mathcal K=O_k(Ta^2)$, orthonormality gives the squared Hilbert--Schmidt norm $\operatorname{tr}\mathcal K^2\le C_k NTa^2$. Thus the per-order cost $C_k\sqrt h(NTa^2)^{1/4}$ suffices for $T=N^3/(a^2L^{16})$ in (7.4).

\subsubsection{Shared product columns and distance}

Use the product prior of Appendix~\ref{app:multipartite} with $q>1$. For the zero-node sum $P_0$, $\|P_0-\mu I\|\le C_k\sqrt\mu$, also after any factor conjugations. Indeed expand the normalized centered trace moment of even order $r\asymp L^4$. Wick permutations $\pi_i$ have $l$ common orbits under the group they generate. Centering cancels common fixed points by inclusion-exclusion, so $l\le r/2$. Group labels are constant on orbits, last-column indices on cycles of $\pi_b$. The resulting term is
\[
\mu^l m_0^{c(\pi_b)-l}\prod_i n_i^{-(r+1-l-c(\gamma\pi_i))}
 \le \mu^{r/2}\prod_i n_i^{-e_+(\pi_i)}
\]
since $m_0\le p$. Apply (7A.2) and Markov, also for all columns with their actual group size. Consequently $Y\succeq-\delta P_0,\ \|Y\|\le C_k sL^2,\ |\operatorname{Tr}Y|\le C_k sN$ using bounded vector lengths. Each group's last-column matrix has bounded norm by the Gaussian net bound. All these failures are $e^{-\Omega(L^4)}$. Small $as$ gives the physical margin and $c_k\le l_t\le C_k L^2$ for each outcome density. The initial state is fully separable because the marks and background coefficient are nonnegative and the columns are products.

Use $R\otimes(P_0-\mu I+\theta I)$ with $R$ as before. After transposing one label site and contracting the singlet, use the same frame net at mesh $c_k\theta/\sqrt s$. For each direction the independent group quadratic forms in the transposed $P_0$ are nonnegative of mean $m_0/N$ and second moment $\le2^k m_0^2/N^2$ by Wick and Cauchy--Schwarz. Applying $e^{-x}\le1-x+x^2/2$ gives lower tail at $\mu-\theta/2$ at most $e^{-c_k\theta^2N/(sm_0)}$, beating log net size $O_k(pL)$.

For the pairing, center each group's zero and weighted sums $A_g,B_g$ by subtracting their expectations, denoting this by circles. Then
\[
\operatorname{Tr}(P_0-\mu I)Y
 =\sum_{g,j}\operatorname{Tr}A_g^\circ B_j^\circ+
 (\mathbb E\operatorname{Tr}Y/N)\operatorname{Tr}(P_0-\mu I).
\]
Self terms contribute at most $-\delta Jm_0/2$ by length concentration. Remaining within-group terms cost $O_k(Jm_0^2/p)$ in expected absolute value by independent last-vector overlap $1/p$ and bounded fourth moments of shared lengths. Centering costs $O(Jm_0^2/N)$. Distinct unordered group pairs are uncorrelated and each centered pairing has second moment $O_k(m_0^4/N^2)$ by independent product overlap moments. The final trace has standard deviation $O_k(\sqrt J m_0)$ before multiplication by $O(s)$. All errors are $o(Jm_0)$ since $m_0/p=o(1)$ and $s/\sqrt J=o(1)$. Small $\theta$ thus gives negative expectation of order $as$, and distance $\gtrsim_k a\sqrt s$. If $q=1$, keep a second label at a discarded site and use $J=\lfloor c_0N/m_0\rfloor,\ a=C_k\varepsilon,\ R\otimes P_0$. Filtering on the last site proves validity, and the isolated-cut self-term estimate applies without noise. With $p=N$ the score square bound follows directly from $A^2\preceq A$ and completeness.

\subsubsection{Posterior control for adaptive product measurements}

In the notation of (7.7)--(7.8), call a prefix good when the Gaussian bounds on the prior, both versions of (7.7), and the following conditions hold through that prefix. Every accumulated controlled score must have norm at most $n_i/8$, and for each affected column require
\begin{equation}
\Big\|\sum_{t\le j} A_{il,t}\Big\|\le C_k TL^2/N .\tag{7A.3}
\end{equation}
Indeed conditional means of the observed positive matrices are $\preceq C_k L^2 I/N$ by the density bound. Their norms are bounded, so $e^{A_{il,t}}\preceq I+C_k A_{il,t}$. The trace exponential argument of (7A.1) at time $T$ gives failure $n_i e^{-c_k TL^2/N}$ for a large threshold constant. Positivity covers every prefix.

Fix a record and every variable except one controlled vector, with a good realization $v_0$. Enlarge its good section to the ball $\|v\|\le2$ intersected with (7.7). This set is convex and phase invariant since $f_U$ is fixed. Changing one group preserves the lower density margin throughout it. Indeed the affected negative sum has bounded norm by the group column matrix bound, and changing one last vector increases it by at most a constant. The trace correction remains $O_k(as)$. Set the fallback threshold below this margin. Use the original Gaussian density and the actual likelihood on this convex section. Neither the cutoff nor the score constraints enter its density.

Write $S_{it}(v)=B_t/l_t(v)$ and $D_t=I/N+\sum_l A_{il,t}/m'$ for $m'$ affected columns. $B_t,D_t$ are independent of $v$, and $\pm B_t\preceq C_k aL^{14} D_t$. Applying observed (7.7) to full contractions at both points gives
\[
|l_t(v)^{-1}-l_t(v_0)^{-1}|\le C_k aL^{14}(L^{H_0}R_*/N+e_t),
 \qquad \sum_t e_t\le2m'T\zeta ,
\]
where $e_t$ sums their excesses. Here $n_V=N/R_*$ and $f_U$ is bounded. Multiply the two-sided matrix bounds before taking norms. Since $\|\sum_tD_t\|\le C_k TL^2/N$ by (7A.3),
\begin{equation}
\Big\|\sum_t(S_{it}(v)-S_{it}(v_0))\Big\|
 \le C_k a^2L^{28}\left[\frac{L^{H_0}R_*}{N}\Big\|\sum_tD_t\Big\|+C_k m'T\zeta\right]
 \le C_k n_*L^{-2H_0-70}+o(1)\le n_i/8 .\tag{7A.4}
\end{equation}
Here $a^2T\zeta L^{40}=o(1)$ uniformly in the gap. Summing individual norms could lose $n_i$ and invalidate this step.

The log likelihood Hessian is bounded above by twice the realified score sum, since each negative gradient outer product can be discarded. By the good realization and (7A.4) this sum has norm at most $n_i/4$ on the entire section. Adding the Gaussian Hessian $-2n_iI$ gives curvature at least $n_i$. Each real unit marginal has density $e^{-n_i x^2/2}g(x)$ with $g$ even log-concave. Indeed strip off that Gaussian and integrate the log-concave remainder. Integration preserves log-concavity by matching normalized parallel slices $f,g_1$ through the monotone quantile map $T'=f/g_1(T)$. The interpolation Jacobian $1-t+tT'\ge(T')^t$ cancels the interpolated density ratio, giving the geometric mean lower bound on slice masses. Iterate over coordinates. Thus the absolute marginal is dominated by the Gaussian since the density ratio decreases. Spectral decomposition yields moments $\mathbb E(v^*Pv)^j\le(Cj\operatorname{Tr}P/n_i)^j$ for $P\succeq0$.

In posterior integrals keep the good-prefix indicator, enlarge only its section as above and bound the enlarged mass by the unrestricted posterior mass. Sections with no good point or of zero volume contribute zero. Apply this separately to each ratio adding a controlled factor in $f_I/f_U$ for the next effect, then use H\"older. Each denominator is fixed on the section of the vector being added. The indicated $j$-th moment of $n_V f_I/f_U$ is at most $(C_kj)^{kj}$. Thus expected next excess on good prefixes is $e^{-\Omega(L^4\log L)}$, also for observations after multiplying by $C_kL^2$. Sum through the first crossing and use Markov at $T\zeta$, cancelling $T$.

For the score martingales, fix the Gaussian vectors and a controlled factor $i$. The past record determines the reference measure $\nu_t$ before the current observation. For each affected column $l$ let $\mathrm{excess}_{l,t}=(f_{\hat i}-L^{H_0}f_U/n_V)_+$ at step $t$, with $U,V$ the uncontrolled and controlled parts of $\hat i$. Here $n_V=N/(R_*n_i)$ and $f_U=O_k(1)$. Thus
\[
A_{il,t}^2\preceq (C_k L^{H_0}R_*n_i/N+\mathrm{excess}_{l,t})A_{il,t}.
\]
At this step use $\int A_{il,t}\,d\nu_t\preceq C_k I/N$ on the first term and $\|A_{il,t}\|\le C_k$ on the excess. Since $l_t\ge c_k$, squaring the sum of $O(L^{12})$ terms with weights $O(L^2)$ by Cauchy--Schwarz gives
\[
\mathbb E_{t-1}S_{it}^2=\int S_{it}^2 l_t\,d\nu_t\preceq v_t I,\qquad
 v_t=C_k a^2 L^{28}\left(L^{H_0}R_* n_i/N^2+\max_l\int\mathrm{excess}_{l,t}\,d\nu_t+N^{-2}\right).
\]
The last term covers the trace correction. The reference constraints bound the sum over steps of the maxima by the sum over all affected columns, at most $O(L^{12}T\zeta)=o(T/N^2)$. Hence $\sum_t v_t$ satisfies (7.8). Decide whether to include step $t$ using the reference constraints before observing its outcome, stopping before a reference violation or an excess over the variance budget. Since $V_i\le C_kn_*n_i L^{-2H_0-70}$, (7A.1) bounds score failure by $e^{-\Omega(L^4)}$. Together with (7A.3) and polynomially many constraints this closes the first-crossing argument. The unmarked last score now meets the variance budget of (7.4).

\subsubsection{Completion in bounded dimension}

For bounded systems mix the two GHZ phase projectors with probabilities $1/2\pm t$, comparing $t=0,\varepsilon$. The first mixture is fully separable. The positive-phase projector has expectation at most $1/2$ on every product cut and on every cut-PPT state by transposition, giving gap $\varepsilon$. The commuting product laws have total variation at most $\sqrt{(1+4\varepsilon^2)^T-1}/2$ by Cauchy--Schwarz. This supplies $\Omega(u)$ in both theorems without auxiliary promises.

\subsubsection{Pauli weights of a product projector}

For independent uniform Bloch directions $x_j\in S^2$, write $P_x=\bigotimes_j(I+x_j\cdot\vec\sigma)/2$. Let $\Pi_w$ project orthogonally onto weight-$w$ Pauli strings. Expansion gives
\[
L_w=\operatorname{rank}\Pi_w=\binom nw3^w,\quad
 p_w=\|\Pi_wP_x\|_2^2=\binom nw/D,\quad
 K_w(x,y)=\operatorname{Tr}P_y\Pi_wP_x=D^{-1}e_w(x_j\cdot y_j),
\]
where the Pauli matrices form $\vec\sigma$ and $e_w$ is the elementary symmetric polynomial. Each support contributes norm at most $1/D$, hence $\|\Pi_wP_x\|\le p_w$. From $\mathbb E x_jx_j^{\mathsf T}=I/3$, for $w>0$ the kernel has mean zero and second moment $p_w^2/L_w$.

\subsubsection{The collective selection measurement}

For the checks in Appendix~\ref{app:multipartite}, if $v+R\delta=0$, then $R=0$, so every check vanishes identically and returning an arbitrary candidate with zero copies succeeds with probability $1$; otherwise choose the batch constant sufficiently large and set $\lambda=c\xi\delta/(v+R\delta)$, $G_X=e^{\lambda t(\bar X-\delta I/2)}$ for the copy average, $B_i=I+\sum_{X\in i}G_X,\ F_i=B_i^{-1/2},\ S=\sum_i F_i$. Use effects $\int_0^\infty e^{-rS/2}F_i e^{-rS/2}dr$, summing to identity by differentiation. Purify a copy as $\psi$, put $z=e^{-rS/2}\psi^{\otimes t}$. For the qualifying candidate $\langle B_i\rangle\le2$ since each exponential expectation is at most $e^{-\lambda t\delta/2+C\lambda^2tv}$ by scalar expansion and independence. Hence $\langle\log S\rangle\ge-\log(2)/2$ by log monotonicity and Jensen. Operator convexity of $x\log x$ gives
\[
\sum_i\int\langle z,F_i\log B_i\,z\rangle dr
 \le2\log M-2\langle\log S\rangle .
\]
Both operator facts follow from $\log x=\int_0^\infty[(1+s)^{-1}-(x+s)^{-1}]ds$ and order reversal and convexity of inversion by completing squares.

Put $H=\sum_j(I-P_\psi)^{(j)},\ y=(s+B_i)^{-1}z,\ d\mu=ds/(\pi\sqrt s)$.
Then $\int y\,d\mu=F_i z$, and integrating $s\langle y,f(B_i)y\rangle$ or $\langle y,B_i f(B_i)y\rangle$ gives $\langle z,F_i f(B_i)z\rangle/2$ by scalar integration. Also
$\Re\langle y,HG_X y\rangle\ge-Ct\lambda^2 v\langle y,G_X y\rangle$.
Indeed for $A=\lambda(X-\langle X\rangle)/2,\ h=I-P_\psi$, the symmetrized $e^A h e^{-A}$ dominates $h/2-C\lambda^2vI$. Expanding $e^{\pm A}\psi$ gives corrections to the diagonal blocks bounded by $C\lambda^2 v$ and off-diagonal norm $C\lambda^2R\sqrt v$ after cancellation of linear terms. Complete the square using $\lambda R\le c$, then conjugate by $G_X^{1/2}$ and sum positions. Integrate $\Re\langle z,HSz\rangle=-\partial_r\langle z,Hz\rangle$ to zero and substitute $z=(s+B_i)y$. Thus with measure $s\,d\mu\,dr$ summed over candidates, $\|y\|^2$ integrates to $1/2$ and $e=\langle y,Hy\rangle/t$ to at most $C\lambda^2v$. For each bad candidate use $\log B_i\succeq\log G_X$ for one violated check. Splitting along $\psi$ in each copy gives
$|\langle y,(\bar X-\langle X\rangle)y\rangle|\le2\sqrt{ve}\|y\|+2Re$.
Integration bounds bad probability by $C[\log(2M)/(\lambda t)+\lambda v+R\lambda^2v]/\delta$, proving the claim.

\subsubsection{Construction of the nested projections}

Enforce all budgets and ranks by rejection. At scale $x=x_j$ let $Q$ be the current remainder, $A=Q\rho Q$. For any rank $r$ projection $P\le Q$, interlacing and the previous bound give
$\operatorname{Tr}P\rho\le2rx+2\sqrt{rnG}$.
There is a list of log size ${\rm poly}(n)/x$ containing $\widehat A$ within $\pm\eta(A+xI)$ of $A$ in matrix order, for inverse-polynomial $\eta$. Sample $O(n/(x\eta^2))$ product atoms and compress. After whitening by $(A+xI)^{-1/2}$ their norm is $\le1/x$, mean $\preceq I$ and second moment $\preceq I/x$. Apply (7A.1) and round atoms to $\eta x/4$, enumerating all lists.

Let $l=\lceil\log_2(x/G)\rceil,\ y_i=x(1+i/l)/8,\ B_i=2^{-i}$. Reduce $\operatorname{Tr}(A-y_i I)_+\le B_i$ to the next bound. If the next bound fails, some top $r$ eigenvalues sum to $U>y_{i+1}r+B_{i+1}$. For $\eta=1/(1000l)$ the corresponding top projection of $\widehat A$ has mass at least
$((1-\eta)U-2\eta rx)/(1+\eta)$
by comparing both projections. This exceeds $y_ir+B_{i+1}/2+2c(rx+B_{i+1})/l$ for a small absolute $c$.
Search all such projections over all ranks by the single check
\[
(y_ir+B_{i+1}/2-\operatorname{Tr}P\rho)/(rx+B_{i+1})+2c/l
\]
interpreted as a mean, with gap $c/l$. Norm and variance are $O(n x/G)$ by the rank estimate and $B_{i+1}\ge G/(2x)$. Independently remeasure the returned projection to normalized accuracy $c/(4l)$, removing it if the estimated excess above $y_ir+B_{i+1}/2$ exceeds $c(rx+B_{i+1})/(2l)$. If the next bound fails, selection guarantees a true normalized excess above $c/l$, so remeasurement triggers removal. If no removal occurs, advance the threshold. Start at $i=0$ with potential at most one. Each removal decreases the old potential by at least $B_{i+1}/2$ by adjoining the projection to the remaining positive spectral subspace. Thus at most four removals and one failed attempt suffice. Each removed dimension accounts for mass at least $x/8$, giving the rank bound. At the end the potential at $x/4$ is at most $G/x$. The scalar bound
$(t-x)_+^2\le(t-2x)_+^2+4x(t-x/4)_+$
and eigenvalue interlacing prove the inductive claim. There are $O(n^2)$ calls since $\log(1/G)=O(n)$. With inverse-polynomial failure budgets the cost is ${\rm poly}(n)/G$ by cancellation of $x$.

\subsubsection{A uniform qubit lower bound}

Use the Bell label matrices, $q=n-2$ and $N=2^q$ as in Appendix~\ref{app:multipartite}. For $d=N/2$ let $A$ have zero diagonal blocks and opposite off-diagonal blocks $G,G^{\mathsf T}$ with independent signs divided by $\sqrt d$ in $G$. With probability $1-o(1)$, $\|A\|\le C,\ \sup_x|\operatorname{Tr}AP_x|\le1/2$ by the two sphere nets and product net above, since fixed quadratic forms have a sum of squared sign coefficients at most $1/d$. Compare $\omega=\tau\otimes I/N$ with $\omega+t\sigma\otimes A/N$ for $t=C'\varepsilon$ sufficiently small. Positivity follows from the norm bound, and $R\otimes(I/2-A)$ is nonnegative on products with expectation $-t/4$ on the alternative since $\operatorname{Tr}A^2=N$. Choose $C'$ large and then shrink the absolute gap threshold. For the difference $H$ of the averaged tensor powers, weighted Cauchy--Schwarz gives
\[
\|H\|_1^2\le\operatorname{Tr}H(\omega^{-1})^{\otimes T}H
 =\mathbb E_{\rm good}(1+c t^2\operatorname{Tr}AA'/N)^T-1
 \le(1+o(1))e^{C T^2t^4/d^2}-1,
\]
where $c=\operatorname{Tr}\sigma\tau^{-1}\sigma$. Exponentiate before removing conditioning, then use the moment generating function of a mean of $d^2$ independent signs. This proves the baseline.

\subsubsection{Uniform lower bound for the even-weight kernel}

Write $f_x(y)=K_w(x,y)/p_w$ as in Appendix~\ref{app:multipartite}.

1. By separate affinity a single minimum occurs at signs. For $b$ negatives, even $w$ allows $b\le q/2$. The value is $[z^w](1-z)^b(1+z)^{q-b}/\binom qw$. For $b\le C\log q$ interchange the two sampled subsets. Sampling $b$ times with replacement changes the mean by at most $b(b-1)/q$ by the collision bound, giving $(1-2w/q)^b\ge-0.51$. Otherwise put $r=w/(q-w)$. Pairing $b$ factors into $1-z^2$ and using $\binom qw r^w\ge(1+r)^q/(q+1)$ bounds the absolute coefficient ratio by $(q+1)[(1+r^2)/(1+r)^2]^b$. Thus one term is always at least $-0.65$.
2. The same circle bound gives $|f_x(y)|\le(q+1)\exp[-(w/q)\sum_j(1-|x_j\cdot y_j|)]$. Exceeding $q^{-4}$ forces total squared distance up to local signs $O(\log q)$. Two exceptional columns at one point must themselves be this close. The deficits $1-|x_j\cdot x'_j|$ are independent uniform variables, so the probability is at most $M^2(C\log q)^q/q!=o(1)$ by simplex volume.
3. Clip to $\pm q^{-4}$. The total bias is at most $Mq^4/L_w$, variance at most $M/L_w$, by the kernel moments. A deviation of $0.1$ costs $2e^{-\Omega(q^4)}$ by (7A.1). Each clipped term is 1-Lipschitz in summed local distances. A local $1/(100qM)$-net of log size $O(q^2)$ gives uniform lower bound $-0.2$. Restore the sole possible exception.

\subsubsection{Hermite representation and exact integer multiplicities}

Use the union of bases of Appendix~\ref{app:multipartite}. For even $4\le j\le k$ write $M_j=L_0^{-1}\sum_a a^{\otimes j}$, $r=j-1$. Let $Z$ be real standard Gaussian in dimension $N$ and
\[
W=(dJr!)^{-1/2}\sum_a a\,{\rm He}_r(a^\top Z),\qquad
 \sum_l{\rm He}_l(x)t^l/l!=e^{tx-t^2/2}.
\]
Multiplication of generating functions and expectation give covariance $r!(a^\top b)^r$. The row bound and frame identity give $\mathbb E WW^\top\preceq I$. Similarly $\mathbb E(u^\top Z)^r{\rm He}_r(a^\top Z)=r!(u^\top a)^r$. Contracting with every $u^{\otimes j}$ yields
\begin{equation}
\partial_s\mathbb E(Z+sW)^{\otimes j}|_0
 =j\sqrt{r!}\,L_0 M_j/\sqrt{dJ}.\tag{7A.5}
\end{equation}

We detail why bounded directions suffice exactly. For Gaussian polynomials of degree $l$ and even $p\ge2$,
$\|Q\|_{L^p}\le(Cp)^{l/2}\|Q\|_{L^2}$.
Indeed expand into homogeneous Hermite components using the multivariate generating function $e^{t^\top Z-\|t\|^2/2}$. For degree $b$ with symmetric coefficient tensor $A$, its squared norm is $b!\|A\|_2^2$. The $p$-th moment pairs indices only across distinct copies because expectation of the product of generators is $e^{\sum_{i<j}t_i^\top t_j}$. Each contraction is at most $\|A\|_2^p$ by successively merging tensors along all shared indices with Cauchy--Schwarz. There are at most $(pb)^{pb/2}$ pairings. Use $b!\ge(b/e)^b$, sum degrees and apply orthogonality.

Choose even $p\asymp m+k^2$ with large constant. For $B_0=C\sqrt p,\ B_1=(C\sqrt p)^r$ the compact set $|Z|_*\le B_0,\ |W|_*\le B_1$ has failure $\beta\le2L_0 4^{-p}$. Any polynomial $Q$ of degree $\le k^2$ nonnegative there has, with Gaussian function norms,
$\mathbb E Q\ge\|Q\|_1-2\sqrt\beta\|Q\|_2\ge0$
using $\|Q\|_2^3\le\|Q\|_1\|Q\|_4^2$ and the preceding bound. Each coefficient used next has degree at most $j(j-1)\le k^2$. By affine separation the joint expectation of all coefficients in $(Z/B_0+sW/B_1)^{\otimes j}$ lies in the convex hull of their values there. Eliminate affine dependencies to retain at most $(j+1)N^j+1$ points. Extract the linear coefficient by interpolation at $s=i/j,\ 0\le i\le j$. Absolute coefficient cost is at most $(j+1)(2j)^j$ by the Lagrange denominators. Dividing each sampled direction by two and using (7A.5) gives
\[
M_j=\sum_l c_{jl}\beta_{jl}^{\otimes j},\quad |\beta_{jl}|_*\le1,\quad
 N\sum_l|c_{jl}|\le
 \sqrt{J/d}\frac{B_0^r B_1\,2^j(j+1)(2j)^j}{j\sqrt{r!}}
 \le (3/4)^{m/2}e^{Ck\log(2m+2k)} .
\]

Add $R=\lceil\lambda^2/\eta^2\rceil$ lists of length $P$ with directions $\pm\lambda R^{-1/2}\cos\theta\,a$. Odd sums vanish, second moments are constant, and the higher even sums are $Pf_j M_j$, where $f_j=\lambda^j(\sin^j\theta+R^{1-j/2}\cos^j\theta)$. For each nonzero $c=c_{jl}$ append $b=\lceil P|c|B_k\rceil$ copies of each $y_i\beta_{jl}$, $1\le i\le k$, with
\[
y_i(0)=\eta i/(2k),\qquad
 \sum_i l' y_i^{l'-1}\dot y_i=-\mathbf{1}_{l'=j}(Pc/b)\dot f_j,\quad 1\le l'\le k .
\]
Within $\eta/(10k)$ of the starting nodes, spacing is at least $\eta/(4k)$, so the inverse row sums are at most $k(8k/\eta)^k$ by Lagrange coefficients. Since $|\dot f_j|\le4k\lambda^k$, choosing $B_k=e^{C_\eta k\log(2k)}$ makes speeds $\le\eta/(40k)$, ensuring continuation. Multiplying by the actual integer $b$ cancels the specified moment derivative exactly.

There are $Q_0\le e^{O(km)}$ coefficients. Choose $C_m$ large after $B_k$ so $kNB_k\sum|c_{jl}|\le1/2$ by exponential decay in $m$. Take the smallest multiple $P$ of $2L_0$ at least $2kN(Q_0+1)$. The correction count is at most $kQ_0+kPB_k\sum|c_{jl}|\le P/N$. Each costs squared norm at most $N\eta^2$ since standard coordinates are included. Total squared norm is at most $17P$, total length $M_0=O_\eta(P)$, $\log M_0=O_\eta(k^2\log(2k))$, and coordinates and speeds are bounded by four in all bases.

\subsubsection{Correlated Pauli conjugations}

To prove (7.9), use the Wick expansion of $\mathbb E\operatorname{Tr}Z_s^q$ with $\gamma=(1\ldots q)$. Pair position $l$ with barred position $\pi(l)$. Centering cancels all fixed points by inclusion-exclusion. Each cycle of $\pi$ uses one common column. Data row indices obey $x_{\gamma(l)}=x_{\pi(l)},\ y_l=y_{\gamma\pi(l)}$, contributing $a^{c_-}b^{c_+}$, $c_\pm=c(\gamma^{\pm1}\pi)$. On $F$ the ordered product of $U_{v_l}U_{v_{\pi(l)}}^*$ around each $\gamma\pi$ cycle has trace of magnitude at most $d$, zero unless the sum of $v_l+v_{\pi(l)}$ around that cycle vanishes over the binary field.

For each binary coordinate this system is the incidence matrix on the $c_+$ cycles, with edge $l$ joining the cycles containing $l,\pi^{-1}(l)$. It is connected since $\pi,\gamma\pi$ generate a transitive group. A spanning tree gives rank $c_+-1$. Modulo translations constant on the $r=c(\pi)$ cycles of $\pi$, exactly $N^{q+1-c_+-r}=N^{e_+}$ cosets remain. For a representative $w$, each cycle $C$ contributes by H\"older at most
\[
\sum_{i,v}\prod_{l\in C}|s_{i,v+w_l}|
 \le\sum_{i,v}|s_{iv}|^{|C|}\le D\eta^2(K\eta)^{|C|-2}.
\]
Different cycles may use the same column. Including the Gaussian factor $D^{-q}$, the bound per permutation is
\[
D\eta^q a^{-e_-}(db)^{-e_+}N^{e_+}K^{q-2r}
 \le D\eta^q\lfloor b/(NK)\rfloor^{-e_+}
\]
by the cycle deficit inequality preceding (7A.2). Equation (7A.2) and Markov yield (7.9) since $108/324<e^{-1}$. Replacing deterministic centering by trace removal $\Pi X=X-I\operatorname{Tr}X/D$ costs a factor at most two.

%% file: appendices/app_G.tex
\section{Proofs for Product and Non-Entangling Unitary Testing}
\label{app:unitaries}

\noindent\textit{Proof strategy.}---Connecting vectorized two-copy swap tests across random bipartitions to worst-input half-diamond distance yields uniform $\Theta(N/\varepsilon)$ forward and parallel testers (using shared-control power interference and parallel $2\lceil\log_2 k\rceil$-call permutation decoding) and $\Theta(\sqrt N/\varepsilon)$ reversible adaptive amplitude amplification with perfect completeness. Matching lower bounds through the closed radius combine single-marked-cell perturbations with an eight-dimensional distance-one winding family, while covariant estimation and semicircle Gram volume bounds establish $\Theta(N^2/\varepsilon)$ proper unitary tomography throughout $0<\varepsilon<1$.

\subsection{Master theorem and exact promise radii}

\textbf{Theorem 8.1.} Reversible adaptive access reduces the cost of both tests from $\Theta(N/\varepsilon)$ to $\Theta(\sqrt N/\varepsilon)$, uniformly for $k,d_i\ge2$ and $0<\varepsilon\le R_{\mathcal C}$ in half diamond distance.

Let $\mathcal H=\bigotimes_{i=1}^k\mathbb C^{d_i}$, $k,d_i\ge2$, $N=\prod_i d_i$. Let $K_k=\{\bigotimes_i A_i:A_i\in U(d_i)\}$ and let $E_k$ consist of unitaries mapping every pure product state to a product state. For $\mathcal U(X)=UXU^\dagger$ write
\[
\Delta_\diamond(U,V)=\tfrac12\|\mathcal U-\mathcal V\|_\diamond,\quad
 D_{\mathcal C}(U)=\min_{V\in\mathcal C}\Delta_\diamond(U,V),\quad
 R_{\mathcal C}=\max_U D_{\mathcal C}(U).
\]
Test $U\in\mathcal C$ against $D_{\mathcal C}(U)\ge\varepsilon$ for either class. Tomography outputs a classical unitary estimate within $\varepsilon$ in the same metric. Costs are worst-case with success at least $2/3$ per instance.

\begin{center}
\small
\begin{tabular}{@{}lrr@{}}
\toprule
Access & Testing either class, $0<\varepsilon\le R_{\mathcal C}$ & Full tomography, $0<\varepsilon<1$ \\
\midrule
Forward parallel & $\Theta(N/\varepsilon)$ & $\Theta(N^2/\varepsilon)$ \\
Forward adaptive & $\Theta(N/\varepsilon)$ & $\Theta(N^2/\varepsilon)$ \\
Reversible parallel & $\Theta(N/\varepsilon)$ & $\Theta(N^2/\varepsilon)$ \\
Reversible adaptive & $\Theta(\sqrt N/\varepsilon)$ & $\Theta(N^2/\varepsilon)$ \\
\bottomrule
\end{tabular}
\end{center}

Tests achieve \textbf{perfect completeness}. Lower bounds allow two-sided error. With $P_\pi$ routing input $i$ to output $\pi(i)$,
\[
E_k=\bigcup_{\pi:\,d_{\pi(i)}=d_i\ \forall i}P_\pi K_k,\quad
 R_{K_k}=1,\quad
 R_{E_k}=\begin{cases}
 \sin(3\pi/8)& k=2,\ d_1=d_2=2,\\
 1&\text{otherwise}.
 \end{cases}
\]
For unequal bipartite dimensions the classes coincide. Above the radius unconditional acceptance suffices. At zero they overlap. Tomography is free at error one.

Only queries cost resources, one per use of $U$ or, in reversible models, $U^\dagger$. Parallel access allows joint preparation and processing around one layer on distinct registers. Adaptive access allows arbitrary intermediate operations. Upper bounds use unconditional calls. Lower bounds permit coherent skips and direction choices, provided the algorithm succeeds for every valid matrix representative $U$ of the channel (with the global phase held fixed across queries in a run, chosen adversarially rather than by a pre-fixed projective section).

\subsubsection{Spectral geometry}

The diamond norm is the supremum of induced trace norms over all identity extensions. For channel differences, embedding $X,X^\dagger$ as off-diagonal blocks with zero diagonal doubles both trace norms. Spectral decomposition of this Hermitian input and the triangle inequality bound the ratio by the best pure-input ratio. Schmidt rank limits the reference to dimension $N$.

For $Q=U^\dagger V$ and input marginal $\rho$, pure outputs have overlap $c=\mathrm{Tr}(\rho Q)$. Their projector difference has trace zero, rank at most two and squared Frobenius norm $2(1-|c|^2)$, hence half trace norm $\sqrt{1-|c|^2}$. Eigenbasis mixtures realize arbitrary spectral weights. Thus
\begin{equation}
\nu=\min_\rho|\mathrm{Tr}(\rho Q)|
 =\operatorname{dist}(0,\operatorname{conv}\operatorname{spec}Q),\quad
 \Delta_\diamond(U,V)=\sqrt{1-\nu^2}\le\|U-V\|\le\|U-V\|_F.
 \tag{8.1}
\end{equation}
Replacing left and right multipliers separately costs at most the operator norm $\|U-V\|$ each in induced trace norm. The Frobenius norm is unnormalized. Unitary multiplication on either side preserves distance.

If $\nu>0$, rephase $V$ to rotate the nearest hull point to $\nu$. Differentiating squared distance along segments from it gives $\mathrm{Re}\,Q=(Q+Q^\dagger)/2\succeq\nu I$. The spectrum lies in an arc of half-width $h=\arcsin\Delta_\diamond(U,V)<\pi/2$, giving $\|U-V\|\le2\sin(h/2)\le2\Delta_\diamond(U,V)$. Conversely such an arc gives distance at most $\sin h$ by projection onto its central direction. Thus distance below one is equivalent to containment in an open semicircle.

\subsubsection{Product-preserving unitaries}

Independent product vectors have product sum exactly when their factor lines differ at one site. Two differences give rank two upon flattening at either, by independence on both sides. A subspace of products and zero varies at most at one site. Given an independent pair differing at $j$, any vector differing from the first elsewhere would differ from the second at two sites.

Vary input $i$ alone. Its image varies at one site $\pi(i)$. Two fixed orthogonal choices give output marginal trace distances one there and zero elsewhere. Continuity on the connected product of the other unit spheres makes $\pi(i)$ independent of those inputs. A missed output would have fixed line throughout the product basis by changing inputs one at a time, contradicting surjectivity. Thus $\pi$ permutes sites and $d_i\le d_{\pi(i)}$ forces equality around each cycle.

Undo the permutation. Each output line depends only on its own input. On a product basis, orthogonality for inputs differing at one site gives orthonormal local representatives. Removing these local basis changes leaves a diagonal gate. Applying it to the uniform product superposition shows its diagonal array factors. Taking entrywise phases yields local diagonal unitaries. The converse is immediate. Compactness now guarantees all extrema.

\subsubsection{Extremizers}

On the first two sites swap within the $2\times2$ block of their first two levels and act identically elsewhere. Against a product fix a first input $x$ in these levels and choose a second $y$ there orthogonal, under identification, to $A_1x$. Orthogonal outputs prove $R_{K_k}=1$. For $k=2,\ d_1=d_2\ge3$, the gate acts identically on inputs with first factor the third basis vector. Choose the second input orthogonal to the swapped comparator's fixed second output.

For $k\ge3$ enable the block swap only at level zero of site three. If the first two sites are fixed, use the product witness with control zero. If it moves one of them, say $j$, set the control to one and fix all inputs except $j$. Choose that input orthogonal to the comparator's fixed output there.

For two qubits use the basis
\[
(\Phi^+,i\Phi^-,i\Psi^+,\Psi^-),\quad
 \Phi^\pm=(|00\rangle\pm|11\rangle)/\sqrt2,\quad
 \Psi^\pm=(|01\rangle\pm|10\rangle)/\sqrt2.
\]
We use the magic basis of Hill--Wootters (1997) and the two-qubit Cartan decomposition as in Kraus--Cirac (2001). Here $E_2=U(1)O(4)$. Computational basis conjugation followed by $Y\otimes Y$, $Y=\left(\begin{smallmatrix}0&-i\\ i&0\end{smallmatrix}\right)$, negates each basis vector. It commutes with local special unitaries since $Y\bar A Y=A$ for $A=\left(\begin{smallmatrix}a&b\\-\bar b&\bar a\end{smallmatrix}\right)\in SU(2)$. Thus their matrices are in $SO(4)$. On traceless skew-Hermitian pairs the map $(X,Z)\mapsto X\otimes I+I\otimes Z$ is injective by partial traces. Its six dimensions fill the real skew-symmetric matrices. Exponentiation gives all plane rotations, generating $SO(4)$ by successively aligning columns. Swap is $\operatorname{diag}(1,1,1,-1)$, giving the other component, and local phases supply $U(1)$.

For unitary $T$, symmetry and unitarity of $T^tT$ make its real and imaginary parts commuting real symmetric matrices. Thus $O^tT^tTO=D^2$ for real orthogonal $O$ and diagonal unitary $D$. Then $TOD^{-1}$ is both unitary and complex orthogonal, hence real. By invariance it suffices to treat $D=\operatorname{diag}(e^{i\phi_j})$. Let $h_*$ be the least covering half-width of the four angles modulo $\pi$. Choosing diagonal signs and a common phase achieves distance at most $\sin h_*$. Conversely a comparator $e^{i\gamma}O'$ at distance below one satisfies, after rephasing,
\[
\cos h\le O'_{jj}\cos(\gamma-\phi_j)\le|\cos(\gamma-\phi_j)|,
\]
so $h\ge h_*$. The largest gap on a circle of length $\pi$ is at least $\pi/4$, giving $h_*\le3\pi/8$, with equality for $\phi_j=j\pi/4$, $0\le j<4$.

\subsection{Operator Schmidt weights, random cuts and the logarithmic contrast}

Pair each site's input and output in $u=\operatorname{vec}(U)/\sqrt N$, equivalently using local matrix inner products $\mathrm{Tr}(A^\dagger B)/d_i$. Let $g(u)$ be the maximum squared overlap with a product of unit vectors in these spaces and $t=1-g(u)$. Projecting onto an optimal line gives a simple tensor $B$ with $\|U-B\|_F^2=Nt$. Complete singular bases locally to obtain a product polar unitary $P$. It minimizes Frobenius distance to $B$ among unitaries by maximizing $\mathrm{Re}\,\mathrm{Tr}(P^\dagger B)$, bounded by the sum of singular values in singular bases. Thus
\begin{equation}
D_{K_k}(U)\le\|U-P\|_F\le2\sqrt{Nt},\quad
 D_{K_k}(U)\ge\varepsilon\ \Longrightarrow\ t\ge\varepsilon^2/(4N).
 \tag{8.2}
\end{equation}

For $S\subseteq[k]=\{1,\ldots,k\}$, a singular value decomposition of the coefficient matrix in orthonormal operator bases across $S|S^c$ gives
\[
U=\sum_j s_j A_j\otimes B_j,\quad p_j=s_j^2,\quad p_1\ge p_2\ge\cdots,\quad\sum_j p_j=1.
\]
Both families are orthonormal for traces divided by their side dimensions. Put $t_S=1-p_1,\ \delta_S=1-\sum_j p_j^2$. The maximum overlap with a product across the cut is $s_1$ by the singular value formula, so $t_S\le t$. Since $p_1^2\le\sum p_j^2\le p_1$, $t_S\le\delta_S\le2t_S$.

The swap projections and average-purity identity below come from the product test of Harrow--Montanaro (JACM 2013), here applied to the vectorized unitary. For the bound on acceptance in terms of maximum product overlap we use the Schmidt decomposition argument of Soleimanifar--Wright (\emph{Testing Matrix Product States}, SODA 2022). We pair cuts by symmetric difference to obtain the uniform random-cut hitting probability of at least $1/2$ at threshold $t/4$. Our half-diamond lift uses the product polar factor in (8.2). Appendix~\ref{app:unitaries} gives the query lower bounds for all four access models.

\textbf{Lemma 8.2 (sharp random-cut bounds).} For uniform $S\subseteq[k]$, including both trivial cuts,
\begin{equation}
\mathbb E_S\delta_S\ge t/2,\quad
 \Pr_S\{\delta_S\ge t/4\}\ge1/2.
 \tag{8.3}
\end{equation}
Both factors $1/2$ are optimal.

\textbf{Proof.} Let $R_i$ swap factor $i$ between two operator vectors. The expectation of $\prod_{i\in S}R_i$ on $u^{\otimes2}$ equals $\sum_j p_j^2$, since only equal Schmidt indices survive. Hence
\[
a(u)=\left\|\prod_i\frac{I+R_i}{2}\,u^{\otimes2}\right\|^2=1-\mathbb E_S\delta_S .
\]
Inductively $a(u)\le(1+g(u))/2$, trivially for one site. Write $u=\sum_i\sqrt{\lambda_i}|i\rangle v_i$ in Schmidt form at the first site. The first symmetric label $ii$ contributes $\lambda_i^2a(v_i)$ after further projections. Each normalized symmetric label $i<j$ carries $\sqrt{\lambda_i\lambda_j/2}(v_i\otimes v_j+v_j\otimes v_i)$, of squared norm $\lambda_i\lambda_j$, which cannot increase. Thus
\[
a(u)\le\sum_i\lambda_i^2(1+g(v_i))/2+\sum_{i<j}\lambda_i\lambda_j
 =\tfrac12+\tfrac12\sum_i\lambda_i^2g(v_i)\le(1+g(u))/2
\]
since fixing $|i\rangle$ gives $\lambda_i g(v_i)\le g(u)$.

Jointly measure the commuting swaps and let $J$ be the set of negative signs. Then $\delta_S=2\Pr_J(|J\cap S|\text{ odd})$, so $\delta_{S\triangle T}\le\delta_S+\delta_T$ by parity. For a maximizing $S_*$, at least one of $T,T\triangle S_*$ has deficit at least $\delta_{S_*}/2\ge t/4$. Both are uniform for uniform $T$. Finally a two-qubit swap tensored with idle identities has four equal Schmidt weights $1/4$ when the two sites are separated, by its expansion $\sum_{a,b}|a\rangle\langle b|\otimes|b\rangle\langle a|$. Thus $t=3/4$ and $\delta_S=t$ on exactly half the cuts, zero elsewhere. $\square$

\subsubsection{What a cut preserves in channel distance}

Let $D=D_{K_k}(U)$, $d_S$ be the half-diamond distance to products across $S|S^c$, and $M=\max_S d_S$. Then
\begin{equation}
\Pr(d_S\ge M/64)\ge1/2,\quad M\le D\le O(\log k)M .
 \tag{8.4}
\end{equation}

Let $F_S$ exchange physical sites $S$ between copies, $W=U^{\otimes2}$, $q_S=\|W-F_SWF_S\|$. Then $q_{S\triangle T}\le q_S+q_T$ by the swap group law. Replacing $U$ by a nearest rephased cut product costs at most $2d_S$ per occurrence by Appendix~\ref{app:unitaries} and makes the difference zero. Thus $q_S\le8d_S$. Conversely $d_S\le4q_S$ is trivial for $q_S\ge1/4$. Otherwise apply the difference to $(a\otimes b)^{\otimes2}$ for unit inputs. Its squared norm is twice the reduced purity deficit of $U(a\otimes b)$ by the swap identity. The largest Schmidt weight dominates purity, giving product overlap $\alpha=\langle c,d|U|a,b\rangle\ge\sqrt{1-q_S^2/2}>1/2$. Contracting the second copy between these inputs and outputs gives
\[
\|\alpha U-\langle d|U|b\rangle\otimes\langle c|U|a\rangle\|\le q_S
\]
with partial matrix elements on opposite sides. After division by $\alpha$ all singular values are within $q_S/\alpha$ of one by testing unit vectors. Product polar completion costs at most that much again. Thus for $S$ maximizing $d_S$, $M\le32(d_T+d_{S\triangle T})$, proving the probability bound. Inclusion gives $M\le D$.

Set $m=\lceil\log_2 k\rceil$. For Hermitian $H$ let $r$ be its operator distance to sums of single-site Hermitians including scalars, and $b$ the maximum analogous distance to two-block sums. We show $r\le2mb$. For $r>0$, define $f(L+cH)=cr$ on single-site sums $L$ extended by $H$. This functional has norm one by definition of $r$. Extend one real dimension at a time by choosing $f(x)$ between $\sup_y(f(y)-\|y-x\|)$ and $\inf_z(f(z)+\|z-x\|)$ over the old space. The triangle inequality orders the bounds and scaling gives contractivity. The Hermitian trace representative has trace norm one by testing its sign. Annihilating scalars and local terms makes it $(\rho-\sigma)/2$ for states with equal single-site marginals.

Give sites distinct $m$-bit labels. For each successive bit replace each state by the product of its marginals across that cut. The expectation of $H$ changes by at most $2b$ since the nearest block sum has unchanged expectation. Each cut splits previous groups, leaving original marginals grouped by equal prefixes. Finally both states equal the product of their common local marginals. Their initial half difference in energy is therefore $r\le2mb$.

Let $a(V),a_S(V)$ denote operator distances to full and cut products. If $a(V)\le1/8,\ \max_S a_S(V)\le\eta\le1/8$, remove a nearest full product on the left. Now $V$ lies within $1/8$ of identity and cut approximants within $1/4$. Telescoping the log series bounds the difference of principal logarithms by $\eta\sum_{n\ge1}(1/4)^{n-1}\le2\eta$. In product eigenbases the approximants' principal angles lie in $(-\pi/4,\pi/4)$. Rectangular alternating sums vanish modulo $2\pi$, hence exactly. Fixing a row and column writes these angles as row plus column terms. Apply the Hermitian bound to $-i\log V$ to obtain $a(V)\le4m\eta$. Single-site sums exponentiate to products and $\|e^{iH}-e^{iG}\|\le\|H-G\|$ by integrating the derivative of $e^{itH}e^{i(1-t)G}$.

Put $\mu=\max_S a_S(U)\le2M$. For $\mu\ge1/(200m)$ use $D\le1$. Otherwise take prefix approximants $V_j\otimes W_j$ across $[j]|[j]^c$ within $\mu$ of $U$, with $V_k=U$. Compare to an approximant at $T\subseteq[j]$ and contract the suffix between unit $x$ and $W_jx$. This leaves $V_j$ within $2\mu$ of a cut product, so polar completion gives $a_T(V_j)\le4\mu$. Comparing to the previous prefix leaves $V_{j-1}$ times a contraction at $j$, giving $a(V_j)\le a(V_{j-1})+4\mu$. Since $a(V_1)=0$, induction using the local bound gives $a(V_j)\le16m\mu$ throughout, as $16m\mu+4\mu<1/8$. Thus $D\le16m\mu$.

\subsubsection{An empirical-entropy phase}

Take $d_i=k$, $H(x)=-\sum_i v_i\log_2 v_i$ for empirical symbol frequencies $v_i$ in $x$, and $U_{xx}=e^{i\lambda H(x)}$, where $0<A=\lambda\log_2 k\le\pi/4$. With $w=|S|/k$ and $h_2(w)=-w\log_2 w-(1-w)\log_2(1-w)$, using $0\log0=0$,
\[
D=\sin(A/2),\quad d_S=\sin(\lambda h_2(w)/2).
\]
For a diagonal target and block product at distance below one, the supporting inequality on basis vectors forces all local diagonal entries nonzero. Replacing them by their phases preserves the lower bound $\cos h>0$ on real parts. Thus additive block phases approximate the target modulo $2\pi$ within angle $h$.

The midpoint $A/2$ suffices since Jensen gives $0\le H\le\log_2(\sum_{v_i>0}v_i/v_i)\le\log_2 k$. A better approximation lifts pointwise to $(-A/2,3A/2)$. Each coordinate rectangle has alternating sum divisible by $2\pi$ and smaller than $4A$ in magnitude, hence zero. Coordinate increments are therefore independent of other sites, making the lift additive. Its averages on uniform constant strings and uniform permutations coincide by identical marginals, yet the target averages differ by $A$.

For nontrivial cuts let $p,q$ be the side frequencies and $v=wp+(1-w)q$. Subtract side entropies weighted by $w,1-w$. The residual is nonnegative by concavity and at most $h_2(w)$ by using $v_i\ge wp_i,(1-w)q_i$ separately in $-\sum_i v_i\log_2 v_i$. Adding the residual midpoint gives the upper bound. Choose either of two constant symbols on each side. The four target angles have alternating sum of magnitude $2\lambda h_2(w)\le\pi$. Additive phases cancel modulo $2\pi$, forcing error at least one quarter of this magnitude. Trivial cuts give zero.

Let $e_i=\operatorname{vec}(I_{d_i})/\sqrt{d_i}$, $e=\bigotimes_i e_i$, $c=\langle e,u\rangle=\mathbb E_x e^{i\lambda H(x)}$ for uniform $x$, and $z=u-ce$.
Since the phases lie in $[0,A]$, $\mathrm{Re}(e^{-iA/2}c)\ge\cos(A/2)$, so $t_0=\|z\|^2=1-|c|^2\le\sin^2(\pi/8)<1/3$.
Site and alphabet symmetry give conditional mean $c$ at every site for every symbol, and off-diagonal coordinates vanish. Thus $z=P_{\ge2}z$, where $P_{\ge2}$ projects onto the sum of tensor sectors with at least two factors in $e_i^\perp$.
For a product unit vector $v=\bigotimes_i v_i$ put $p_i=|\langle e_i,v_i\rangle|^2,\ q=\sqrt{\prod_i p_i}$. Subtracting the squared masses with zero or one factor orthogonal to its local identity gives $\|P_{\ge2}v\|^2=1-q^2(1+\sum_i(1-p_i)/p_i)\le1-q^2(1-2\log q)\le2(1-q)^2$.
The first inequality uses $p^{-1}-1\ge-\log p$ with natural logarithms. For the second, the right side minus the middle expression vanishes at one and has derivative $4(q-1-q\log q)\le0$. Zero overlaps follow by continuity.
Cauchy--Schwarz now gives $|\langle v,u\rangle|\le q\sqrt{1-t_0}+(1-q)\sqrt{2t_0}\le\sqrt{1-t_0}$. Equality holds at $v=e$, proving $g(u)=|c|^2$ and $t=t_0$.

A most balanced cut maximizes $d_S$, so $D/M=\Theta(\log k)$ for this growing alphabet. Equations (8.2) and (8.3) transfer the global promise directly to purity.

\subsection{One-sided algorithms}

\subsubsection{Two-copy interference}

At a fixed cut let $V=F_SWF_S$. The Schmidt expansion gives
\[
V=\sum_{i,j}s_i s_j(A_j\otimes B_i)\otimes(A_i\otimes B_j),\quad
 X=\frac{\mathrm{Tr}_2(W^\dagger V)}N
 =U^\dagger\sum_i s_i^3 A_i\otimes B_i .
\]
Indeed the second copy contributes $\mathrm{Tr}[U^\dagger(A_i\otimes B_j)]/N=s_i\mathbf{1}_{i=j}$. With $\phi_N=N^{-1/2}\sum_a|aa\rangle$, $X$ is the compression of $W^\dagger V\otimes I$ under $\psi\mapsto\psi\otimes\phi_N$, so $\|X\|\le1$. Orthogonality gives, for $L=I-X$,
\[
\mathrm{Tr}\,X/N=1-\delta_S,\quad
 \|L\|_F^2=N\sum_i p_i(1-p_i)^2\ge Nt_S/4\ge N\delta_S/8,
\]
using $p_i\le1/2$ for $i>1$. By (8.2) and (8.3), if $D_{K_k}(U)\ge\varepsilon$ then with probability at least $1/2$ the cut is good, meaning
\begin{equation}
\delta_S\ge\varepsilon^2/(16N),\quad \|L\|_F^2\ge\varepsilon^2/128.
 \tag{8.5}
\end{equation}

Prepare $|+\rangle$, controlling $F_S$ before and after two unconditional parallel queries. The branches $W,V$ coincide for product gates. After a Hadamard, outcome one has probability $(1-\mathrm{Re}\,\langle x|W^\dagger V|x\rangle)/2$ on input $x$, allowing references.

\subsubsection{Forward parallel queries by interference of powers}

Independently sample a uniform cut, a known Haar unit vector $\psi\in\mathbb C^N$ and a uniform integer $1\le r\le T=\lceil72N/\varepsilon\rceil$. Prepare $r$ copies of the \textbf{same} $\psi\otimes\phi_N$ with one shared control. The $2r$ parallel calls give branch overlap $z^r$, $z=\psi^\dagger X\psi$, taking the power before averaging over $\psi$. Reject on outcome one.

For a good cut let $Y=|1-z|^2=|\psi^\dagger L\psi|^2$. Then
\[
m=\mathbb E Y=\frac{\|L\|_F^2+|\mathrm{Tr}\,L|^2}{N(N+1)}
 \ge\frac{\varepsilon^2}{160N^2},\quad \mathbb E Y^2\le24m^2.
\]
Indeed the $b$-copy moment of $|\psi\rangle\langle\psi|$ equals the sum of tensor permutations divided by $(N)_b=N\cdots(N+b-1)$. For independent complex Gaussians of density $e^{-|z|^2}/\pi$, polar coordinates give a uniform direction independent of the squared radius, whose moment generating function is $(1-x)^{-N}$, hence moment $(N)_b$. For one Gaussian coordinate $g$, integration gives $\mathbb E g^j\bar g^l=\delta_{jl}j!$, counting precisely the matching permutations. Contracting for $b=2$ gives the mean, using (8.5) and $N\ge4$. For $b=4$ insert $L,L^\dagger,L,L^\dagger$. Each cycle traces a product. Singletons contribute modulus $|\mathrm{Tr}\,L|$, longer cycles of length $a$ at most $\|L\|_F^a$ by Frobenius Cauchy--Schwarz and submultiplicativity. Each numerator is thus bounded by $(\|L\|_F^2+|\mathrm{Tr}\,L|^2)^2$. There are 24 terms and $(N)_4\ge(N)_2^2$.

Since $m/2\le\mathbb E[Y\mathbf{1}_{Y\ge m/2}]$, Cauchy--Schwarz gives probability at least $1/96$ that $|1-z|\ge\varepsilon/(\sqrt{320}N)\ge\varepsilon/(18N)$. Then
\[
\left|T^{-1}\sum_{r=1}^T z^r\right|\le2/(T|1-z|)\le1/2
\]
by $|z|\le1$. Rejection thus has probability at least $1/4$ conditionally and $1/768$ overall. Rejecting on any outcome one in 1024 independent parallel rounds gives error at most $e^{-1024/768}<1/3$ with $2048T$ calls at most.

\subsubsection{Reversible adaptive queries by amplitude amplification}

For unknown success amplitude we randomize the number of Grover iterations as in Boyer--Brassard--H\o{}yer--Tapp (1998). Draw a uniform cut and pair each data register with a reference in $\phi_N$. Let $C$ include preparation from zero, interference and final Hadamard. With $\Pi$ testing control one, $\xi=C|0\rangle$ satisfies
\[
p=\|\Pi\xi\|^2=\frac{\|W-V\|_F^2}{4N^2}=\delta_S/2\le1/2.
\]
Draw $j$ uniformly from $0,\ldots,J-1$, $J=\lceil8\sqrt N/\varepsilon\rceil$, and apply
$G=C(2|0\rangle\langle0|-I)C^\dagger(I-2\Pi)$
to $\xi$ exactly $j$ times. Reject on $\Pi$. If $p=0$ the state is fixed. Otherwise in the normalized bad and good components, $\xi=(\cos\alpha,\sin\alpha)^t$, $\sin^2\alpha=p$. The reflections about the first axis and then $\xi$ rotate by $2\alpha$. Summing the cosines in the double-angle formula gives
\[
J^{-1}\sum_{j=0}^{J-1}\sin^2((2j+1)\alpha)
 =\tfrac12-\frac{\sin(4J\alpha)}{4J\sin(2\alpha)} .
\]
On a good cut $\sin(2\alpha)\ge\sqrt{2p}\ge\varepsilon/(4\sqrt N)$, giving at least $3/8$ conditionally and $3/16$ overall. Six independent rounds with fresh cuts miss with probability at most $e^{-18/16}<1/3$. Each uses $2+4j\le4J-2$ calls.

\subsubsection{Identifying a dimension-preserving permutation}

Assign distinct $\ell=\lceil\log_2 k\rceil$-bit labels. Use two forward calls per bit, preparing each site's pair in $|00\rangle$ for zero or $(|01\rangle-|10\rangle)/\sqrt2$ for one. Measure all output swaps. On $E_k$ their signs give the exact labels at $\pi(i)$ since $A_i^{\otimes2}$ commutes with swap. Reject invalid or dimension-incompatible permutations. For a valid $\sigma$, test $P_\sigma^\dagger U$ against $K_k$.

Query both independent batches together. Initial controlled swaps need no decoding. Store main outputs and apply $P_\sigma^\dagger$ to each before the final controlled swaps. Adaptive algorithms can decode first and use $U^\dagger P_\sigma$ for inverse calls. On negative instances every valid decoding leaves distance at least $\varepsilon$ to $K_k$. Conditional on any such outcome the independent main test retains its error bound. Members always pass. The extra $2\ell=2\lceil\log_2 k\rceil$ calls are absorbed since $k\le\log_2 N=O(\sqrt N)$.

\subsection{Lower bounds through the closed endpoint}

We compare identity with intervals of gates $e^{i\theta H}$ far from both classes.

\subsubsection{A single marked cell}

For a basis address $x$ let $H=|x\rangle\langle x|$. For $0\le\theta\le\pi$,
\begin{equation}
D_{K_k}(e^{i\theta H})=D_{E_k}(e^{i\theta H})
 =\sin\left(\frac{k-1}{2k}\theta\right).
 \tag{8.6}
\end{equation}
Every diagonal gate has distance one to each nonidentity permutation branch. Fix basis inputs outside a moved site. There the comparator output is fixed while the diagonal gate acts by a local unitary, allowing orthogonal outputs.

At Hamming distance $r$ from $x$, additive angles $(k+1-2r)\theta/(2k)$ have maximum error $(k-1)\theta/(2k)$ by checking $r=0,1,k$. Conversely a closer product gives additive phases within $h<\pi/2$ by Appendix~\ref{app:unitaries}. Choose one alternative per site. For nonempty sets $T$ of changes lift comparison phases to $b_T\in[-h,h]$. Differences along edges adding $i$ agree modulo $2\pi$ and lie in $(-\pi,\pi)$, hence equal one $c_i$. Every direction occurs and the punctured cube connects through the full set. Thus
\[
b_T=b_*+\sum_{i\in T}c_i,\quad b_*=\frac{\sum_i b_{\{i\}}-b_{[k]}}{k-1}.
\]
As $b_*=b_{\{i\}}-c_i$ represents the phase at $x$, circular distance gives $\theta\le h+|b_*|\le2kh/(k-1)$, proving (8.6).

For $0<\varepsilon\le1/2$ the whole interval
\[
I_\varepsilon=[4\pi\varepsilon/3,2\pi\varepsilon]
\]
works, since $\sin(\pi\varepsilon/3)\ge\varepsilon$ by concavity on this range. Uniform $x$ gives $\mathbb E H=I/N$.

\subsubsection{An eight-dimensional family at distance one}

To reach one we use a sparse nondiagonal gate.

Split the second side of $\mathbb C^2\otimes\mathbb C^4$ into two planes $b=0,1$. In plane $b$ use
\[
T_b|a,c\rangle=i^{ba}|1-c,a\oplus c\rangle .
\]
It fixes $01$ and cycles $00,10,11$ with weight product $(-1)^b$, giving the three cube roots of that sign. Replace each eigenvalue $e^{im\pi/3}$ by its integer $m\in[0,5]$ to get $H_b$. The lists $(0,0,2,4)$, $(0,1,3,5)$ give $H=H_0\oplus H_1$ of trace 15, rank five and norm five. Set
\[
U_8(\theta)=e^{i\theta H},\quad I_*=[\pi/3-\pi/2048,\pi/3+\pi/2048].
\]

For every $A\in U(2),\theta\in I_*$ we claim some unit $x,y$ satisfy
\begin{equation}
(\langle Ax|\otimes I)U_8(\theta)(x\otimes y)=0 .
 \tag{8.7}
\end{equation}
Put $u=A^\dagger|1\rangle,\ v=A^\dagger|0\rangle,\ X=u+zv,\ x=X/\sqrt{1+|z|^2}$. Since $AX=(z,1)^t$, at the central angle the block compression and determinant are
\[
\frac1{1+|z|^2}
 \begin{pmatrix}X_0&\bar z\,i^b X_1\\ i^b X_1&\bar z X_0\end{pmatrix},
 \quad f_b(z)=\frac{\bar z(X_0^2-(-1)^bX_1^2)}{(1+|z|^2)^2}.
\]
At zero the bracketed quadratics have mean squared modulus $|u_0|^4+|u_1|^4\ge1/2$. Choose a block with modulus at least $1/\sqrt2$. On $|z|\le r=1/8$ the quadratic changes by at most $2r+r^2$ by expansion and Cauchy--Schwarz. It stays nonzero, and on the boundary
\[
|f_b(z)|\ge r(2/3-2r-r^2)/(1+r^2)^2>1/24 .
\]
By the spectral formula perturbing the angle changes the compression by at most $5\pi/2048$ in norm. Replacing columns of these contractions separately bounds the determinant change by $10\pi/2048<1/24$.

Linear interpolation thus preserves the boundary winding number. Indeed joining local arguments continuously around a nonzero loop gives total increment in $2\pi\mathbb Z$. Dividing by $2\pi$ gives an integer, unchanged for nearby loops since their quotient stays in the right half-plane. A nonvanishing extension over the disk has winding zero by radial contraction. Thus the quadratic contributes zero and $\bar z$ contributes $-1$. The perturbed determinant must vanish inside. A unit kernel vector $y$ gives (8.7) by block invariance, hence orthogonality to $Ax\otimes By$ for every $B\in U(4)$.

For $N\ge17$ separate a smallest site from the rest of dimension $N/d_{\min}\ge\sqrt N>4$. Embed on two local levels and four complementary basis addresses with $H=0$ outside. A comparator fixing that site in its permutation factors across this cut. Distance below one would imply after rephasing and compression
\[
\mathrm{Re}\,[U_8^\dagger(C_1\otimes C_2)]\succ0
\]
by block invariance. The local compressions are invertible since a kernel vector contradicts positivity. Write $C_1\otimes C_2=PR$ with product unitary $P$ and $R\succ0$. Each eigenpair $(w,\lambda)$ of $U_8^\dagger P$ gives $\mathrm{Re}\,(\lambda)\langle w|R|w\rangle>0$ by normality. This open semicircle contradicts (8.7). For permutations moving the site, fix an unused complementary address. The target acts identically, allowing local input orthogonal to the fixed comparator output. For $2\times n,\ n\ge4$ only compression is needed.

Conjugate by independent local diagonal signs followed by uniform local basis permutations. Class distances are unchanged. Signs cancel off-diagonal means and permutations mix all diagonal entries, so $\mathbb E H=(15/N)I$.

\subsubsection{Three query inequalities}

Write $\mathbb E H=(a/N)I$ and $h_{\max}=\|H\|$. Take $(a,h_{\max},\mathcal I)=(1,1,I_\varepsilon)$ for $\varepsilon\le1/2$, otherwise $(15,5,I_*)$ for $N\ge17$. For $N\le16,\varepsilon>1/2$ a nonempty promise requires one or more queries and $N/\varepsilon<32$.

Purify the algorithm, retaining randomness and environments. Measurements become isometries $v\mapsto\sum_j|j\rangle B_jv$ since $\sum B_j^\dagger B_j=I$. Control on records and pad to $q$ slots with skips. Let $v_\ell$ precede slot $\ell$ under identity and $\Psi_0,\Psi_H(e^{i\theta})$ be final vectors under identity and alternative. Acceptance probabilities differ by at least $1/3$, bounded by half the trace norm of the state difference by taking its positive part. Hence
\begin{equation}
1-\mathrm{Re}\,\langle\Psi_0|\Psi_H(e^{i\theta})\rangle
 \ge c_0=1-\sqrt{8/9},\quad\theta\in\mathcal I .
 \tag{8.8}
\end{equation}

\textbf{Forward adaptive access.} Substitute $z^{H_\ell}=\sum_m z^m P_{\ell,m}$ via spectral projections, with $H_\ell=H$ on enabled data and zero on skips. Then $f(z)=\langle\Psi_0|\Psi_H(z)\rangle$ is holomorphic of degree at most $qh_{\max}$, with $|f|\le1$ on the circle and $f(1)=1$. At one the other slots are identity and suffix isometries cancel. Thus
\[
f'(1)=\sum_\ell\langle v_\ell|H_\ell|v_\ell\rangle\ge0,\quad
 \mathbb E_H f'(1)\le aq/N .
\]
For $0<r<1$, geometric summation gives the Poisson kernel $(1-r^2)/|e^{i\theta}-r|^2=\sum_{n\in\mathbb Z}r^{|n|}e^{in\theta}$. Integrating against $1-\mathrm{Re}\,f(e^{i\theta})$ with normalized angular measure gives $1-\mathrm{Re}\,f(r)$. Divide by $1-r$ and let $r\uparrow1$. Since $f'(1)$ is real, the angular numerator is $O(\theta^2)$ at zero and the denominator $(1-r)^2+2r(1-\cos\theta)$ gives uniform domination. Hence
\[
f'(1)=\int_{-\pi}^{\pi}\frac{1-\mathrm{Re}\, f(e^{i\theta})}{1-\cos\theta}\frac{d\theta}{2\pi}.
\]
Equivalently symmetrize to remove sines. Parseval gives the mean of $(1-\cos m\theta)/(1-\cos\theta)=|\sum_{j=0}^{m-1}e^{ij\theta}|^2$ as $m$ by orthogonality. Inverse slots introduce negative powers, so the integral counts absolute degree and the derivative signed degree.

Restrict the nonnegative integral to $\mathcal I$. By (8.8) and $1-\cos\theta\le\min(2,\theta^2/2)$,
\[
aq/N\ge c_0\begin{cases}
 \pi^{-1}[(4\pi\varepsilon/3)^{-1}-(2\pi\varepsilon)^{-1}]
 =1/(4\pi^2\varepsilon)&\text{on }I_\varepsilon,\\
 |I_*|/(4\pi)=1/4096&\text{on }I_* .
 \end{cases}
\]
Thus $q=\Omega(N/\varepsilon)$.

\textbf{Reversible parallel access.} Fix $\theta=4\pi\varepsilon/3$ or $\pi/3$ respectively. Encode directions and skips in separate, possibly entangled controls. The layer is $e^{i\theta M_H}$, where $M_H$ counts forward exponents positively and inverse exponents negatively in a common eigenbasis. Pointwise $|M_H|\preceq\sum_\ell D_{\ell,H}$ for unsigned generators, zero on skips. The input $\rho$ is independent of $H$. Cancel the final isometry and use $1-\cos x\le|x|$ to obtain
\[
c_0\le\mathbb E_H\mathrm{Tr}\,\rho(I-\cos(\theta M_H))
 \le|\theta|\sum_\ell\mathrm{Tr}(\rho\,\mathbb E_H D_{\ell,H})
 \le|\theta|aq/N .
\]
Thus $q=\Omega(N/\varepsilon)$.

\textbf{Reversible adaptive access.} Telescope with identity prefixes and alternative suffixes, which preserve norm. Each slot change in either direction has norm at most $b=\min(2,h_{\max}|\theta|)$ and vanishes outside the support projection $\Pi_{\ell,H}\preceq D_{\ell,H}$ by integral spectra. By (8.8) and Cauchy--Schwarz,
\[
\sqrt{2c_0}\le\mathbb E_H\|\Psi_H-\Psi_0\|
 \le b\sum_\ell\mathbb E_H\|\Pi_{\ell,H}v_\ell\|
 \le bq\sqrt{a/N}.
\]
These angles give $b\le4\pi\varepsilon/3$, proving $\Omega(\sqrt N/\varepsilon)$.

\subsection{Full unitary tomography and exact distance certificates}

\subsubsection{Covariant estimation by parallel queries}

We follow Holevo (1982), \emph{Probabilistic and Statistical Aspects of Quantum Theory}~\cite{Holevo1982}, in using a covariant measurement for estimation. Normalize Frobenius volume on $U(N)$ to obtain left and right invariant Haar measure. For any nonzero conjugation-invariant homogeneous polynomial $f$ of degree $q$ in entries of $U$, $q$ parallel forward calls suffice to make $\widehat U^\dagger U$ have density $|f|^2/\|f\|_2^2$.

Each monomial is an entry of $U^{\otimes q}$. Split this representation into irreducibles by taking invariant subspaces and orthogonal complements. Averaging $R_\lambda(g)B R_\mu(g)^\dagger$ intertwines the two irreducibles by invariance. A nonzero intertwiner forces equivalence by its kernel and image. For identical types the average is scalar by subtracting an eigenvalue and considering the kernel, hence $(\mathrm{Tr}\,B/b_\lambda)I$ in dimension $b_\lambda$. Applying this to matrix units gives, for one representative per type,
\[
\int (R_\lambda)_{ij}\overline{(R_\mu)_{kl}}
 =\mathbf{1}_{\lambda=\mu}\delta_{ik}\delta_{jl}/b_\lambda .
\]
Thus characters $\chi_\lambda=\mathrm{Tr}\,R_\lambda$ are orthonormal. Averaging $f$ under conjugation leaves it unchanged and replaces each block entry by a multiple of its character. Hence $f/\|f\|_2=\sum c_\lambda\chi_\lambda,\ \sum|c_\lambda|^2=1$.

Use one copy per type with equal reference. For $e_b=\sum_{j=1}^b|jj\rangle,\ R=\bigoplus R_\lambda\otimes I_{b_\lambda}$ take
\[
\xi=\bigoplus_\lambda c_\lambda e_{b_\lambda}/\sqrt{b_\lambda},
 \quad \eta=\bigoplus_\lambda\sqrt{b_\lambda}e_{b_\lambda}.
\]
Measure $R(U)\xi$ and report $V$ using $R(V)\eta\eta^\dagger R(V)^\dagger\,dV$. This integrates to identity by entry orthogonality, and $\langle\eta|R(V^\dagger U)|\xi\rangle=\sum c_\lambda\chi_\lambda(V^\dagger U)$, as required.

Randomly labeled eigenvalues $z_j=e^{i\theta_j}$ have Haar density relative to independent uniform angles
\begin{equation}
\frac1{N!}\prod_{i<j}|z_i-z_j|^2
 =\frac1{N!}|\det[z_j^a]_{j=1,\ldots,N,\ a=0,\ldots,N-1}|^2 .
 \tag{8.9}
\end{equation}
Differentiate $V\operatorname{diag}(z_j)V^\dagger$ in its eigenbasis modulo column phases. Diagonal entries are $iz_j\,d\theta_j$. Each complex coordinate $(V^\dagger dV)_{ij}$, $i<j$, gains factor $z_j-z_i$, giving real Jacobian $|z_j-z_i|^2$. Basis volume is angle independent. Repeated spectra require fewer angles, hence have zero volume. The determinant factors by alternation and leading coefficient. Its squared modulus integrates to $N!$ by monomial orthogonality.

\subsubsection{Concentrating the error}

Take $m=\lceil64/\varepsilon\rceil,\ w=1/m,\ p=8N$,
\[
h(z)=m^{-1}\sum_{a=0}^{m-1}z^a,\quad f(U)=(\det h(U))^p .
\]
Under density proportional to $|f|^2$, fixing other points $z_j$ gives conditional weight $|h(e^{i\theta})|^{2p}\prod_j|e^{i\theta}-z_j|^2$ by (8.9). Set $a_j=|1-z_j|$. On $[-w,w]$, $|h|=|\sin(m\theta/2)/(m\sin(\theta/2))|\ge2/\pi$. Uniform averaging there gives
\[
\mathbb E\log|e^{i\theta}-z_j|\ge\log((a_j+w)/16).
\]
For $a_j\ge2w$ use $a_j-w$. Otherwise $z_j=e^{i\beta}$, $|\beta|<\pi w$, and the chord is at least $2|\theta-\beta|/\pi$. The mean of $\log|\theta-\beta|$ is minimized at zero since centering maximizes overlap with every $[-t,t]$. Its minimum is $\log w-1$, and $2/(\pi e)>3/16$. Jensen thus bounds the normalizing integral in $d\theta$ below by $2w\,2^{-2p}\prod_j[(a_j+w)/16]^2$.

For $|\theta|\ge\varepsilon$, $r=|\theta|/w\ge64$, $|h|\le\pi/r$, and each chord is at most $r(a_j+w)$. The conditional tail is bounded by
\[
\int_{64}^\infty (2\pi/r)^{16N}(16r)^{2(N-1)}\,dr
 \le\frac{64}{14N-1}\left[(16\cdot64)^2(2\pi/64)^{16}\right]^N
 <\frac1{3N}
\]
since the bracket is below $10^{-9}$. A union bound and (8.1) give $\Delta_\diamond(I,U)\le\varepsilon$ with probability at least $2/3$.

Split $f=\sum_q f_q$ by degree. On the success ball and full group, global phase averaging cancels cross terms. Sampling degree with weights $\|f_q\|_2^2/\|f\|_2^2$ and using its homogeneous measurement reproduces this success with at most $Np(m-1)=O(N^2/\varepsilon)$ calls. For finite output halve the error and round to a finite $\varepsilon/2$-net by compactness.

\subsubsection{A lower bound at fine resolution}

For $0<\varepsilon\le1/512$ set $a=64\varepsilon$. Pack the operator unit ball of Hermitians with last row and column zero by a maximal $1/4$-separated set. Its radius $1/4$ balls cover, giving $M\ge4^b$ points by volume in real dimension $b=(N-1)^2$. Encode $H$ as $U_H=e^{iaH}$. Telescoping gives $\|H^j-G^j\|\le j\|H-G\|$. Subtracting the bound on higher powers from the linear term gives
\[
\|U_H-U_G\|\ge a(2-e^a)\|H-G\|>8\varepsilon
\]
for distinct points. Distance at most $2\varepsilon$ implies operator error at most $4\varepsilon$ after rephasing. The common fixed last vector forces the phase within $4\varepsilon$ of one, a contradiction. Success therefore identifies the point.

Each purified slot is $\exp(iaB_\ell(H))$ with generator of norm at most one, real linear via controlled blocks $H,-H,0$. Truncate the final vector $\Psi$ at degree $s=\max(4,\lceil2eqa\rceil)$. By the multinomial formula, interleaved isometries and $j!\ge(j/e)^j$ from integrating $\log x$, the vector error satisfies
\[
\|\Psi-\Psi_{\le s}\|\le\sum_{j>s}(qa)^j/j!\le\sum_{j>s}2^{-j}=2^{-s}.
\]
Coefficient vectors span dimension at most $R=\binom{b+s}s$, counting monomials with a slack exponent. Projection there incurs at most this error, changing probabilities by at most $2^{1-s}$ by replacing bra and ket separately. Each projected outer product is bounded by that projection. Summing measurement effects thus bounds mean projected success by $R/M$, so $R\ge M/2$. Yet $\log R\le s\log(e(1+b/s))$ by the factorial bound. For $s\le b/2$ this increasing bound is at most $b\log(3e)/2<b\log4-\log2$ since $b\ge9$. Thus $s>b/2>4$, giving $2eqa>b/2-1$ and $q=\Omega(N^2/\varepsilon)$.

\subsubsection{Uniformity up to distance one}

Let $v_N=\Pr_{\rm Haar}(\Delta_\diamond(I,U)<1)$. In an open semicircle one eigenpoint starts a positive arc of length $\pi$ containing all others. Fix that label and rotate it to one in (8.9). The remaining weight is the squared Vandermonde on $N-1$ points times $\prod_j|z_j-1|^2$. On the upper semicircle $P(z)=z^2-iz/2-1/3$ satisfies
\[
|P(e^{it})|^2=\tfrac49\cos^2t+(\tfrac43\sin t-\tfrac12)^2\le25/36
\]
by convexity in $\sin t$ and endpoint values. Replace monomial columns by $z^{j\bmod 2}P(z)^{\lfloor j/2\rfloor}$, $0\le j\le N-2$, a unit triangular change. Absorb row factors $z-1$ to get columns $g_j$. Integrating the squared determinant yields $(N-1)!\det G$ for their Gram matrix on $[0,\pi]$ under $dt/(2\pi)$. Indeed expanding both determinants, each first permutation gives the same signed sum over relative permutations. With $1/N!$ and a union over labels this gives $v_N\le\det G$.

Integrating $2-2\cos t$ alone or against $\cos t$ gives $G_{00}=G_{11}=1,\ \mathrm{Re}\,G_{01}=-1/2$. Orthogonalizing the first pair and bounding remaining squared norms individually gives
\[
v_N\le\tfrac34(5/6)^{2\sum_{j=0}^{N-2}\lfloor j/2\rfloor}
 \le25/48<2/3,\quad v_N\le e^{-\Omega(N^2)} .
\]

Every purified final vector is polynomial of degree at most $q$ in the $2N^2$ entries of $U,\bar U$, including inverse calls. Its outer product is bounded by the projection onto coefficient space of rank at most $\binom{2N^2+q}q$. For Haar input gates, each unitary estimate's success ball has volume at most $v_N$ by invariance for $\varepsilon<1$. Integrating over inputs first and summing measurement effects bounds mean success by $v_N\binom{2N^2+q}q$. As $q\log(e(1+2N^2/q))=o(N^2)$ for $q=o(N^2)$, this forces $q=\Omega(N^2)$ for large $N$, and $v_N<2/3$ excludes zero calls even for $N=4$. This covers $1/512<\varepsilon<1$, completing Theorem 8.1.

\subsubsection{Primal and dual Choi certificates}

Choose $\rho$ in (8.1) by mixing eigenvectors of $Q$ with the convex weights of the nearest hull point. Rephase $V$ so $\mathrm{Tr}(\rho Q)=\nu$, with $\mathrm{Re}\,Q\succeq\nu I$ if $\nu>0$. Write $a=\sum_j U|j\rangle\otimes|j\rangle$, define $b$ similarly for $V$, and put $J=aa^\dagger-bb^\dagger$. We specialize the diamond-norm SDP of Watrous (2009)~\cite{Watrous2009} to a difference of channels. With this unnormalized output-first difference $J=N\,\mathrm{SWAP}(J_{\mathcal U}-J_{\mathcal V})\mathrm{SWAP}$ in the notation of Sec.~\ref{sec:intro}, the half-diamond semidefinite programs (SDPs) are
\[
\begin{array}{ll}
 \max &\tfrac12\mathrm{Tr}(JF)\\
 &\sigma\succeq0,\quad\mathrm{Tr}\,\sigma=1,\\
 &C=I\otimes\sigma,\quad C\pm F\succeq0
 \end{array}
 \quad
 \begin{array}{ll}
 \min &\tau\\
 &Z\pm J/2\succeq0,\\
 &\mathrm{Tr}_{\rm out}Z\preceq\tau I .
 \end{array}
\]
Indeed $C\pm F\succeq0$ forces $F$ to vanish on $\ker C$, so $F=C^{1/2}G C^{1/2}$ for a Hermitian contraction $G$. In the eigenbasis each diagonal entry of $G$ has modulus at most one. The spectral sign thus attains half the trace norm of $C^{1/2}JC^{1/2}$, the output difference for a purification of $\sigma^t$. Pairing $(Z\pm J/2)/2$ with $C\mp F$ gives $\mathrm{Tr}(JF)/2\le\mathrm{Tr}(ZC)\le\tau$.

For $s=\sqrt{1-\nu^2}>0$, take
\[
\sigma=\rho^t,\quad F=CJC/s,\quad
 Z=\frac{aa^\dagger+bb^\dagger-\nu(ab^\dagger+ba^\dagger)}{2s},
 \quad \tau=s .
\]
The unit vectors $C^{1/2}a,C^{1/2}b$ have overlap $\nu$, so the sandwiched difference has nonzero eigenvalues $\pm s$, proving feasibility and primal value $s$. Then $Z\pm J/2$ are congruences by $[a\ b]$ of
\[
\frac1{2s}\begin{pmatrix}1\pm s&-\nu\\-\nu&1\mp s\end{pmatrix}\succeq0
\]
by nonnegative diagonals and zero determinant. Since $\mathrm{Tr}_{\rm out}(ba^\dagger)=Q^t$,
$\mathrm{Tr}_{\rm out}Z=(I-\nu(\mathrm{Re}\,Q)^t)/s\preceq sI$, also for $\nu=0$. Both objectives thus equal $\Delta_\diamond(U,V)$. For $s=0$ the channels coincide and $F=Z=0,\ \tau=0$ suffice. This certifies a fixed pair. The outer minimization is separate.

%% file: appendices/app_H.tex
\section{Proofs for Rectangular Memoryless Channel Entanglement Testing}
\label{app:channels}

\noindent\textit{Proof strategy.}---On the upper-bound side, parallel maximally entangled probes combined with weighted-path tree estimation, a Fock-space rectangular quadratic test, and local exclusion against a single shared trace-preserving separable Choi target overcome the classical EB tangent obstruction across all aspect ratios. On the lower-bound side, the causal weighted-Schatten engine and Haar replacement yield $\widetilde\Omega(F)$ (EB) and $\widetilde\Omega(H)$ (PPT, AD) against unrestricted coherent quantum memory, converting Hastings's constant-degree random-unitary expander into a three-reflection antidegradability witness and physical two-flag CPTP processor; finite-degree Bernstein polynomial approximation on $J^\Gamma$ finally establishes the fixed-output Choi-vs-diamond polynomial PPT exponent separation.

\textbf{Coherent feedback preserves the polynomial advantage of testing entanglement breaking over testing PPT or antidegradability in the intermediate precision regime.} For rectangular channels with fixed output dimension even the choice of distance changes the polynomial order of PPT testing.

\subsection{Rectangular channel phase diagram}

One query applies the same memoryless completely positive trace-preserving (CPTP) map forward, without environment, inverse or controlled access. Parallel inputs can be jointly entangled. Adaptive strategies allow arbitrary coherent memory and feedback. Both permit collective final measurements. We count worst-case calls for success at least $2/3$ on each member and each instance at distance at least $\varepsilon>0$ from the class.

\textbf{Theorem 9.1.} Let $a=d_{\rm in}, b=d_{\rm out}, D=ab, m=\min(a,b), M=\max(a,b), L=\log(2D)$. Here $(a,b)$ are $(x,y)$ of Theorem~\ref{thm:channels} in that order. We impose no inequality between them. Below, $x,y$ used after removing labels denote reduced dimensions. Write
\[
u=\varepsilon^{-2},\quad H=D^2u,\quad F=\min(DMu^2,H)=DMu\min(m,u).
\]
For $a,b\ge2,\ 0<\varepsilon\le\varepsilon_0$ with absolute $\varepsilon_0$, the lower bounds below hold up to absolute constant factors against adaptive algorithms. The upper bounds, also up to absolute constants, use parallel calls. The lower bounds for the three \textbf{Choi property tests} additionally assume $\varepsilon\le c\min(1,b/L^2)$.

For the three property rows the parallel upper bounds hold for every positive gap in both metrics. Above the fixed small-gap cutoff and up to one, run the corresponding upper-bound algorithm at the cutoff. Both branches increase by at most an absolute factor when evaluated there. The extra Choi restriction concerns lower bounds only. Above one accept unconditionally.

\begin{center}
\small
\begin{tabular}{@{}lrrr@{}}
\toprule
Task & Lower bound & Half-diamond upper bound & Choi upper bound \\
\midrule
Entanglement breaking (EB) & $F/L^7$ & $\min(H,DMu^2\log^4(2a)L^2)$ & $F$ \\
Positive partial transpose (PPT) & $H/L^7$ & $H$ & $H$ \\
Antidegradability (AD) & $H/L^6$ & $H$ & $H$ \\
Full channel tomography & $H$ & $H$ & $H$ \\
\bottomrule
\end{tabular}
\end{center}

Thus both query models in half-diamond distance give $\widetilde\Theta(F)$ for EB and $\widetilde\Theta(H)$ for PPT and AD. Even adaptive PPT or AD versus parallel EB has ratio $\widetilde\Theta(\max(1,m\varepsilon^2))$, at least $m^{2\eta}$ up to dimension logarithms for $\varepsilon\ge m^{-1/2+\eta}$. This is polynomial in $D$ for fixed $\eta>0,\ m\ge D^{\Omega(1)}$. The uniform bounds retain the displayed logarithmic losses. Their necessity is open. For fixed $b$, including $2,3$, and a fixed small gap, adaptive diamond PPT needs $\Omega(a^2u/L^2)$ while parallel Choi PPT uses $O_{b,\varepsilon}(a^{2-2/h})$ for finite $h=h(b,\varepsilon)$. These estimates do not determine the fixed-gap Choi exponent. Throughout, ``diamond distance'' means half-diamond distance.

\subsubsection{Geometry}

Let $\phi_d=\sum_i|ii\rangle/\sqrt d,\ \Phi_d=\phi_d\phi_d^*,\ J=(\mathrm{id}\otimes\mathcal N)\Phi_a,\ X=aJ$. Thus $J=J_{\mathcal N}$ and $X=aJ_{\mathcal N}$ in the notation of Sec.~\ref{sec:intro} (with $(a,b)=(x,y)$). Competitors always satisfy $J\ge0,\ \mathrm{Tr}_B J=I/a$. Use operator norm $\|\cdot\|$, Schatten norms $\|\cdot\|_p$, and output transpose $\Gamma$. Suppress spectator identities. Purification, polar decomposition of input coefficients and trace duality give
\[
2\Delta_\diamond=\|\mathcal N-\mathcal N'\|_\diamond
 =\max_\rho\|\sqrt\rho(X-X')\sqrt\rho\|_1
 =\max_{\rho,\ -\rho\le Z\le\rho}\mathrm{Tr}Z(X-X'),
 \quad \Delta_J=\|J-J'\|_1/2\le\Delta_\diamond\le a\Delta_J .
\]
Here $\rho$ ranges over reference states. Pure tests suffice since off-diagonal dilation makes trace-norm inputs Hermitian and their signed parts reduce to states. Class distance is the infimum over CPTP members. Compact convex minimax gives one $(\rho,Z)$ separating a distant channel from every competitor by $2\varepsilon$.

An EB channel leaves every reference separable from the output. This is equivalent to separability of $J$ by the characterization of Horodecki--Shor--Ruskai (2003). Necessity tests $\Phi_a$, and $J=\sum A_i\otimes\rho_i$ gives measurement $aA_i^T$ and preparations $\rho_i$, hence $X\le I$. PPT requires $J^\Gamma\ge0$. AD means the environment simulates the output, equivalently $J$ extends to two identical reference-output marginals (Myhr--L\"utkenhaus, 2009). Apply the simulator for necessity. Conversely a purification of the extension dilates the first channel and factors through its minimal dilation by an environment isometry, since environment vectors indexed by input and output bases have identical Gram matrices. Trace out unused systems. Exchange averaging suffices. Copying conditional preparations gives ${\rm EB}\subseteq{\rm PPT}\cap{\rm AD}$.

All three descriptions persist under pre- and postprocessing. Measure disjoint input blocks, use one identical smaller channel on each active block, prepare a constant elsewhere and embed outputs isometrically. This costs one call, preserves diamond class distance and scales Choi class distance by active fraction. Embed a nearest competitor for upper bounds. For lower bounds restrict a competitor and retract its output by a channel, pinching the reference first and summing active trace norms for Choi distance.

The tomography assertion is proved in Subsection~\ref{app:ch-9A}. Its parallel estimator to accuracy $\varepsilon/3$ immediately gives the $O(H)$ testing bounds by the triangle inequality.

\subsection{Testing entanglement breaking}

Use parallel Choi probes. Let $R_d X=I_d\mathrm{Tr}X/d,\ \Lambda=(\mathrm{id}+R_a)\otimes(\mathrm{id}+R_b)/4,\ G=\Lambda X,\ \mathcal Y=\Lambda\{aJ_{\rm EB}\}$. The inverse factors $2\mathrm{id}-R_d$ cost at most nine together in trace norm. Taking absolute coefficients gives
$\pm\Lambda^{-1}Z/9\le\rho_*=(2\rho+I/a)/3$.
Thus by self-adjointness $\|\sqrt{\rho_*}(G-Y)\sqrt{\rho_*}\|_1\ge2\varepsilon/9$ simultaneously for all $Y\in\mathcal Y$.

All $Y/a$ mix a common dictionary of $e^{O(M)}$ pure products. Independently round each real and imaginary coordinate of a unit vector unbiasedly to neighboring multiples of $1/\sqrt d$. The expected outer product gains diagonal variance $\le I/(2d)$. Supplement by axis projectors to gain exactly $I/d$, divide by two and absorb squared lengths into weights. The integer vectors have squared length and hence absolute sum $\le6d$, giving $e^{O(d)}$ signed compositions. Tensor the dictionaries.

\subsubsection{Choi distance and the tangent obstruction}

Subsection~\ref{app:ch-9B} proves the finite dictionary bound of Appendix~\ref{app:entropy} here for the noisy TP slice. It gives $O(DMu^2)$ calls for Choi testing, hence $O(F)$ with tomography. Its key identity is symmetry of the joint probabilities $P_{ij}$ of a true and a reported target. For a common positive quadratic form the symmetrized linear gain equals half the mean squared loss. Allowing different input filters breaks that identity.

\textbf{Tangent obstruction.} Take classical EB Choi diagonals $(.30,.20,.25,.25),(.45,.05,.25,.25)$. Let $f_i$ read row $i$ times two, $\mathcal A_i=f_i^*f_i$. At equal prior and $l=0$ all joint weights are $1/4$. Instance-dependent filtering changes the symmetric term to
\[
\tfrac18\sum_{ij}\langle J_i-J_j,\mathcal A_iJ_i-\mathcal A_jJ_j\rangle=-3/200,
\]
since both cross products equal $(-.3,.3)\cdot(.6,.4)=-3/50$. Half the desired mean squared row loss is $9/400$. The same obstruction persists inside the actual noisy slice $\mathcal Y/2$ used in Subsection~\ref{app:ch-9B}: applying $\Lambda=(\mathrm{id}+R_2)\otimes(\mathrm{id}+R_2)/4$ gives $\widetilde J_1=\tfrac{1}{160}(43,37,41,39)$ and $\widetilde J_2=\tfrac{1}{40}(13,7,11,9)$ in $\mathcal Y/2$, with cross product $\langle\widetilde J_1-\widetilde J_2,\mathcal A_1\widetilde J_1-\mathcal A_2\widetilde J_2\rangle=-3/640$, symmetrized linear term $-3/2560<0$, and half mean squared row loss $9/2560$. This rules out direct lifting. Subsection~\ref{app:ch-9B} quantifies the obstruction.

\subsubsection{Three input geometries}

Write $Z_{VW}(T)=VTW^*/\sqrt{rs}$ for row isometries with $r,s$ rows and $F_s$ for swap.

\textbf{Concentrated-input channel.} For $\eta=1/8,p=\eta^2/2$ take
$B=\mathrm{diag}(1-p,p,1/2,1/2)+(\eta/2)(|00\rangle\langle11|+\mathrm{h.c.})$,
$X=B+z\,\mathrm{diag}(1,-1,0,0),\ 0<z\le p$.
Both are positive TP by the corner determinant. Average outer products of $(\sqrt p,\sqrt p e^{it},e^{-it}/\sqrt2,1/\sqrt2)$ over phase and fill the missing diagonal to obtain separable $B$. After padding, the distances to $B$ are $z,z/a$ since only row one changes. A constant EB matches that row. Yet $(vv^*)^\Gamma,\ v=|01\rangle-\eta|10\rangle$ scores $-z$ and is nonnegative on PPT. Inverse filtering the witness by reference amplitudes $(\sqrt{4/5},\sqrt{1/5})$ gives spectrum $5/4,5/64,\pm5/16$, hence class diamond lower bound $16z/25$ by spectral width.

\textbf{Balanced-block channel.} For $a=b=n+1$ let $X$ be the sum of outer products of $x_i/\sqrt n+y_i,\ x_i=|0i\rangle,y_i=|i0\rangle,\ 1\le i\le n$. Changing every $y_i$ to $-y_i$ yields another channel with EB midpoint $B$. For $\Pi=\sum_i(x_i+y_i)(x_i+y_i)^*/2,\ Q=I-|0\rangle\langle0|,\ v=|00\rangle-\sum_i|ii\rangle$,
$I-2\Pi=(Q\otimes Q)(I-F_s)+(vv^*)^\Gamma$.
PPT scores at most half, versus $1/2+\sqrt n/a$ on Choi and one for input weights $1/2,1/(2n),\ldots$. Diagonalizing the difference and using the midpoint gives exact class distances $\sqrt n/a,1/2$ respectively. Equal-rank normalized errors are $\le2/\sqrt n$ since each orientation has rank $\le r$ after compression (fixed $y_i$ output) and norm $\le1/\sqrt n$. Row zero versus all others gives one.

\textbf{Multiscale-rank channel.} For $k\ge2$, on $a=b=2^k-1$ use groups $P_i$ of ranks $r_i=2^i,\ 0\le i<k$. Put
\[
B=\sum_{i\ne j}\frac{P_i\otimes P_j}{(k-1)r_j},\quad
 E=-\sum_{i\ne j}\frac{(P_i\otimes P_j)F_s}{(k-1)\sqrt{r_i r_j}},\quad X=B+E .
\]
Both partial traces of $E$ vanish. On swapped basis pairs from different groups, $(k-1)(B\pm E)$ is the outer product of $(r_j^{-1/2},\mp r_i^{-1/2})$. The channels $B\pm E$ have EB midpoint $B$. Reference density $\sum P_i/(kr_i)$ yields antisymmetric output, whereas PPT gives antisymmetric probability at most half by $F_s^\Gamma=a\Phi_a$. The distance to every EB channel is at least $1/2$, attained by $B$. Constant preparation in group zero has distance one by testing an input in that group. Moving $W^*$ past swap leaves numerator norm $\|VP_i\|_1\|P_jW^*\|_1\le\min(r,r_i)\min(s,r_j)$. Hence
\[
\|Z_{VW}(E)\|_1\le A(r)A(s)/(k-1),\quad A(r)=\sum_i2^{-|i-\log_2r|/2}\le2/(1-2^{-1/2}).
\]
Distinct whole groups attain $1/(k-1)$. Noise gives $\Lambda E=E/4$, retaining distance at least $1/18$ to $\mathcal Y$. For $k\ge3$ even exact EB matches for individual group pairs exist (Subsection~\ref{app:ch-9E}).

\subsubsection{Weighted path measurement}

Fix $K\ge0$ and use a tree of integer depth $l\ge1$ with nondecreasing $h_j\ge1+\log(2l)$. At level $j$ allow at most $e^{h_j}$ children per parent and as many tests per edge. Tests $X$ have norm $\le R_j^{\rm bd}$, variance $\le v_j$. Let $d_e=\max(0,\max_X\langle X\rangle)$, $\gamma_e\ge0,\ 0\le\gamma_e R_j^{\rm bd}\le c$. With $t_j$ fresh copies shared per level and sample means $\bar X$, form
\[
G_{eX}=e^{t_j\gamma_e(\bar X-2\gamma_ev_j)-3h_j},\quad B_e=I+\sum_XG_{eX},\quad F_e=B_e^{-1/2}\otimes T^{\alpha_j}
\]
where $T$ sums child operators $F$, $\alpha_j=h_j/h_{j+1}$, omitting leaf factors. Prune dead ends, returning empty if no path remains. At root add empty edge $e^{-K}I$. With root sum $S$, measure $\int_0^\infty e^{-tS/2}F_e e^{-tS/2}dt$, summing to identity. A path with $d_e=0$ on every edge gives empty probability $\le e^{-K}\prod(1+e^{-2h_j})$. Indeed centered scalar exponential moments give $\langle B_e\rangle\le1+e^{-2h_j}$, and $S\ge\bigotimes B_e^{-h_1/(2h_j)}$ by operator monotonicity. Invert and use Jensen.

A path law extending the measured edge satisfies
\begin{equation}
\mathbb E\sum t_j\gamma_e d_e/h_j\lesssim l+K/h_1+\mathbb E\sum t_j\gamma_e^2 v_j/h_j . \tag{9.1}
\end{equation}
Subsection~\ref{app:ch-9C} proves (9.1). The empty path contributes zero to both sums. The distribution on complete paths is used only to analyze the first-edge measurement.

\subsubsection{Local exclusion}

Set $l=1+\lfloor\log_2a\rfloor,\ z=\varepsilon/(4096l)$. On copies of $G/a$ combine empirical rank-one projector tails above $2/a$ on a $1/8$-net. Target means are $\le1/a$, while $\|G\|>4$ gives one above $3/a$. Bernstein costs $O(a^2b)$ for errors below .005. Henceforth assume $\|G\|\le4$. For row contractions and positive $T$ of marginal $I$, norm $\le4$,
\[
\|Z_{VW}(T)\|_1\le\min(1,2\sqrt{rb/s}),\qquad r\le s,
\]
by factoring through $\sqrt T$, then using rank $rb$ and $\mathrm{Tr}VT^2V^*\le4r$. Keep dyadic ranks with $s/r\le16b/z^2$. Omitted differences cost at most $z$.

For every operator-norm $1/4$-net pair filter by $K/\sqrt2,\ K=\left(\begin{smallmatrix}V\\W\end{smallmatrix}\right)$. Even overlapping frames give success $(r+s)/(2a)$ and state $\tau=KGK^*/(r+s)$ of norm $\le8/s$. With sectors $P,R,\ \lambda=r/s$, filtered targets $\sigma$ have norm $\le2/s$, a known filtered dictionary, and
\[
\|P(\tau-\sigma)R\|_1=\sqrt\lambda\|Z_{VW}(G-Y)\|_1/(1+\lambda).
\]
We require rejection above .97 when all left sides exceed $z\sqrt\lambda$, and at most $e^{-AsM}$ on targets. The test intersects a single target set with every selected constraint and rejects on emptiness.

Subsections~\ref{app:ch-9C}--\ref{app:ch-9E} construct this effect using $O_A(sbML^2/z^4)$ successful copies. For any collection of effects $E_i$, writing $S=\sum_i E_i$, we use
\[
E_i/(1+\alpha)\le S(S+\alpha I)^{-1}\le S/\alpha
\]
by operator monotonicity. This single binary measurement combines tests on the same copies.

\subsubsection{A common target}

Pull all local effects back to $O(abML^2/z^4)$ copies, accepting locally on too few successes by the binomial tail bound (probability below .005). Combine with $\alpha=.01$. Target error is below .01 by summing $100e^{Cas-AsM}$ over rank pairs. Any far pair gives rejection above .94. If no such pair exists, each coarse block has its own target within $2z$.

Target blocks are sums of unit product-vector outer products of total absolute weight at most one by separability and Cauchy--Schwarz on masses $r,s$. Row contractions mix row isometries by randomizing singular values to signs. Repeated residual expansion on coarse nets costs $4/3$ per side. Hence all true blocks are within $4z$ of sums of weight $\le2$. Expand each of four vectors similarly on $1/2$-nets. Enumerate averages of $\lceil32^2rb/z^2\rceil$ terms at scale 32 with zero padding. Sampling with expansion weights gives expected squared Hilbert--Schmidt error $\le z^2/(rb)$, hence achievable trace error $z$ by rank. This list of log size $O(rbM/z^2)$ covers targets within $z$, true blocks within $5z$.

At level $j\le l,\ r_j=2^{j-1}$ enumerate independent frame pairs and list centers for each retained $s\ge r_j$. Use radius $\xi=\min(1/4,z\max(1,\sqrt{s/(r_jb)})/16)$. Rounding costs $\le z$ per matrix by the contraction bound. Frame entropy $O(as\log(C/\xi))=O(r_j bM/z^2)$ follows since $v^2\log(C/v)$ is bounded for $v=z\sqrt{s/(r_j b)}\le4$. Also enumerate dyadic $p_j$ from $2^{-\lceil\log_2\sqrt l\rceil}$ to four. For $\omega_j=\sqrt l\,p_j,\ f_j(Y)=\max_{\rm row}\|Z_{VW}(Y)-B\|_1$ retain leaves with
\[
\sum p_j^2\le16,\qquad \inf_{Y\in\mathcal Y}\sum\omega_j f_j(Y)>40lz .
\]
The infimum lies outside the sum. The test uses only known sets and records, with finite product decompositions by Carath\'eodory.

For the analysis of a distant instance, group the descending spectrum of $\sqrt{\rho_*}$ in positions $r_j,\ldots,2r_j-1$, padding the last group with zeros and completing its frame. Write parts $V_j^*D_jV_j$. The squares of $\sqrt{r_j}\|D_j\|$ sum to at most three by comparison with twice the preceding group's mass. Rounding up, each square increases to at most four times its value plus $1/l$, giving $\sum p_j^2\le13$. Rounded frames and true matches satisfy for every common $Y$
\[
2\varepsilon/9\le2\sum_{j\le k}p_jp_k(7z+f_j(Y))
 \le8\sum_j\omega_j(7z+f_j(Y))
\]
by expanding the filtered difference and paying both roundings. Thus this leaf survives since $4096/36-28>40$.

Test each center against all entries $B'$ by $\mathrm{Re}\,\mathrm{Tr}U^*(Z_{VW}(G)-B)-5z\le0$, with $U$ polar for $B'-B$. The chosen path qualifies by trace duality. On targets use a $z$-match as $B'$ to obtain $f_j(G)\le7z+d_e$, hence every retained path has $\sum\omega_jd_e>12lz$. The observable's variable part is the Hermitian part of $aW^*U^*V/\sqrt{rs}$, with square bounded by $a^2(V^*V+W^*W)/(2rs)$. TP gives variance and norm bounds $O(a/r)$. Use (9.1) with
$h_j=Clr_j bM/z^2,\ t_j=\lceil C'h_j a/(r_jz^2)\rceil,\ \gamma_e=c\omega_jzr_j/a,\ K=10$.
These cover branching and tests. Nonempty target paths cost at least $12C'cl$ against right side $O(l+C'c^2 l)$ since $\sum\omega_j^2\le16l$. Take $c$ small then $C'$ large for nonempty probability below .03. Reject on nonempty. A qualifying path gives empty probability below .001. As $\sum t_j=O(l^2abM/z^4)$, the three independent batches prove the diamond bound. Subsection~\ref{app:ch-9E} applies this construction to the three channel geometries above. Only the final consistency test needs a common competitor.

\subsection{Lower bounds with coherent feedback}

\subsubsection{Causal derivatives}

Parallel orthogonality fails after three calls. For swaps put $H_{ij}=(F^A_{ij}-I/n)(F^B_{ij}-I/n)$, proportional to the centered second moment of a Haar maximally entangled projection by local invariance and vanishing marginals. Feed zero twice, measure output swap sign, then feed $a_+=0,a_-=1$ respectively. Writing $\Pi_\pm=(I\pm F^B_{12})/2$, the normalized depolarizing tester is
$\Xi=n^{-3}\sum_\pm |00a_\pm\rangle\langle00a_\pm|\otimes(\Pi_\pm^{12}\otimes I)$.
Normalized trace over output three leaves $(F_{12}-I/n)/n$, giving weights $\pm(1-1/n^2)/(2n)$. Input weights are $(1-1/n)^2,1/n^2$, so $\mathrm{Tr}\Xi H_{13}H_{23}=(1-2/n)(1-1/n^2)/(2n)=4/81$ at $n=3$.

We develop the Appendix~\ref{app:indist} argument. Purify and pad to $T$ calls. Interface basis histories span finite memory. Acceptance $f$ is polynomial by slot multilinearity. At each differentiation point suppose one can extract a constant probability $\beta$ of a mixed $d\to vq$ channel with $d\le D$, fixed processing and bypasses. Freeze this decomposition only at the differentiation point, predraw independent branches and absorb other operations into the circuit. Derivatives concern the original affine channel family. Write the differential inside this branch, already divided by $\beta$, as
\[
[S_1(Y)\otimes|1\rangle\langle1|+S_0(Y)\otimes I_q/q]/(dvq).
\]
Require $\mathrm{Tr}_v(S_1+S_0)=0$ and every mixed tensor of $r$ maps to have induced operator norm $\le C^r$. For $p=2\lceil L\rceil,\ r\le k=O(L)$ and a correlated tensor $Z$ acting on $r$ input matrix spaces of the differential, complex multilinear extension gives
\begin{equation}
|D^rf[Z]|\le\sqrt{r!}\,B^r\|Z\|,\qquad B=C\sqrt{p(T/q+pk)} . \tag{9.2}
\end{equation}
Use $|X|_\rho=\|\rho^{-\theta/2}X\rho^{-\theta/2}\|_p,\ \theta=1-1/p$ on support. H\"older gives $\|X\|_1\le|X|_\rho$. CP maps $A$ with $A\rho=\sigma,A^*I\le hI$ cost $h^{1/p}$. Each Kraus map preserves the specified supports by positivity. Interpolate $\sigma^{-z/2}A(\rho^{z/2}X\rho^{z/2})\sigma^{-z/2}$ at $\theta$ between trace bound $h$ by duality and operator bound one by unital complete positivity on support. Imaginary powers are unitary there.

Symmetrize slots. For each binary word store its tensor of maps on $Z$ divided by $(dv)^r$, tensored with initial state. Reference slots are mixed, hence initial norms $\le C^r\|Z\|$. At level $j$ sum all time subsets consuming $j$ slots in order and all consumed prefixes, grouped by unused suffix. Let $b_j(t)$ be maximum group norm relative to unperturbed memory and remaining mixed slots. Connect current input and next reference by $d^2\langle\phi_d|\cdot|\phi_d\rangle$, giving $d\sum X_{ij}\otimes J_{ij}$ on products. This sends reference to memory marginal times $I_v/v$ and costs $d^{2/p}=O(1)$.

For suffix $w$ combine insertions from $1w,0w$ with propagation at $w$. Extra denominator $q$ and weight of $I_q/q$ give blocks
$q^{-1/p}(U+V_i),\ V_i=\mathbf1_{i=1}V^1+V^0/q$,
with $\|U\|_p\le b_j,\ \|V^h\|_p\le Cb_{j-1}$. The propagated term is scalar on the fresh $v$ factor. Since both groups have identical prefixes and previous operations leave this slot untouched, $\sum_i\mathrm{Tr}_v V_i=0$. Terms linear in the insertions in $\mathrm{Tr}\big([(U+V_i)^*(U+V_i)]^{p/2}\big)$ cancel on averaging. H\"older gives
\[
b_j(t+1)^p\le b_j^p+q^{-1}\sum_{h=2}^p\binom ph b_j^{p-h}(Cb_{j-1})^h ,
\]
since $\sum_i\|V_i\|_p^h\le(Cb_{j-1})^h$. Further processing contracts. Divide out the initial bound. Majorize by $B_j=(Apw/q)^{j/2}/\sqrt{j!},w=t+pkq$. Indeed $CpB_{j-1}/B_j\le1$ so the exponential series bounds relative increment in power $p$ by $C^2pj/(Aw)$, covered by $pj/(2w)$. Pair with the final effect and multiply by $r!$ for time permutations to obtain (9.2).

\subsubsection{Haar replacement}

Take $k=\lceil100L\rceil,K=4k^2$. On $-1,0,1,2,3,4j^2\ (1\le j\le k)$ use $b_t=1/\prod_{s\ne t}(t-s)$. Normalize positive and absolute negative parts of $b_t/b_{-1}$ separately as $\nu_-,\nu_+$. Interpolation's leading coefficient matches moments through $k+3$. Fixed node ratios are bounded by convergence of products with factors $1+O(j^{-2})$. Factoring square differences bounds square-node ratios by $Cj^{-8}(k!)^2/((k-j)!(k+j)!)$. Thus second moments are bounded, and only $\nu_-$ charges $-1$, with probability bounded below.

For one mark consider $f(z\Theta(gg^*))$ in relative coordinates, $g$ uniform of length $\sqrt N$ in $\mathbb C^N,\ D^{c_0}\le N\le D,\ z=\lambda t/N,\ 0<\lambda\le C$. For $t\in[-1,K]$ require (9.2) on $[-\lambda/N,\lambda K/N]$. Take $\Theta$ to be the identity or a fixed partial transpose in $N=xy$. The same choice applies to every slot. For transpose insert a smooth cutoff $\chi$ equal to one for $\|\mathrm{mat}(g)\|\le C\sqrt{\max(x,y)}$, zero above twice that, with bounded gradient. Require (9.2) only on its support. Gaussian normalization, exponential length concentration and two sphere nets give exceptional probability $O(e^{-c\max(x,y)})$. Otherwise $\chi=1$.

For a matching $E$ between some rows and columns of $r$ slots form $Q_E$ by multiplying edge deltas, free row factors $g_i$ and free column factors $\bar g_j$. For $l=r-|E|$, $\|\Theta^{\otimes r}Q_E\|\le N^l$. Permute row and column factors separately. Edges are identities with second wire reversed under transpose. Each free vector becomes a vector or reshaped matrix of norm $\le\sqrt N$. Gradient replacements use their own length. Mixing transpose choices would turn a two-slot swap on the second factors into $y\Phi_y$. Even centering both by output replacement leaves $y\Phi_y-I/y$, of norm $y-1/y$. All mixed tensor bounds apply after the common transpose.

Let $V_{r,E}$ average $D^rf(z\Theta(gg^*))[\Theta^{\otimes r}Q_E]$ with weight $\chi/\mathbb E\chi$, divided by $N^{(l-1)_+}$. Thus $|V|\le N\sqrt{r!}B^r$. For $l=0$ integrate from zero adding a free slot. Otherwise use
\[
\mathbb E g_i A=\mathbb E\partial_{\bar g_i}A-N^{-1}\mathbb E g_i\sum_hg_h\partial_{g_h}A .
\]
Indeed for a Hermitian orthonormal basis differentiate along $D_jg=iH_jg$. Completeness $\sum(H_j)_{ab}(H_j)_{cd}=\delta_{ad}\delta_{bc}$ gives $\sum D_j^2g=-Ng$ and gradient products with $\bar g_h,g_h$ equal $N\delta_{ih},-g_i g_h$ after summation. Integrate $\sum D_j((D_jg_i)A)$ by invariance. These Wirtinger derivatives use the polynomial extension. The combination is tangential.

Extract free row $i$. Hits on columns add edges, hits on other rows return $-(l-1)V/N$. At the evaluation point $\partial_{\bar g_i}gg^*=ge_i^*$ connects the old row to a new column ($E_1$), while $\sum g_h\partial_{g_h}gg^*=gg^*$ adds a free slot ($E_2$). Thus
\[
(1+(l-1)/N)V_{r,E}=a_l\sum_{j\ {\rm free}}V_{r,E+(i,j)}
 +z(V_{r+1,E_1}-V_{r+1,E_2})+\mathcal R ,
 \quad a_1=1,\quad a_{l>1}=1/N .
\]
Normalization absorbs the last $1/N$. Cutoff hits replace a vector by a gradient or multiply by its radial contraction divided by $N$, so $|\mathcal R|\le CN^2e^{-c\max(x,y)}\sqrt{r!}B^r$, zero without cutoff.

Set level $k$ approximants to zero. Descend preserving closed values at zero, integrating with signed endpoint $z$, then increasing $l$ by the recurrence without $\mathcal R$. The same-level coefficient sum is one for a single free pair, thereafter $\le k/N\le1/4$. Thus error propagates by $CZ,\ Z=\lambda K/N$, plus $C\max|\mathcal R|$ per level. One polynomial of degree $<k$ approximates the entire asymmetric interval with error
$CNr_*^k+CN^2e^{-c\max(x,y)}\sum_{j=1}^k r_*^j,\ r_*=CZ\sqrt k B$.
For
\begin{equation}
T\le cN^2 q/(\lambda^2 L^6) \tag{9.3}
\end{equation}
we have $r_*\le C'\sqrt c+O(\lambda L^4/N)$. Moment matching and restoring cutoff give replacement cost below $D^{-12}$. Without cutoff the coefficient of $z^j,\ j<k$, is at most $C^j\sqrt{j!}B^j$. Level $j$ constants reduce to closed terms without $N$, then descending costs a constant per step. Thus comparing mark one to zero directly with $Z=\lambda/N$ costs $\le\sum_{j=1}^{k-1}r_*^j+CNr_*^k<1/3$ for $T\le cN^2q/(\lambda^2 L^2)$.

Draw parameters once for all calls. Replace independent marks one at a time fixing other columns, mapping illegal matrices to a common fixed channel. Pay bad background probability per replacement, condition on the promises only at the end. With at most $D^3$ replacements, background failures below $D^{-12}$ and endpoint failures totaling below .1, acceptance gap $1/3$ is impossible. The probability estimates are uniform in the query count, even for arbitrarily small gaps.

\subsubsection{Random sums}

Write $d=xy$ after removing labels. Use $n$ independent full Haar projectors $P_i$ or Haar products $A_i\otimes B_i$, and $X_t=\sum t_iP_i,\ W=\sum_{i\in I_-}P_i,\ I_-=\{i:t_i=-1\}$. The column count grows at least as a fixed power of $D$ in these applications. Hoeffding gives $\sum t_i^2\le Cn$ except with probability $2e^{-cn/K^4}$ and $|I_-|\gtrsim n$ with high probability under $\nu_-$. Condition on the marks independently of the projections. Both models have mean $I/d$ and $\mathbb E(dv^*P_iv)^2\le4$ by the spherical moment (sum of permutations divided by the rising factorial of dimension, by invariance and trace). For the sparse choice $n=\lfloor c_*d\rfloor$ with small constant $c_*$, under $\nu_-$,
\begin{equation}
S=\mathrm{Tr}WX_t\le-cn \tag{9.4}
\end{equation}
with probability .99 by the negative diagonal and Markov on absolute cross terms of mean sum $O(n^2/d)$.

Subsection~\ref{app:ch-9F} proves the norm bounds used below for these independent columns. Each holds on the background with one column deleted with failure probability below $D^{-15}$.

\subsubsection{PPT and EB}

Take $x=\lfloor a/2\rfloor,y=\lfloor b/2\rfloor,\ \varepsilon\le c\min(1,b/L^2)$. Group the qubits, writing
\[
\tau=(I+2\Phi_2)/6,\ \sigma=I/4,\ R=I/2-\Phi_2,\quad
 dJ=\tau\otimes I+\lambda(C\otimes\Theta X_t-\tau\otimes\mathcal E X_t),
 \qquad\mathcal EY=\mathrm{Tr}_yY\otimes I_y/y .
\]
The small factors $\tau,\sigma,R$ all have reference marginal $I/2$, so the perturbation has zero output trace. The conjugate product twirl is $\tau$, $R^\Gamma=K_-$ is the antisymmetric projection, $\tau^\Gamma=(I-K_-)/3$, and $\mathrm{Tr}R\tau=0,\mathrm{Tr}R^2=1,\mathrm{Tr}R\sigma=1/4$.

For \textbf{PPT} when $x\ge K$, take sparse full columns as in (9.4), $C=R,\Theta=\Gamma,\lambda=C_0\varepsilon$. Apply the transpose estimate of Subsection~\ref{app:ch-9F} with weights $\theta t_i,\theta=\min(1,y/K)$. Then $\lambda\|X_t^\Gamma\|\lesssim\lambda/\theta$, also controlling compensation by $\mathcal E\Gamma=\mathcal E$. A restored column on cutoff support has $\|P^\Gamma\|\lesssim1/\min(x,y)$ by Schmidt decomposition. Thus $dJ\ge c'I$ throughout. Under $\nu_+$ transpose gives positive blocks $K_-\otimes\lambda X_t$ and $(I-K_-)\otimes(I-\lambda\mathcal EX_t)/3$. Under $\nu_-$, $R\otimes W^\Gamma$ has positive transpose, bounded norm and score $\lambda S/d$, giving Choi distance $\gtrsim\lambda$ by (9.4) and trace duality. After transposition the branch differential is $4(R\otimes Y-\tau\otimes\mathcal EY)/\beta$ in relative units. Unital CP contraction of $\mathcal E$ gives the tensor bounds. Use (9.3) with $N=d,q=1$ to obtain $\Omega(H/L^6)$ in this range. Since $K=O(L^2)$ here, $m\ge C L^6$ guarantees $x,y\ge K$ after the two floors and allows an absolute small-gap cutoff in both metrics.

For \textbf{EB} use products, $C=\sigma,\Theta=\mathrm{id}$. For $\min(x,y)\ge C_1 L$ with $C_1$ large take
$v=\lfloor\min(c_1\min(x,y)/L,c_2^2u)\rfloor\ge1,\ n=vd,\ \lambda=C_0\varepsilon/\sqrt v$.
The negative sum and compensation cost $O(\lambda\max(v,K/y))$ including a restored column. This is small for sufficiently small $c_2,c$, leaving a mixed branch. Nonnegative marks give separability since the compensated $\tau$ coefficient is a positive reference matrix tensored with the mixed output.

Use $R\otimes B,\ B=\delta I+\sum_{I_-}(P_i-I/d)$, of norm $O(\sqrt v)$. For small fixed $\delta$, $B^{\Gamma_y}$ is nonnegative on Schmidt rank two with high probability. For each fixed unit vector the tail below $-\delta/2$ costs $e^{-c\delta^2 d/v}$ by output conjugation invariance and $e^{-z}\le1-z+z^2/2$ applied to the nonnegative scaled overlap at parameter $c\delta/v$ using second moment four. Net four local vectors and coefficients to accuracy $\delta/(100n)$, costing log size $O((x+y)L)$, absorbed by small $c_1$. Extend by crude norm $3n$. Conjugating a product vector's output and contracting the small antisymmetric vector leaves Schmidt rank at most two, proving witness positivity. Its score times $4d/\lambda$ is
\[
\delta\sum t_j-|I_-|(1-1/d)+
 \sum_{i\in I_-,j\ne i}t_j\mathrm{Tr}[(P_i-I/d)(P_j-I/d)] .
\]
Distinct unordered pairs are uncorrelated by conditioning on a shared index. The last variance is $O(n^2/d^2)$ by second moments and the squared mark sum. Thus small $\delta$ gives score $\le-c\lambda v$ with high probability and distance $\gtrsim\lambda\sqrt v$. Alternatively use sparse products as in (9.4), $v=1,\lambda=C_0\varepsilon$. Unweighted sums suffice for positivity. Now $R\otimes W$ has positive transpose and score $\lambda S/(4d)$, giving EB members and alternatives far even from PPT.

\textbf{Wide input $x\ge y$.} Fix $B_i$ and choose its eigenbasis with its image first. The maps in (9.2) are $4\sigma\otimes Y/\beta,-4\tau\otimes Y/\beta$, $q=y,N=x$. Equation (9.3) gives $\Omega(x^2yvu/L^6)$. Since $v\gtrsim\min(m,u)/L$ in the dense case, this gives $F/L^7$ up to constants, using sparse columns for $y<C_1L$.

An independent coin simulation explains the output factor. Using Bell labels to apply Paulis on the small input gives a seed with relative matrix $I+\lambda t A_i\otimes Z_0,\ Z_0=4(\sigma\otimes B_i-\tau\otimes I/y)/\beta$, output dimension $p=4y$. Write $Z_0/C=Z_+-Z_-$ in spectral parts of equal trace $s_0=O(1)$. For $y\gtrsim K,\ y\ge2$, $Z_++KZ_-\le I$ for large fixed $C$ by norms $\le1/(\beta C),2/(\beta Cy)$. With probability $(K+1)s_0/p$ use relative matrix
$I+C\lambda t A_i\otimes\mathrm{diag}(1,-1/K,\ldots,-1/K)$
on $K+1$ symbols, dominating $3I/4$ for small $\lambda$. Prepare $Z_+/s_0$ on symbol one, $Z_-/s_0$ otherwise. On inactivity prepare normalized $I-Z_+-KZ_-$, omitting zero branches. Multiplication gives the required seed divided by $xp$. Predraw independent coins including dummy slots. Conditional on the string the mark and direction laws persist. For $T\le cx^2y/(\lambda^2L^8)$ mean activations are below a quarter of the $q=1$ budget (9.3), so Chernoff suffices. This method alone loses $K$, and fails for $y=1$ since $\sigma-\tau$ has eigenvalue $-1/4$.

\textbf{Large output $x<y$.} In the mixed branch measure $\bar A_i$, using a mixed program on misses and on hits
$\zeta=I/(4y)+\lambda t(\sigma\otimes B_i-\tau\otimes I/y)/(\beta y)$.
Positivity uses $t\ge-1$ and small $\lambda K/y$. Apply the Bell label's Pauli retaining the large output. Hit reference weight $A_i/x$ recovers the channel. Cap at $h=\lceil CTL/x\rceil$ hits then use mixed programs. For fixed $A_i$ the capped process including cap detection acts on $h$ program copies. For independent draws
\[
4y\mathrm{Tr}\zeta\zeta'=1+
 4\lambda^2tt'(\mathrm{Tr}B_i B_i'/4-1/(6y))/(\beta^2 y).
\]
Expanding power $h$, $\mathbb E(\mathrm{Tr}B_i B_i')^j\le j!/y^j$ gives for $\rho_\pm=\mathbb E_{\nu_\pm}\zeta^{\otimes h}$
$(4y)^h\mathrm{Tr}\rho_\pm^2\le\sum_{j\ge0}r^j,\ \|\rho_+-\rho_-\|_1^2\le4\sum_{j\ge k}r^j$
by matching moments and Cauchy--Schwarz. Here $r=Ch\lambda^2K^2/y^2\le1/4$ padding to $T=\lfloor cxy^2/(\lambda^2L^5)\rfloor$.

Here $A_i$ is hidden. Under mixed programs $\Omega$, save discarded inputs and measure last, padding unused slots. Their joint state is independent of $A_i$ since the same program is used on hits and misses. A known direction could instead be hit on every call. Counting $j=k$ simultaneous hits bounds cap probability by
$\binom Tj\|\mathbb E\bar A_i^{\otimes j}\|/\binom hj\le(2Tj/(hx))^j<D^{-40}$
for large cap constant since $h\ge2j$ (omit cap if $h>T$). For fixed direction the cap effect satisfies $\mathrm{Tr}\rho_\pm E_A\le\sqrt{2\mathrm{Tr}\Omega E_A}$ by purity. Average by Jensen. Processes coincide until the cap, proving replacement. Dense columns give $\Omega(xy^2vu/L^5)$. Sparse columns for $x<K$ give $\Omega(H/L^7)$ covering both short-input tasks. Choose gap amplification constants including embedding losses before shrinking the allowed gap.

\subsubsection{Antidegradability with one input qubit}

We use the random-unitary expander theorem of M. B. Hastings (2007), ``Random unitaries give quantum expanders'', \emph{Phys. Rev. A} \textbf{76}, 032315. We need only the existence consequence of the theorem for the self-adjoint average of $h$ independent Haar conjugations and their adjoints, of fixed degree $2h$. For some absolute integer $h\ge2$, some absolute $\gamma>0$ and every sufficiently large $r$, there are $V_1,\ldots,V_h\in U(r)$ such that
\[
\mathcal A(X)=\frac1{2h}\sum_{j=1}^h(V_j X V_j^*+V_j^* X V_j),\qquad
 \lambda_{\max}(\mathcal A|_{I^\perp})\le1-\gamma .
\]
Here $I^\perp$ is the traceless subspace for the Hilbert--Schmidt inner product. Expanding the squares gives
$\sum_{j=1}^h\|[X,V_j]\|_2^2=2h\langle X,(I-\mathcal A)X\rangle\ge2h\gamma\|X-I\,\mathrm{Tr}X/r\|_2^2$
for every $X$. This is the only expander input.

From this average we now construct three reflections (Hermitian unitaries) on $y=4hr$ dimensions satisfying
\begin{equation}
3I-\sum_{i=1}^3 U_i\otimes U_i^T\ge c(I-\Phi_y). \tag{9.5}
\end{equation}
Use $2h$ labels, a qubit and the $r$-factor. On label $l$ take $U_1=Z$ and $U_2=\cos\theta_l Z+\sin\theta_l X$ using Pauli matrices for distinct angles in $(0,\pi)$. Their anticommutator distinguishes labels and their commutant is $\bigoplus_l I_2\otimes X_l$. Distance to it is bounded by the commutator norms by the fixed-dimensional singular gap tensored with identity. On qubit zero let $U_3$ reflect about the uniform label vector. On qubit one swap labels $j,h+j$ with blocks $V_j,V_j^*$. On the commutant the third squared norm is
$4(2h)^{-2}\sum_{l,k}\|X_l-X_k\|_2^2+2\sum_j\|X_jV_j-V_jX_{h+j}\|_2^2$.
The first term controls deviations from the average, hence both control its commutators. Apply Hastings's gap. Projection onto the commutant changes the third commutator by at most twice projection error. Vectorizing gives (9.5).

Use the largest such $y$ with $3y+13\le b$, hence $y\asymp b$ above an absolute threshold. Keep $x=\lfloor a/2\rfloor,d=xy$, reference $A,H_0$ of dimensions $x,2$. For Paulis $S_i$ and small fixed $\delta$, define
\[
Vv=2^{-1/2}\sum_{l=0}^1|l\rangle\otimes
 (I+\delta\sum S_i^T\otimes U_i)^{1/2}(|l\rangle\otimes v).
\]
Pauli orthogonality gives $V^*V=I,\ V^*S_iV=\delta U_i$. This map into $H_0\otimes D_1,\ D_1=\mathbb C^2\otimes\mathbb C^y$, differs from $\phi_2\otimes I_y$ by $O(\delta)$. Set $Q=VV^*,\ \mathcal T Y=\mathrm{Tr}_{D_1}VYV^*$. On six separate auxiliary qubit blocks take square-root purification projectors $\Psi_j$ of
\[
\rho_{i,\pm}=(I\pm\delta S_i/4)/2,\quad
 g_{i,\pm}(Z)=\mathrm{Tr}Z/6\pm(2/\delta)\mathrm{Tr}S_iZ .
\]
Then $\sum\rho_jg_j(Z)=Z$ by Pauli expansion. Extend maps over $A$.

For $\varepsilon\le c\min(1,b/L^2)$ use sparse full columns, $X_0=I/d,\ X=X_0+\lambda X_t/d,\ \lambda=C_0\varepsilon,\ B=I/(2x)$. Let $C$ denote a $y$-dimensional output, $\psi=(V\otimes I_C)\phi_y,\ \Omega=I_A/x\otimes\psi\psi^*,\ \Omega_C=\mathrm{Tr}_{D_1}\Omega$. Two output types have equal probabilities and conditional blocks
\begin{equation}
\begin{array}{c|cl}
1&D_1&\alpha VXV^*\\
 &D'_j&\Psi_j\otimes g_j(B-\alpha\mathcal TX)\\ \hline
2&C&\alpha\Omega_C\\
 &F\ (\dim 1)&B-\alpha\mathcal T X_0 .
\end{array} \tag{9.6}
\end{equation}
Both reference marginals equal $B$. Random sum bounds give $X\ge I/(2d),\ \|\mathrm{Tr}_y X\|\lesssim1/x$, including insertions since $\lambda K/y$ is small. Block Cauchy--Schwarz gives $\mathcal TX\le2\mathrm{Tr}_y X\otimes I_{H_0}$. Thus small fixed $\alpha$ gives auxiliary coefficients $\ge I_A/(12x)$ and positive flag block. Under $\nu_+$ pair main and $C$ by $\alpha\Omega$. Pair the positive main excess $\alpha V(X-X_0)V^*$ and auxiliaries with $F$. Their reference marginal equals its block. Average with the swap.

\textbf{Extension witness.} Set
\[
H_C=3\delta I-\sum S_i\otimes U_i^T,\quad E=\sum S_i VU_i-3\delta V,\quad
 H_D=EV^*+VE^*,\quad Z_D=VWV^*,\quad Z_C=-I_{H_0}\otimes W^{\Gamma_y}.
\]
Both $W,W^{\Gamma_y}$ have bounded norm even for $x=1$. Since $V^*E=0,H_DV=E$, moving transposes across $\phi_y$ gives $(H_D+H_C)\psi=0$. Compression to $Q$ gives $\delta$ times the left side of (9.5). Moving each $A$-block of $W$ likewise shows $Z_D+Z_C$ annihilates $A\otimes\psi$ as vectors.

Use blocks $Z_D+tH_D+\rho I,0,Z_C+tH_C-\rho I,0$ in table order. Add $b_0(I/2-P_1)+c_0L_0$ with type-one projection $P_1$ and $L_0$ blocks $I-Q,I-\Psi_j,0,0$. Fix small $\rho>0$. The two-output sum is positive for successively large $t,b_0,c_0$.

\begin{itemize}
\item Main with $C$ has the exact kernel above and a positive compressed gap off it by (9.5). Auxiliary with $C$ compresses $H_C$ to at least $(3\delta-\delta/4)I$.
\item Main with $F$ compresses to $W+\rho I$. Auxiliary with $F$ leaves only penalty. Mixed type terms cancel. For compressed gap $\gamma$ off an exact kernel and full norm $B'$, adding $B'+2(B')^2/\gamma$ on the complement suffices by completing the square.
\item Two second types are covered by $b_0$. Two first types share reference Bell projections at $\delta=0$ with product norm $1/2$ by contraction, hence sum norm $3/2$ by the image Gram matrix. The penalties still sum to at least $I/4$ for small $\delta$.
\end{itemize}

Thus all extensions give nonnegative expectation. On (9.6) penalties and type terms vanish in expectation, the $X_0,C$ pair cancels and $V^*H_DV=0$. The score is $\alpha\lambda(S+\rho\sum t_i)/(2d)$. By (9.4) and $\sum |t_i|\lesssim n$, small $\rho$ gives Choi distance $\gtrsim\lambda$.

\textbf{Two physical flags.} Define
\[
\mathcal L(Y)=VYV^*\oplus\bigoplus_j[-\Psi_jg_j(\mathcal T Y)],\quad
 \mathcal C_0(Y)=0\oplus\bigoplus_j\Psi_j\mathrm{Tr}(Y)/6,\quad
 \mathcal C_1=\mathcal C_0+\kappa\mathcal L .
\]
For small fixed $\kappa>0$ both processors are CP since the main increment is CP and auxiliary functionals perturb $I/6$ by $O(\kappa)$. Output traces equal $I_{H_0}\mathrm{Tr}Y/2$. Applying each to half of $\Phi_y$ gives a joint Choi matrix with marginal $I/(2y)$, hence a CPTP operation on seed and small input, with seed reference blocks $\mathcal C_i(E_{kl})/y$.

From the full deleted background subtract a fixed probability $\beta$ of the mixed $x\to2y$ seed followed by the processor indexed by its flag. Its main block is $O(1/d)$ and auxiliaries $O(1/x)$ on the respective supports. Thus normalized remainder is CPTP. Restore $P$ with seed
\[
[I+\lambda t_i\alpha(P\oplus-\mathcal EP)/(\beta\kappa)]/(2d).
\]
Perturbation traces cancel. Negative marks cost one projection, positive compensation at most $K/y$ before scaling. Extending the negative endpoint to $-K$ could destroy positivity. Small gaps leave uniform mixed weight. Since $\mathcal C_0\mathcal E=\mathcal C_0$, net increment is $\alpha\lambda t_i\mathcal L(P)/(2d)$, exactly (9.6) with arbitrary external memory. Equation (9.3) with $N=d,q=1$ gives $\Omega(H/L^6)$.

\subsubsection{Short outputs and the Choi separation}

Write $J_f=f\Phi_2+(1-f)(I-\Phi_2)/3$. The membership interval is $[0,h]$, $h=1/2$ for EB and PPT and $3/4$ for AD. Indeed $\Phi_2^\Gamma=F_s/2$ bounds PPT overlap, and twirling orthogonal and conjugate-matched products by $\bar U\otimes U$ gives the separable endpoints. Two Bell projections sharing a reference have sum norm $3/2$ by the shared-reference projection calculation of Appendix~\ref{app:geometry}. Twirl the normalized sum $\phi_{AB}|0\rangle_C+\phi_{AC}|0\rangle_B$ by $\bar U\otimes U\otimes U$ for the upper AD endpoint, since it is a symmetric top eigenvector. Convexity fills the intervals. Bell measurement and simulation by Pauli probabilities give both class distances $(f-h)_+$.

Let $x=\lfloor a/2\rfloor$ and $D_h=\partial_f J_f$. Use
\[
J=(I_x\otimes J_h+Z\otimes D_h)/x .
\]
For $Z=\varepsilon A$ with hidden Haar projector, restricting to its conjugate input gives diamond distance $\varepsilon$ and pinching gives Choi distance $\varepsilon/x$ before padding, exactly by block comparison with zero. Implement by four equally likely baseline symbols on the large input. The first $4h$ apply identity, the others choose a uniform nonidentity Pauli. Relative perturbation is $Z\otimes\operatorname{diag}(1/h,\ldots,-1/(1-h),\ldots)$ with corresponding multiplicities. There is a constant mixed component for small gaps. The single-direction bound following (9.3) gives $\Omega(x^2u/L^2)$ adaptive calls, enough for the entire diamond table when $b\le C L^2$. For larger $b$ the Choi constructions apply after choosing $\varepsilon_0$ small.

For Choi testing below the absolute output threshold for (9.6), use $Z=-\lambda\sum t_i A_i$ with $\lfloor c_*x\rfloor$ independent Haar projectors. The unweighted sum has bounded norm by Gaussian normalization, so $\lambda=C_0\varepsilon,\ \varepsilon\le c/L^2$ ensures a mixed component throughout. Under $\nu_+$ diagonalize $Z$ to obtain weights in $[0,h]$. Under $\nu_-$ the bounded witness $W\otimes(hI-\Phi_2)$ scores $\lambda S/x$ and is nonnegative on competitors by positive reference filtering and tracing out the large reference. Equation (9.4) gives distance and (9.3) gives $\Omega(x^2u/L^6)$. All remaining bounded dimensions use repeated qubit blocks with $J_h,J_{h+2\varepsilon}$. Active fraction is at least $2/3$. Independent Bernoulli samples simulate the two channels including feedback. Their product chi-square divergence is $(1+4\varepsilon^2/[h(1-h)])^T-1$, giving $\Omega(u)$ by Cauchy--Schwarz. These bounded cases absorb every finite exception to the concentration estimates. This completes the uniform small-gap bounds.

\textbf{Fixed-output PPT.} Put $N=(J^\Gamma)_-,\ S=\operatorname{Tr}_B N,\ \nu=\operatorname{Tr}N$. Block Cauchy--Schwarz gives $N\le X=b S\otimes I_b$. Hence $J+X$ is positive and PPT. Filter by $G=(I+ab^2S)^{-1/2}$ on the reference to restore the marginal exactly. Since $(I-G)^2\le ab^2 S$, factoring $J$ into square roots in $J-GJG$ gives
\[
\Delta_J(J,{\rm PPT})\le\sqrt{\operatorname{Tr}J(I-G)^2}+\operatorname{Tr}X/2
 \le b\sqrt\nu+b^2\nu/2.
\]
Thus distance $\varepsilon$ forces $\nu\ge\delta=\varepsilon^2/(4b^2)$. The spectrum of $aJ^\Gamma$ lies in $[-1,1]$. Indeed for Kraus operators $K_i$ compress swap of the output and a fresh $b$-register by the isometry $x\mapsto\sum_i\overline{K_i}x\otimes|i\rangle$. The resulting entry at $xu,yv$ is $\sum_i(K_i)_{vx}\overline{(K_i)_{uy}}$.

Approximate $(-t)_+$ on this interval by a Bernstein polynomial of degree $h=\lceil(8b/\delta)^2\rceil$. Lipschitz continuity and binomial standard deviation give error at most $1/\sqrt h$, hence trace divided by $a$ errs by at most $\delta/8$. Estimate each nontrivial moment $a^{l-1}\operatorname{Tr}(J^\Gamma)^l$ by measuring the Hermitian part of the average of forward reference and inverse output cycles over ordered distinct $l$-tuples of $t$ copies, scaled by $a^{l-1}$. Moving transpose to the output cycle proves unbiasedness.

Disjoint tuples have zero covariance. For $j\ge1$ shared positions take partial expectations first on each tuple's private positions. Expand the output cycle into at most $b^{2l}$ matrix-unit products. Shared vertices cut the reference cycle into chains. Each private vertex inserts a block of $J$ of norm at most $1/a$ by positivity and the marginal. Thus each unscaled contraction has norm $\le C_{b,l}a^{-(l-j)}$. Multiply in the original order on shared positions, bounding the product of means likewise. The overlap fraction is $O_l(t^{-j})$, giving variance
\[
C_{b,l}\sum_{j=1}^l a^{2j-2}/t^j
\]
as an upper bound. At $t=\lceil C_{b,\varepsilon}a^{2-2/h}\rceil$ every exponent $2j/h-2\le0$. Chebyshev on separate batches gives total polynomial estimation error below $\delta/4$ with probability $2/3$. Threshold at $\delta/2$. The adaptive diamond to parallel Choi complexity ratio is therefore at least $\Omega_{b,\varepsilon}(a^{2/h}/L^2)$. This proves a polynomial separation for PPT without inferring one for EB or AD.

\subsection{Large gaps and endpoints}

Put $c_K=1$ for EB and PPT and $1/2$ for AD, $\lambda_j=c_K j/(j+1)$. On dimension $j$ the identity has nearest competitor $(1-\lambda_j)\mathrm{id}+\lambda_j R_j$. Its isotropic Choi overlap is $1/j$ or $(1+1/j)/2$. The former is attained by twirling conjugate products and bounds PPT by partial transpose. The latter follows by the shared-reference projection calculation of Appendix~\ref{app:geometry} since the shared-reference maximally entangled projections have image overlap matrix $I/j$. Twirling the symmetric sum of their two image vectors with the same unused basis index attains the bound. Measuring $\Phi_j$ gives the lower distance $c_K(1-1/j)$. Averaging Weyl conjugations realizes $R_j$, giving the same diamond upper bound by the nonidentity probability.

Composition on the smaller side and transmission of an $m$-dimensional block now give the exact maximum $R_\diamond=c_K(1-1/m)$. The Choi maximum $R_J$ agrees if $a\le b$ or $b\mid a$ by repeating complete blocks. For $a=kb+r,\ 0<r<b,\ k\ge1,\ t=k+1$,
\[
c_K(1-t/a)\le R_J\le\lambda_b(1-t/D)<R_\diamond .
\]
The lower bound transmits every block including the remainder. For the upper bound each eigenvalue of $J$ is at most $b/a$, since its eigenvector's reference marginal has rank at most $b$. Output composition costs at most $\lambda_b(1-\sum_i\min(\mu_i,1/D))$ for eigenvalues $\mu_i$. By concavity filling the cap first minimizes the sum, leaving $r/a\ge1/D$. Above the corresponding maximum zero calls suffice.

\textbf{Square endpoint.} For $a=b=j$, equality in the Choi bound forces a pure Choi state. At diamond equality the input composition bound forces an optimal pure input to distinguish identity from replacement with half-distance $q=1-1/j^2$ even after the channel. Before the channel the positive eigenvalue of the pure projector minus its reference marginal tensored with $I/j$ satisfies
$\sum_i s_i/(q+s_i/j)=1$
by rank-one perturbation, for Schmidt probabilities $s_i$. At this $q$ strict concavity forces uniform $s_i$. Thus we have $\Delta(J,I/j\otimes J_B)=q$ in half-trace distance and $B=j I\otimes J_B-J\ge0$ by block Cauchy--Schwarz. For an optimal effect $P$,
\[
0=q\operatorname{Tr}(I-P)J+j^{-2}\operatorname{Tr}PB .
\]
Thus $\operatorname{Tr}JB=0$, giving $\operatorname{Tr}J^2=j\operatorname{Tr}J_B^2\ge1$. A pure Choi state here represents a unitary channel. PPT members have $J\le I/j$ by the reduction map composed with transpose, whose Choi matrix before normalization is $I-F_s$. For AD let $x$ be the largest eigenvalue and $p$ the corresponding largest Schmidt probability. Then $xp\le1/j$ and $x\le(1+p)/2$ by the two shared projections (their cross Gram matrix has singular values the Schmidt probabilities). Hence purity is at most $x\le(1+\sqrt{1+8/j})/4<.81$. The swap observable on two Choi copies has mean purity. The constant gap from one gives $\Theta(1)$ queries by repetition, since both promises are nonempty.

\textbf{Wide input.} Hide a transmitted $b$-block among $\lfloor a/b\rfloor$ orthogonal blocks, preparing a constant elsewhere. Relative to the constant channel, a single replacement after a constant prefix costs at most the input mass on the hidden block since both channels can first measure blocks. Average and telescope to obtain $T/\lfloor a/b\rfloor$, hence the adaptive lower bound $\Omega(\lfloor a/b\rfloor)$ at the diamond endpoint.

For parallel algorithms one can prove a stronger lower bound. Hiding the block in a Haar subspace gives at least $\Omega((a/b)^2)$ calls even with entangled parallel inputs, as proved in Subsection~\ref{app:ch-9G}. These two lower bounds alone imply no separation between query models at the endpoint.

For fixed $a,b$, both models and distances have order $\Theta_{a,b}(\varepsilon^{-2})$ throughout the respective nonempty ranges. Combine the small-gap Bernoulli bound with at least one necessary call elsewhere and the tomography upper bound.

\subsection{Full channel tomography}
\label{app:ch-9A}

From $T$ copies of $J$ one can prepare a mixture of identical purification powers with one common Haar environment rotation in dimension $D$. Indeed Schur--Weyl decomposition on system and environment pairs equal diagrams in the simultaneously symmetric vector, with maximally entangled permutation factors by Schur orthogonality. Tracing out the environment leaves in each diagram a subnormalized system representation state and a mixed multiplicity. Haar averaging instead keeps that state, appends the maximally mixed environment representation and restores the entangled multiplicities. Measure the diagram and replace these known factors.

Conditional on the purification $\psi$, measure the covariant density $\binom{N+T-1}T(yy^*)^{\otimes T}dy$ on the symmetric power, $N=D^2$, with spherical probability $dy$. Invariance and trace normalize it. After phase alignment $y=\sqrt p\,\psi+\sqrt{1-p}\,\xi$, with $p\sim{\rm Beta}(T+1,N-1)$ by weighting the Haar overlap by $p^T$, and $\xi$ independently uniform in $\psi^\perp$. Reshape into $k\times a$ matrices, $k=bD$. For fixed unit vectors the noise matrix element has tail at most $e^{-(N-2)t^2}$ at $t$, by the spherical law. Two $1/4$-nets of combined size $9^{2(k+a)}$ capture half the norm. Throughout, radius-$r$ nets in a real $d$-dimensional unit ball cost at most $(1+2/r)^d$ by packing. Integration gives $a\,\mathbb E\|\mathrm{mat}(\xi)\|^2\le Ca(k+a)/N=O(1)$. The matrix $\sqrt a\,\mathrm{mat}(\psi)$ is an isometry. Projecting the estimate to a polar isometry at most doubles its error by singular value perturbation. Output half-trace distance on any purified input is bounded by this operator error. Thus mean squared half-diamond error is $O(\mathbb E(1-p))=O(N/(T+N))$. Markov gives accuracy $\varepsilon/3$ with $O(H)$ calls. Distance to a class is 1-Lipschitz.

For the converse split the output nearly equally and write $p,q$ for the joint dimensions. Use a uniform $p\times q$ sign matrix $S$ and
\[
J_S=D^{-1}\left(I+\gamma D^{-1/2}
 \begin{pmatrix}0&S\\ S^*&0\end{pmatrix}\right).
\]
Off-diagonal output blocks preserve the marginal. Hoeffding on two nets gives $\|S\|\le C_0\sqrt D$ except with probability .001. Replace exceptions by $I/D$. For small $\gamma$, good points dominate $I/(2D)$ and two at Hamming distance $l$ have $\Delta_J\ge c\gamma l/D^2$ by $\|Z\|_1\ge\|Z\|_2^2/\|Z\|$. Repeat tomography a constant number of times and select a result with a majority within $2\varepsilon$. With probability .99 its error is at most $3\varepsilon$. Decoding to the closest good point for $\gamma=C_1\varepsilon$ gives mean bit error below .1 for large $C_1$.

For adjacent good points write $aJ_\pm=C\pm E$. Take Kraus vectors as columns of
\[
[(C-I/(4b))^{1/2},\ (I/(4b)\pm E)^{1/2}].
\]
The second roots commute. Their product is $(I/(16b^2)-E^2)^{1/2}$, so taking the transposed output partial trace of the column cross product gives
\[
0\le I-V_+^*V_-\le 4b(\operatorname{Tr}_B E^2)^T
 \le 4ba^2\gamma^2 D^{-3}(|i\rangle\langle i|+|j\rangle\langle j|)
\]
for the dilations and the two input indices. At each call the decrease of real overlap of the purified computations is bounded by the mean expectation of this defect on their inputs, by Cauchy--Schwarz. Actual input marginals at either vertex are independent of the edge dilation. Averaging over bits makes both indices uniform at each vertex when all bits are included in the positive upper bound. Thus mean loss on good edges divided by the full edge count is at most $CT\gamma^2/D^2$. Pure-state trace distance and Jensen bound mean final half-distance by $C\sqrt T\gamma/D+.002$, including bad edges. Pairing the two values of each bit gives mean bit error at least half of one minus this bound. This proves $\Omega(H)$ even for adaptive Choi tomography.

\subsection{The finite dictionary bound for Choi distance}
\label{app:ch-9B}

We give the finite dictionary argument of Appendix~\ref{app:entropy} in the form needed here. For a finite prior $\pi_i$ on possible noisy targets $\sigma_i=\sum_x p_{ix}H_x$, write $Q_l=\sum_i\pi_i\sigma_i^{\otimes l}$. Define
$\mathcal L_Q(B)=\int_0^\infty(Q+tI)^{-1}B(Q+tI)^{-1}dt$.
The effects $\pi_j\mathcal L_{Q_l}(\sigma_j^{\otimes l})$ sum to identity. The joint law $P_{ij}$ of truth and report is symmetric by self-adjointness. For integer $n\ge1$, choose $l$ uniformly from $\{0,\ldots,n-1\}$. For a positive self-adjoint quadratic form $q(B)=\operatorname{Tr}B\mathcal A(B)$ on Hermitian matrices set $O_x=\mathcal A(H_x)$. If $\alpha>0$ and $\alpha\|O_x\|\le1$ for every $x$, then
\begin{equation}
\mathbb E q(\sigma_i-\sigma_j)
 \le 2\log(\#x)/(\alpha n)+2\alpha\,\mathbb E\sum_xp_{jx}\operatorname{Tr}\sigma_i O_x^2. \tag{9B.1}
\end{equation}
Here is the entropy calculation. Let $B_{xl}=\sum_i\pi_i p_{ix}\sigma_i^{\otimes l}$, and $D_r(B\|Q)=\operatorname{Tr}B(\log B-\log Q)$. The sum over $x$ of these divergences lies between $-\log(\#x)$ and zero by normalization and $B_{xl}\le Q_l$. In the variational inequality
$D_r(B\|Q)\ge\operatorname{Tr}BK+\operatorname{Tr}B-\operatorname{Tr}\exp(\log Q+K)$
(Klein's inequality), use level $l+1$ and $K=(\log B_{xl}-\log Q_l)\otimes I+I\otimes\alpha O_x$. The exponential trace is at most
$\operatorname{Tr}Q_{l+1}[\mathcal L_{Q_l}(B_{xl})\otimes e^{\alpha O_x}]$.
Indeed $A\mapsto\operatorname{Tr}\exp(\log A+K)$ is concave by maximizing the preceding variational expression over $B$ using joint convexity of relative entropy. Its tangent at $Q_l\otimes I$ gives the bound by homogeneity and the displayed log derivative. Singular cases follow by limits. Subtract level $l$ and use $e^z\le1+z+z^2$ on $[-1,1]$. The linear gain is $\alpha\mathbb E\operatorname{Tr}\sigma_i\mathcal A(\sigma_i-\sigma_j)=\alpha\mathbb E q(\sigma_i-\sigma_j)/2$. Summation proves (9B.1).

For $R\ge dI>0$ take $\mathcal A$ entrywise in its eigenbasis with multiplier $1/\sqrt{\max(r_i,r_j)}$. Put $V_R(S)=\|R^{-1/4}SR^{-1/4}\|_2^2$. Then
\[
\|S\|_1^2\le2\operatorname{Tr}\sqrt R\,q(S),\quad
 V_R(S)\le q(S)/\sqrt d,\quad
 \sum_xp_{jx}\operatorname{Tr}\sigma_i O_x^2\le 2\sqrt{V_R(\sigma_i)V_R(\sigma_j)}.
\]
The first follows by weighted Cauchy--Schwarz against a unitary, the second entrywise. For the last write $H_x=h_xh_x^*$. Form columns indexed by $x,l$ equal to $\sqrt{p_{jx}}\,\bar h_{xl} R^{-1/4}h_x$ in a matrix $B$. Multiply row $k$ of each column by $\min(1,\sqrt{r_k/r_l})$ to obtain $C$. Then $BB^*=R^{-1/4}\sigma_j R^{-1/4}$ and the variance sum equals $\operatorname{Tr}[(R^{-1/4}\sigma_iR^{-1/4})CC^*]$. This mask averages nested threshold projections on columns. For each threshold result $E$, every entry of $E^*E$ equals the corresponding entry of $B^*E$ or $E^*B$ by nesting. Thus $\|E\|_4^4\le2\|E\|_4^2\|B\|_4^2$. Convexity and Hilbert--Schmidt duality prove the claim.

On targets with $V_R\le16$, (9B.1) gives expected loss at most $\delta\sqrt d$ using $O(M/(d\delta^2))$ copies, by taking $\alpha=c\delta\sqrt d$ since $\|O_x\|\le d^{-1/2}$. The same guarantee holds uniformly by minimax. Indeed every finite subset admits such a measurement by finite minimax against priors, and measurements reporting in the compact target set are weakly compact (entrywise bounded measures with fixed total identity). Continuous losses give the finite intersection argument. To avoid any measurable-selection issue across rounds, reduce each fixed-$R$ POVM $E(dS)$ to finite support: since $q_R(\sigma-S)=q_R(\sigma)-2\langle\mathcal A_R(\sigma),S\rangle+q_R(S)$, the expected loss on every $\sigma$ depends only on the finite-dimensional operator moments $\int E(dS),\ \int s_i E(dS),\ \int q_R(S)E(dS)$ in a real Hermitian basis. Normalizing by the trace measure and applying Carath\'eodory's theorem produces a finitely supported POVM on the compact target set with identical expected loss and normalization, turning the multi-round procedure into a finite branching tree with no extra copies.

Start at $R=I,d=1$. Until $d\asymp1/D$, take $\delta=c(Dd)^{-1/4}$, obtain a target $S$, and replace $R,d$ by $R/2+S+dI,3d/4$. Except with probability $\delta$, the error has $V_R\le1$. In the new metric its square-root loss increases by at most $\sqrt2$ by inverse order and contraction on both sides. The new $V(S)\le1$ since the reference dominates $S$ and $\operatorname{Tr}S=1$. Thus the true target remains eligible by the triangle inequality. Empty sets trigger rejection. The failure sum is small and cost $O(MD)$ by geometric summation. The final trace of $R$ is $O(1)$ by the update. Now take $\delta=c\varepsilon^2$. With high probability on members, $w=q(G/a-S)\le g=c'\varepsilon^2/\sqrt D$ for any prescribed small $c'$. On distant instances $w\ge4g$ by trace duality above.

Verify by averaging the two-copy kernel $\sum_\mu w_\mu(H_\mu'-s_\mu I)^{\otimes2}$ over pairs, where $H_\mu'$ is a Hermitian orthonormal eigenbasis of $\mathcal A$, $w_\mu$ its eigenvalues and $s_\mu=\operatorname{Tr}SH_\mu'$. The unshifted kernel is the swap times the entrywise weights on basis pairs, of norm $O(\sqrt D)$. Contractions with states obey the same bound. The mean is $w$, and variance on $t$ copies is $O(D/t^2+\sqrt D\,w/t)$. Disjoint pairs cancel, equal pairs use the norm bound, and a shared position leaves the variance of $\mathcal A(G/a-S)$, bounded by its squared Hilbert--Schmidt norm $\le w/\sqrt d$. Chebyshev at threshold $2g$ costs $O(Du)$. Together with tomography this proves $O(F)$.

\textbf{Limits of a single quadratic form.} In the classical example in Appendix~\ref{app:channels}, adding $\delta I$ to both forms changes the cross product to $-3/50+9\delta/200$, still negative for $0<\delta<4/3$. For a single quadratic form dominating squared full diamond norm on unnormalized differences, let $E_i=|i\rangle\langle i|\otimes\mathrm{diag}(1,-1,0,\ldots)$. Each $E_i$ and every signed sum are EB channel differences of full norm two. The sign average of the form on the sum is at least $4a$, since all cross terms cancel.

\subsection{Proof of the weighted path bound and the selection rule}
\label{app:ch-9C}

Purify copies by $\psi$, total vector $\Psi$. Use $z=e^{-tS/2}\Psi$ with measure $dt$ at the root, giving edge mass $\langle z,F_ez\rangle$. Send $x=B_e^{-1/4}z$ if $\alpha=1$, else $y=s(s+T)^{-1}x$ with measure $\sin(\pi\alpha)s^{\alpha-2}ds/(\pi\alpha)$. Spectral integration sends $\langle y,Tf(T)y\rangle$ to $\langle x,T^\alpha f(T)x\rangle$ for $f=1,\log$. This conserves mass. At each node with sum $S'$, operator convexity gives $\sum F_e\log F_e\ge S'\log S'-S'\log(\#e)$. Divide by $h_j$ and sum. Child logarithms cancel, root contributes $\langle\Psi,\log S\,\Psi\rangle\ge-K$, hence $\sum h_j^{-1}\int\langle z,F_e\log B_e\,z\rangle\lesssim l+K/h_1$.

For $N=\sum_{i\in j}(I-\psi\psi^*)_i$, the root integral of $\mathrm{Re}\langle z,NSz\rangle$ vanishes by differentiation. Earlier $B_e$ commute with $N$. Integrate
$\mathrm{Re}\langle x,N(x-y)\rangle=\|\sqrt N(x-y)\|^2+s^{-1}\mathrm{Re}\langle y,NTy\rangle$
against $\sin(\pi\alpha)s^{\alpha-1}ds/\pi$. Parent real parts dominate $\alpha$ times child integrals, so the level sum is nonpositive. Here set $w=T^{\alpha/2}z,\ u_s=(s+B_e)^{-1}w,\ d\mu=ds/(\pi\sqrt s),\ d\nu=2s\,d\mu$. Then
$\int\langle u_s,f(B_e)u_s\rangle d\nu=\langle z,F_ef(B_e)z\rangle$, and $\int\langle u_s,B_eu_s\rangle d\mu$ is half the mass. For $G=G_{eX}$,
$\mathrm{Re}\langle u_s,NG u_s\rangle\ge-Ct_j\gamma_e^2v_j\langle u_s,G u_s\rangle$.
After congruence by $G^{-1/2}$ each site's Hermitian part equals identity minus the outer product of $\cosh(A)\psi$ plus that of $\sinh(A)\psi$, $A=\gamma_e(X-\langle X\rangle)/2,\ \|\cosh(A)\psi\|^2\le1+C\gamma_e^2v_j$.
Insert $B_e^{-1/2}=\int(s+B_e)^{-1}d\mu,\ w=(s+B_e)u_s$ in the nonpositive sum. For $e(u_s)=\langle u_s,Nu_s\rangle/t_j$ this gives $\sum_e\int e(u_s)d\nu\lesssim\sum_e\gamma_e^2v_j\Pr(e)$ including ancestor integrals. Splitting sites along $\psi$ bounds the centered mean form by $2\sqrt{v_je(u_s)}\|u_s\|+2R_j^{\rm bd}e(u_s)$. Multiply by $\gamma_e$, absorb into $C\gamma_e^2v_j\|u_s\|^2+C e(u_s)$, use $\log B_e\ge\log G_{eX}$ at maximal positive violation and the zero lower bound otherwise. Summing proves (9.1).

\textbf{Single-level selection.} For $h,k\ge0$, suppose at most $e^h$ candidates each have at most $e^h$ tests with norm and current target second moments $\le C/v,\ 0<v\le1$. Every target satisfies some candidate with means $\le0$. In $O((h+k+1)/v)$ copies return a candidate, reject or retry. Retry probability is $\le1/4$ on any state. On targets rejection or returning violation above one costs probability $\le e^{-k}$.

Combine effects $E_i$ via $S=\sum E_i,\ E_i/(1+\alpha)\le S(S+\alpha I)^{-1}\le S/\alpha$ by inverse order. Combine empirical $X^2$ tails above $2C/v$, $\alpha=e^{-C'(k+1)}$. Bernstein with $\mathrm{Var}X^2\le C^2\langle X^2\rangle/v^2$ gives exponentially small target error after summation and rejection above .99 if any second moment exceeds $3C/v$. Otherwise apply (9.1) with $h_1=h+k+2,K=2k+10,\gamma=cv,t=C''h_1/v$, rejecting on empty. Expected nonempty violation is $O(c+1/(cC''))$, making probability above $1/4$ below .05. On fresh copies combine returned tests' tails above $1/2$, retrying on detection. Bernstein gives exponentially small detection below $1/4$ and exponentially small escape above one on targets. Increase constants for both guarantees.

\subsection{Rectangular quadratic test}
\label{app:ch-9D}

For $\omega$ of dimension $n\le2sb,\ s\le a$, let
$\mathcal T X=PXR+RXP-P'XR'-R'XP'$ for nested projections $P'\le P,R'\le R,PR=0$. Assume $\|\omega\|,\|B\|\lesssim1/s,\ B=B^*=\mathcal TB$. Distinguish $w=\|\mathcal T\omega-B\|_2^2\le g$ from $w\ge4g$ for $g\ge z^2/(sb)$, $0<z\le1$, with false rejection $\le e^{-AsM}$ and miss below .01.

Take Poisson mean $t=C_A sbM/z^2$, accepting above $2t$ copies or first Schur row above $h=\lceil C_*t/s\rceil$. For Hermitian orthonormal image basis $H_i,\ c_i=\mathrm{Tr}BH_i$, reject above $2t^2g$ for
\[
U=\sum_i(\sum_{j\ne k}H_i^{(j)}H_i^{(k)}-2tc_i\sum_j H_i^{(j)}+t^2 c_i^2 I).
\]
It commutes with diagram cutoff $P_h$. The diagram law equals that of a random word of eigenvalue letters under Robinson--Schensted--Knuth since both weights equal tableau count times Schur polynomial. Counting increasing (weak) subsequences bounds row failure by $\binom{n+h-1}h(Ct/s)^h/h!<.001$ for $h\ge n$ and large $C_*$.

Purify with equal environment. In the symmetric Fock space coherent amplitude $\alpha$ equal to $\sqrt t$ times the purification gives Poisson weights and $\alpha\alpha^*=t\omega$ as matrices. In Gaussian polynomial coordinates normalized occupations are $Z^p/\sqrt{p!}$, creation multiplies and annihilation $a_i$ differentiates. Cutoff polynomials have degree $\le nh$, paired diagrams, and are stable under differentiation by one-box symmetric-group branching (A. Okounkov and A. Vershik, \emph{A new approach to representation theory of symmetric groups}, Selecta Math. \textbf{2}, 581--605, 1996; R. P. Stanley, \emph{Enumerative Combinatorics}, Vol. 2, Cambridge Univ. Press, 1999)~\cite{OkounkovVershik1996,Stanley1999}, hence translation and scaling. Put $\tilde a_i=a_i-\alpha_i,\ N=\tilde a^*\tilde a$. For a cutoff vector $p$, $v=r^Np,\ 1/2\le r\le1$, removing displacement gives $e^{-t/2-r\alpha\cdot Z}p(rZ+\bar\alpha)$ by Gaussian translation. Thus in $\tilde a$ coordinates this is a displacement by $-r\alpha$ of a cutoff polynomial.

Let $D_i=H_i\otimes I,\ v_i=D_i\alpha,\ A_i=v_i^*\tilde a,\ B_i=\tilde a^*D_i \tilde a,\ m_v=\langle v,Nv\rangle$. Then
$\sum(\|A_iv\|^2+\|B_iv\|^2)\lesssim h m_v$.
Indeed the Gram norm of $v_i$ is at most $t\|\omega\|$ by Hilbert--Schmidt orthogonality. Complete the basis and change to matrix units for $B_i$. The creation map $(w_\beta)\mapsto(\sum_\beta a_{i\beta}^*w_\beta)_i$ has Gram blocks $n\delta_{\beta\gamma}I+\sum_i a^*_{i\gamma}a_{i\beta}$. The latter term sums swaps with an extra environment index, hence has eigenvalue column minus row of the added box by the Jucys--Murphy content formula (Okounkov and Vershik, 1996), at most $h$. Displacement adds at most $r\|\alpha\|=r\sqrt{t\|\omega\|}$ to map norm, using the rectangular amplitude matrix. Apply to $(\tilde a_{j\beta}v)_\beta$ still in the displaced space and sum over $j$.

For $Z_0=(\mathcal T\omega-B)\otimes I$, commuting once removes equal positions, giving the normally ordered identity
\[
U-t^2w=2t[(Z_0\alpha)^*\tilde a+\tilde a^*Z_0\alpha+\tilde a^*Z_0\tilde a]
 +\sum_i :(A_i+A_i^*+B_i)^2: .
\]
In the last sum the quartic part is $\sum_i(B_i^2-\tilde a^*D_i^2\tilde a)$, the cubic part is $2\sum_i(A_i^*B_i+B_iA_i)$ and the number-preserving quadratic part is $2\sum_i A_i^*A_i$. Their forms cost $O(hm_v)$ by the preceding estimate, Cauchy--Schwarz and the subtracted contraction $\sum H_i^2\le nI$. The pair coefficient $\sum v_iv_i^T$ has norm $O(h)$ and Hilbert--Schmidt norm $\le t$ because $\sum H_i\otimes H_i$ is swap times $P\otimes R+R\otimes P-P'\otimes R'-R'\otimes P'$. Takagi diagonalization and $|\langle \tilde a_i^2\rangle_v|\le n_i+\sqrt{n_i}\|v\|,\ n_i=\|\tilde a_iv\|^2$, give $O(hm_v+t\sqrt{m_v}\|v\|)$. Also $\|Z_0\alpha\|^2\lesssim hw,\ t\|Z_0\|\lesssim h$.

Take $p=e^{\pm x(U-t^2w)/h}P_h|\alpha\rangle,\ r=e^{-Kx},\ K=\log(2)/x_0$. Here $x\in[0,x_0]$. Conjugating by $r^N$ multiplies each creation by $r$ and each annihilation by $r^{-1}$ in displaced coordinates. Differentiating $v$ adds $-KNv$, so
\[
\tfrac12(\|v\|^2)'\le-(K-C)m_v+C(t/h+t\sqrt{w/h})\sqrt{m_v}\|v\|.
\]
Complete the square and integrate to small $x_0$. The truncated exponential moment $\langle\alpha|P_he^{\pm x(U-t^2w)/h}P_h|\alpha\rangle$ equals $\langle\alpha|v\rangle$ since $N|\alpha\rangle=0$ and $U$ preserves cutoff, hence is bounded by $\exp[Cx_0^2(t^2/h^2+t^2w/h)]$. Error requires deviation $\ge t^2(g+w)/3$. Exponential Markov with $t^2/h^2\le sM,\ t^2g/h\gtrsim C_AsM/C_*$ proves the claim. Cutoffs only increase misses.

\subsection{Proof of local exclusion}
\label{app:ch-9E}

Use the notation of Appendix~\ref{app:channels}. We maintain a single set of possible filtered targets, initialized to the entire filtered image. Each constraint intersects this set, and emptiness triggers rejection.

\textbf{Relative lists.} For $1/(2rb)<x\le1$ enumerate $e^{O(M/x)}$ matrices covering each target by $\pm(B-\sigma)\le\eta(\sigma+xI)$ for small fixed $\eta$. Whiten the dictionary sum by $(\sigma+xI)^{-1/2}$, giving $A=\sum v_iv_i^*\le I,\ \mathrm{Tr}A\le1/x$. Starting at zero keep $S$ between barriers $j(1\pm\delta)A\pm hI,\ h=10/(\delta x)$, maintaining both traces of $A$ times inverse gaps $\le\delta/10$. Advance $j$ by one. New upper and lower gaps $X,Y$ remain positive since $A$ is bounded by $\delta/10$ times the old lower gap. For upper potential decrease $u'$ and lower increase $v'$, rank-one inversion permits adding $tv_iv_i^*$ if
\[
v_i^*(X^{-1}AX^{-1}/u'+X^{-1})v_i\le1/t\le
 v_i^*(Y^{-1}AY^{-1}/v'-Y^{-1})v_i .
\]
By inverse differences $u'\ge(1+\delta)\mathrm{Tr}[(AX^{-1})^2]$, $v'\le(1-\delta)\mathrm{Tr}[(AY^{-1})^2]$. The lower potential at most doubles. Hence summed bounds are respectively $\le1/(1+\delta)+\delta/10$ and $\ge1/(1-\delta)-\delta/5$. Choose a strict pair. After $j=\lceil h/\delta\rceil$ steps averaging errs by $\le2\delta I$. Undo whitening. Coefficients are $\le3$. Delete those below $\delta x/j$ and round down geometrically by $1+\delta$, adding error $\le\delta xI+\delta B_{\rm old}$. Small $\delta$ works with $O(1+\log(1/x))$ choices each.

\textbf{Subspaces.} Halve $x_j=4/(s2^j)$ to first $x_J\le1/(rb)$. Put
\[
q=J+1,\quad g_*=c_*z^2/(sb),\quad G_*=g_* /(100q),\quad
 g_j=g_*+c_*z^2\lambda x_j/q .
\]
From $P_0=P,R_0=R$ maintain $\mathrm{Tr}(P_j\sigma P_j-x_j I)_+\le G_*/x_j$ on both sides. For $x=x_{j+1}\ge2/s$ skip. The target norm bound $2/s$ preserves the invariant on skipped steps. If $s=1$, skip $x=2$ and start the relative list at the next point $x=1$. If $s\ge2$, every call has $x<2/s\le1$. Also $x>1/(2rb)$ by minimality of $J$. If $J=0$, there is no relative list call.

At each unskipped step, \textbf{before compression}, retain only list entries $B_i$ admitting a currently feasible target $\sigma_i$ with
\[
-\eta(\sigma_i+xI)\preceq B_i-\sigma_i\preceq\eta(\sigma_i+xI).
\]
This filter uses only the known feasible set and the recorded constraints. Reject on emptiness. Every feasible target keeps a match by the covering property. Now compress the retained $B_i$ to $P_j$, keeping the same notation. For every ordered pair form $Q=\mathbf1_{B_i-B_k>xI/32},\ p=x\mathrm{rank}Q+G_*/x$. For every feasible $\sigma$, the invariant at $x_j=2x$ gives $\mathrm{Tr}(Q\sigma)\le2x\mathrm{rank}Q+G_*/(2x)\le2p$. Applying this bound to each witness $\sigma_i$ gives the deterministic prediction bound for every retained entry and every such $Q$,
\[
\mathrm{Tr}(QB_i)\le(1+\eta)(2x\mathrm{rank}Q+G_*/x)+\eta x\mathrm{rank}Q\le3p .
\]
For any target $\sigma$ matched to $B_i$, $|\mathrm{Tr}(Q(B_i-\sigma))|\le\eta(\mathrm{Tr}(Q\sigma)+x\mathrm{rank}Q)\le3\eta p$. Choose $3\eta\le\eta'=10^{-3}$. For each candidate test both signed prediction errors divided by $\eta'p$, minus one. For $m_i=\mathrm{Tr}(QB_i)$ we have $|m_i|\le3p$ by the match to $\sigma_i$. Since $Q^2=Q$, every feasible $\sigma$ satisfies $\mathrm{Tr}[\sigma(Q-m_iI)^2]\le2\mathrm{Tr}(Q\sigma)+2m_i^2\le4p+18p^2$. Thus the test norm and target second moment are $O(1+1/p)=O(1+x/G_*)$ since $p\ge G_*/x$. Use the selection rule of Subsection~\ref{app:ch-9C} with confidence parameter $C_A sM$, retaining states within $2\eta'p$ of all returned predictions. Discard entries with no surviving match.

Surviving matches differ by $\le6\eta'p$ on every projection. Their own projection gives $\mathrm{Tr}(B_i-B_k-xI/32)_+\le6\eta'G_*/x$. Delete the space above $x/2$ of any surviving match $B_k$. Every remaining subprojection $Q'$ satisfies
\[
(1-\eta)\mathrm{Tr}Q'\sigma\le(1/2+1/32+\eta)x\mathrm{rank}Q'+6\eta'G_*/x ,
\]
preserving the invariant. Reversing the comparison bounds deleted mass below by $cx$ times deleted rank minus $CG_*/x$. Repeat on $R_j$. Summing against one final survivor bounds the sum of deleted ranks times $x_j$, since $\sum_{j<J}G_*/x_{j+1}=O(1)$.

For $Q_j=P_j+R_j$ we have $Q_j\sigma Q_j\le2x_j Q_j+E_j,\ E_j\ge0,\ \|E_j\|_2\lesssim\sqrt{g_*}$. On each side compression decreases ordered eigenvalues. For $y\in(x_i,2x_i],i<j$, use $y^2\le4x_i(y-x_{i+1})$ and the invariant at $i+1$, costing $8G_*$ per group. For the lowest use $(y-x_j)^2\le x_j(y-x_j)$. Positive blocks are bounded by twice their block diagonal.

\textbf{Centers.} Put $P_{J+1}=R_{J+1}=0$, taking $\mathcal T_j$ between consecutive pairs. Clipping $Q_j\sigma Q_j$ at $2x_j$ costs $O(\sqrt{g_*})$ in Hilbert--Schmidt norm by eigenvalue comparison. Cross dictionary terms including adjoints have weighted norm sum $\le2\sqrt\lambda$ by sector masses. Enumerate averages of $\lceil4\lambda/g_j\rceil$ normalized terms at this scale with zero padding. Sampling proportional to weighted norms gives expected squared error $\le g_j$. Apply $\mathcal T_j$ and project metrically onto its image with norm $\le4x_j$. Nonexpansiveness and clipping give a $C_5\sqrt{g_j}$ match. Discard unmatched centers.

For $D_1=B_k-B_i,\ h=\|D_1\|_2>8C_5\sqrt{g_j}$ test $i$ by $8(D_1-\mathrm{Tr}(B_iD_1)I-h^2I/4)/h^2$. A match gives mean $\le-1$, a match to $k$ gives $\ge5$. Select and retain states within $C_6\sqrt{g_j}$ of the returned center, $C_6=9C_5$. Norm and second moment are $O(1+x_j/g_j)$, since
$\mathrm{Tr}\sigma D_1^2\le2x_jh^2+C\sqrt{g_*}\,8x_jh\lesssim x_jh^2$
and a match to $i$ gives $|\mathrm{Tr}B_iD_1|\lesssim\sqrt{x_j}h+\sqrt{g_j}h$.

Use Subsection~\ref{app:ch-9D} independently at $C_6^2g_j$ with its precision parameter a sufficiently small constant times $z$. Indeed $\|\tau\|\le8/s$ gives $\|\mathcal T_j\tau\|\lesssim1/s$, and the reported centers have norm at most $4x_j$. If all actual squared errors are below $4C_6^2g_j$, telescoping against one survivor bounds cross trace error by $3C_6\sum\sqrt{h_j'g_j}$, where $h'_j$ is twice total deleted rank (expand deleted rows and remaining rows with deleted columns). At the final layer take $h'_J=2rb$ since the remaining left subspace has rank at most $rb$, so the cross block plus its adjoint has rank at most $2rb$. Thus $\sum h_j'x_j=O(1)$. For $J>0,\ \sum g_j/x_j\le5c_*z^2\lambda$ geometrically. For $J=0,\ 2rb\,g_0\le4c_*z^2\lambda$ directly. Cauchy--Schwarz with small $c_*$ contradicts distance. Thus any completed distant history has a far layer.

Subspaces cost $O(M/G_*)$ per step since $sx\le4$. Centers cost $O(M(\lambda/g_j+s)(1+x_j/g_j))$. Use $\lambda/g_j\lesssim rb/z^2,\ \sum x_j/g_j\lesssim q^2/(z^2\lambda),\ 1/\lambda\le16b/z^2$. Including verification costs $O_A(sbML^2/z^4)$ successes. Retries multiply expected cost by at most $4/3$ conditionally. Accept above 400 times the one-pass budget, costing below .005 by Markov. Sum target first-error probabilities over $O(q)$ stages with geometric retry factor $4/3$. Enlarging constants gives $e^{-AsM}$, while any far layer suffices for rejection above .97.

\textbf{Application to the three channel geometries.} In the multiscale-rank channel for $k\ge3$ each whole-group pair even admits a separate exact EB match. For distinct groups draw uniform basis vectors $p,q$ in them and a uniform cube root $\zeta$ of unity. Average outer products of
$(\sqrt{r_i}p+\zeta\sqrt{r_j}q)\otimes(p-\zeta q)/\sqrt2$
and add $(I-P_i-P_j)\otimes I/a$. The reference marginal is identity. Phase averaging gives $ij$ block $-\sum_{p,q}|pq\rangle\langle qp|/(2\sqrt{r_i r_j})$. Mixing this channel with $B$ at weight $2/(k-1)$ matches the block. Diagonal groups already match. The matches can depend on the pair.

This proof uses no recursive estimation of a global competitor. All three geometries have the required lists directly. In the concentrated-input channel, deleting coherence gives an EB matrix and noise divides its two coherence coefficients by four. In the balanced-block channel, the forward normalized cross coefficients sum to at most
$\|V|0\rangle\|\sum_i\|W|i\rangle\|/\sqrt{nrs}\le1/\sqrt r$,
and the reverse sum is at most $1/\sqrt s$, again before division by four. In the multiscale-rank channel, $Z=-\sqrt\rho F_s\sqrt\rho$ with $\rho=\sum_iP_i/(kr_i)$ separates the channel from PPT. The groups coincide with the witness's dyadic frames, including after adding the uniform reference component. Separate exact matches survive noise since output traces of differences vanish and reference replacement has no cross blocks. Rounding costs at most $2z$ more. For $k=2$ use the balanced-block channel with reversed sign. Conversely the dyadic expansion before rounding bounds the full diamond norm by $3l$ times the maximum normalized block error against one competitor. The multiscale-rank channel makes this logarithm sharp for that conversion.

\subsection{Norms of random projection sums}
\label{app:ch-9F}

Use the notation of Appendix~\ref{app:channels}. The following bounds fail with probability below $D^{-15}$, also after deleting one column. For even $h\asymp L$, long cycle $\gamma$, $e_\pm=h+1-\#\pi-\#(\gamma^{\pm1}\pi)\ge0$ by transposition distance, Wick expansion of a standard complex Gaussian square matrix gives
$\sum_{\pi\in S_h}r^{-e_\pm}=r^{-1}\mathbb E\mathrm{Tr}[(GG^*/r)^h]\le C^h$ for $r\gtrsim h$. Here $\#$ counts cycles. Columns run along $\pi$, rows along $\gamma^{\pm1}\pi$. Integrate the two-net Gaussian tail.

\begin{itemize}
\item Full columns, $n\le d$, give $\|\sum P_i\|\lesssim1$ by Gaussian normalization. Also $\|\sum w_iP_i^\Gamma\|\lesssim1$ for $\sum w_i^2\lesssim d,\ |w_i|\le K'\le\min(x,y),\ 1\le K'\le\sqrt{\max(x,y)}$. Replace spherical denominators by powers of $d$. Free cycle labels of length $j$ cost $Cd(K')^{(j-2)_+}$. Opposite wiring bounds the moment by $dC^h\sum_\pi x^{-e_+}y^{-e_-}(K')^{h-2\#\pi+f}$ with $f$ fixed points. Deleting them preserves defects. On remaining length $l$, $|\gamma\pi|+|\gamma^{-1}\pi|\ge|\gamma^2|\ge l-2$. Thus $e_++e_-\ge h-2\#\pi+f$, including identity. Absorb weights leaving the square root of the larger dimension for summation. Apply Markov. Negative indicators allow $K'=1$.
\item Products, $x,y\gtrsim L,\ n\le vd,\ v\ge1$, give $\|\sum(P_i-I/d)\|\lesssim\sqrt v$ on mark-selected subsets. For $d$ unweighted terms permutations $\pi,\sigma$ allow at most $d^{\min(\#\pi,\#\sigma)}\le x^{\#\pi}y^{\#\sigma}$ labelings. Two square-matrix sums give $dC^h$, all equality patterns nonnegative. Center by independent subtraction and Jensen, exchange copies by random signs, then split by Schatten triangle at cost $2^h$. Only even multiplicities survive. For $j\le h/2$ labels the assignment count grows by at most $(vd/(d-j+1))^j\le2v^{h/2}$. Restore all patterns and apply Markov.
\item Even with small $y\le x,\ n\asymp d,\ n\le d$, product sums have bounded norm. Condition on $\|\sum B_i\|\lesssim x$ by a net and factorial moments. Use first-factor Gaussians of variance $1/x$, losing at most two upon normalization except exponentially rarely. Wick gives $x^{\#(\gamma\pi)-h}$ times the trace of the ordered product of $B$'s summed over independent cycle labels. Open repeated labels with $v\mapsto\sum_i B_iv\otimes|i\rangle$, apply controlled $B_i$ at intermediate occurrences and close by the adjoint. Singletons give $\sum B_i$. Since $\sum B_i^2=\sum B_i$, interlaced cycles cost at most $y(Cx)^{\#\pi}$. Use the $x$-sum. Factors may be exchanged.
\item For both models $n\asymp vd$ gives $\|\sum|t_i|\mathrm{Tr}_yP_i/y\|\lesssim\max(v,K/y)$. The $j$-th moment of $x\langle u,\mathrm{Tr}_yP_i u\rangle$ is $\le j!$ by spherical moments. At $c/K$ the weighted centered sum has log moment generating function $O(n/K^2)$ by expansion. Tail at $C'\max(n,xK)$ is $\le e^{-cC'\max(n/K,x)}$, enough for the input net.
\end{itemize}

\subsection{Parallel lower bounds for a hidden input subspace}
\label{app:ch-9G}

Assume $a\ge b$. For parallel calls choose a Haar isometry $U:\mathbb C^b\to\mathbb C^a$, and put
$P=(U\otimes I)\Phi_b(U^*\otimes I),\ H_0=UU^*/b$.
Transmit the conjugate image perfectly and depolarize elsewhere. Relative to complete depolarization the Choi matrix is
$B=I+b^2(P-H_0\otimes I_b/b)$.
It has the correct marginal and reaches the endpoint. Put $Z=\mathbb E B^{\otimes T}-I,\ S=\operatorname{sign}Z$. Any parallel input with transposed marginal $R$ gives trace difference bounded by
$b^{-T}\|\sqrt R Z\sqrt R\|_1\le b^{-T}\operatorname{Tr}R|Z|$
by positive and negative parts. The normalized output trace of $|Z|$ commutes with global input unitaries and permutations. Hence by Schur--Weyl duality it is scalar per diagram. For a diagram of column heights $h_i$ use
$w=\bigotimes_i(e_1\wedge\cdots\wedge e_{h_i})$
with normalized wedges. This highest-weight vector belongs to the diagram since its weight is the row lengths and all raising operators annihilate it. Write $\omega=ww^*\otimes I/b^T$.

Retain the event $\mathcal G$ that $\operatorname{Tr}\Pi_h H_0\le C h/a$ for all coordinate prefixes. Each column has prefix mass moments $h^{\overline j}/a^{\overline j}$, so by convexity $\mathbb E\exp((a/2)\operatorname{Tr}\Pi_hH_0)\le2^h$. Sum the exponential tails for arbitrarily small failure $\delta$. Removing bad terms from $\operatorname{Tr}\omega S Z$ costs at most $\sqrt\delta+\delta$ by Cauchy--Schwarz with positive $B^{\otimes T}$ and trace preservation. Indeed $\operatorname{Tr}\omega S(\mathbb E B^{\otimes T})S\le1$ since symmetry permits replacing $ww^*$ by the normalized diagram projector, which commutes with $S$, and $S^2\le I$. This factor uses the untruncated average.

For $M_j=\mathbb E\mathbf1_{\mathcal G}P^{\otimes j}$,
$\|M_j\|\le e^j j!/(ab)^j$. Drop the indicator in positive order. In the Schur decomposition of $\phi_b^{\otimes j}$, diagram $\lambda$ has weight $u_b f_\lambda/b^j$, with $u_d$ the unitary representation dimension and $f_\lambda$ the permutation dimension. Embedding and twirling on $a$ leaves mixed representation factors and paired maximally entangled multiplicities. Thus the eigenvalue is $f_\lambda/(b^j u_a)$. The hook-content formula (Stanley, 1999) gives $u_a/f_\lambda=\prod_{(i,l)\in\lambda}(a+l-i)/j!$, and each column has geometric mean at least $(a!)^{1/a}\ge a/e$.

Expand $Z_g=\mathbb E\mathbf1_{\mathcal G}(B^{\otimes T}-I)$ by nonempty subsets. Different subsets are orthogonal in $\operatorname{Tr}\omega Z_g^2$ by tracing any private output. For $j$ selected slots with input marginal $\rho$ of $w$, output centering is an orthogonal Hilbert--Schmidt projection commuting with right multiplication by $\sqrt\rho$. The contribution is at most
\[
b^{4j-j}\operatorname{Tr}(\rho\otimes I) M_j^2
 \le b^{3j}\frac{e^j j!}{(ab)^j}
 \mathbb E\mathbf1_{\mathcal G}\operatorname{Tr}\rho H_0^{\otimes j}.
\]
Selecting $l$ positions in a height-$h$ column leaves the normalized antisymmetric projection in the prefix by unitary invariance. Its contraction is the mean order-$l$ principal minor of the prefix of $H_0$, at most $(Ch/(ah))^l$ by Hadamard and symmetric means. Multiply columns and sum subsets. Cauchy--Schwarz bounds the remaining difference by $(\sum_{j\ge1}(CTb^2/a^2)^j)^{1/2}$. Thus $T=\Omega((a/b)^2)$.

The same proof on the four-symbol hidden direction of Appendix~\ref{app:channels} replaces $P$ by $A$, uses $\|\mathbb E A^{\otimes j}\|\le j!/x^j$, and replaces output centering by a fixed traceless symbol matrix of bounded normalized second moment. The series becomes $\sum_{j\ge1}(CT\varepsilon^2/x^2)^j$. This gives $\Omega(a^2u)$ parallel calls through $\varepsilon=1-h$, even when a symbol probability vanishes. For fixed $b$ and $1-h<\varepsilon\le R_{\diamond,K}$, use the independent endpoint lower bound $\Omega((a/b)^2)$ just proved for the hidden input subspace, and monotonicity from that endpoint. Here $u=O(1)$. For $a<b$ one necessary call already gives this lower bound. Together with tomography this gives $\Theta_b(a^2u)$ for parallel testing throughout the nonempty half-diamond range.

\textbf{Precision-dependent Choi bound.} For $x=\lfloor a/2\rfloor$ large, $1\le j\le C\log(2x)$ integral and $\varepsilon\le c/j^2$, all three parallel Choi tests require
\[
\Omega\left(\frac{x^{\,2-2/(j+4)}}{\varepsilon^2j^4\log(2x)}\right).
\]
Use the sparse four-symbol construction with $j$ square nodes and $\lambda=C_0\varepsilon$. The projection sum bound gives constant slack on deleting one column since $\lambda j^2$ is small. Extract a fixed mixed branch, multiplying the signal by the reciprocal branch weight. Condition on the independently drawn branch string. The remaining active channel has one Haar input direction and a fixed traceless output multiplier. In the preceding wedge proof take the prefix constant $C'\log(2x)$, making discarded probability below $x^{-20}$. The difference of the two truncated averages vanishes through order $j+3$ by moment matching, including order zero. At order $l$ its scalar coefficient is at most $2(C\lambda j^2)^l$. Thus the squared bound is
$4\sum_{l\ge j+4}(CT\lambda^2j^4\log(2x)/x^2)^l$.
Taking the ratio at most $c'x^{-2/(j+4)}$ gives trace error at most $C(c')^{(j+4)/2}/x$ per replacement besides the cutoff error. Choose $c'$ small and sum over $O(x)$ columns before conditioning. Fixed positive gaps do not permit $j$ growing without bound.